\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{notation}[theorem]{Notation}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}
\newcommand{\Qlbar}{\overline{\QQ}_\ell}
\newcommand{\Fl}{\FF_\ell}
\newcommand{\Flbar}{\overline{\FF}_\ell}
\newcommand{\GQ}{G_{\QQ}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\gsp}{\mathfrak{gsp}}
\newcommand{\spl}{\mathfrak{sp}}
\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Lie}{\mathrm{Lie}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\tr}{\mathrm{tr}}

\newcommand{\disc}{\mathrm{disc}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\rk}{\mathrm{rk}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}

\newcommand{\ord}{\mathrm{ord}}
\newcommand{\Li}{\mathrm{Li}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\lift}{\mathcal{A}_*}
\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}
\providecommand{\cHpole}{\hyperref[c:Hpole]{\textup{(H-pole)}}}
\providecommand{\cHsum}{\hyperref[c:Hsum]{\textup{(H-sum)}}}
\providecommand{\cHcomp}{\hyperref[c:Hcomp]{\textup{(H-comp)}}}
\providecommand{\cHrec}{\hyperref[c:Hrec]{\textup{(H-rec)}}}
\providecommand{\cHcompl}{\hyperref[c:Hcompl]{\textup{(H-compl)}}}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}
\newcommand{\atcsource}[2]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca/preprints/The-arithmetic-tensor-curve-December-30-2026/#1/paper.tex}{#2}}
\newcommand{\leanmod}[2]{\href{https://github.com/openai/math/blob/a2bbc6fd79ca/lean/OAI/NumberTheory/Langlands/#1.lean}{#2}}

\providecommand{\Zp}{\ZZ_p}
\providecommand{\Qp}{\QQ_p}

\begin{document}

\title[Integral images and a rank-44 sieve]{Maximal integral images and a quantitative sieve for a rank-ten reciprocal motive}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}

\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}

\dedicatory{Research manuscript}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Maximal integral images and a quantitative sieve for a rank-ten reciprocal motive}}
\date{1 January 2027}
\begin{abstract}
For a reciprocal double octic we bound the exceptional set of coefficient primes for which the rank-ten factor fails to have maximal integral image subject to its multiplier. The bound is $O(X\exp(-c(\log\log X)^2))$. The primitive exterior square then has no fixed vector in characteristic zero or in the residue field. We prove semisimplicity at every prime and give a finite certificate for full algebraic monodromy at all primes below $10^{10}$ on a Zariski dense family. The finite calculation and the sieve are independent of reciprocity on the arithmetic tensor curve. A separate conditional part gives effective bounds for fixed Frobenius traces.
\end{abstract}
\maketitle
\tableofcontents
\section{Main results}\label{sec:main}

An irreducible polynomial at an auxiliary place can rule out a
decomposition of the underlying representation. To control the
integral image one needs a residual statement as well. We use the
kernel of symplectic contraction on the exterior square and a family
of degree-five splitting fields. The estimate in \cref{thm:r4main}
concerns integral images, whereas the interval in \cref{B9}
concerns Zariski closures.
\subsection{Setting and standing facts}\label{ss:setting}
The objects and the facts quoted from the earlier papers of the series are fixed here. Let
\begin{equation}\label{eq:lift}
 \lift=\bigl((a_i,b_i)\bigr)_{1\le i\le4}=\bigl((1,2),\ (1,-9),\ (1,\tfrac79),\ (\tfrac17,-\tfrac12)\bigr),
 \qquad A_i=a_ib_i,\qquad \prod_{i=1}^4A_i=1 ,
\end{equation}
and $f_i(z)=(1-a_iz)(1-b_iz)$. More generally, a reciprocal tuple
consists of four ordered pairs of nonzero parameters with
$\prod_i a_i b_i=1$. We call it nondegenerate when $a_i\ne b_i$
in each row and $\prod_i s_i\ne1$ for all choices
$s_i\in\{a_i,b_i\}$. Ordered unit reductions at $p$ mean that
all eight entries are $p$-adic units and are reduced in their given order.

Let $X$ be the smooth projective toric threefold of~\cite[Section~4]{SevenVIII}, a
small resolution of the closure in $(\mathbb P^1)^4$ of the torus $z_1z_2z_3z_4=1$, and let $Y\to X$ be the
smooth projective cover with group $\Gamma_0=\{\pm1\}^4$ constructed there, given over the torus by the four
equations $y_i^2=f_i(z_i)$; it is defined over $\QQ$. Let $\chi\colon\Gamma_0\to\{\pm1\}$ be the product of the
four coordinates and $e_\chi=\frac1{16}\sum_{\sigma\in\Gamma_0}\chi(\sigma)\sigma^*$. The quotient of $Y$ by the
kernel of $\chi$ is the double cover $w^2=f_1(z_1)f_2(z_2)f_3(z_3)f_4(z_4)$ of $X$. In the coordinates
$z_i=x_{i+1}/x_i$ on $\mathbb P^3$, the indices being read modulo four, one has
$\prod_if_i(z_i)=(x_1x_2x_3x_4)^{-2}\prod_i(x_i-a_ix_{i+1})(x_i-b_ix_{i+1})$, so this double cover is birational
to the double octic
\[
 w^2=\prod_{i=1}^4(x_i-a_ix_{i+1})(x_i-b_ix_{i+1}),
\]
which is called \emph{reciprocal} because $\prod_iA_i=1$~\cite{SevenX}. The following facts are used.
\begin{enumerate}[label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)},leftmargin=11mm]
\item\label{F1} \emph{The involution and the two factors}~\cite[Section~3 and Theorems~3.1, 5.1, 6.1]{SevenX}.
 Since $f_i(1/(A_iz))=f_i(z)/(A_iz^2)$, the map $z_i\mapsto1/(A_iz_i)$ preserves the torus and the branch
 locus. It extends to $X$ and lifts to an automorphism $J$ of $Y$ with $J^2=\id$, defined over
 $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$ by $y_i\mapsto y_i/(\gamma_iz_i)$, where $\gamma_i^2=A_i$ and
 $\gamma_1\gamma_2\gamma_3\gamma_4=1$; it commutes with $\Gamma_0$, and its conjugate by an element of
 $\Gal(K/\QQ)$ is $J\circ\sigma$ with $\sigma\in\Gamma_0$, $\chi(\sigma)=1$. The operators
 $e_\pm=\frac12e_\chi(1\pm J^*)$ are therefore orthogonal idempotent correspondences of $Y$ defined over $\QQ$,
 with coefficients in $\ZZ[\frac12]$, and for every prime $\ell$
 \[
  W_\ell:=e_-H^3_{\et}(Y_{\Qbar},\Ql),\qquad U_\ell:=e_+H^3_{\et}(Y_{\Qbar},\Ql)\cong H^1_{\et}(E_{\Qbar},\Ql)(-1)
 \]
 have dimensions $10$ and $2$, where $E\colon y^2=\tfrac{10}{7}\,x(x-1)(x-\tfrac{35}{3})$.
\item\label{F2} \emph{Concentration and Hodge numbers}~\cite[Proposition~4.2]{SevenVIII},
 \cite[Theorem~3.1]{SevenX}. The projector $e_\chi$ is zero on $H^k(Y)$ for $k\ne3$. The Hodge structure
 $e_-H^3(Y(\CC),\QQ)$ has Hodge numbers $h^{3,0}=h^{0,3}=1$, $h^{2,1}=h^{1,2}=4$.
\item\label{F3} \emph{Pairing.} The cup product restricts to a perfect alternating pairing
 $W_\ell\times W_\ell\to\Ql(-3)$, equivariant for $\GQ=\Gal(\Qbar/\QQ)$, and $W_\ell$, $U_\ell$ are orthogonal;
 this follows from \ref{F1}, because automorphisms preserve the cup product (\cref{lem:lat-MWU}).
\item\label{F4} \emph{Good reduction and traces}~\cite[Theorem~A and Proposition~7.1]{SevenIX},
 \cite[Section~4 and Theorem~5.1]{SevenX}. For a prime $p\notin S_0=\{2,3,5,7\}$ the reductions of the rows
 satisfy $a_ib_i\not\equiv0$, $a_i\not\equiv b_i$ and $s_1s_2s_3s_4\not\equiv1$ for all choices
 $s_i\in\{a_i,b_i\}$; under these conditions $Y$ has a smooth projective model over
 $\ZZ_{(p)}$ with its $\Gamma_0$-action. The lift $J$ acts after
 adjoining the $\gamma_i$. This is a finite \'etale base change
 because $2$ and all $A_i$ are units. The signed graph sums
 defining $e_\pm$ descend, since a change of these roots with
 fixed product permutes their terms without changing the signs. For $p\notin S_0$, $\ell\ne p$ and $q=p^r$ with $r\ge1$, put
 $a_q(E)=q+1-\#E(\FF_q)$. Then
 \begin{equation}\label{eq:traces}
  \Tr(F_p^r\mid W_\ell)=\tfrac12(D_q-C_q),\qquad \Tr(F_p^r\mid U_\ell)=-\tfrac12(C_q+D_q)=q\,a_q(E),
 \end{equation}
 where $F_p$ is a geometric Frobenius element, $C_q$ is the character sum of~\cite[Theorem~A]{SevenIX} and
 $D_q$ its twisted analogue~\cite[Section~4]{SevenX}; both are recalled in \cref{ss:data}. The twisted trace identity is proved in \cref{lem:twisted}.
 The untwisted formula of \cite[Proposition~7.1]{SevenIX} also
 holds with $\QQ_2$ coefficients at these odd $p$. Indeed $16e_\chi$
 is a signed sum of graphs. Compose each with the $q$-power Frobenius
 and apply the Lefschetz trace formula. The alternating traces are
 intersection numbers independent of the auxiliary prime. By \ref{F2}
 their signed sum is $-16$ times the middle trace, and we can divide
 in $\QQ_2$.
\end{enumerate}
The open part of $Y$ is geometrically irreducible. Indeed for
each $i$ the valuation along $z_i=1/a_i$ on the three-dimensional
torus is odd on $f_i$ and zero on the other $f_j$, so their square
classes are independent even over $\Qbar$. The four square roots
therefore generate a field of degree $16$ over the function field
of this torus. Its smooth projective model is geometrically
irreducible as well.
These facts are the geometric input and imply \cref{hyp:lat-geom}. From them and the general
theory one obtains the following properties, which are all that the arguments of
\cref{sec:data,sec:structure,sec:full,sec:obstruction,sec:generic,sec:joint} use; the references are given in
\cref{ss:general}.
\begin{enumerate}[label=\textup{(P\arabic*)},ref=\textup{(P\arabic*)},leftmargin=11mm]
\item\label{P1} For $p\notin S_0$ and $\ell\ne p$, $W_\ell$ is unramified at $p$ and
 $P_p(X)=\det(X-F_p\mid W_\ell)\in\ZZ[X]$ does not depend on $\ell$; its roots have complex absolute value
 $p^{3/2}$. The same polynomial is the characteristic polynomial of the crystalline Frobenius on
 $D_{\cris}(W_p)$.
\item\label{P2} $\GQ$ acts on $W_\ell$ through $\GSp(W_\ell)$ with multiplier $\chi_\ell^{-3}$, where
 $\chi_\ell$ is the cyclotomic character; $F_p$ has multiplier $p^3$, and
 \begin{equation}\label{eq:Rp}
  P_p(X)=X^5\,R_p\bigl(X+p^3/X\bigr),\qquad R_p\in\ZZ[Y]\ \text{monic of degree }5 .
 \end{equation}
\item\label{P3} $W_\ell$ is de~Rham at $\ell$ with filtration jumps
 (our Hodge--Tate weights, so $\Ql(1)$ has weight $-1$) $0,1,1,1,1,2,2,2,2,3$; in particular
 $\dim_{\Ql}\operatorname{gr}^0D_{\dR}(W_\ell)=1$. For $\ell\notin S_0$ it is crystalline.
\end{enumerate}
Write $\rho_\ell$ for the action of $\GQ$ on $W_\ell$,
$\mu$ for the symplectic multiplier and $w_r(p)=\Tr(F_p^r\mid W_\ell)$
for $p\notin S_0$, $p\ne\ell$. We abbreviate this trace to $w_r$
when $p$ is fixed. The \emph{algebraic monodromy group} $G_\ell$
is the Zariski closure of $\rho_\ell(\GQ)$ in $\GSp(W_\ell)$.
Group equalities in terms of absolutely irreducible summands are
understood after scalar extension to $\Qlbar$.
The Frobenius polynomials $P_p$ were computed for the ten primes $11\le p\le43$ (\cref{tab:frob}).

\subsection{The structure of the monodromy groups}\label{ss:thmA}
The following result holds at every coefficient prime using the
standing geometric facts. No reciprocity assumption is needed.

\begin{maintheorem}[Structure at every prime]\label{thm:A}
Let $\ell$ be a prime.
\begin{enumerate}
\item The representation $W_\ell$ of $\GQ$ is semisimple.
\item There are an integer $h_\ell\ge1$, integers $g_1,\dots,g_{h_\ell}\ge1$ with $g_1+\dots+g_{h_\ell}=5$, and
 an orthogonal decomposition into absolutely irreducible, pairwise non-isomorphic subrepresentations
 \begin{equation}\label{eq:thmA}
 \begin{gathered}
  W_\ell\otimes\Qlbar=\bigoplus_{i=1}^{h_\ell}D_i,\qquad\dim D_i=2g_i,\\
  \boxed{\;G_\ell=\Bigl\{(B_i)\in\prod_{i=1}^{h_\ell}\GSp(D_i)\ :\ \mu(B_1)=\dots=\mu(B_{h_\ell})\Bigr\}.\;}
 \end{gathered}
 \end{equation}
 In particular $G_\ell$ is connected, and $G_\ell=\GSp_{10}$ if and only if $h_\ell=1$, if and only if $W_\ell$
 is irreducible over $\Ql$.
\item If $\ell\ge5$ then every $g_i$ is at least two: either $h_\ell=1$, or $h_\ell=2$ and
 $W_\ell=D_4\oplus D_6$ with $D_4$, $D_6$ defined over $\Ql$, of dimensions $4$ and $6$.
\end{enumerate}
\end{maintheorem}

The indices in \eqref{eq:thmA} enumerate summands. When there are
two of different dimensions we instead write $D_4$ and $D_6$ with
subscripts indicating dimensions. Part~(3) uses the modularity theorem of Pan~\cite{Pan} for two-dimensional representations. The proof of
\cref{thm:A} uses only the Frobenius polynomials at $p=11,13,17$, so the theorem holds for every rational
fibre of the reciprocal family for which these three primes are good and whose reductions modulo them
coincide with those of $\lift$.

\subsection{Full monodromy}\label{ss:thmB}
The second result identifies primes with $h_\ell=1$.

\begin{maintheorem}[Full monodromy]\label{thm:B}
\begin{enumerate}
\item $G_2=G_3=\GSp_{10}$.
\item $G_\ell=\GSp_{10}$ for every prime $5\le\ell<10^7$ outside an explicit set $\mathcal U$ of $10\,389$ primes,
 whose least elements are $139$, $1747$ and $1913$. Hence
 \begin{equation}\label{eq:thmB}
  \boxed{\;\#\{\ell<10^7:\ G_\ell=\GSp_{10}\}\ \ge\ 654\,190\quad\text{out of }664\,579\text{ primes}.\;}
 \end{equation}
\item The set of primes $\ell$ with $G_\ell=\GSp_{10}$ has natural density one.
\item For every $\ell$ with $h_\ell=1$ the image of $\GQ$ in $\GL(W_\ell)\times\GL(U_\ell)$ is open in the
 group of $\Ql$-points of
 \[
  \mathbf G=\GSp_{10}\times_{\Gm}\GL_2=\{(A,B):\ \mu(A)=\det B\},
 \]
 and $\mathbf G$ is its Zariski closure.
\end{enumerate}
\end{maintheorem}

The larger computation of \cref{thm:interval} settles all primes of
$\mathcal U$ and extends the interval to $10^9$. The interval calculation in \cref{B9} extends it further to $10^{10}$.
The primes of $\mathcal U$ are undecided by the nine tests, including $1259$ below
$10^6$. A polynomial at $p=\ell$ or with discriminant divisible by $\ell$ is skipped.
Without Pan's theorem this initial
computation gives $G_\ell=\GSp_{10}$ for $69\,462$ of the primes $5\le\ell<10^6$.

\subsection{Exceptional primes and companions}\label{ss:thmC}
The proof of \cref{thm:B} alone does not give $h_\ell=1$ for every $\ell$.  The decomposition $4+6$ of \cref{thm:A}(3)
cannot be excluded by the formal character, which is the same for $\GSp_{10}$ and for its subgroup of
maximal rank $\{(A,B)\in\GSp_4\times\GSp_6:\mu(A)=\mu(B)\}$; and the Hodge--Tate weights of $W_\ell$ are not
regular, so that the automorphy lifting theorems do not apply to $W_\ell$. The third result records what can be
proved about an exceptional prime.

\begin{maintheorem}[Obstructions]\label{thm:C}
Let $\ell$ be a prime with $h_\ell\ge2$ and let $D\subset W_\ell\otimes\Qlbar$ be a nonzero proper
$\GQ$-stable subspace.
\begin{enumerate}
\item \textup{(No companion.)} Let $\ell'$ be a prime with $h_{\ell'}=1$, for instance $\ell'=3$, and fix an
 isomorphism $\iota\colon\Qlbar\to\overline{\QQ}_{\ell'}$. There is no continuous representation
 $D'\colon\GQ\to\GL_d(\overline{\QQ}_{\ell'})$, $d=\dim D$, such that
 \[
  \det(X-F_p\mid D')=\iota\det(X-F_p\mid D)\qquad\text{for all but finitely many primes }p .
 \]
\item \textup{(Regular weights.)} Assume $\ell\ge11$ and $\dim D=4$. Then either the Hodge--Tate weights of $D$
 are $1,1,2,2$, or they are $0,1,2,3$ and the semisimplified reduction of $D$ modulo $\ell$ becomes reducible
 after restriction to $\Gal(\Qbar/\QQ(\zeta_\ell))$.
\end{enumerate}
\end{maintheorem}

Part~(2) combines part~(1) with the potential automorphy theorem of Barnet-Lamb, Gee, Geraghty and
Taylor~\cite{BLGGT14}. In the remaining case $1,1,2,2$ the twist $D(1)$ has the Hodge--Tate weights of the first
cohomology of an abelian surface, and its complement has weights $0,1,1,2,2,3$.

\subsection{Frobenius polynomials}\label{ss:thmD}
Among the ten primes $11\le p\le43$ the quintic $R_p$ is irreducible, with Galois group $S_5$, for
$p=13,17,23,37,43$, and has a rational root for $p=11,19,29,31,41$:
\begin{equation}\label{eq:roots}
 R_{19}(4\cdot19)=R_{29}(-6\cdot29)=R_{31}(8\cdot31)=R_{41}(6\cdot41)=0,\qquad
 R_{11}=(Y-44)(Y+44)^3(Y+60).
\end{equation}
A root $pc$ of $R_p$ is a factor $X^2-pcX+p^3$ of $P_p$: the Frobenius polynomial of the Tate twist of an
elliptic curve over $\FF_p$ with trace $c$. The five primes of~\eqref{eq:roots} are those among the ten that
split in $\QQ(\sqrt5)$. The fourth result shows that such factors are nevertheless exceptional.

\begin{maintheorem}[Generic irreducibility]\label{thm:D}
The set of primes $p$ for which $P_p$ is irreducible over $\QQ$ has natural density one. More precisely, for
every Galois number field $K$ and every conjugacy class $c$ of $\Gal(K/\QQ)$, the polynomial $P_p$ is
irreducible for a set of primes of density one among the primes $p$ unramified in $K$ with Frobenius class $c$.
\end{maintheorem}

In particular $P_p$ is irreducible for a relative density-one set
of primes that split in $\QQ(\sqrt5)$, and the coincidence
observed in~\eqref{eq:roots} does not persist. The proof combines \cref{thm:B}(3) with Larsen's maximality
theorem~\cite{Larsen}. Elliptic factors are frequent at small primes in the whole family: among $107$ fibres
over $\FF_{17}$, $\FF_{19}$ and $\FF_{23}$ chosen at random with pairwise distinct classes $\{r_i,r_i^{-1}\}$,
$r_i=b_i/a_i$, the quintic has a rational root for $33$ (\cref{ss:sporadic}).

\Cref{thm:regularfinite} excludes the regular alternative for all sufficiently
large $\ell$ without giving an explicit cutoff. \Cref{thm:weyl,cor:rows,thm:joint-zero}
give the full Weyl group in density one, a family version and unconditional
prime bounds for algebraic relations.

\Cref{prop:integrality,cor:tracefield,thm:sparse} further rule out an effective
twist, constrain fields of traces of any summand and allow the obstruction to
companions to use a single common eigenvalue up to torsion on a sparse set.

\subsection{Conditional statements}\label{ss:thmF}
Part~II derives consequences of five hypotheses, labelled \cHpole, \cHsum, \cHcomp, \cHrec\ and \cHcompl\ and
stated in full in \cref{c:sec-hyp}. They are of the kind that would follow from the Langlands reciprocity
conjecture for $\GL_n$ over $\QQ$ together with the Riemann hypothesis for the corresponding $L$-functions; no
proof of them is claimed or used.

\begin{maintheorem}[Conditional]\label{thm:F}
\begin{enumerate}
\item If the hypothetical summand $D_4$ of \cref{thm:A}(3) has a continuous $3$-adic companion
 \textup{(\cHcomp)}, or if the order of the pole at $s=1$ of the partial $L$-function of the rank-$44$ system
 $\ker\bigl(\Lambda^2W_\ell\to\Ql(-3)\bigr)$ counts copies of $\Ql(-3)$ at both coefficient primes, after weight normalization \textup{(\cHpole}(a)\textup{)},
 then $G_\ell=\GSp_{10}$ for every prime $\ell$.
\item Under the hypothesis \cHcompl\ on the $L$-functions of the irreducible representations of
 $\mathrm{USp}(10)\times\mathrm{SU}(2)$, the Frobenius classes of $W\oplus U$ are equidistributed with an
 effective error term $O(d\sqrt X\log(3+n+X))$ for the characters of test representations of degree $n$ and dimension
 $d$ as defined in \cref{c:def-test}. For each fixed integer $t$, we have
 \[
  \#\{p\le X:\ p\notin S_0,\ p\ne\ell,\ \Tr(F_p\mid W_\ell)=t\}\ll_tX^{55/56}(\log X)^{-13/14}.
 \]
\end{enumerate}
\end{maintheorem}

The precise statements and their proofs are in Part~II.

\subsection{A quantitative form of full monodromy}\label{ss:r4main}
The following assertion belongs to the unconditional part. It also explains
the difference between certification of a Zariski closure and of an integral image.
At an odd prime $\ell$ put
$M_W=W_\ell\cap (H^3_{\et}(Y_{\Qbar},\Zl)/\mathrm{torsion})$,
the geometric middle lattice on $W_\ell$,
and $\mathcal K_\ell$ the kernel of the contraction
$(\bigwedge^2 M_W)(3)\to\Zl$.

\begin{maintheorem}[The primitive exterior square]\label{thm:r4main}
For the fibre \eqref{eq:lift}, any $\delta>0$ and all sufficiently large $X$,
outside at most $O_\delta(X\exp(-c_\delta(\log\log X)^2))$ odd primes
$\ell\le X$, where $c_\delta>0$, one has simultaneously
\[
 \begin{gathered}
 \rho_\ell(\GQ)=\{g\in\GSp(M_W):\mu(g)\in(\Zl^\times)^3\},\\
 (\mathcal K_\ell\otimes\Ql)^{\GQ}
 =(\mathcal K_\ell/\ell\mathcal K_\ell)^{\GQ}=0 .
 \end{gathered}
\]
At each such prime a good $p\ne\ell$ with $p\le\exp((\log X)^\delta)$
gives a squarefree $R_p\bmod\ell$ of type $(5)$ or $(4,1)$.
Independently, the lower bound in \cref{eq:thmB} improves to $654\,195$
for the algebraic group, by the five primes in \cref{cor:fiveextra},
and to $654\,394$ by \cref{cor:r5finite}.
\end{maintheorem}

See \cref{sec:r4sieve,cor:r4strong,cor:fiveextra,cor:r5finite} for the proof. The quantitative bound permits an
infinite exceptional set. The exact obstruction at a fixed large prime
is described by \cref{prop:r4depth}.
\subsection{Initial intervals and independent Frobenius fields}
\begin{maintheorem}[Full algebraic image in a finite interval]\label{thm:interval}
For all $50\,847\,534$ primes $\ell<10^9$, the algebraic
monodromy group of \eqref{eq:lift} is $\GSp_{10}$. This holds
simultaneously on the rational tuples with the same good ordered
reductions at the primes from $11$ through $163$. For the original fibre, the proof can also dispense
with the modularity input for two-dimensional representations by
using auxiliary primes through $227$.
\end{maintheorem}
The proof is \cref{cor:billion}. It replaces the separate estimates
in \cref{thm:B,thm:r4main} for this interval. In particular the
primitive space of rank $44$ has zero rational invariants there.
The statement leaves the integral image and the primes beyond the
interval to the separate criteria in \cref{sec:r4sieve}.

\begin{maintheorem}[A finite simultaneous obstruction]\label{thm:simul6}
If a splitting $4+6$ exists, the trace of the $r$-th power of
geometric Frobenius at $13$ on the Tate twist by one of a block
of dimension $d$ has degree ten and the least common denominator
of its monic minimal polynomial is $13^{dr}$, for every $r\ge1$.
There are $156$ explicit auxiliary primes through $997$ at which
the analogous traces together have field degree $10^{156}$ over
the maximal solvable extension of $\QQ$.
\end{maintheorem}
The proofs in \cref{cor:R6den,thm:signed156} allow different powers
at different places.
\subsection{Local integrality and a finite certificate}
\begin{maintheorem}[Implication at one place]\label{A9}
Keep the geometric inputs and \cref{thm:A}. Assume the lower bound of \cite[Theorem 1.3]{V} only for the dual of a putative constituent with filtration jumps in $[1,2]$, at a single good prime $p=13$ for $\ell\ne13$ and $p=17$ otherwise. Then
\[
                       G_\ell=\GSp_{10}\quad\text{for every }\ell .
\]
It suffices that one eigenvalue divided by $p$ be an algebraic integer. Alternatively, for some positive power of Frobenius it suffices that the corresponding trace have strictly positive valuation at every place over $p$.
\end{maintheorem}
In this statement integrality means integrality over $\ZZ$, or
equivalently nonnegative valuation at every finite place of a field
of definition. The hypothesis ranges over all candidate coefficient primes. The local place stays fixed except for the one indicated change. The reduction in \cref{A9} is proved here. The arithmetic tensor curve (ATC) integrality assertion in \cite{V} is separate from the reciprocity theorem of \cite{PTenATC}. We have checked its formulation and implication, without a verification of the entire proof or the formal library.

\begin{maintheorem}[Finite calculation, independent of ATC]\label{B9}
With the structure and local polynomials of \cref{sec:structure,sec:data}, the conclusion $G_\ell=\GSp_{10}$ holds for all $455\,052\,511$ primes $\ell<10^{10}$. It holds on the same interval for a Zariski dense family of rational reciprocal fibres.
\end{maintheorem}

\subsection{Comparison with earlier results}\label{ss:compare}
The statements above are measured against the following results.

\emph{Abelian varieties and elliptic curves.} For an elliptic curve without complex multiplication Serre's
open image theorem~\cite{SerreOpen} determines the image for all $\ell$, and for abelian varieties the
independence of $\ell$ of the commutant is Faltings' theorem~\cite{Faltings}. In the threefold case the obstruction is
the alternative $4+6$ in \cref{thm:A}(3).

\emph{Independence of $\ell$.} For any compatible system, Serre's theory of Frobenius tori and the theorems
of Larsen and Pink~\cite{LarsenPink92} and Hui~\cite{Hui13} show that the rank and the formal character of
$G_\ell$ do not depend on $\ell$. For $W$ these invariants are those of $\GSp_{10}$ for every $\ell$
(\cref{prop:torus}); they do not distinguish $\GSp_{10}$ from the common-multiplier subgroup of
$\GSp_4\times\GSp_6$. \Cref{thm:A} gives the finer statement that $G_\ell$ is connected, that $W_\ell$ is
semisimple, and that the only possible proper shape is this subgroup.

\emph{Irreducibility for a density-one set of $\ell$.} For regular, polarised, weakly compatible systems,
Patrikis and Taylor~\cite{PatrikisTaylor} prove irreducibility for a set of $\ell$ of positive density, by
potential automorphy. The system $W$ is not regular, and \cref{thm:B}(3) gives density one by elementary means:
Chebotarev's theorem applied to an infinite family of auxiliary primes with linearly disjoint $S_5$-fields.

\emph{Double octics.} For rigid double octics, and for some with $h^{2,1}=1$, the Galois representations are
known to be modular (see Cynk and Meyer~\cite{CynkMeyer} and the references there). \Cref{thm:B} concerns a
factor with $h^{2,1}=4$, where the expected automorphic form lives on $\GSp_{10}$-type groups and no
modularity statement is available; the initial tests use ten Frobenius polynomials.
\Cref{cor:fiveextra} also uses normalised coefficients at the prime being tested.

\emph{Irreducibility of Frobenius polynomials.} \Cref{thm:D} is the analogue for $W$ of Chavdarov's theorem
for families of curves~\cite{Chavdarov}; the difference is that the large mod-$\ell$ images are not known for
all $\ell$ but only, through \cref{thm:B}(3) and~\cite{Larsen}, for a set of density one, which suffices.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[font=\footnotesize,box/.style={draw=black!65,rounded corners=2pt,inner sep=4pt,align=center,text width=39mm,minimum height=13mm},e/.style={-{Stealth[length=4pt]},black!75}]
\node[box,dashed,draw=citeblue] (x0) at (0,0.0) {Trace formulas\\\cite{SevenIX,SevenX}};
\node[box] (x1) at (5,0.0) {Frobenius tori\\\cref{prop:torus}};
\node[box,very thick,fill=black!5] (x2) at (10,0.0) {Structure\\\cref{thm:A}};
\node[box,dashed,draw=citeblue] (x3) at (0,-1.9) {Large images\\\cite{Larsen}};
\node[box] (x4) at (5,-1.9) {Splitting fields\\\cref{sec:r4sieve}};
\node[box,very thick,fill=black!5] (x5) at (10,-1.9) {Integral image\\\cref{thm:r4main}};

\draw[e](x0)--(x1);\draw[e](x1)--(x2);
\draw[e](x3)--(x4);\draw[e](x4)--(x5);
\end{tikzpicture}
\end{center}
Dashed boxes record inputs. The shaded boxes give the conclusions.

The global estimates are independent of the finite verification.
For the latter we derive an exact lifting algorithm in
\cref{sec:digits} before applying the local tests. The auxiliary
analytic hypotheses of Part~II and their uses are listed separately
in \cref{c:tab-use}.
\part*{Part I. Geometry, monodromy and Tate classes}\label{part:one}

\section{Frobenius polynomials and Frobenius tori}\label{sec:data}

The properties \ref{P1}, \ref{P2}, \ref{P3} are derived from the standing facts; the ten Frobenius
polynomials are listed with the checks they were subjected to; and their Galois groups are determined, which
gives Frobenius tori of maximal rank.

\subsection{General facts}\label{ss:general}
The three properties follow from standard theorems.

\emph{Proof of \ref{P1}.} Let $p\notin S_0$ and let $Y_p$ be the reduction modulo $p$ of the smooth projective
model of \ref{F4}. For $\ell\ne p$, smooth and proper base change shows that $H^k_{\et}(Y_{\Qbar},\Ql)$ is
unramified at $p$ and isomorphic, compatibly with $\Gamma_0$, with $J$ and with Frobenius, to
$H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)$. The correspondence $e_-=e_-e_\chi$ is zero on $H^k$ for $k\ne3$ by
\ref{F2}, so by the Lefschetz trace formula for correspondences
\[
 \Tr(F_p^r\mid W_\ell)=-\sum_k(-1)^k\Tr\bigl(F_p^r\circ e_-\mid H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)\bigr)
\]
is, up to the factor $-\frac1{32}$, the intersection number on $Y_p\times Y_p$ of the graph of the $r$-th power
of the Frobenius endomorphism with the transpose of the cycle $E_-$ of \cref{lem:lat-cycle}: a rational number
independent of $\ell$. Hence $P_p\in\QQ[X]$ does not depend on $\ell$. Its roots are eigenvalues of $F_p$ on
$H^3$ of a smooth projective variety over $\FF_p$, so they are algebraic integers of absolute value $p^{3/2}$
by Deligne~\cite{DeligneWeilII}, and $P_p\in\ZZ[X]$.

For the crystalline statement, recall that the crystalline cohomology of $Y_p$ is a Weil cohomology with a
Lefschetz trace formula, and that the K\"unneth projectors $\pi_k$ of $Y_p$ are algebraic, by Katz and
Messing~\cite[Theorem~2]{KatzMessing}. The trace of the idempotent induced by $e_-\circ\pi_k$ on $H^k_{\cris}$ is
$(-1)^k$ times an intersection number, hence equal to the trace of $e_-$ on $H^k_{\et}$, which is zero for
$k\ne3$; an idempotent of trace zero is zero. So $e_-$ vanishes on $H^k_{\cris}$ for $k\ne3$, and the Lefschetz
formula expresses the traces of the powers of the Frobenius endomorphism on $e_-H^3_{\cris}$ by the same
intersection numbers as above. By the crystalline comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $D_{\cris}(W_p)=e_-H^3_{\cris}(Y_p)\otimes\QQ$, with its Frobenius. Hence $P_p$ is the
characteristic polynomial of the crystalline Frobenius on $D_{\cris}(W_p)$.

\emph{Proof of \ref{P2}.} The cup product is $\GQ$-equivariant with values in $\Ql(-3)$, on which $\GQ$ acts by
$\chi_\ell^{-3}$ and $F_p$ by $p^3$. For $A\in\GSp_{10}$ with multiplier $m$,
let $\omega$ denote the alternating form. Since $\omega^5$ generates
the top exterior power in characteristic zero, $A^*\omega=m\omega$
implies $\det A=m^5$. The form conjugates $A$ to $m\,{}^t A^{-1}$,
so its eigenvalues, with multiplicities, are permuted by
$\alpha\mapsto m/\alpha$. Taking complementary products of eigenvalues
in $\det(X-A)=\sum_{i=0}^{10}c_iX^{10-i}$ gives
$c_{10-i}=m^5m^{-i}c_i$ and
\[
 X^{-5}\det(X-A)=c_5+\sum_{i=0}^4c_i\Bigl(X^{5-i}+\bigl(\tfrac mX\bigr)^{5-i}\Bigr).
\]
Since $X^k+(m/X)^k$ is a monic polynomial of degree $k$ in $Y=X+m/X$ with coefficients in $\ZZ[m]$, this
is $R(Y)$ for a monic quintic $R$ with coefficients in $\ZZ[m,c_1,\dots,c_5]$. With $A=\rho_\ell(F_p)$ and
$m=p^3$ this is~\eqref{eq:Rp}.

\emph{Proof of \ref{P3}.} By the de~Rham comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $W_\ell$ is de~Rham at $\ell$ and $D_{\dR}(W_\ell)=e_-H^3_{\dR}(Y/\QQ)\otimes\Ql$ with its Hodge
filtration, whose graded pieces have the dimensions $1,4,4,1$ given by \ref{F2}. For $\ell\notin S_0$ the
variety $Y$ has good reduction at $\ell$ by \ref{F4}, and $W_\ell$ is crystalline. \qed

\subsection{The ten polynomials}\label{ss:data}
For $q=p^r$ let $\eta_q$ be the quadratic character of $\FF_q^\times$ extended by zero, $f_i(z)=(1-a_iz)(1-b_iz)$,
$\varepsilon_i=\eta_q(A_i)$, $e_k$ the elementary symmetric functions of $\varepsilon_1,\dots,\varepsilon_4$, and
\[
 T_q=\sum_{\substack{z\in(\FF_q^\times)^4\\ z_1z_2z_3z_4=1}}\prod_{i=1}^4\eta_q\bigl(f_i(z_i)\bigr),\qquad
 C_q=T_q+e_1+(q+1)e_2+e_3 .
\]
The sum $D_q$ is the analogue of $T_q$ on translates of the
norm-one torus. The $z_i$ run through the elements of
$\FF_{q^2}^\times$ with $z_i^{q+1}=1/A_i$ and $z_1z_2z_3z_4=1$, and the character is $\eta_q$ of the values
$A_i\Tr_{\FF_{q^2}/\FF_q}(z_i)-a_i-b_i\in\FF_q$~\cite[Section~4]{SevenX}. Both sums are fourfold convolutions on
cyclic groups, of orders $q-1$ and $q+1$, and were evaluated for $r\le5$ and $11\le p\le43$
by the programs in \cref{sec:code}. For an exact route it suffices to compute
$T_q$ and $a_q(E)$ and use $w_r=-C_q-q a_q(E)$. The traces~\eqref{eq:traces} for $r\le5$ determine $P_p$ by Newton's
identities and the functional equation.

\begin{lemma}[Twisted trace by fixed points]\label{lem:twisted}
At every odd good reduction and for all extensions of size $q$,
$\Tr(F_q J^*\mid e_\chi H^3)=-D_q$. For $d$ reciprocal rows assume the same smooth projective construction,
the extension of the involution and an equivariant map to the
compactified base in $(\mathbb P^1)^d$ whose inverse image of the
torus is the given affine cover. Then the alternating trace on the
product-character part is the analogous twisted sum. When that
part is concentrated in the middle its trace has sign $(-1)^{d-1}$.
\end{lemma}
\begin{proof}
Here $F_q=F_p^r$. For the version with $d$ rows use the same product
constraint, $d$ square roots with product of the $\gamma_i$ equal to one,
and the product character on $\{\pm1\}^d$. We assume the same smooth
projective construction with $J$ acting by inversion on the base coordinates.
On geometric points compose the $q$-power endomorphism with $J$ and then
$\sigma\in\Gamma_0$. The trace formula applies over the algebraic closure
even when $J$ is not rational over the base field. All fixed points are simple
because the differential of Frobenius is zero. There are none on the boundary,
since a zero in any row is sent to a pole and conversely. On the torus the
fixed base coordinates satisfy $z_i^{q+1}=1/A_i$ and $\prod z_i=1$.
In particular they are in $\FF_{q^2}$.
If some $y_i=0$, the two choices of $\sigma_i$ cancel in the signed sum.
Otherwise each of the $2^d$ lifts has exactly one choice of signs, since
\[
 \sigma_i=\gamma_i z_i y_i^{q-1},\qquad
 (\gamma_i z_i y_i^{q-1})^2=A_i z_i^2 f_i(z_i^q)/f_i(z_i)=1 .
\]
In fact the fixed-point equation gives $\sigma_i=\gamma_i z_i^q y_i^{1-q}$,
the reciprocal of the displayed sign since $A_i z_i^{q+1}=1$.
The product is $(\prod y_i)^{q-1}$, independent of the lift. Now
$f_i(z_i)/z_i=A_i(z_i+z_i^q)-a_i-b_i$ is rational over $\FF_q$ and
$\prod_i f_i(z_i)=\prod_i(f_i(z_i)/z_i)$. Hence the product of signs equals
the quadratic character in $D_q$. Dividing the weighted count by $2^d$ gives
the alternating trace, by cyclic invariance of trace and the definition of
$e_\chi$. Apply \ref{F2} in four rows. Together with the untwisted identity
of \cite[Proposition~7.1]{SevenIX} this proves the two projector formulas
in \eqref{eq:traces} independently of the identification with $E$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrl@{}}
\toprule
$p$ & $w_1(p)$ & $a_p(E)$ & coefficients of $Y^4,Y^3,Y^2,Y,1$ in $R_p$\\
\midrule
$11$ & $-148$ & $4$ & $(148,\ 5\,280,\ -170\,368,\ -13\,970\,176,\ -224\,885\,760)$\\
$13$ & $-14$ & $2$ & $(14,\ -12\,792,\ -100\,048,\ 37\,436\,880,\ -114\,244\,000)$\\
$17$ & $-2$ & $6$ & $(2,\ -23\,256,\ 4\,624,\ 114\,846\,288,\ -1\,077\,086\,816)$\\
$19$ & $96$ & $0$ & $(-96,\ -20\,064,\ 1\,755\,904,\ 26\,338\,560,\ -2\,668\,974\,080)$\\
$23$ & $-168$ & $8$ & $(168,\ -41\,952,\ -7\,583\,744,\ -65\,409\,792,\ 10\,889\,172\,992)$\\
$29$ & $-150$ & $10$ & $(150,\ -66\,584,\ -9\,109\,712,\ 655\,966\,544,\ 61\,176\,977\,376)$\\
$31$ & $232$ & $-8$ & $(-232,\ -117\,056,\ 24\,109\,568,\ 1\,464\,287\,232,\ -121\,047\,744\,512)$\\
$37$ & $146$ & $2$ & $(-146,\ -222\,296,\ 30\,818\,928,\ 6\,231\,534\,672,\ 199\,290\,784\,096)$\\
$41$ & $6$ & $-2$ & $(-6,\ -279\,128,\ 779\,984,\ 14\,270\,506\,576,\ -281\,310\,159\,072)$\\
$43$ & $264$ & $-8$ & $(-264,\ -360\,512,\ 79\,048\,448,\ 31\,263\,424\,512,\ -5\,881\,431\,736\,320)$\\
\bottomrule
\end{tabular}
\caption{The Frobenius quintics $R_p$ of the fibre $\lift$, with $P_p(X)=X^5R_p(X+p^3/X)$,
$w_1(p)=\Tr(F_p\mid W_\ell)$, and the trace $a_p(E)$ of the elliptic factor.}\label{tab:frob}
\end{table}

\begin{computation}\label{comp:frob}
For the ten primes $11\le p\le43$ and $r\le5$: (a) the two direct sums were compared to an integer
convolution calculation through $p=31$. The direct floating-point calculations are
consistency checks. For the larger primes the integer route uses only $T_q$ and
the elliptic recurrence, avoiding any rounding assumption on $D_q$. (b) the second identity
of~\eqref{eq:traces} holds, with $a_q(E)$ obtained by counting points on $E$; (c) Newton's identities give
integers; (d) all ten roots of $P_p$ have absolute value $p^{3/2}$, verified exactly: the squarefree part of
$R_p$ has all its roots real and in the interval $|Y|\le2p^{3/2}$, by Sturm sequences; (e) the Newton polygon of
$P_p$ at $p$ is the Hodge polygon, with slopes $0,1^4,2^4,3$. Consequently the roots $\alpha+p^3/\alpha$ of
$R_p$ have $p$-adic valuations $0,1,1,1,1$; in particular $p\nmid w_1(p)$, and the coefficient of $Y^{5-i}$ in
$R_p$ is divisible by $p^{i-1}$ for $1\le i\le5$.
\end{computation}

\subsection{Galois groups}\label{ss:galois}
The Galois groups of the polynomials $P_p$ are certified by reductions modulo auxiliary primes.

\begin{lemma}\label{lem:WC5}
Let $m$ be a nonzero integer, $R\in\ZZ[Y]$ a monic quintic and $P(X)=X^5R(X+m/X)$. Assume that there are primes
$a,b,c_1,c_2$ such that
\begin{enumerate}
\item[\textup{(a)}] $R$ is irreducible modulo $a$;
\item[\textup{(b)}] $R$ modulo $b$ is the product of an irreducible quadratic and an irreducible cubic;
\item[\textup{(c)}] $P$ is irreducible modulo $c_1$;
\item[\textup{(d)}] $P$ modulo $c_2$ is squarefree with irreducible factors of degrees $3,3,4$ or $4,6$.
\end{enumerate}
Then the Galois group of $R$ over $\QQ$ is $S_5$, and the Galois group of $P$ is the group
$\mathcal W=(\ZZ/2)^5\rtimes S_5$, of order $3840$, of all permutations of the ten roots of $P$ that commute with
$\alpha\mapsto m/\alpha$.
\end{lemma}
\begin{proof}
By (c), $P$ is irreducible, hence separable. Its roots are $\alpha_i$ and $\alpha_i'=m/\alpha_i$, $1\le i\le5$,
where $x_i=\alpha_i+\alpha_i'$ are the roots of $R$. The Galois group $G$ of $P$ permutes the five pairs
$\{\alpha_i,\alpha_i'\}$, so $G\subset\mathcal W$; let $\pi\colon G\to S_5$ be the action on the pairs, which is
the action on the $x_i$, and $N=\ker\pi\subset(\ZZ/2)^5$, an element of $N$ being recorded by the set of pairs
whose two roots it exchanges.

By (a) and (b), $\pi(G)$ contains a $5$-cycle and an element of cycle type $(2,3)$, whose cube is a
transposition. Number the letters modulo five so that the cycle
acts by translation. Conjugating the transposition by all powers
of the cycle gives the transpositions on edges of a connected
graph, since their common nonzero step generates $\ZZ/5\ZZ$.
Transpositions along the edges of any connected graph generate
all transpositions, by conjugating along paths. Hence $\pi(G)=S_5$.

The subgroup $N$ is normalised by $G$, which acts on $(\ZZ/2)^5=\FF_2^5$ through $\pi(G)=S_5$ by permutation of
the coordinates; so $N$ is an $S_5$-stable subspace of $\FF_2^5$. Such a subspace is $0$, the line spanned by
$\mathbf 1=(1,1,1,1,1)$, the hyperplane $\{\sum v_i=0\}$, or $\FF_2^5$: if it contains a non-constant vector
$v$, say $v_i\ne v_j$, it contains $v+(ij)v=e_i+e_j$, hence all $e_k+e_l$, which span the hyperplane.

By (c) a Frobenius element $\varphi_1$ at $c_1$ acts on the roots as a $10$-cycle. Then $\pi(\varphi_1)$ is a
$5$-cycle, $\varphi_1^5\in N$, and $\varphi_1^5$ has no fixed point; so $\varphi_1^5$ exchanges the two roots of
every pair: $\mathbf 1\in N$. By (d) a Frobenius element $\varphi_2$ at $c_2$ has cycle type $(3,3,4)$ or $(4,6)$
on the roots. An orbit of length $k$ on the roots lies over an orbit of length $k$ or $k/2$ on the five pairs.
In the first case the two orbits of length $3$ lie over the same orbit of length $3$ on the pairs, and the orbit
of length $4$ over an orbit of length $2$, since the lengths on the pairs add up to $5$; in the second case the
orbit of length $6$ lies over one of length $3$ and the orbit of length $4$ over one of length $2$. In both
cases $\varphi_2^6$ is trivial on the pairs, fixes the six roots of the first kind, and acts on the four roots
of the orbit of length $4$ as $\varphi_2^2$, which exchanges the two roots of each of the two pairs. So $N$
contains a vector of weight $2$. A stable subspace containing $\mathbf 1$, of odd weight, and a vector of weight
two is $\FF_2^5$. Hence $N=(\ZZ/2)^5$ and $G=\mathcal W$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rcccclll@{}}
\toprule
$p$ & group & $a,\ b$ & $c_1,\ c_2$ & root$/p$ & $H_p\bmod p$ & over $\QQ_2$ & over $\QQ_3$\\
\midrule
$11$ & split & -- & -- & $4,-4,-4,-4$ & $(1,1,1,1)$ & $(1,1,1,1,1)$ & $(1,1,1,1,1)$\\
$13$ & $S_5$ & $3,\ 7$ & $3,\ 19$ & -- & $(4)$ & $(1,4)$ & $(5)$\\
$17$ & $S_5$ & $7,\ 5$ & $109,\ 107$ & -- & $(1,1,1,1)$ & $(2,3)$ & $(1,4)$\\
$19$ & $S_4$ & $3,\ 7$ & -- & $4$ & $(1,3)$ & $(1,1,1,2)$ & $(1,4)$\\
$23$ & $S_5$ & $5,\ 3$ & $31,\ 3$ & -- & $(4)$ & $(1,1,1,2)$ & $(2,3)$\\
$29$ & $S_4$ & $23,\ 3$ & -- & $-6$ & $(1,1,2)$ & $(1,1,3)$ & $(1,1,3)$\\
$31$ & $S_4$ & $3,\ 7$ & -- & $8$ & $(1,1,2)$ & $(1,2,2)$ & $(1,4)$\\
$37$ & $S_5$ & $7,\ 13$ & $7,\ 13$ & -- & $(1,3)$ & $(2,3)$ & $(1,4)$\\
$41$ & $S_4$ & $3,\ 7$ & -- & $6$ & $(1,1,1,1)$ & $(1,1,1,2)$ & $(1,4)$\\
$43$ & $S_5$ & $17,\ 29$ & $31,\ 47$ & -- & $(4)$ & $(2,3)$ & $(1,2,2)$\\
\bottomrule
\end{tabular}
\caption{For $p=11$: $R_{11}=(Y-44)(Y+44)^3(Y+60)$, and the column ``root$/p$'' lists the roots divisible by
$11$. For $p=13,17,23,37,43$: the Galois group of $R_p$ and the witnesses of \cref{lem:WC5}. For
$p=19,29,31,41$: $R_p=(Y-pc)\,g_p$ with $g_p$ a quartic of Galois group $S_4$, the witnesses being primes modulo
which $g_p$ is irreducible, resp.\ has factor degrees $(1,3)$, and the column ``root$/p$'' gives $c$. The last
three columns give the degrees of the irreducible factors of the slope-one quartic
$H_p(X)=p^{-4}R_p(pX)\bmod p$ over $\FF_p$ and of $R_p$ over $\QQ_2$ and $\QQ_3$.}\label{tab:gal}
\end{table}

\begin{computation}\label{comp:galois}
\textup{(1)} For $p\in\{13,17,23,37,43\}$ the hypotheses of \cref{lem:WC5} hold with the primes of
\cref{tab:gal}; hence $R_p$ has Galois group $S_5$ and $P_p$ has Galois group $\mathcal W$.
\textup{(2)} For $p\in\{19,29,31,41\}$, $R_p=(Y-pc)g_p$ with $c=4,-6,8,6$, and $g_p$ has Galois group $S_4$: it
is irreducible modulo one prime and has factor degrees $(1,3)$ modulo another, and a subgroup of $S_4$
containing a $4$-cycle and a $3$-cycle is $S_4$.
\textup{(3)} The squarefree parts of the discriminants of the nine polynomials $R_p$ ($p=13,17,23,37,43$) and
$g_p$ ($p=19,29,31,41$) are multiplicatively independent modulo squares. Consequently the nine splitting
fields are linearly disjoint over $\QQ$: every nontrivial quotient of $S_5$ or $S_4$ has a quotient of order
two, so a nontrivial intersection of one splitting field with the compositum of the others would contain its
quadratic subfield $\QQ(\sqrt{\disc})$, and the quadratic subfields of the compositum of linearly disjoint
fields with groups $S_5$ or $S_4$ are generated by products of the square roots of their discriminants.
\textup{(4)} $P_{13}$ is irreducible modulo $3$, and
$P_{11}=(X^2+60X+11^3)(X^2-44X+11^3)(X^2+44X+11^3)^3$.
\end{computation}

\subsection{Frobenius tori}\label{ss:tori}
The Galois groups give the multiplicative independence of the Frobenius eigenvalues.

\begin{proposition}[Tori of rank six]\label{prop:torus}
Let $p\in\{13,17,23,37,43\}$ and let $\alpha_i$, $p^3/\alpha_i$ $(1\le i\le5)$ be the roots of $P_p$.
\begin{enumerate}
\item The numbers $\beta_i=\alpha_i^2/p^3$ $(1\le i\le5)$ and $p$ are multiplicatively independent.
\item For every $n\ge1$ the $n$-th powers of the ten roots of $P_p$ are distinct.
\item For every prime $\ell\ne p$ the identity component of the Zariski closure of
 $\{\rho_\ell(F_p)^n:n\in\ZZ\}$ is a maximal torus of $\GSp(W_\ell)$.
\end{enumerate}
Consequently, for every prime $\ell$, the group $G_\ell^\circ$ contains a maximal torus $T_\ell$ of
$\GSp(W_\ell)$; the ten weights of $T_\ell$ on $W_\ell\otimes\Qlbar$ are distinct.
\end{proposition}
\begin{proof}
(1) Let $\Lambda=\{m\in\ZZ^5:\prod_i\beta_i^{m_i}\text{ is a root of unity}\}$. An element of the Galois group
$\mathcal W$ of $P_p$ maps $\beta_i$ to $\beta_j^{\pm1}$, and all signed permutations occur
(\cref{comp:galois}); so $\Lambda$ is stable under signed permutations. If $m\in\Lambda$ and $m_1\ne0$,
changing the sign of the first coordinate and subtracting gives $2m_1e_1\in\Lambda$: $\beta_1$ is a root of
unity, so $|\alpha_1|_v^2=|p^3|_v$ for every absolute value $v$ of $\Qbar$. Applying this to a place above $p$
and to all conjugates of $\alpha_1$, which are all the roots of the irreducible polynomial $P_p$, every root of
$P_p$ has $p$-adic valuation $\frac32$, and $p$ divides $w_1(p)$. This contradicts \cref{comp:frob}(e). Hence
$\Lambda=0$. If $p^a\prod\beta_i^{m_i}$ is a root of unity, taking complex absolute values, where
$|\beta_i|=1$, gives $a=0$, and then $m=0$.

(2) An equality $\alpha_i^n=\alpha_j^n$ with $i\ne j$, $\alpha_i^n=(p^3/\alpha_j)^n$, or
$\alpha_i^n=(p^3/\alpha_i)^n$ gives $(\beta_i\beta_j^{-1})^n=1$, $(\beta_i\beta_j)^n=1$ or $\beta_i^n=1$,
against~(1).

(3) By~(2), $\rho_\ell(F_p)$ has ten distinct eigenvalues and is diagonalisable over $\Qlbar$. The Zariski
closure of the group it generates is a diagonalisable group whose character group is the subgroup of
$\Qbar^\times$ generated by the eigenvalues; this subgroup has rank six by~(1), since $\alpha_i^2=\beta_ip^3$.
Its identity component is a torus of dimension six, the rank of $\GSp_{10}$.

The consequence follows by taking $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$: a connected subgroup of the
Zariski closure of a subgroup of $\rho_\ell(\GQ)$ lies in $G_\ell^\circ$. The weights of a maximal torus of
$\GSp_{10}$ in the standard representation are distinct.
\end{proof}

\section{Semisimplicity and the shape of the monodromy groups}\label{sec:structure}

This section proves parts~(1) and~(2) of \cref{thm:A}. The order is: stable subspaces are nondegenerate
(\cref{ss:semisimple}); a connected group of maximal rank acting irreducibly is everything
(\cref{ss:lie}); the prime $3$ (\cref{ss:three}); the summands are stable under the whole Galois group
(\cref{ss:stable}).

\subsection{Stable subspaces are nondegenerate}\label{ss:semisimple}
The determinant of a stable subspace is a character of known shape, and the independence of the Frobenius
eigenvalues then forces the subspace to be a sum of hyperbolic planes.

\begin{lemma}\label{lem:det}
Let $\ell$ be a prime and $D\subset W_\ell\otimes\Qlbar$ a $\GQ$-stable subspace of dimension $d$. Then $d$ is
even, and for every prime $p\notin S_0\cup\{\ell\}$ there is a root of unity $\zeta_p$ with
\begin{equation}\label{eq:det}
 \det(F_p\mid D)=\zeta_p\,p^{3d/2}.
\end{equation}
\end{lemma}
\begin{proof}
The subspace $D$ is defined over a finite extension $E$ of $\Ql$, and $\psi=\det D\colon\GQ\to E^\times$ is a
continuous character, unramified outside $S_0\cup\{\ell\}$ and de~Rham at $\ell$, being a subquotient of a
tensor power of $W_\ell\otimes E$. A de~Rham character of $\Gal(\Qlbar/\Ql)$ coincides with an integral power
$\chi_\ell^{-k}$ of the cyclotomic character on an open subgroup of the inertia group~\cite[Chapter~III]{Serre68}.
So $\psi\chi_\ell^{k}$ has finite image on the inertia group at $\ell$. At a prime $s\ne\ell$ the image of the
inertia group under any continuous character with values in $E^\times$ is finite: the wild inertia group is a
pro-$s$ group, whose image in the group of units of $E$, which has an open pro-$\ell$ subgroup,
is finite. Raise the local character to the order of that finite
image to obtain a character $\theta$ trivial on wild inertia.
Arithmetic Frobenius acts on tame inertia by raising to the power
$s$, so $\theta(\tau)=\theta(\tau^s)$ for each inertia element
$\tau$. Thus $\theta(\tau)^{s-1}=1$ and the original character
also has bounded exponent, hence finite image on inertia. By the Kronecker--Weber theorem the abelianisation of $\GQ$ is the product of the
inertia groups $\ZZ_s^\times$; a continuous character which is trivial on almost all of them and of finite
image on the others has finite image. Hence
\[
 \psi=\chi_\ell^{-k}\cdot\epsilon,\qquad\epsilon\ \text{of finite order},\qquad
 \det(F_p\mid D)=p^{k}\,\epsilon(F_p).
\]
The left side is a product of $d$ roots of $P_p$, of absolute value $p^{3d/2}$ in every complex embedding
by \ref{P1}. Therefore $k=3d/2$ and $d$ is even.
\end{proof}

\begin{proposition}[Semisimplicity]\label{prop:semisimple}
Let $\ell$ be a prime. Every $\GQ$-stable subspace $D$ of $W_\ell\otimes\Qlbar$ is nondegenerate for the
pairing, and $W_\ell\otimes\Qlbar=D\oplus D^\perp$. In particular $W_\ell$ is a semisimple representation of
$\GQ$ and $G_\ell$ is a reductive group.
\end{proposition}
\begin{proof}
Let $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$, and $F=\rho_\ell(F_p)$. By \cref{prop:torus}(2), $F$ has ten
distinct eigenvalues $\alpha_i$, $\alpha_i'=p^3/\alpha_i$, with eigenlines $L_i$, $L_i'$. Since
$\langle Fx,Fy\rangle=p^3\langle x,y\rangle$, two eigenlines are orthogonal unless the product of their
eigenvalues is $p^3$; as the pairing is perfect, $\langle L_i,L_i'\rangle\ne0$ and $L_i\oplus L_i'$ is a
hyperbolic plane orthogonal to the other eigenlines. The subspace $D$ is stable under $F$, hence a sum of
eigenlines; let $u_i,v_i\in\{0,1\}$ record whether $L_i\subset D$, $L_i'\subset D$. Then $d=\sum_i(u_i+v_i)$ and,
by~\eqref{eq:det},
\[
 \prod_{i=1}^5\alpha_i^{u_i}\Bigl(\frac{p^3}{\alpha_i}\Bigr)^{v_i}=\zeta_p\,p^{3d/2}
 \quad\Longrightarrow\quad
 \prod_{i=1}^5\Bigl(\frac{\alpha_i^2}{p^3}\Bigr)^{u_i-v_i}
 =\zeta_p^2\ p^{3d-3\sum_i(u_i-v_i)-6\sum_iv_i}=\zeta_p^2 ,
\]
where the middle expression is obtained by squaring and the exponent of $p$ vanishes because
$d=\sum_i(u_i+v_i)$. By \cref{prop:torus}(1), $u_i=v_i$ for all $i$. So $D$ is the sum of the hyperbolic planes
$L_i\oplus L_i'$ with $u_i=1$: it is nondegenerate, and $D^\perp$, which is $\GQ$-stable because the pairing is
equivariant up to the character $\chi_\ell^{-3}$, is a complement. A representation whose extension of scalars
to $\Qlbar$ is semisimple is semisimple, and the Zariski closure of a group acting semisimply and faithfully is
reductive.
\end{proof}

\subsection{Connected subgroups of maximal rank}\label{ss:lie}
The following elementary lemma replaces the classification of subgroups of maximal rank.

\begin{lemma}\label{lem:maxrank}
Let $V$ be a symplectic space of dimension $2g$ over an algebraically closed field of characteristic zero and
$H\subset\GSp(V)$ a connected closed subgroup which contains a maximal torus $T$ of $\GSp(V)$ and acts
irreducibly on $V$. Then $H\supset\Sp(V)$.
\end{lemma}
\begin{proof}
Let $\Omega=\{\pm e_1,\dots,\pm e_g\}$ be the set of weights of $T\cap\Sp(V)$ on $V$ and $\Phi$ the root system
of $\Sp(V)$, of type $C_g$: its elements are the differences $\omega'-\omega$ of two distinct weights
$\omega,\omega'\in\Omega$, and each root space $\mathfrak g_\alpha$ is a line. For a root $\alpha$ and a weight
$\omega$ such that $\omega+\alpha$ is a weight, $\mathfrak g_\alpha$ maps the weight line $V_\omega$ onto
$V_{\omega+\alpha}$. The Lie algebra $\mathfrak h$ of $H$ is stable under $T$, so
$\mathfrak h\cap\mathfrak{sp}(V)=\mathfrak t\oplus\bigoplus_{\alpha\in\Phi'}\mathfrak g_\alpha$ for a subset
$\Phi'\subset\Phi$. Consider the directed graph on $\Omega$ with an edge $\omega\to\omega'$ whenever
$\omega'-\omega\in\Phi'$. The sum of the weight lines that can be reached from a given $\omega$ is stable under
$\mathfrak h$, hence under $H$; by irreducibility every weight can be reached from every other. Let
$\omega=\omega_0\to\omega_1\to\dots\to\omega_k=\omega'$ be a path without repeated vertices. By induction on
$k$, $\omega_{k-1}-\omega_0\in\Phi'$; also $\omega_k-\omega_{k-1}\in\Phi'$, and the sum $\omega_k-\omega_0$ of
these two roots is a root. In a semisimple Lie algebra
$[\mathfrak g_\alpha,\mathfrak g_\beta]=\mathfrak g_{\alpha+\beta}$ whenever $\alpha,\beta,\alpha+\beta$ are
roots; as $\mathfrak h$ is a Lie algebra, $\omega_k-\omega_0\in\Phi'$. Hence $\Phi'=\Phi$,
$\mathfrak h\supset\mathfrak{sp}(V)$ and $H\supset\Sp(V)$.
\end{proof}

\subsection{The prime 3}\label{ss:three}
At $\ell=3$ two Frobenius polynomials give irreducibility on every open subgroup.

\begin{proposition}\label{prop:three}
$G_3=\GSp_{10}$, and the image of $\GQ$ in $\GSp(W_3)$ is open. More generally, for every prime $\ell$ with
$G_\ell=\GSp_{10}$ the image $\Gamma_\ell=\rho_\ell(\GQ)$ is open in $\GSp(W_\ell)(\Ql)$.
\end{proposition}
\begin{proof}
Let $H\subset\GQ$ be an open subgroup and $n\ge1$ with $F_{13}^n,F_{11}^n\in H$ for suitable Frobenius
elements.

\emph{Irreducibility over $\QQ_3$.} Since $P_{13}$ is irreducible modulo $3$ (\cref{comp:galois}(4)), its roots
generate the unramified extension of degree ten of $\QQ_3$ and are permuted transitively by its Galois group.
The $n$-th powers of the roots are distinct (\cref{prop:torus}(2)) and permuted transitively by the same group,
so the characteristic polynomial of $\rho_3(F_{13})^n$ is irreducible over $\QQ_3$. Hence $W_3$ is an
irreducible representation of $H$ over $\QQ_3$, and $\Delta=\End_H(W_3)$ is a division algebra.

\emph{Absolute irreducibility.} The factor $X^2+60X+11^3$ of $P_{11}$ has discriminant $-4\cdot431$, and
$-431\equiv1$ modulo $3$ is a square in $\QQ_3$: the factor has two roots in $\QQ_3$. One of them, $\alpha$, is an
$11$-adic unit, because $11\nmid60$, and the other nine roots of $P_{11}$ have $11$-adic valuations $1$, $2$ or
$3$. So $\alpha^n$ is a simple eigenvalue of $\rho_3(F_{11})^n$, with an eigenline defined over $\QQ_3$. Every
element of $\Delta$ commutes with $\rho_3(F_{11})^n$ and preserves this line; this gives a homomorphism of
$\QQ_3$-algebras $\Delta\to\QQ_3$, injective because $\Delta$ is a division algebra. Hence $\Delta=\QQ_3$ and
$W_3$ is absolutely irreducible as a representation of $H$.

\emph{Conclusion.} Applying this to $H=\rho_3^{-1}(G_3^\circ)$ shows that $G_3^\circ$ acts irreducibly on
$W_3\otimes\overline{\QQ}_3$. It contains a maximal torus by \cref{prop:torus}. By \cref{lem:maxrank},
$G_3^\circ\supset\Sp_{10}$; the multiplier $\chi_3^{-3}$ has infinite image, so $G_3=\GSp_{10}$.

\emph{Openness.} Let $G_\ell=\GSp_{10}$. The Lie algebra $\mathfrak l$ of the compact $\ell$-adic Lie group
$\Gamma_\ell$ is stable under the adjoint action of $\Gamma_\ell$, hence of its Zariski closure: it is an ideal
of $\mathfrak{gsp}_{10}=\mathfrak{sp}_{10}\oplus\Ql$. If it did not contain $\mathfrak{sp}_{10}$, it would lie in
the centre, the image of $\Gamma_\ell$ in the adjoint group would be finite, and $\Gamma_\ell$ would not be
Zariski dense in $\GSp_{10}$. The multiplier $\chi_\ell^{-3}$ has open image in $\ZZ_\ell^\times$. Hence
$\mathfrak l=\mathfrak{gsp}_{10}$ and $\Gamma_\ell$ is open.
\end{proof}

\subsection{The summands are stable}\label{ss:stable}
It remains to show that $G_\ell$ does not permute the irreducible summands of $G_\ell^\circ$. This is the only
step of the proof of \cref{thm:A}(2) that transfers information from the prime $3$ to another prime.

\begin{lemma}\label{lem:measure}
Let $\ell'$ be a prime with $G_{\ell'}=\GSp_{10}$ and $Z\subsetneq\GSp_{10}$ a Zariski closed subset stable
under conjugation. Then the set of primes $p\notin S_0\cup\{\ell'\}$ with $\rho_{\ell'}(F_p)\in Z$ has natural
density zero.
\end{lemma}
\begin{proof}
The image $\Gamma_{\ell'}$ is open in $\GSp_{10}(\QQ_{\ell'})$ by \cref{prop:three}, and $Z\cap\Gamma_{\ell'}$
is a closed subset of Haar measure zero, since $Z$ has smaller dimension than the connected group $\GSp_{10}$.
The assertion is then the Chebotarev density theorem for infinite extensions unramified outside a finite set,
applied to the closed conjugation-stable set $Z\cap\Gamma_{\ell'}$, whose boundary has measure
zero~\cite[Chapter~I, Section~2.2, Corollary~2]{Serre68}; see also~\cite[Section~4.1]{SerreChebotarev}.
\end{proof}

\begin{proposition}\label{prop:stable}
Let $\ell$ be a prime and let $W_\ell\otimes\Qlbar=\bigoplus_{i=1}^hD_i$ be the decomposition into irreducible
representations of $G_\ell^\circ$. Then the $D_i$ are pairwise non-isomorphic, each $D_i$ is stable under
$\GQ$, the decomposition is orthogonal, and
$G_\ell=\{(B_i)\in\prod_i\GSp(D_i):\mu(B_1)=\dots=\mu(B_h)\}$.
\end{proposition}
\begin{proof}
The torus $T_\ell\subset G_\ell^\circ$ of \cref{prop:torus} has ten distinct weights on $W_\ell\otimes\Qlbar$, so
the decomposition is unique and its summands are pairwise non-isomorphic; the group $G_\ell$ permutes them.

\emph{No permutation.} Suppose that some element of $\rho_\ell(\GQ)$ induces a nontrivial permutation. The set
$\mathcal C\subset\GQ$ of elements inducing a nontrivial permutation is open, closed, stable under conjugation
and nonempty, so the set of primes $p$ with $F_p\in\mathcal C$ has positive density by Chebotarev's theorem. Let
$\tau\in\mathcal C$, $g=\rho_\ell(\tau)$, and let $D_1,gD_1,\dots,g^{m-1}D_1$ be a cycle of length $m\ge2$ of the
permutation. Then $g^m$ stabilises $D_1$ and $gD_1$, and its restriction to $gD_1$ is conjugate by $g$ to its
restriction to $D_1$; so $g^m$, and hence $g^N$ for $N=10!$, has a repeated eigenvalue. The discriminant of
the characteristic polynomial of $g^N$ is a polynomial in the coefficients of the characteristic polynomial of
$g$; it defines a conjugation-stable Zariski closed subset $Z$ of $\GSp_{10}$, proper because a generic element
of a maximal torus has distinct $N$-th powers of eigenvalues. For $p$ with $F_p\in\mathcal C$ the polynomial
$P_p$ satisfies this condition, hence $\rho_3(F_p)\in Z$. This contradicts \cref{lem:measure} with $\ell'=3$.

\emph{Orthogonality.} Each $D_i$ is therefore $\GQ$-stable, hence nondegenerate by \cref{prop:semisimple}; the
pairing induces a $G_\ell^\circ$-equivariant map from $D_i$ to the dual of $D_j$ twisted by the multiplier,
which is isomorphic to $D_j$; for $i\ne j$ this map is zero. So the decomposition is orthogonal and $G_\ell$ is
contained in the group $G(D)$ of the statement.

\emph{Equality.} The group $G(D)$ is connected, being an extension of $\Gm$ by $\prod_i\Sp(D_i)$, and $T_\ell$
is a maximal torus of it. The Lie algebra of $G_\ell^\circ$ is stable under $T_\ell$; the roots of
$\prod_i\Sp(D_i)$ with respect to $T_\ell$ are distinct characters; and $G_\ell^\circ$ acts irreducibly on each
$D_i$. The argument of \cref{lem:maxrank}, applied in each $D_i$ to the root spaces of $\Sp(D_i)$ contained in
the Lie algebra of $G_\ell^\circ$, shows that this Lie algebra contains $\bigoplus_i\mathfrak{sp}(D_i)$. Hence
$G_\ell^\circ\supset\prod_i\Sp(D_i)$, and since the multiplier is surjective, $G_\ell^\circ=G(D)=G_\ell$.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $\ell$ be a prime.
\begin{enumerate}
\item If $W_\ell$ is irreducible over $\Ql$, then it is absolutely irreducible.
\item If $h_\ell\ge2$, there is a nonzero proper $\GQ$-stable subspace $D_0\subset W_\ell$, defined over
 $\Ql$, nondegenerate, of dimension $2$ or $4$; for every $p\notin S_0$ the polynomial $R_p$ has a monic factor
 of degree $\frac12\dim D_0$ with coefficients in $\Zl$.
\item If the dimensions of the summands $D_i$ of \cref{prop:stable} are pairwise distinct, every $D_i$ is
 defined over $\Ql$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The division algebra $\Delta=\End_{\GQ}(W_\ell)$ acts $\Ql$-linearly on $D_{\dR}(W_\ell)$, by functoriality,
and preserves its filtration; it acts on $\operatorname{gr}^0D_{\dR}(W_\ell)$, which has dimension one by
\ref{P3}. This gives an injective homomorphism of $\Ql$-algebras $\Delta\to\Ql$. So $\Delta=\Ql$, and a
semisimple representation with scalar commutant is absolutely irreducible.

(3) The group $\Gal(\Qlbar/\Ql)$ acts on $W_\ell\otimes\Qlbar$ through the second factor, commuting with $\GQ$;
it permutes the summands $D_i$, which are the isotypic components, preserving dimensions. If the dimensions are
distinct each $D_i$ is stable, hence defined over $\Ql$.

(2) By~(1), $W_\ell$ is reducible over $\Ql$; let $D_0$ be a proper nonzero stable subspace over $\Ql$. By
\cref{prop:semisimple} it is nondegenerate and $D_0^\perp$ is a stable complement; replacing $D_0$ by
$D_0^\perp$ if necessary, $\dim D_0\le5$, and the dimension is even by \cref{lem:det}. For $p\notin S_0$,
$p\ne\ell$, the restriction of $F_p$ to $D_0$ is a symplectic similitude of multiplier $p^3$, so its
characteristic polynomial is $X^{d/2}r(X+p^3/X)$ with $d=\dim D_0$ and $r\in\Ql[Y]$ monic of degree $d/2$, as in
the proof of \ref{P2}, and $r$ divides $R_p$; its roots are algebraic integers, so $r\in\Zl[Y]$. For $p=\ell$
the same argument applies to the crystalline Frobenius on $D_{\cris}(D_0)\subset D_{\cris}(W_\ell)$, which is a
symplectic similitude of multiplier $\ell^3$ with characteristic polynomial dividing $P_\ell$ by \ref{P1}.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\textup{(1), (2)}]
Part~(1) is \cref{prop:semisimple}. Part~(2) is \cref{prop:stable}, with $h_\ell=h$ and $2g_i=\dim D_i$; the
summands are absolutely irreducible representations of $\GQ$ because $G_\ell=G(D)$ acts irreducibly on each
$D_i$. The group $G(D)$ equals $\GSp_{10}$ exactly when $h_\ell=1$, and by \cref{lem:descent}(1) this holds
exactly when $W_\ell$ is irreducible over $\Ql$.
\end{proof}

\section{Full monodromy}\label{sec:full}

This section proves \cref{thm:A}(3), \cref{thm:B}(1)--(3) and \cref{thm:C}(1). The first step is that a
proper summand at one prime cannot be transported to a prime where the monodromy is full; with Pan's theorem
this excludes planes. The second step is a finite test on the polynomials $R_p$, which is then applied to the
primes below $10^7$ and to an infinite sequence of auxiliary primes.

\subsection{No companions}\label{ss:companion}
The following proposition is \cref{thm:C}(1).

\begin{proposition}[No companion]\label{prop:nocomp}
Let $\ell,\ell'$ be primes with $h_{\ell'}=1$, let $\iota\colon\Qlbar\to\overline{\QQ}_{\ell'}$ be an isomorphism
of fields, and let $D\subset W_\ell\otimes\Qlbar$ be a $\GQ$-stable subspace of dimension $d$ with $0<d<10$.
There is no continuous representation $D'\colon\GQ\to\GL_d(\overline{\QQ}_{\ell'})$, unramified outside a
finite set of primes, with
\begin{equation}\label{eq:companion}
 \det(X-D'(F_p))=\iota\det(X-F_p\mid D)\qquad\text{for all but finitely many }p .
\end{equation}
\end{proposition}
\begin{proof}
Suppose $D'$ exists. For almost all $p$ the polynomial $\det(X-F_p\mid D)$ divides $P_p$ in $\Qlbar[X]$; applying
$\iota$, which fixes $P_p\in\ZZ[X]$, the polynomial $\det(X-D'(F_p))$ divides
$P_p=\det(X-\rho_{\ell'}(F_p))$. Divisibility of one monic polynomial by another is the vanishing of the
remainder of the Euclidean division, a polynomial condition on the coefficients. The Frobenius elements $F_p$,
$p$ outside a finite set, are dense in the Galois group of the maximal extension unramified outside that set,
so by continuity
\[
 \det(X-D'(\tau))\ \text{divides}\ \det(X-\rho_{\ell'}(\tau))\qquad\text{for all }\tau\in\GQ,
\]
and the same holds for all elements $(A,B)$ of the Zariski closure $\mathbf H\subset\GSp_{10}\times\GL_d$ of the
image of $(\rho_{\ell'},D')$: $\det(X-B)$ divides $\det(X-A)$. The first projection maps $\mathbf H$ onto
$G_{\ell'}=\GSp_{10}$. Let $\mathfrak h$ be the Lie algebra of $\mathbf H$ and
$\mathfrak k=\mathfrak h\cap(\mathfrak{gsp}_{10}\times0)$, the kernel of the second projection. Its image in
$\mathfrak{gsp}_{10}$ is an ideal of $\mathrm{pr}_1(\mathfrak h)=\mathfrak{gsp}_{10}$. If this ideal did not
contain $\mathfrak{sp}_{10}$ it would be central, and the Lie algebra $\mathrm{pr}_2(\mathfrak h)\cong\mathfrak
h/\mathfrak k$, a subalgebra of $\mathfrak{gl}_d$, would have $\mathfrak{sp}_{10}$ as a quotient; a Levi
subalgebra of it would then contain a copy of $\mathfrak{sp}_{10}$, which has no nonzero representation of
dimension $d<10$. Hence $\mathfrak k\supset\mathfrak{sp}_{10}\times0$ and $\mathbf H\supset\Sp_{10}\times\{1\}$. For
$A\in\Sp_{10}$ the polynomial $\det(X-1)=(X-1)^d$ then divides $\det(X-A)$: every element of $\Sp_{10}$ has the
eigenvalue $1$, which is absurd.
\end{proof}

\begin{proposition}[No planes]\label{prop:planes}
Let $\ell\ge5$. There is no $\GQ$-stable subspace of dimension two in $W_\ell\otimes\Qlbar$.
\end{proposition}
\begin{proof}
Let $D$ be such a plane. It is irreducible, since a stable line would have odd dimension, against
\cref{lem:det}. It is nondegenerate (\cref{prop:semisimple}), so $\det D=\chi_\ell^{-3}$ and $D$ is odd. It is
de~Rham at $\ell$, and since $D\cong D^\vee\otimes\chi_\ell^{-3}$ its two Hodge--Tate weights are exchanged by
$w\mapsto3-w$, which has no integral fixed point: they are $\{0,3\}$ or $\{1,2\}$, in particular distinct. It is
unramified outside $S_0\cup\{\ell\}$. By the theorem of Pan~\cite{Pan} (Theorem~1.0.4 there together with the earlier results recalled in its
introduction), which for $\ell\ge5$ completes the proof of the Fontaine--Mazur conjecture for odd irreducible
two-dimensional representations of $\GQ$ with distinct Hodge--Tate weights, there are a cuspidal eigenform $f$
and a character $\psi$ with
$D\cong\rho_{f,\lambda}\otimes\psi$, where $\rho_{f,\lambda}$ is the $\lambda$-adic representation attached to $f$ by
Deligne. The character $\psi$ occurs in $\rho_{f,\lambda}^\vee\otimes D$; it is de~Rham and unramified outside a
finite set, hence of the form $\chi_\ell^{j}\epsilon$ with $\epsilon$ of finite order, as in the proof of
\cref{lem:det}. Let $\lambda'$ be a place above $3$ of the number field generated by the coefficients of $f$ and the values of
$\epsilon$. The representation $\rho_{f,\lambda'}\otimes\chi_3^{j}\epsilon$ is continuous, unramified outside a
finite set, and has the same characteristic polynomials of Frobenius as $D$ under an isomorphism $\iota$
compatible with the embeddings of that number field. This contradicts \cref{prop:nocomp} with $\ell'=3$
(\cref{prop:three}).
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\textup{(3)}]
By \cref{prop:planes} every $g_i$ is at least two. The partitions of $5$ into parts $\ge2$ are $5$ and $2+3$.
In the second case the two summands have different dimensions and are defined over $\Ql$ by
\cref{lem:descent}(3).
\end{proof}

\subsection{Finite tests}\label{ss:tests}
For a monic polynomial $f\in\ZZ[Y]$ and a prime $\ell$ let $\mathcal D_\ell(f)$ be the set of degrees of the
monic factors of $f$ in $\Zl[Y]$ other than $1$ and $f$, and $\overline{\mathcal D}_\ell(f)$ the analogous set
for the reduction of $f$ modulo $\ell$. Since a monic factor over $\Zl$ reduces to a monic factor of the same
degree, $\mathcal D_\ell(f)\subset\overline{\mathcal D}_\ell(f)$.

\begin{proposition}[Finite tests]\label{prop:tests}
Let $\ell$ be a prime and $B$ a finite nonempty set of primes not in $S_0$.
\begin{enumerate}
\item If $\{1,2\}\cap\bigcap_{p\in B}\mathcal D_\ell(R_p)=\varnothing$, then $G_\ell=\GSp_{10}$.
\item If $\ell\ge5$ and $2\notin\mathcal D_\ell(R_p)$ for some $p\in B$, then $G_\ell=\GSp_{10}$.
\item Let $\ell\ge11$ be a prime of \cref{tab:frob}. If the slope-one quartic
 $H_\ell(X)=\ell^{-4}R_\ell(\ell X)\bmod\ell$, a polynomial of degree four over $\FF_\ell$, is irreducible,
 then $G_\ell=\GSp_{10}$.
\end{enumerate}
In \textup{(1)} and \textup{(2)} the sets $\mathcal D_\ell$ may be replaced by the larger sets
$\overline{\mathcal D}_\ell$.
\end{proposition}
\begin{proof}
(1) If $h_\ell\ge2$, \cref{lem:descent}(2) gives $e\in\{1,2\}$ and, for every $p\notin S_0$, a monic factor of
degree $e$ of $R_p$ over $\Zl$; so $e\in\mathcal D_\ell(R_p)$ for all $p\in B$. (2) If $h_\ell\ge2$ and $\ell\ge5$
then $W_\ell=D_4\oplus D_6$ over $\Ql$ by \cref{thm:A}(3), and the argument of \cref{lem:descent}(2) applied to
$D_0=D_4$ gives a factor of degree $2$ of every $R_p$. (3) By \cref{comp:frob}(e) the roots of $R_\ell$ have $\ell$-adic valuations $0,1,1,1,1$; so the coefficient
of $Y^{5-i}$ in $R_\ell$ is divisible by $\ell^{i-1}$ for $1\le i\le5$, the coefficient $-w_1(\ell)$ of $Y^4$
is prime to $\ell$, and
$\ell^{-4}R_\ell(\ell X)=\ell X^5+H(X)$ with $H\in\ZZ[X]$ of degree four with leading coefficient prime to
$\ell$, and $H_\ell$ is its reduction. If $H_\ell$ is irreducible, the roots of $R_\ell$ in
$\overline{\QQ}_\ell$ are one root $x_0$ of valuation $0$, which lies in $\Ql$, and four roots of the form
$\ell x$ with $x$ integral and with reductions the four roots of $H_\ell$, conjugate over $\FF_\ell$; these
four roots are conjugate over $\Ql$. So $\mathcal D_\ell(R_\ell)=\{1,4\}$ and the conclusion follows from the
case $p=\ell$ of \cref{lem:descent}(2), as in~(2).
\end{proof}

\subsection{The primes below one million}\label{ss:million}
The tests are applied with the nine polynomials $R_p$, $13\le p\le43$.

\begin{proof}[Proof of \cref{thm:B}\textup{(1)}]
$G_3=\GSp_{10}$ is \cref{prop:three}. For $\ell=2$, the coefficients of $X^0,\dots,X^5$ in the translates
$R_{13}(X+6)$ and $R_{17}(X+6)$ have $2$-adic valuations
\[
 (15,13,9,6,2,0)\qquad\text{and}\qquad(15,12,8,6,5,0).
\]
The Newton polygon of the first has the vertices $(0,15),(4,2),(5,0)$, with slopes $-\frac{13}4$ and $-2$; that
of the second has the vertices $(0,15),(2,8),(5,0)$, with slopes $-\frac72$ and $-\frac83$. A segment whose
horizontal length equals the denominator of its slope corresponds to an irreducible factor over $\QQ_2$,
because all roots of an irreducible factor have the same valuation and its constant term has integral
valuation. Hence $R_{13}$ has factors of degrees $4,1$ over $\QQ_2$ and $R_{17}$ has factors of degrees $2,3$:
$\mathcal D_2(R_{13})=\{1,4\}$, $\mathcal D_2(R_{17})=\{2,3\}$, and \cref{prop:tests}(1) applies with
$B=\{13,17\}$.
\end{proof}

\begin{computation}\label{comp:million}
For each prime $5\le\ell<10^6$ and each $p\in\{13,17,23,37,43,19,29,31,41\}$ with $p\ne\ell$ and
$\ell\nmid\disc(R_p)$ the degrees of the irreducible factors of $R_p$ modulo $\ell$ were computed. Let
\emph{(irr)} be the condition that some $R_p$ is irreducible modulo $\ell$, \emph{(comb)} the condition of
\cref{prop:tests}(1) with $\overline{\mathcal D}_\ell$, and \emph{(pan)} the condition of \cref{prop:tests}(2)
with $\overline{\mathcal D}_\ell$. The numbers of primes $5\le\ell<10^6$, out of $78\,496$, satisfying each
condition when the polynomials are added in the order indicated are given in \cref{tab:million}. The condition
\emph{(pan)} fails for exactly $1259$ primes; the least are $139$, $1747$, $1913$. The irreducibility of
$H_\ell$ in \cref{prop:tests}(3) holds for $\ell=13,23,43$; these primes also satisfy \emph{(pan)}.
\end{computation}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ added & \emph{(irr)} & \emph{(comb)} & \emph{(pan)} & expected density of \emph{(pan)}\\
\midrule
$13$ & $15\,617$ & $15\,617$ & $35\,314$ & $0.4500$\\
$17$ & $28\,260$ & $34\,941$ & $54\,890$ & $0.6975$\\
$23$ & $38\,423$ & $50\,106$ & $65\,561$ & $0.8336$\\
$37$ & $46\,326$ & $60\,351$ & $71\,289$ & $0.9085$\\
$43$ & $52\,748$ & $67\,202$ & $74\,511$ & $0.9497$\\
$19$ & $52\,748$ & $68\,032$ & $75\,516$ & $0.9623$\\
$29$ & $52\,748$ & $68\,652$ & $76\,239$ & $0.9717$\\
$31$ & $52\,748$ & $69\,116$ & $76\,802$ & $0.9788$\\
$41$ & $52\,748$ & $69\,462$ & $77\,237$ & $0.9841$\\
\bottomrule
\end{tabular}
\caption{Numbers of primes $5\le\ell<10^6$ certified by the three tests, cumulatively. The last column is
$1-(11/20)^a(3/4)^b$, where $a$ and $b$ are the numbers of polynomials used with Galois group $S_5$ and of the
form $(Y-pc)g_p$ with group $S_4$.}\label{tab:million}
\end{table}

\begin{remark}\label{rem:density}
The last column of \cref{tab:million} is the density predicted by Chebotarev's theorem. For a quintic with
group $S_5$ the reduction has no factor of degree two exactly when the Frobenius has cycle type $(5)$ or
$(1,4)$, a proportion $\frac{24+30}{120}=\frac9{20}$; for $(Y-pc)g_p$ the cofactor must be irreducible, a
proportion $\frac6{24}=\frac14$; and the nine splitting fields are linearly disjoint
(\cref{comp:galois}(3)). The observed proportion $77\,237/78\,496=0.98396$ agrees with $0.98408$. A fixed
finite set of polynomials can never certify all primes: the primes that split completely in the compositum of
their splitting fields escape every test of this kind.
\end{remark}

\begin{proof}[Proof of \cref{thm:B}\textup{(2)}]
By \cref{comp:million} and \cref{prop:tests}(2), $G_\ell=\GSp_{10}$ for the $77\,237$ primes $5\le\ell<10^6$
satisfying \emph{(pan)}; with $\ell=2,3$ this gives $77\,239$ primes. The set $\mathcal U$ consists of the
remaining $1259$ primes in that range. For the extension to $10^7$ we use the
same nine polynomials. For each admissible pair $(\ell,p)$ compute
$d_i=\deg\gcd(R_p,X^{\ell^i}-X)$ for $i=1,2$ over $\Fl$. There is no degree-two
divisor exactly when $d_1<2$ and $d_2=d_1$, since the input is squarefree.
In the order of \cref{tab:million}, encode absence of linear and quadratic
divisors by bits one and two respectively, setting both bits to zero for skipped
pairs. The two independent runs in \cref{sec:code} give identical matrices on
$664\,578$ odd primes and $654\,189$ rows with a quadratic exclusion.
Adding $2$ gives \eqref{eq:thmB}. The complement of this sufficient test
defines $\mathcal U$ for the whole range.
\end{proof}

\subsection{Density one}\label{ss:density}
An infinite sequence of test polynomials with linearly disjoint splitting fields is constructed by Chebotarev's
theorem in the images at two auxiliary primes.

\begin{lemma}\label{lem:tester}
Let $L$ be a finite Galois extension of $\QQ$. There is a prime $p\notin S_0$ such that $R_p$ is irreducible with
Galois group $S_5$ and its splitting field $M_p$ satisfies $M_p\cap L=\QQ$.
\end{lemma}
\begin{proof}
Let $\Lambda_0$ be the set of primes $q\ge11$ modulo which $R_{13}$ is irreducible. It is infinite by
Chebotarev's theorem, since the Galois group $S_5$ of $R_{13}$ contains $5$-cycles, and $G_q=\GSp_{10}$ for
$q\in\Lambda_0$ by \cref{prop:tests}(1). Choose distinct primes $a,b\in\Lambda_0$ unramified in $L$.

\emph{The joint image.} The images $\Gamma_a$, $\Gamma_b$ of $\GQ$ are open in $\GSp_{10}(\QQ_a)$ and
$\GSp_{10}(\QQ_b)$ (\cref{prop:three}). Let $\Gamma\subset\Gamma_a\times\Gamma_b$ be the image of
$(\rho_a,\rho_b)$ and $N_a=\{x\in\Gamma_a:(x,1)\in\Gamma\}$, $N_b=\{y\in\Gamma_b:(1,y)\in\Gamma\}$. By
Goursat's lemma $\Gamma_a/N_a\cong\Gamma_b/N_b$. This profinite group has an open pro-$a$ subgroup and an open
pro-$b$ subgroup, because $\Gamma_a$ and $\Gamma_b$ do; their intersection is open and trivial, so the group is
finite. Hence $N_a$ and $N_b$ are open and $\Gamma\supset N_a\times N_b$.

\emph{Two open conditions.} Fix a symplectic basis of $W_a$ and let $n$ be so large that $N_a$ contains all
$g\in\Sp_{10}(\ZZ_a)$ congruent to $1$ modulo $a^n$. Choose $n\ge2$
large enough for the same inclusion at $b$ in a symplectic basis of
$W_b$. Let $K$ be the unramified extension of degree five of
$\QQ_a$, $u$ a unit of $K$ whose residue class generates $\FF_{a^5}$, and $A\in\GL_5(\ZZ_a)$ the matrix of
multiplication by $\lambda=1+a^nu$ in a basis of the ring of integers of $K$. Then
$g_a=\operatorname{diag}(A,{}^t\!A^{-1})$ lies in $N_a$, its eigenvalues are the conjugates of $\lambda$ and of
$\lambda^{-1}$, and the quintic attached to it as in \ref{P2} is the characteristic polynomial of
$\lambda+\lambda^{-1}$. Since
$a^{-2n}(\lambda+\lambda^{-1}-2)=u^2(1+a^nu)^{-1}$ has the residue class $u^2$, which generates $\FF_{a^5}$
(otherwise $u^2\in\FF_a$ and $u\in\FF_{a^2}\cap\FF_{a^5}=\FF_a$), this quintic is irreducible over $\QQ_a$. The
coefficients of the quintic are continuous functions on $\GSp_{10}(\QQ_a)$, and irreducibility of a separable
polynomial over $\QQ_a$ is an open condition by Krasner's lemma; so there is an open neighbourhood $O_a$ of
$g_a$ in $N_a$ on which the quintic is irreducible over $\QQ_a$.

At $b$, let $K'=\QQ_b(\sqrt b)\times\QQ_b^3$ and $u'=(1+\sqrt b,2,3,4)$, and define $g_b\in N_b$ in the same way
from the multiplication by $\lambda'=1+b^nu'$ on the maximal order of $K'$. The quintic of $g_b$ has the roots
$\lambda'_j+\lambda_j'^{-1}$ in the components, and
$b^{-2n}(\lambda'_j+\lambda_j'^{-1}-2)=u_j'^2(1+b^nu'_j)^{-1}\equiv u_j'^2$ modulo $b^n$. These numbers are
congruent to $(1+\sqrt b)^2=1+b+2\sqrt b$ and its conjugate $1+b-2\sqrt b$ in $\QQ_b(\sqrt b)$, and to $4$,
$9$, $16$ in $\QQ_b$. The first two are not in $\QQ_b$, since their coefficient of $\sqrt b$ is congruent to
$\pm2$ modulo $b^{n-1}$, and they are exchanged by the Galois group of $\QQ_b(\sqrt b)$; the residue classes
$1,4,9,16$ are distinct because $b\ge11$. So the quintic is separable, with three roots in $\QQ_b$ and two
conjugate roots generating the ramified extension $\QQ_b(\sqrt b)$. By Krasner's lemma the same holds on an open neighbourhood $O_b$ of $g_b$ in
$N_b$: three roots in $\QQ_b$ and two roots generating $\QQ_b(\sqrt b)$.

\emph{The prime $p$.} The set of $\tau\in\GQ$ with $(\rho_a(\tau),\rho_b(\tau))\in O_a\times O_b$ is open and
nonempty, since $O_a\times O_b\subset\Gamma$. By Chebotarev's theorem it contains a Frobenius element $F_p$ for
infinitely many primes $p$; take $p\notin S_0\cup\{a,b\}$. Then $R_p$, which is the quintic of $\rho_a(F_p)$ and
of $\rho_b(F_p)$, is irreducible over $\QQ_a$, hence over $\QQ$, and its Galois group contains a $5$-cycle; over
$\QQ_b$ it has three rational roots and two roots generating a ramified quadratic extension, so the inertia
group at a place of $M_p$ above $b$ is generated by a transposition. A transitive subgroup of $S_5$ containing a
transposition is $S_5$. Finally $M_p\cap L$ is unramified at $b$, so the transposition fixes it; the normal
subgroup $\Gal(M_p/M_p\cap L)$ of $S_5$ contains a transposition and is therefore $S_5$. Hence $M_p\cap L=\QQ$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}\textup{(3)}]
By \cref{lem:tester} there are primes $p_1,p_2,\dots$ such that each $R_{p_k}$ has Galois group $S_5$ and
$M_{p_k}$ is linearly disjoint from the compositum of $M_{p_1},\dots,M_{p_{k-1}}$. For every $n$ the Galois group
of the compositum of $M_{p_1},\dots,M_{p_n}$ is $S_5^n$, and by Chebotarev's theorem the set of primes $\ell$
modulo which none of $R_{p_1},\dots,R_{p_n}$ is irreducible has density $(1-\frac{24}{120})^n=(\frac45)^n$. If
$R_{p_k}$ is irreducible modulo $\ell$ and $\ell\ne p_k$, then $G_\ell=\GSp_{10}$ by \cref{prop:tests}(1). So the
upper density of the set of primes $\ell$ with $G_\ell\ne\GSp_{10}$ is at most $(\frac45)^n$ for every $n$.
\end{proof}

\section{An exceptional prime with regular weights}\label{sec:obstruction}

\Cref{thm:C}(1) is \cref{prop:nocomp}. This section proves \cref{thm:C}(2): a summand of dimension four with
distinct Hodge--Tate weights would lie in a compatible system as soon as its reduction is sufficiently
irreducible, and a compatible system provides a companion.

\begin{proof}[Proof of \cref{thm:C}\textup{(2)}]
Let $\ell\ge11$, $h_\ell\ge2$ and $\dim D=4$. By \cref{thm:A}(3), $W_\ell=D\oplus D^\perp$ with $D$ defined over
$\Ql$, absolutely irreducible and nondegenerate, so $\GQ$ acts on $D$ through $\GSp_4$ with multiplier
$\chi_\ell^{-3}$, which is odd. The Hodge--Tate weights of $D$ form a multiset of four elements of
$\{0,1,1,1,1,2,2,2,2,3\}$ stable under $w\mapsto3-w$: either $\{0,1,2,3\}$ or $\{1,1,2,2\}$.

Assume that the weights are $0,1,2,3$ and that the reduction $\overline D$ of a stable lattice remains
irreducible on $\Gal(\Qbar/\QQ(\zeta_\ell))$. The hypotheses of~\cite[Theorem~C]{BLGGT14} hold for $r=D$, $n=4$ and
the totally real field $\QQ$:
\begin{itemize}
\item $\ell\ge11\ge2(n+1)$;
\item $D$ is unramified outside $S_0\cup\{\ell\}$;
\item $D$ factors through $\GSp_4$ with totally odd multiplier;
\item $D$ is crystalline at $\ell$, because $\ell\notin S_0$ (\ref{P3}), with the four distinct Hodge--Tate weights
 $0,1,2,3$ in an interval of length $3\le\ell-2$, and $\ell$ is unramified in $\QQ$; such a representation is
 potentially diagonalisable by~\cite[Lemma~1.4.3(2)]{BLGGT14};
\item $\overline D$ is irreducible on $\Gal(\Qbar/\QQ(\zeta_\ell))$.
\end{itemize}
The conclusion of that theorem is that $D$ becomes automorphic over a finite totally real Galois extension
and is a member of a weakly compatible system: there are a number field $M\subset\Qlbar$ and, for every prime
$\lambda'$ of $M$, a continuous representation $r_{\lambda'}\colon\GQ\to\GL_4(\overline M_{\lambda'})$,
unramified outside a finite set, whose characteristic polynomials of Frobenius have coefficients in $M$ and do
not depend on $\lambda'$, with $r_{\lambda}=D$ for the place $\lambda$ induced by the inclusion in $\Qlbar$.
Taking $\lambda'$ above $3$ and an isomorphism $\iota\colon\Qlbar\to\overline{\QQ}_3$ extending the corresponding
embedding of $M$, the representation $D'=r_{\lambda'}$ satisfies~\eqref{eq:companion} with $\ell'=3$. This
contradicts \cref{prop:nocomp}. Hence $\overline D$ is reducible on $\Gal(\Qbar/\QQ(\zeta_\ell))$; this property
does not depend on the lattice, since the semisimplification of the reduction does not.
\end{proof}

\begin{remark}\label{rem:open}
For $\ell\ge11$, an exceptional splitting would have either a regular $D_4$ and a complement
of weights $1,1,1,2,2,2$, or a $D_4$ of weights $1,1,2,2$ and a complement of weights
$0,1,1,2,2,3$. The first alternative forces residual reducibility already over $\QQ$ and
occurs at most finitely often by \cref{thm:regularfinite}. The proof gives no cutoff.
In the second alternative the four-dimensional factor has a twist of Hodge--Tate weights
$0,0,1,1$. These weights alone do not produce an abelian surface or a compatible system.
\end{remark}

\section{Irreducibility of the Frobenius polynomials}\label{sec:generic}

\Cref{thm:D} is proved here by the method of Chavdarov~\cite{Chavdarov}: an integer polynomial that is
irreducible modulo one prime is irreducible, and for infinitely many primes $\ell$ the reduction modulo $\ell$
of the Galois image is large. The second fact comes from \cref{thm:B}(3) and Larsen's theorem.

\subsection{Elements with irreducible characteristic polynomial}\label{ss:count}
The proportion of such elements in every coset of the symplectic group is bounded below.

\begin{lemma}\label{lem:count}
Let $\ell\ge3$ be a prime, $V$ a symplectic space of dimension $10$ over $\FF_\ell$ and
$\mu\in\FF_\ell^\times$. Among the elements of $\GSp(V)$ of multiplier $\mu$, the proportion of those whose
characteristic polynomial is irreducible over $\FF_\ell$ is at least $\frac1{11}$.
\end{lemma}
\begin{proof}
Let $k=\FF_\ell$, $k_5=\FF_{\ell^5}$, $k_{10}=\FF_{\ell^{10}}$ and $\sigma(x)=x^{\ell^5}$, the generator of
$\Gal(k_{10}/k_5)$. The set $X_\mu=\{x\in k_{10}^\times:x\sigma(x)=\mu\}$ is a fibre of the norm
$k_{10}^\times\to k_5^\times$, which is surjective, so $\#X_\mu=\ell^5+1$. An element of $X_\mu$ lying in a
proper subfield of $k_{10}$ lies in $k_5$, where $x^2=\mu$, or in $\FF_{\ell^2}$, where
$x^{\ell+1}=x^{\ell^5+1}=\mu$; there are at most $2+(\ell+1)$ such elements. So at least $\ell^5-\ell-2$
elements of $X_\mu$ have degree ten over $k$; their minimal polynomials are irreducible of degree ten, and each
has ten roots in $X_\mu$. This gives at least $(\ell^5-\ell-2)/10$ polynomials.

Let $f$ be one of them and $x$ a root. Choose $\delta\in k_{10}^\times$ with $\sigma(\delta)=-\delta$. On the
$k$-vector space $k_{10}$ the form $\langle u,v\rangle=\Tr_{k_{10}/k}(\delta\,u\,\sigma(v))$ is nondegenerate and
alternating, since $\delta u\sigma(u)$ has trace zero to $k_5$; and
$\langle xu,xv\rangle=\Tr(\delta x\sigma(x)u\sigma(v))=\mu\langle u,v\rangle$. So multiplication by $x$ is an
element $g$ of the general symplectic group of this space, of multiplier $\mu$ and characteristic polynomial
$f$; transporting by an isometry with $V$ gives such an element in $\GSp(V)$. The commutant of $g$ in
$\End_k(V)$ is the field $k[g]\cong k_{10}$, on which the adjunction for the form induces the automorphism
$g\mapsto\mu g^{-1}$, that is $\sigma$; so the centraliser of $g$ in $\Sp(V)$ is $\{y\in
k_{10}^\times:y\sigma(y)=1\}$, of order $\ell^5+1$, and the conjugacy class of $g$ under $\Sp(V)$ has
$\#\Sp(V)/(\ell^5+1)$ elements, all of multiplier $\mu$ and characteristic polynomial $f$. Classes belonging to
different $f$ are disjoint. The number of elements of multiplier $\mu$ is $\#\Sp(V)$, so the proportion is at
least
\[
 \frac{\ell^5-\ell-2}{10}\cdot\frac1{\ell^5+1}\ \ge\ \frac{238}{2440}\ >\ \frac1{11}\qquad(\ell\ge3). \qedhere
\]
\end{proof}

\subsection{Large images modulo \texorpdfstring{$\ell$}{l}}\label{ss:larsen}
Larsen's theorem provides the primes at which the image is as large as possible.

\begin{proposition}\label{prop:larsen}
There is an infinite set $\Sigma$ of primes $\ell$ such that $W_\ell$ contains a $\Zl$-lattice $L_\ell$, stable
under $\GQ$, on which a multiple of the pairing is perfect, and the image of $\GQ$ in
$\GSp(L_\ell/\ell L_\ell)$ contains $\Sp(L_\ell/\ell L_\ell)\cong\Sp_{10}(\FF_\ell)$.
\end{proposition}
\begin{proof}
The representations $W_\ell$ form a compatible system of semisimple representations (\ref{P1},
\cref{prop:semisimple}). By~\cite[Theorem~3.17]{Larsen} there is a set of primes $\ell$ of Dirichlet density one
for which $\Gamma_\ell^{\mathrm{sc}}$ is a hyperspecial maximal compact subgroup of
$G_\ell^{\mathrm{sc}}(\Ql)$, where $G_\ell^{\mathrm{sc}}$ is the simply connected cover of the derived group
of $G_\ell$ and $\Gamma_\ell^{\mathrm{sc}}$ is the preimage of the
projective image in the semisimple quotient. Intersect this set with the full
monodromy primes of \cref{thm:B}(3) and omit $\ell<5$. The resulting $\Sigma$
has Dirichlet density one. For $\ell\in\Sigma$, let $H$ be the preimage of the
projective image of $\Gamma_\ell$ in $\Sp(W_\ell)(\Ql)$. The hyperspecial property
gives $H=\Sp(L_\ell)$ for a lattice $L_\ell$ on which a multiple of the form
is perfect. The group $\Gamma_\ell$ normalises $H$. The lattices stable under $\Sp(L_\ell)$ are the multiples $\ell^kL_\ell$: if $L'$ is
stable, with $L'\subset L_\ell$ and $L'\not\subset\ell L_\ell$ after scaling, its image in $L_\ell/\ell L_\ell$
is a nonzero subspace stable under $\Sp_{10}(\FF_\ell)$, hence everything, and $L'=L_\ell$ by Nakayama's lemma.
So $\gamma L_\ell=\ell^{k(\gamma)}L_\ell$ for $\gamma\in\Gamma_\ell$, and the homomorphism $k$ from the compact
group $\Gamma_\ell$ to $\ZZ$ is trivial. Thus $L_\ell$ is stable under $\GQ$.
For any $x,y\in H$ there are elements of $\Gamma_\ell$ differing from them by
scalars. Their commutator equals $[x,y]$. Since $\Sp(L_\ell)$ reduces onto
$\Sp(L_\ell/\ell L_\ell)$ and this finite symplectic group is perfect for
$\ell\ge5$, the reduction of $\Gamma_\ell$ contains the entire symplectic group.
\end{proof}

\subsection{Proof of Theorem D}\label{ss:proofD}
The two preceding results are combined with Goursat's lemma.

\begin{proof}[Proof of \cref{thm:D}]
Let $K$ be a finite Galois extension of $\QQ$ and $c$ a conjugacy class of $\Gal(K/\QQ)$. Let $S\subset\Sigma$ be
a finite set of primes $\ell\ge5$ with $\#\mathrm{PSp}_{10}(\FF_\ell)>[K:\QQ]$, and let
\[
 \bar\rho_S\colon\GQ\to\Gal(K/\QQ)\times\prod_{\ell\in S}\GSp(L_\ell/\ell L_\ell)
\]
be the product of the natural maps, with image $\mathcal G$.

\emph{Step 1: $\mathcal G\supset\{1\}\times\prod_{\ell\in S}\Sp_{10}(\FF_\ell)$.} Let $\mathcal G_K$ be the image
of $\Gal(\Qbar/K)$, a normal subgroup of $\mathcal G$ of index at most $[K:\QQ]$ contained in
$\{1\}\times\prod_\ell\GSp_{10}(\FF_\ell)$, and $\mathcal G_K'$ its commutator subgroup, contained in
$\prod_\ell\Sp_{10}(\FF_\ell)$. The projection of $\mathcal G$ to the factor $\ell$ contains
$\Sp_{10}(\FF_\ell)$ (\cref{prop:larsen}); the projection of $\mathcal G_K$ is a normal subgroup of index at most
$[K:\QQ]$ of it, and its intersection with the perfect group $\Sp_{10}(\FF_\ell)$ is a normal subgroup of index
less than $\#\mathrm{PSp}_{10}(\FF_\ell)$, hence equal to $\Sp_{10}(\FF_\ell)$, because a proper normal
subgroup of $\Sp_{10}(\FF_\ell)$ is central. So $\mathcal G_K'$ projects onto each
$\Sp_{10}(\FF_\ell)'=\Sp_{10}(\FF_\ell)$. The groups $\Sp_{10}(\FF_\ell)$, $\ell\in S$, are perfect and their
proper normal subgroups are central, so the only simple quotient of $\Sp_{10}(\FF_\ell)$ is
$\mathrm{PSp}_{10}(\FF_\ell)$, of order $\frac12\ell^{25}\prod_{i=1}^5(\ell^{2i}-1)$; these simple groups are
pairwise non-isomorphic for distinct $\ell$. By Goursat's lemma the image of $\mathcal G_K'$ in a product of two
factors, which projects onto both, is the inverse image of the graph of an isomorphism between a quotient of
one factor and a quotient of the other; a nontrivial common quotient would have a common simple quotient, so the two quotients
are trivial and the image is the product of the two factors. A subgroup of a product of finitely many perfect groups that projects onto the product of any two
factors is the whole product~\cite[Lemma~5.2.2]{Ribet}. Hence $\mathcal G_K'=\prod_{\ell\in S}\Sp_{10}(\FF_\ell)$.

\emph{Step 2: counting.} Let $\mathcal N=\{1\}\times\prod_{\ell\in S}\Sp_{10}(\FF_\ell)\subset\mathcal G$. For
$\gamma=(\kappa,(\gamma_\ell))\in\mathcal G$ the coset $\gamma\mathcal N$ is the product of the sets
$\gamma_\ell\Sp_{10}(\FF_\ell)$, which consist of all elements of a fixed multiplier. By \cref{lem:count} the
proportion of elements of $\gamma\mathcal N$ all of whose components have a reducible characteristic
polynomial is at most $(\frac{10}{11})^{\#S}$. The set $\mathcal C$ of elements of $\mathcal G$ with first
component in $c$ and with all characteristic polynomials reducible is stable under conjugation and is a union
of subsets of cosets of $\mathcal N$ contained in the inverse image $\mathcal G_c$ of $c$; hence
$\#\mathcal C\le(\frac{10}{11})^{\#S}\#\mathcal G_c$.

\emph{Step 3: Chebotarev.} If $P_p$ is reducible over $\QQ$, it is reducible modulo every prime $\ell$; and for
$p\notin S_0\cup S$ unramified in $K$ the reduction of $P_p$ modulo $\ell\in S$ is the characteristic polynomial
of the $\ell$-component of $\bar\rho_S(F_p)$. By Chebotarev's theorem the set of primes $p$ with Frobenius class
$c$ in $K$ and $P_p$ reducible has upper density at most $\#\mathcal C/\#\mathcal G$, that is, at most
$(\frac{10}{11})^{\#S}$ times the density $\#\mathcal G_c/\#\mathcal G$ of the primes with Frobenius class $c$.
Since $\Sigma$ is infinite, $\#S$ can be taken arbitrarily large.
\end{proof}

\subsection{Elliptic factors at small primes}\label{ss:sporadic}
The rational roots~\eqref{eq:roots} are placed in context. They are not the traces of a factor of $W$ over
$\QQ(\sqrt5)$ or over any other number field: by \cref{prop:three} the representation $W_3$ remains absolutely
irreducible on every open subgroup of $\GQ$, and by \cref{thm:D} rational roots of $R_p$ occur only for a set
of primes of density zero. Three observations describe what happens instead.

\emph{Coincident rows.} Put $r_i=b_i/a_i$; for $\lift$, $(r_1,r_2,r_3,r_4)=(2,-9,\frac79,-\frac72)$. After the
substitution $z_i\mapsto z_i/a_i$ the $i$-th row becomes $(1-z)(1-r_iz)$, and the substitution $z\mapsto z/r_i$
replaces $r_i$ by $r_i^{-1}$. If two rows of a fibre over $\FF_p$ satisfy $r_i=r_j^{\pm1}$, the exchange of the
two corresponding coordinates is therefore an additional involution of the fibre, and in the samples below the
quintic $R_p$ of such a fibre almost always has a rational root. For $\lift$ this happens at $p=11$, where the
four $r_i$ are congruent to $2$, and at $p=19$, where $r_1r_2\equiv1$; the only other good primes at which two
of the classes $\{r_i,r_i^{-1}\}$ coincide are $61$ ($r_2r_4\equiv1$) and $67$ ($r_3r_4\equiv1$).

\emph{Random fibres.} For fibres over $\FF_p$ chosen at random, subject to the conditions that define good
primes, the polynomial $R_p$ was computed in the same way as for $\lift$ (\cref{tab:random}). Fibres with
coincident rows almost always have rational roots. Among the others the proportion with a rational root is
$0/52$ for $p=13$, $20/54$ for $p=17$, $8/27$ for $p=19$ and $5/26$ for $p=23$. Thus an elliptic factor at a
given small prime is a frequent event in this family, and the three primes $29,31,41$ of~\eqref{eq:roots}
without coincident rows are within what these proportions lead one to expect among the eight primes
$13\le p\le43$, $p\ne19$.

\emph{The quadratic character.} That the five primes of~\eqref{eq:roots} are exactly the primes
$11\le p\le43$ with $(\frac5p)=1$ is therefore a coincidence of small numbers; by \cref{thm:D} it cannot
continue, since $P_p$ is irreducible for a set of density one of the primes that split in $\QQ(\sqrt5)$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rlrrrr@{}}
\toprule
 & & \multicolumn{2}{c}{distinct classes $\{r_i^{\pm1}\}$} & \multicolumn{2}{c}{coincident rows}\\
$p$ & sample & fibres & with a rational root & fibres & with a rational root\\
\midrule
$13$ & all fibres & $17$ & $0$ & $133$ & $119$\\
$13$ & $r_1r_4=r_2r_3$ & $35$ & $0$ & $115$ & $115$\\
$17$ & all fibres & $17$ & $6$ & $53$ & $46$\\
$17$ & $r_1r_4=r_2r_3$ & $37$ & $14$ & $43$ & $43$\\
$19$ & $r_1r_4=r_2r_3$ & $27$ & $8$ & $43$ & $43$\\
$23$ & $r_1r_4=r_2r_3$ & $26$ & $5$ & $14$ & $14$\\
\bottomrule
\end{tabular}
\caption{Rational roots of $R_p$ for random fibres over $\FF_p$. The second sample is restricted to the
hypersurface $r_1r_4=r_2r_3$, on which $\lift$ lies. A fibre has coincident rows if two of the classes
$\{r_i,r_i^{-1}\}$ coincide or some $r_i=-1$.}\label{tab:random}
\end{table}

\section{The joint monodromy with the elliptic factor}\label{sec:joint}

\begin{proof}[Proof of \cref{thm:B}\textup{(4)}]
Let $h_\ell=1$. The elliptic curve $E$ has no complex multiplication: its Frobenius polynomials at the ordinary
primes $11$ and $13$, $X^2-4X+11$ and $X^2-2X+13$, generate the different fields $\QQ(\sqrt{-7})$ and
$\QQ(\sqrt{-3})$. By Serre's theorem~\cite{SerreOpen} the Zariski closure of the image of $\GQ$ in
$\GL(U_\ell)$ is $\GL_2$. The determinant of $U_\ell=H^1(E)(-1)$ is $\chi_\ell^{-3}$, the multiplier of
$W_\ell$; so the image of $\GQ$ in $\GL(W_\ell)\times\GL(U_\ell)$ lies in $\mathbf G(\Ql)$. Let $\mathbf H$ be
its Zariski closure and $\mathfrak h$ its Lie algebra. The derived algebra $[\mathfrak h,\mathfrak h]$ is a
subalgebra of $\mathfrak{sp}_{10}\times\mathfrak{sl}_2$ which projects onto both factors; the kernel of its
projection to one factor is an ideal of the other, and since the two simple algebras are not isomorphic,
$[\mathfrak h,\mathfrak h]=\mathfrak{sp}_{10}\times\mathfrak{sl}_2$. So
$\mathbf H\supset\Sp_{10}\times\SL_2$; as the common multiplier has infinite image, $\mathbf H=\mathbf G$. The
openness of the image is proved as in \cref{prop:three}: its Lie algebra is an ideal of the Lie algebra
$\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2\oplus\Ql$ of $\mathbf G$. If it did not contain $\mathfrak{sp}_{10}$
(respectively $\mathfrak{sl}_2$), the image of $\GQ$ in the adjoint group of $\Sp_{10}$ (respectively of
$\SL_2$) would be finite, against the Zariski density. So it contains
$\mathfrak{sp}_{10}\oplus\mathfrak{sl}_2$, and since the multiplier has open image it is the whole Lie algebra.
\end{proof}

\section{Finiteness of the regular alternative}\label{sec:residual}

We strengthen the obstruction at a regular four-dimensional summand in two steps. The first
works at each good coefficient prime. The second uses the bounded ramification of the cohomology
of a fixed variety and gives a finiteness statement without a numerical cutoff.

\begin{theorem}\label{thm:regularfinite}
\begin{enumerate}
\item If $\ell\ge11$ and $D_4$ in \cref{thm:A}(3) has weights $0,1,2,3$, its reduction is
reducible over $\Flbar$ already as a representation of $\GQ$.
\item For all sufficiently large $\ell$, the dimensions of the absolutely irreducible constituents
of the reduction of $W_\ell$ are either $10$ or $4,6$. Each constituent of dimension $d$ has
determinant $\bar\chi_\ell^{-3d/2}$.
\item Only finitely many $\ell$ can have a regular four-dimensional summand.
At every sufficiently large exceptional prime the two summands have weights $1,1,2,2$ and
$0,1,1,2,2,3$, respectively, and both have absolutely irreducible reductions.
\end{enumerate}
\end{theorem}

\begin{proof}
Throughout, reduction means reduction of a stable lattice with scalars extended to $\Flbar$.
Write $V_\ell=W_\ell^\vee$. Thus arithmetic Frobenius on $V_\ell$ has polynomial $P_p$.
For $W_\ell$ we keep the convention of \ref{P3}. For the dual
in this proof we use the opposite convention, in which the
cyclotomic character has weight $+1$. Thus the positive digits
for a dual constituent refer to filtration jumps on its original
constituent. In particular, dualising and reversing this convention
leaves the numerical list unchanged.

\emph{Restriction to the cyclotomic field.}
Let $\ell\ge11$ and suppose $B=\overline{D_4}^{\,\vee}$ is irreducible.
Set $H=\Gal(\Qbar/\QQ(\zeta_\ell))$. If $B|_H$ is reducible, it is semisimple since the
sum of its simple submodules is nonzero and stable under $\GQ$. Then $\dim\End_H(B)>1$.
The cyclic group $\GQ/H$ of order $\ell-1$ acts semisimply on this space, and its invariant
subspace consists of scalars. A nontrivial eigenspace therefore gives
$B\simeq B\otimes\eta$ for a nontrivial character of $\GQ/H$. Determinants give $\eta^4=1$,
so iteration gives a self-twist by $\bar\chi_\ell^{(\ell-1)/2}$.

By Fontaine--Laffaille theory \cite[Th\'eor\`eme~5.3]{P1FL}, the tame characters in the
semisimplification of $B$ on inertia at $\ell$ have exponents with base-$\ell$ digits
in $\{0,1,2,3\}$. Indeed $D_4$ is crystalline with weights in $[0,3]\subset[0,\ell-2]$,
and we use the fundamental characters for which the level-one character is $\bar\chi_\ell$ on
the dual side. Their levels divide $m=\operatorname{lcm}(1,2,3,4)=12$ by Frobenius conjugacy.
Writing them all at level $m$ repeats the digit strings, so every exponent lies in
\[
 \left[0,\frac{3(\ell^m-1)}{\ell-1}\right]\subset
 \left[0,\frac{\ell^m-1}{2}\right).
\]
The quadratic twist translates this interval by $(\ell^m-1)/2$ modulo $\ell^m-1$.
The resulting characters are disjoint from the original ones. This contradiction shows that
$B|_H$ is irreducible. Part~(1) follows by contraposition from \cref{thm:C}(2).

\emph{A uniform conductor bound.}
For each $v\in S_0$, an open subgroup of inertia at $v$ acts unipotently on
$H^3_{\et}(Y_{\Qbar},\Ql)$ simultaneously for all $\ell\ne v$
\cite[Theorem~2]{P1Ume}. Here $Y$ is smooth projective, and one may also apply the result to
each geometric component over a fixed finite extension. Thus for some fixed $u_v>0$ the
upper ramification groups of index $u>u_v$ act trivially. Indeed they lie in that subgroup
and are pro-$v$, with finite image in an $\ell$-adic lattice group because the congruence
kernel is pro-$\ell$. A finite unipotent group in characteristic zero is trivial.
The same groups act trivially on all residual subquotients and their determinants.
The Artin conductor exponent away from $\ell$ of any such representation of dimension $d$
is bounded by $d(1+u_v)$ at $v$, by the upper numbering formula for the Swan conductor.
There is no other ramification away from $\ell$ by \ref{P1}.

\emph{Determinants.}
Let $B$ be any simple constituent of $\overline V_\ell$ of dimension $d$.
Its restriction to the decomposition group at $\ell$ is a subquotient of a lattice
reduction. The Fontaine--Laffaille category in the indicated range is closed under
subquotients and its filtrations are strict \cite[Section~2.3]{P1GHLS}.
On the dual side its weights $a_1,\ldots,a_d$ therefore lie in $[0,3]$.
The determinant on inertia equals $\bar\chi_\ell^e$ with $e=\sum_i a_i$.
This follows also by multiplying the characters in each Frobenius orbit in the
Fontaine--Laffaille formula, which adds their weight digits.
Consequently $\det B=\bar\chi_\ell^e\bar\epsilon$, where $\bar\epsilon$ is unramified
at $\ell$ and has bounded conductor elsewhere. By Kronecker--Weber these characters
lift to a fixed finite list of Dirichlet characters. In fact they factor through a fixed
finite abelian group, and their prime-to-$\ell$ values admit Teichm\"uller lifts.

Fix $d,e,\epsilon$ occurring for infinitely many $\ell$. For each fixed $p\notin S_0$ write
$\alpha_1,\ldots,\alpha_{10}$ for the roots of $P_p$, counted with multiplicity. The product
\[
 \prod_{\substack{I\subset\{1,\ldots,10\}\\ |I|=d}}
 \left(p^e\epsilon(p)-\prod_{i\in I}\alpha_i\right)
\]
is an algebraic integer in a fixed number field and vanishes modulo places over
infinitely many $\ell\ne p$. It is zero. Purity gives $e=3d/2$, so $d$ is even.
If $\epsilon$ were nontrivial, $\epsilon(p)\ne1$ would hold on a set of positive density.
For such primes $\bigwedge^d\rho_3(F_p)$ would have an eigenvalue
$\mu(\rho_3(F_p))^{d/2}\zeta$ with $\zeta\ne1$ among the roots of unity of order dividing
the order of $\epsilon$. This finite union of closed conditions is proper on $\GSp_{10}$.
On its diagonal torus, every product of $d$ distinct weight coordinates is a character
and cannot be the indicated nontrivial constant times a character identically.
This contradicts \cref{lem:measure}. Thus $\epsilon=1$. The finitely many triples
occurring only finitely often can now be discarded.

\emph{Eliminating residual planes.}
Suppose $d=2$ occurs infinitely often. For sufficiently large $\ell$ we have
$\det B=\bar\chi_\ell^3$, so $B$ is odd, and its two local weights $a\le b$ satisfy
$a+b=3$. They are distinct, either $0,3$ or $1,2$. This is where the determinant
argument replaces any regularity assumption on $W_\ell$.

Locally $B\otimes\bar\chi_\ell^{-a}$ admits a crystalline lift of weights $0,b-a$ in
the convention of \cite{P1Wier}. To see this for the actual local representation,
including any extension class, take the Fontaine--Laffaille module of its untwisted
dual over a sufficiently large finite residue field. Lift a basis adapted to the
filtration and lift the invertible matrix whose columns are the divided Frobenius
images of those basis vectors at their respective filtration jumps. The lower
divided Frobenius maps on each lifted basis vector are obtained by multiplication
by successive powers of $\ell$. This defines a free Fontaine--Laffaille module over
the Witt vectors with the same jumps and the prescribed reduction. Its associated
lattice is crystalline by \cite[Section~2.3]{P1GHLS}. Dualising and twisting gives
the asserted lift.

By \cite[Theorem~5.2]{P1Wier} the Serre weight of $B\otimes\bar\chi_\ell^{-a}$ is
at most $1+b-a\le4$. Its prime-to-$\ell$ conductor is bounded by the preceding argument.
The strong form of Serre's modularity theorem \cite{P1KW} supplies a cuspidal eigenform
of that weight and level realising this representation modulo a place above $\ell$.
There are only finitely many normalised newforms of the possible weights and levels,
including their conjugates. Passing to an infinite subsequence fixes a form $f$ and $a$.
Write $Q_{p,f,a}$ for the arithmetic Frobenius polynomial of the representation of $f$
twisted by $\chi^a$, at a prime $p$ outside the level. For each fixed $p\notin S_0$
away from the level, the monic quadratic $Q_{p,f,a}$ divides $P_p$ modulo infinitely
many places of the coefficient field. The two coefficients of the remainder vanish,
so divisibility holds in characteristic zero.

Take the dual of the twisted representation of $f$ at a place above $3$. Its
\emph{geometric} Frobenius polynomials therefore divide $P_p$ for all but finitely many $p$.
This is impossible by the proof of \cref{prop:nocomp} with $\ell'=3$.
Indeed that proof uses only divisibility and yields a joint Zariski closure containing
$\Sp_{10}\times\{1\}$, contrary to divisibility at $(-1,1)$.
This rules out residual planes for all sufficiently large $\ell$.

The only partitions of $10$ into even integers at least four are $10$ and $4+6$.
Dualising proves part~(2). In a characteristic-zero splitting $D_4\oplus D_6$,
take a direct sum of stable lattices. Each summand must reduce irreducibly by the
dimension bound. Part~(1) now excludes the regular alternative, proving part~(3).
\end{proof}

\begin{corollary}[A test without ordinarity]\label{cor:nonregular-test}
For $\ell\ge11$ define $c_\ell$ to be the minimum valuation of the nonzero coefficients
of $R_\ell(\ell X)$, with $v_\ell(\ell)=1$, and put
\[
 J_\ell(X)=\ell^{-c_\ell}R_\ell(\ell X)\bmod\ell .
\]
If the four-dimensional summand has weights $1,1,2,2$, then $J_\ell$ has a monic
quadratic divisor over $\Fl$. In particular this condition is necessary at every
sufficiently large exceptional prime.
\end{corollary}
\begin{proof}
Write $R_\ell=A B$ for the factors of degrees two and three from the crystalline
modules of $D_4,D_6$ as in \cref{lem:descent}. Weak admissibility places all
Newton slopes of $D_4$ in $[1,2]$. Every root $\alpha+\ell^3/\alpha$ of $A$ has
valuation at least one, so $\ell^{-2}A(\ell X)$ is monic integral. Multiplicativity
of the content over $\Zl$ shows that its reduction divides $J_\ell$.
\end{proof}

If $c_\ell=4$ and $J_\ell$ has degree four, this excludes a linear factor times an
irreducible cubic as well as an irreducible quartic in the nonregular alternative.
The proof gives no numerical bound for the finite set in \cref{thm:regularfinite}.
In particular the strengthened test alone cannot remove a specified prime from
$\mathcal U$ without a separate exclusion of the regular alternative.

\section{Full Weyl group over every fixed number field}\label{sec:weyl}

Irreducibility can be strengthened without enlarging the set of auxiliary hypotheses.
Write $\mathcal W_g=(\ZZ/2\ZZ)^g\rtimes S_g$ for the permutation group of $g$ unordered
pairs, allowing independent exchanges within the pairs.

\begin{lemma}\label{lem:signedcount}
Fix $g\ge1$. Over $k=\FF_q$ of odd order and for every $\mu\in k^\times$, the proportion
in the multiplier-$\mu$ coset of $\GSp_{2g}(k)$ having separable characteristic polynomial
and any prescribed conjugacy class of $q$-power Frobenius in $\mathcal W_g$ on its roots
is at least $1/(2|\mathcal W_g|)$ for all sufficiently large $q$, uniformly in $\mu$.
The pairs here have the form $\{x,\mu/x\}$.
\end{lemma}
\begin{proof}
The permutation of the pairs has cycles of lengths $d_1,\ldots,d_s$ summing to $g$.
A cycle of length $d$ is positive if the $d$-th power fixes its individual roots,
and negative if it exchanges them. These signed lengths determine the class, since
one may label the two roots consistently along each cycle up to the final step.

For a positive cycle take $x\in k_d^\times$, where $k_d=\FF_{q^d}$.
Act on $k_d\oplus k_d$ by multiplication by $x$ and $\mu/x$ on the two factors,
with alternating form $\Tr_{k_d/k}(uv'-u'v)$ on $(u,v),(u',v')$.
For a negative cycle take $x\in k_{2d}^\times$ with $x^{q^d+1}=\mu$, acting by
multiplication on $k_{2d}$ with the alternating trace form of \cref{lem:count}
using $\sigma(t)=t^{q^d}$. Both blocks have multiplier $\mu$. The numbers of choices
are $n_d^+=q^d-1$ and $n_d^-=q^d+1$.

In either case the proposed roots are $x^{q^j},\mu/x^{q^j}$ for $0\le j<d$.
A collision within a block implies $x^{q^j}=x$ for some $0<j<d$ or
$x^{q^j+1}=\mu$ for some $0\le j<d$, by applying an inverse Frobenius.
These equations exclude $O_g(q^{d-1})$ choices. A collision with earlier
blocks excludes at most $2g$ further choices since their roots are stable under
Frobenius and $x\mapsto\mu/x$. Taking the orthogonal sum therefore gives at least
$(1-O_g(q^{-1}))\prod_i n_{d_i}^{\pm}$ ordered choices with all roots distinct.
One polynomial accounts for at most $2^g g!$ choices, by labelling the pairs
and choosing a first root in each.

For distinct roots every commuting operator preserves the blocks.
On a positive block the two irreducible factors are different and the symplectic
centraliser consists of the multiplications $(y,y^{-1})$, $y\in k_d^\times$.
On a negative block it is the norm-one subgroup of $k_{2d}^\times$, as in
\cref{lem:count}. The full centraliser in $\Sp_{2g}(k)$ therefore has size
$\prod_i n_{d_i}^{\pm}$. Taking one $\Sp_{2g}(k)$-class per polynomial proves
the claimed lower bound.
\end{proof}

\begin{theorem}\label{thm:weyl}
Fix a number field $L$, a Galois number field $K$ and a conjugacy class $c$ of
$\Gal(K/\QQ)$. For a set of relative natural density one among primes $p$ of class
$c$, the following hold simultaneously.
\begin{enumerate}
\item The splitting field of $P_p$ over $L$ has group $\mathcal W_5$ on the roots.
In particular the splitting field of $R_p$ over $L$ has group $S_5$.
\item Choosing one $\alpha_i$ from each pair $\{\alpha_i,p^3/\alpha_i\}$,
the six numbers $p,\alpha_1,\ldots,\alpha_5$ are multiplicatively independent.
\item For every $r\ge1$ the characteristic polynomial of $F_p^r$ on $W_\ell$,
$\ell\ne p$, is irreducible over $L$ and has the same splitting field over $L$
as $P_p$.
\end{enumerate}
\end{theorem}
\begin{proof}
Replace $L$ by its Galois closure. The set $\Sigma$ constructed in the proof of
\cref{prop:larsen} has Dirichlet density one, so infinitely many of its members
split completely in $L$ by Chebotarev. Use only those auxiliary primes, large
enough for \cref{lem:signedcount} and the group-order bound in the proof of
\cref{thm:D}. Fix a conjugacy class $C$ in $\mathcal W_5$. For any finite set
$S$ of these primes, the same product argument as in \cref{thm:D} bounds the
relative upper density of primes for which no reduction at $\ell\in S$ is separable
of class $C$ by
\[
 \left(1-\frac{1}{2|\mathcal W_5|}\right)^{|S|}.
\]
If such a reduction occurs, with $\ell\ne p$, the distinct roots lift bijectively
to the roots in an unramified extension of $\Ql$. A prime of $L$ above $\ell$
has residue field $\Fl$, so arithmetic Frobenius there induces exactly that class
in the splitting field over $L$. The reduction bijection respects $x\mapsto p^3/x$.
Thus the subgroup of $\mathcal W_5$ over $L$ meets $C$. Letting $|S|$ tend to
infinity and taking all finitely many classes shows that this subgroup meets
every class for relative density one. A proper subgroup of a finite group misses
a conjugacy class, since the transitive action on its cosets has average fixed point
count one and the identity fixes more than one point. This proves (1), including
the assertion on $R_p$ by taking the induced action on the pairs.

If $p^a\prod_i\alpha_i^{b_i}=1$, exchanging only the two roots in pair $i$
shows that $(\alpha_i^2/p^3)^{b_i}=1$. If one $b_i$ is nonzero, transitivity
forces every root to be $p^{3/2}$ times a root of unity. The splitting field over
$\QQ$ would lie in the compositum of a cyclotomic field and $\QQ(\sqrt p)$,
an abelian extension, contradicting (1). Thus all $b_i$ and then $a$ are zero.
This proves (2). Consequently no quotient of distinct roots is torsion. The
$r$-th power map is a Galois-equivariant bijection of the two root sets for
every $r\ge1$, proving (3).
\end{proof}

The quantifier on $L$ is essential. The exceptional set of primes may depend on $L$,
and taking a completion at a varying coefficient prime is outside the statement.
In particular \cref{thm:weyl} does not rule out a local quadratic divisor of every
$R_p$ at one fixed $\ell$.

\section{Coniveau and the absence of an effective twist}\label{sec:integrality}

The obstruction in this section works at every coefficient prime, independently of any
automorphy theorem. It uses the distinction between integrality at one chosen place
and integrality at every place of a number field.

\begin{proposition}\label{prop:integrality}
For every $\ell$ the following conclusions hold.
\begin{enumerate}
\item The projection of $N^1 H^3_{\et}(Y_{\Qbar},\Ql)$ to $W_\ell$ by $e_-$ is zero.
Here $N^1$ is the subspace of classes supported on a closed subset of positive codimension.
\item For every number field $K$, every smooth projective variety $Z/K$, every $j\ge0$
and every $t\ge1$, the restrictions of $W_\ell(t)$ and $H^j_{\et}(Z_{\Qbar},\Ql)$
to $\Gal(\Qbar/K)$ have no common nonzero subquotient, even after extending coefficients
to $\Qlbar$.
\end{enumerate}
In particular a putative $D_4(1)$ of weights $0,0,1,1$ could not be the first cohomology
of an abelian surface over any number field, or a constituent of the first cohomology
of an abelian variety of any dimension.
\end{proposition}
\begin{proof}
Choose $p=13$ if $\ell\ne13$ and $p=17$ otherwise.
The polynomial $P_p$ is irreducible over $\QQ$ by \cref{comp:galois}, and it has a
$p$-adic unit root by \cref{comp:frob}. Thus for every root $\alpha$ of $P_p$,
every $f\ge1$ and every $t\ge1$, the number $\alpha^f/p^{ft}$ fails to be an algebraic
integer. Indeed some embedding into $\overline{\QQ}_p$ sends $\alpha$ to that unit root.

At a place of $K$ above $p$ of residue degree $f$, any lift of geometric Frobenius
acts on $W_\ell(t)$ with eigenvalues $\alpha^f/p^{ft}$ by good reduction.
By Esnault's integrality theorem \cite[Theorem~1.5(i)]{P1Esn}, the eigenvalues
on $H^j_{\et}(Z_{\Qbar},\Ql)$ are algebraic integers, with no assumption on the
reduction of $Z$. One may first extend $K$ so that the geometric components are
defined over it, since the preceding nonintegrality holds for every residue degree.
The spectra are disjoint, proving (2).

For (1), pass to a finite extension defining supports for a basis of $N^1$ and
complete it above $p$. Base change carries these classes into local coniveau one,
since restriction to the complement of each support still vanishes.
By \cite[Theorem~1.5(ii)]{P1Esn}, every eigenvalue there is divisible by $p^f$
in the ring of algebraic integers. The projector $e_-$ commutes with the chosen
Frobenius lift, and none of the eigenvalues on its image is divisible by $p^f$.
This proves (1).
\end{proof}

\begin{corollary}[Fields of traces]\label{cor:tracefield}
If $W_\ell=D_4\oplus D_6$, fix a number field $L$ inside $\Qlbar$. For a set of primes
$p$ of density one, simultaneously for every $r\ge1$ and $d=4,6$, one has
\[
 [L(\Tr(F_p^r\mid D_d)):L]=10.
\]
The same assertion holds in relative density one in each fixed Chebotarev class.
\end{corollary}
\begin{proof}
Use \cref{thm:weyl} for $L$. For each such $p$ and each $r$, put
$y_i=\alpha_i^r+(p^3/\alpha_i)^r$. These five numbers are distinct, since different
pairs of powered roots have the same product and disjoint root sets. They carry
the full permutation action of $S_5$. A trace on $D_d$ is the sum of $d/2$ of them
by nondegeneracy of the pairing on $D_d$. No two different subsets of the same size
give equal sums. Indeed a putative equality gives a nonconstant vector of coefficients
in a linear relation, and subtracting its translate by a transposition of two unequal
coefficients would equate distinct $y_i$. The orbit of the sum therefore has size
$\binom{5}{d/2}=10$.
\end{proof}

In particular the traces cannot all belong to one number field even after passage
to a finite extension of the base field. At a place above $p$, one simply takes
$r$ to be the residue degree. This gives another obstruction to compatibility for
a proper summand. It does not exclude representations with traces in $\Ql$ whose
global fields of definition vary with $p$.

\begin{corollary}[Solvable extensions and independent trace fields]
\label{cor:tracepowers}
Suppose $W_\ell=D_4\oplus D_6$. Let $L$ be a number field inside
$\Qlbar$ and let $L^{\rm sol}$ be its maximal solvable extension there.
For a set of primes $p$ of density one, simultaneously for $d=4,6$
and $r\ge1$, each of
\[
      t_{p,d,r}=\Tr(F_p^r\mid D_d),\qquad
      t_{p,d,r}^{\,2}/p^{3r}
\]
generates the same degree-ten extension of $L^{\rm sol}$ for a fixed
$p$, with normal closure of group $A_5$. One may restrict to any
fixed Chebotarev class, with relative density one.

From any set of primes of positive upper natural density one can
select a sequence $p_i$ such that the extensions attached to the
first $m$ primes generate an extension of degree $10^m$ over
$L^{\rm sol}$, with normal closure of group $A_5^m$, for every $m$.
In particular even a finite extension of $L^{\rm sol}$ cannot contain
these normalised squared traces on a set of positive upper density.
\end{corollary}
\begin{proof}
For the primes of \cref{thm:weyl}, let $M_p$ be the splitting field
of $R_p$ over $L$. Its group $S_5$ has maximal solvable quotient
$S_5/A_5$, so the group after extension to $L^{\rm sol}$ is $A_5$.
Use the notation $y_i$ of \cref{cor:tracefield}. The sums on two
distinct subsets of equal size two or three cannot be negatives of
each other. Such an equality gives a linear relation whose coefficient
vector has entries in $\{0,1,2\}$ with sum four or six, so is
nonconstant. Subtracting a transposed relation over $L$ gives the
same contradiction as in \cref{cor:tracefield}. Thus squaring
preserves all ten distinct values. The action of $A_5$ on the
two-element subsets is transitive and faithful. Complementation
identifies it with the action on the three-element subsets. Raising
the roots to powers preserves each paired plane and its labels.
Consequently the stabiliser is always the same pair stabiliser
in $A_5$, with trivial core, giving the first assertion.

For the sequence, apply \cref{thm:weyl} successively over the
compositum of $L$ with the preceding splitting fields. At each step
the density-one condition leaves infinitely many choices from the
prescribed set. This gives group $S_5^m$ over $L$ at every finite
stage. Its maximal solvable quotient is $(S_5/A_5)^m$, since
$A_5^m$ is perfect. The group over $L^{\rm sol}$ is therefore
$A_5^m$. The stabiliser of all selected traces is the product
of the pair stabilisers, of index $10^m$ and trivial core.
\end{proof}

The same field obstruction applies to \cref{prop:r4mixed} if the
first Frobenius varies over the primes in this corollary and one
takes a generic second element for each such prime. Indeed the
mixed-trace argument uses only distinct pair sums and the full
permutation action. The unique pair selects the same subfield,
which is then contained in the compositum of the mixed-trace field
with $L^{\rm sol}$. These restrictions concern global fields of
values. They are compatible with all the individual values lying
in the single completion $\Ql$.

\subsection{An open set of local conditions on the rows}\label{ss:family}
The finite inputs can be held fixed while the rational tuple varies.
\begin{corollary}\label{cor:rows}
Let a nondegenerate rational reciprocal four-row tuple have the ordered reductions
of \eqref{eq:lift} at $11,13,17$, with all entries units there. For its rank-ten
factor the conclusions of \cref{thm:A} and \cref{thm:B}(1),(3) hold with its own
finite bad set. The conclusion of \cref{thm:weyl} holds for each such tuple,
as do the eventual residual conclusions in \cref{thm:regularfinite}.
If the reductions also agree at $19,23,29,31,37,41,43$, the same numerical
lower bound in \cref{thm:B}(2) applies. Both sets of tuples are Zariski dense
in the reciprocal parameter space.
\end{corollary}
\begin{proof}
Use the smooth model and projector of \cref{ss:setting}, replacing $S_0$ by
the finite set of primes of bad parameters together with $2,3,5,7$.
The ranks and Hodge numbers persist by the relative smooth construction
and the reciprocal rank formula in \cite[Theorem~3.1]{SevenX}. For each
prescribed reduction the twisted and untwisted sums, hence $P_p$, agree for
all extension degrees by \cref{lem:twisted}. The proofs of semisimplicity
use $13,17$, and the proof at $3$ uses $11,13$. The two translated polygons
at $2$ use just $13,17$. Connectedness, exclusion of planes for $\ell\ge5$,
and density one use these inputs and the compatible system, allowing an
arbitrary fixed finite bad set. In the residual argument only sufficiently
large good $\ell$ are required, and the ramification bound may depend on the
tuple. The signed cycle argument has the same inputs. The numerical test uses
only $p\ne\ell$ among the nine designated good reductions. No identification
of the smaller block with one fixed elliptic curve across the family is needed.

Finally choose seven nonzero entries as free coordinates, with the eighth the
reciprocal of their product. In each coordinate the finitely many prescribed
residues contain an infinite arithmetic progression by the Chinese remainder
theorem. Their product is Zariski dense in the torus by induction on the
number of coordinates. The exclusions are proper closed sets. The density-one
statement for coefficient primes is pointwise in the tuple.
\end{proof}

\subsection{The summand without extreme weights}\label{ss:weightone}
The field obstruction and the integrality obstruction can be used
separately. We spell out how little effectivity would suffice.

\begin{proposition}[Extreme multiplicities and a single place]\label{prop:singleplace}
Let $V$ be a de Rham representation of $\GQ$ with Hodge--Tate
weights in $[0,3]$, split orthogonally into $h$ nonzero subrepresentations
with perfect alternating pairings into $\Ql(-3)$. Let the multiplicity
of weight zero be $r$. Suppose at one good $q\ne\ell$ its rational
Frobenius polynomial has the following property. Every irreducible
factor over $\QQ$ has a root of $q$-adic valuation strictly below one.
Then at least $h-r$ summands $D$ have all the following properties.
\begin{enumerate}
\item The two Hodge--Tate weights of $D(1)$ are $0,1$, each with
multiplicity $\dim(D)/2$.
\item No eigenvalue on $D(1)$ at $q$ is an algebraic integer, even
after any positive power.
\item Over every number field $D(1)$ has no common nonzero subquotient
with ordinary \'etale cohomology in any degree of any scheme of finite
type over that field, even after scalar extension.
\end{enumerate}
\end{proposition}
\begin{proof}
On each summand perfect duality interchanges weights $i$ and $3-i$.
At most $r$ summands carry either extreme. The others have only the
paired middle weights, and twisting subtracts one. Every eigenvalue
$\alpha$ before twisting has an embedding at which
$v_q(\alpha/q)<0$, by the hypothesis on its minimal polynomial.
This inequality persists on taking powers. At a place over $q$ of
residue degree $f$, the eigenvalues of a lift of geometric Frobenius
on $D(1)$ are $(\alpha/q)^f$. By Deligne and Esnault
\cite[Appendix, Corollary~0.3]{P1Esn} the corresponding eigenvalues
on ordinary cohomology over the local field are integral, without a
good reduction hypothesis on the comparison scheme. Base change to
an algebraically closed extension preserves that cohomology. A common
subquotient would have an eigenvalue of both kinds.
\end{proof}

\begin{corollary}[A weight-one obstruction]\label{cor:exotic}
For \eqref{eq:lift}, a proper algebraic group at any coefficient
prime would give an absolutely irreducible geometric representation
$D(1)$ of dimension four or six with both weights $0,1$, crystalline
at $\ell$, and with \emph{every} eigenvalue at $13$ nonintegral over
$\ZZ$. The same conclusion holds for the tuples of \cref{cor:rows}
with $q=17$ in place of $13$ if $\ell=13$ and with crystallinity only claimed
at good $\ell$.
\end{corollary}
\begin{proof}
The primes $2,3$ are already decided in \cref{thm:B,cor:rows}.
For the fixed fibre $\ell=13$ is covered by \cref{cor:billion}.
Take $q=13$ for $\ell\ne13$ and $q=17$ otherwise.
In general the polynomial at $q=13$ (respectively
$17$) is irreducible and has a unit root by \cref{comp:galois,comp:frob}.
Apply \cref{thm:A,prop:singleplace} with $r=1$. The summand inherits
the de Rham property and finite ramification from $W_\ell$, and at
good coefficient primes also crystallinity. For the fixed fibre the
two remaining bad primes $5,7$ are decided by $R_{23}$ and $R_{17}$
respectively by \cref{cor:billion}.
\end{proof}

\section{Algebraic relations among the two Frobenius classes}\label{sec:joint-zero}
The monodromy at the single prime $3$ already bounds the frequency of exact algebraic
relations, without analytic assumptions on the $L$-functions of the two factors.
For a good prime $p\ne3$ set $b_j(p)=\tr(\bigwedge^j F_p\mid\bigwedge^j W_3)$ for $1\le j\le5$.
Consider the two lists
\[
 z_p=\big((b_j(p)/p^{3j/2})_{j=1}^5,\ a_p(E)/\sqrt p\big),\qquad
 v_p=\big(p,(b_j(p))_{j=1}^5,\ a_p(E)\big).
\]
One may also retain only one factor, deleting the other factor's coordinates and keeping $p$
in the second list.

\begin{theorem}[Algebraic exceptional sets]\label{thm:joint-zero}
Let $u_p$ be any of these lists. Let $Z$ be a fixed closed algebraic subset of its complex affine
coordinate space of codimension at least $r\ge1$. For every $\varepsilon>0$,
\[
 \#\{p\le X:u_p\in Z\}\ll_{Z,\varepsilon}
 \frac{X}{(\log X)^{1+r/N-\varepsilon}},
 \qquad \sum_{u_p\in Z}\frac1p<\infty ,
\]
where the sums and counts run over the good primes $p\ne3$ and
\[
\begin{array}{c|ccc}
 &\text{both factors}&W\text{ only}&E\text{ only}\\\hline
 z_p&58&55&3\\
 v_p&59&56&4
\end{array}
\qquad\text{gives }N.
\]
In particular any fixed non-zero polynomial relation in the two normalized traces has
exponent $1+1/58-\varepsilon$. A fixed integral value of $w_1(p)$ gives exponent
$1+1/56-\varepsilon$.
\end{theorem}

\begin{proof}
All coordinates are algebraic. Expand the coefficients of finitely many defining equations
in a basis of their span over $\Qbar$ and impose each component equation separately.
This gives a $\Qbar$-closed subset of $Z$ containing the same algebraic points. The union of
its finitely many Galois conjugates is defined over $\QQ$ and has codimension at least $r$.
We can therefore bound the count using this enlarged rational locus.

Let $H=\Sp_{10}\times\SL_2$, omitting a factor if necessary. Write $\mathbf G$ for the
common-multiplier group of \cref{thm:B}(4), or its projection if just one factor is used.
For the normalized list use $\mathbf G$ modulo the common scalar torus. This is a finite
quotient of $H$ by the simultaneous signs. For the unnormalized list adjoin $t=\chi_3^{-1}$
and take the group $\widetilde{\mathbf G}$ of pairs $(g,t)$ with multiplier of $g$ equal to $t^3$.
It is connected: over an algebraic closure it is covered by $H\times\Gm$ via
$(h,s)\mapsto(s^3 h,s^2)$. The projection forgetting $t$ is finite and surjective.
Thus in each case \cref{thm:B}(4) gives Zariski density of the Galois image in the group of
dimension $N$ under consideration. For the group with $t$ adjoined this follows by dimension
and connectedness.

The compact $3$-adic image $\Gamma$ is open. Indeed its Lie algebra is stable under the adjoint
action of $\Gamma$, hence of the algebraic group by density, and is therefore an ideal.
The projections to each simple adjoint factor and, when present, to the one-dimensional
torus have infinite image. Each projected Lie algebra is consequently non-zero, since a
compact Lie group of dimension zero is finite. The ideal thus contains all simple summands
and the central Lie algebra when present, proving openness.

On $H$ take the first five characteristic coefficients with alternating signs on $\Sp_{10}$
and the trace on $\SL_2$, omitting unused coordinates. Let $l$ be the rank of $H$.
The fibres of this map have dimension at most $\dim H-l$. Indeed the remaining coefficients are
determined by reciprocity. A given characteristic polynomial gives only finitely many Jordan
forms over an algebraic closure. Two symplectic elements conjugate in the general linear group
are conjugate in the symplectic group. To see this, the two invariant alternating forms on
the same space differ by an invertible self-adjoint operator commuting with the common element.
That operator has a square root polynomial in it, obtained by truncated Taylor series at each
non-zero eigenvalue and the Chinese remainder theorem. This square root is an equivariant
isometry between the forms in the appropriate direction. Finally every centralizer has
dimension at least the rank by upper semicontinuity of kernel dimension for $\operatorname{Ad}(g)-1$
and the dense open set with distinct eigenvalues in each factor.

For $z_p$ take the image of the inverse image of $Z$ under the finite quotient from $H$.
This is closed, conjugation-stable, and has codimension at least $r$ by the fibre bound.
It contains the desired Frobenius elements because dividing both matrices by $p^{3/2}$ gives
a lift, well defined up to the simultaneous signs. For $v_p$ use directly the morphism on
$\widetilde{\mathbf G}$ given by $t$, the five exterior traces and the elliptic trace divided by
$t$. At each fixed $t$ these are non-zero rescalings of the coefficients just considered,
so the fibre bound again gives codimension at least $r$.

Intersect the resulting closed locus with $\Gamma$, using inversion if arithmetic Frobenius
is used in the counting theorem. By \cite[Theorems~8 and 10(i)]{SerreChebotarev} this compact
analytic subset has Minkowski dimension at most $N-r$ and the asserted prime bound follows.
Partial summation with $0<\varepsilon<r/N$ proves convergence.
\end{proof}

\begin{remark}\label{extra:aux1}
The same estimate holds after restricting the primes to any fixed Chebotarev class. In any
such class of positive density the two lists are therefore Zariski dense in their respective
spaces. This conclusion concerns exact equations. It gives no estimate for shrinking
neighbourhoods of their zero sets.
\end{remark}

\subsection{Transport on a sparse set of primes}\label{ss:sparse}

A full companion is more than is required. A common eigenvalue after a
variable power already imposes a quantitative restriction.
\begin{theorem}\label{thm:sparse}
Fix $\lambda$ with $G_\lambda=\GSp_{10}$ and let $B$ be a continuous representation
of $\GQ$ of dimension $1\le d<10$ over a finite extension $E/\QQ_\lambda$,
unramified outside finitely many primes. Let $\mathcal S_B$ consist of the good
unramified primes $p\ne\lambda$ such that for some $m=m(p)\ge1$, the two operators
$B(F_p)^m$ and $\rho_\lambda(F_p)^m$ share even one eigenvalue. With
$N=56+d^2[E:\QQ_\lambda]$, for any $\epsilon>0$ one has
\[
 \#\{p\in\mathcal S_B:p\le X\}\ll_{B,\lambda,\epsilon}
 X(\log X)^{-1-1/N+\epsilon},
 \qquad\sum_{p\in\mathcal S_B}1/p<\infty .
\]
\end{theorem}
\begin{proof}
The quotient of the two eigenvalues before taking powers is a root of unity
of degree at most $10d[E:\QQ_\lambda]$ over $\QQ_\lambda$. There are only finitely
many such roots. The prime-to-$\lambda$ part is bounded by the residue degree,
and the $\lambda$-power part by the degrees of local cyclotomic extensions.
Take $M$ a common multiple of their orders. Thus the event is exactly the vanishing
of the resultant of the two characteristic polynomials after the fixed power $M$.

In the notation of the proof of \cref{prop:nocomp}, the inclusion
$\Sp_{10}\times\{1\}\subset\mathbf H^\circ$ follows solely from the dimensions
and the first projection. Hence the resultant is nonzero somewhere on every
component of $\mathbf H$. Starting from $(A,B_0)$, vary $A$ within its entire
multiplier fibre by multiplication on the left by $\Sp_{10}$. A diagonal
matrix with this multiplier can avoid all finitely many forbidden eigenvalues.
Thus the resultant cannot vanish on a nonempty open subset of the compact
joint image $\Gamma$. Such a subset contains a coset of an open subgroup,
whose Zariski closure contains a translate of $\mathbf H^\circ$ by finite index.

The compact $\lambda$-adic Lie group $\Gamma$ has dimension $n\le N$, by
restriction of scalars on the second factor. The zero set just found is compact,
conjugacy-stable and analytic (expand the coefficients in a local basis).
It has dimension at most $n-1$ by the absence of interior. Apply
\cite[Theorems~8 and 10(i)]{SerreChebotarev} as in \cref{thm:joint-zero} and use
partial summation.
\end{proof}

Thus to contradict a splitting at any $\ell$ it would suffice to transport
one eigenvalue of a proper factor, up to roots of unity, to a single
lower-dimensional representation at $3$ on any prime set of divergent reciprocal
sum. The change of coefficient field preserves the roots of the integral $P_p$.
The existence of such a transport remains open.

\section{The primitive lattice and its projectors}
\subsection{Tensor blocks of \texorpdfstring{$W$}{W} and \texorpdfstring{$U$}{U}: odd coefficient primes}\label{ss:lat-odd}

We now construct the lattices on the two summands of the middle cohomology of $Y$. Only
the following properties of $Y$ are used; they are collected in a hypothesis in order to make clear what the
integral statements depend on. For the threefolds $Y$ studied here, \textup{(G2)} is
\cite[Proposition~4.2]{SevenVIII}, and the involution $J$ and the ranks in \textup{(G1)} and \textup{(G3)} are
taken from \cite[Theorems~3.1 and~6.1]{SevenX}; these are the standing facts \ref{F1} and \ref{F2} of
\cref{ss:setting}. Tate twists do not change the underlying $\Zl$-modules; they
are written only where the Galois action matters. The $\ell$-adic cyclotomic character is denoted
$\mathrm{cyc}_\ell$.

\begin{hypothesis}[Geometric input]\label{hyp:lat-geom}
$Y$ is a smooth, projective, geometrically irreducible threefold over $\QQ$, and $K\subset\Qbar$ is a finite
Galois extension of $\QQ$, such that:
\begin{enumerate}
\item[\textup{(G1)}] the group $\Gamma_0=\{\pm1\}^4$ acts on $Y$ by automorphisms defined over $\QQ$, and there
 is an automorphism $J$ of $Y_K$ with $J^2=\id$, commuting with $\Gamma_0$, such that for every
 $\tau\in\Gal(K/\QQ)$ the conjugate of $J$ by $\tau$ is $J\circ\sigma_\tau$ for some $\sigma_\tau\in\Gamma_0$
 with $\chi(\sigma_\tau)=1$, where $\chi\colon\Gamma_0\to\{\pm1\}$ is the product of the four coordinates;
\item[\textup{(G2)}] $e_\chi=\frac1{16}\sum_{\sigma\in\Gamma_0}\chi(\sigma)\sigma^*$ is zero on
 $H^k_{\et}(Y_{\Qbar},\Ql)$ for every $k\ne3$;
\item[\textup{(G3)}] with $e_\pm=\frac12e_\chi(1\pm J^*)$, the spaces $W_\ell=e_-H^3_{\et}(Y_{\Qbar},\Ql)$ and
 $U_\ell=e_+H^3_{\et}(Y_{\Qbar},\Ql)$ have dimensions $10$ and $2$.
\end{enumerate}
\end{hypothesis}

Let $\Gamma'=\Gamma_0\times\{1,J\}$, a group of order $32$, and let $\psi_\pm\colon\Gamma'\to\{\pm1\}$ be the
characters with $\psi_\pm(\sigma)=\chi(\sigma)$ for $\sigma\in\Gamma_0$ and $\psi_\pm(J)=\pm1$. Then
\begin{equation}\label{eq:lat-epm}
 e_\pm=\frac1{32}\sum_{\gamma\in\Gamma'}\psi_\pm(\gamma)\,\gamma^* .
\end{equation}
Let
\[
 H_\ell=H^3_{\et}(Y_{\Qbar},\Zl)/\text{torsion},\qquad
 \langle\ ,\ \rangle\colon H_\ell\times H_\ell\to H^6_{\et}(Y_{\Qbar},\Zl)/\text{torsion}=\Zl(-3)
\]
be the cup product. It is alternating, because the degree is odd, and perfect by Poincar\'e duality, and
$\langle\tau a,\tau b\rangle=\mathrm{cyc}_\ell(\tau)^{-3}\langle a,b\rangle$ for $\tau\in\GQ$ once a generator of
$\Zl(-3)$ is chosen. Put
\[
 M_W=H_\ell\cap W_\ell,\qquad M_U=H_\ell\cap U_\ell .
\]

\begin{lemma}\label{lem:lat-MWU}
Assume \cref{hyp:lat-geom}.
\begin{enumerate}
\item The operators $e_+$, $e_-$ are idempotents of $H_\ell\otimes\Ql$ with $e_+e_-=0$ and $e_++e_-=e_\chi$; they
 are self-adjoint for the cup product and commute with $\GQ$. The spaces $W_\ell$ and $U_\ell$ are
 $\GQ$-stable, orthogonal to each other, and the form is nondegenerate on each of them.
\item $M_W$ and $M_U$ are saturated in $H_\ell$, of ranks $10$ and $2$; their dual lattices in $W_\ell$ and
 $U_\ell$ are $M_W^\vee=e_-(H_\ell)$ and $M_U^\vee=e_+(H_\ell)$; and $32\,M_W^\vee\subset M_W$,
 $32\,M_U^\vee\subset M_U$.
\item The elementary divisors of the forms on $M_W$ and $M_U$ divide $32$. If $\ell$ is odd, both forms are
 perfect, $M_W=e_-(H_\ell)$, $M_U=e_+(H_\ell)$, and
 $H_\ell=M_W\oplus M_U\oplus(1-e_\chi)(H_\ell)$ is an orthogonal decomposition.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) An automorphism $\gamma$ of $Y_{\Qbar}$ induces a ring automorphism $\gamma^*$ of the cohomology which is the
identity in degree six, so $\langle\gamma^*a,\gamma^*b\rangle=\langle a,b\rangle$ and $\gamma^*$ preserves
$H_\ell$. For $\gamma\in\Gamma'$ one has $\gamma^2=1$, hence
$\langle\gamma^*a,b\rangle=\langle\gamma^*a,\gamma^*\gamma^*b\rangle=\langle a,\gamma^*b\rangle$: every
$\gamma^*$ is self-adjoint. Formula \eqref{eq:lat-epm} follows from
$\frac12e_\chi(1\pm J^*)=\frac1{32}\sum_\sigma\chi(\sigma)(\sigma^*\pm\sigma^*J^*)$ and
$\sigma^*J^*=(J\sigma)^*$. Since $\gamma\mapsto\gamma^*$ is a representation of the commutative group
$\Gamma'$ and $\psi_+\ne\psi_-$ are characters, $e_\pm$ are idempotents with $e_+e_-=0$; their sum is $e_\chi$
by definition, and they are self-adjoint as combinations of self-adjoint operators. For $\tau\in\GQ$ one has
$\tau\gamma^*\tau^{-1}=({}^\tau\gamma)^*$, where ${}^\tau\gamma$ is the conjugate automorphism. By (G1),
${}^\tau\sigma=\sigma$ for $\sigma\in\Gamma_0$ and ${}^\tau(\sigma J)=\sigma\sigma_\tau J$, with
$\psi_\pm(\sigma\sigma_\tau J)=\pm\chi(\sigma)\chi(\sigma_\tau)=\psi_\pm(\sigma J)$. So conjugation by $\tau$
permutes the terms of \eqref{eq:lat-epm}, and $\tau e_\pm\tau^{-1}=e_\pm$. Finally
$\langle e_-a,e_+b\rangle=\langle a,e_-e_+b\rangle=0$, and $H_\ell\otimes\Ql$ is the orthogonal direct sum of
$W_\ell$, $U_\ell$ and the image of $1-e_\chi$, so the form, being nondegenerate on the whole space, is
nondegenerate on each summand.

(2) $M_W$ is saturated because it is the intersection of $H_\ell$ with a subspace; its rank is $\dim W_\ell$.
For $h\in H_\ell$ and $m\in M_W$, $\langle e_-h,m\rangle=\langle h,e_-m\rangle=\langle h,m\rangle\in\Zl$, so
$e_-(H_\ell)\subset M_W^\vee$. Conversely let $v\in M_W^\vee$. The linear form $\langle v,\cdot\rangle$ on $M_W$
extends to a linear form on $H_\ell$, because $M_W$ is a direct summand, and this form is
$\langle h,\cdot\rangle$ for some $h\in H_\ell$, because the cup product is perfect; then
$\langle v,m\rangle=\langle h,m\rangle=\langle e_-h,m\rangle$ for all $m\in M_W$, hence $v=e_-h$. By
\eqref{eq:lat-epm}, $32e_-$ is a combination with integer coefficients of the $\gamma^*$, so it maps $H_\ell$
into $H_\ell\cap W_\ell=M_W$. The same holds for $U$.

(3) By the elementary divisor decomposition of an alternating form over a discrete valuation ring, $M_W^\vee/M_W\cong\bigoplus_i(\ZZ/\ell^{k_i})^2$, and this group is killed by $32$
by~(2). If $\ell$ is odd, $32$ is a unit, so $M_W^\vee=M_W=e_-(H_\ell)$, likewise for $U$, and $e_\pm$ and
$1-e_\chi$ preserve $H_\ell$.
\end{proof}

The inverse pairings of the forms on $W_\ell$ and $U_\ell$ are denoted
$P_W\in(W_\ell\otimes W_\ell)(3)$ and $P_U\in(U_\ell\otimes U_\ell)(3)$. For a smooth projective variety $Z$
over $\QQ$, a class in $H^{2c}_{\et}(Z_{\Qbar},\Ql(c))$ is called
\emph{algebraic over $\QQ$ with coefficients in a subring $R\subset\Ql$}
if it is an $R$-linear combination of classes of cycles of codimension
$c$ on $Z$ defined over $\QQ$. We view integral classes modulo torsion
as a lattice in this rational space. At $\ell=2$, allowing coefficients
in $\ZZ[1/2]$ is a statement in the rational space.

For precision, the external product identifies the torsion-free part
of the integral cohomology of $Y^m$ with the graded tensor power of
the torsion-free cohomology of $Y$. Indeed comparison over $\CC$
reduces this to the integral K\"unneth sequence for finite CW complexes
with coefficients in the principal ideal domain $\Zl$. The sequence
splits as a sequence of modules, though the splitting need not be
canonical. Its $\operatorname{Tor}$ terms are torsion, so the external
product induces an isomorphism after quotienting both sides by torsion.
Iterating gives $H_\ell^{\otimes m}$ as a direct summand in degree $3m$.

\begin{lemma}[Cycle classes of the projectors]\label{lem:lat-cycle}
Assume \cref{hyp:lat-geom}. Let $\Delta_\gamma\subset Y_K\times Y_K$ be the graph of $\gamma\in\Gamma'$ and
$E_\pm=\sum_{\gamma\in\Gamma'}\psi_\pm(\gamma)\,\Delta_\gamma$.
\begin{enumerate}
\item $E_+$ and $E_-$ are cycles with integer coefficients on $Y\times Y$ defined over $\QQ$.
\item The class of $E_-$ in $H^6_{\et}((Y\times Y)_{\Qbar},\Zl(3))/\textup{torsion}$ lies in the summand
 $H_\ell\otimes H_\ell$ and equals $\epsilon\,32\,P_W$; the class of $E_+$ equals $\epsilon\,32\,P_U$. Here
 $\epsilon\in\{1,-1\}$ depends only on the sign conventions for the K\"unneth isomorphism.
\end{enumerate}
In particular $P_W$ and $P_U$ are algebraic over $\QQ$ with coefficients in $\ZZ[1/2]$, and $32P_W$, $32P_U$
are algebraic over $\QQ$ with coefficients in $\ZZ$.
\end{lemma}
\begin{proof}
(1) An element $\tau\in\Gal(K/\QQ)$ maps $\Delta_\gamma$ to $\Delta_{{}^\tau\gamma}$, and
$\psi_\pm({}^\tau\gamma)=\psi_\pm(\gamma)$ as in the proof of \cref{lem:lat-MWU}(1). So the cycle $E_\pm$ on
$Y_K\times Y_K$ is invariant under $\Gal(K/\QQ)$: it is a combination with integer coefficients of sums of
Galois orbits of prime cycles. The sum of the conjugates of a prime cycle of $(Y\times Y)_K$ is the base
change of a prime cycle of $Y\times Y$, namely its image, with multiplicity one because $K/\QQ$ is separable.

(2) For a cycle $Z$ of codimension three on $Y\times Y$ with class $[Z]$ let
$Z^*(a)=\mathrm{pr}_{1*}([Z]\cup\mathrm{pr}_2^*a)$ for $a\in H^k_{\et}(Y_{\Qbar},\Ql)$. If $\iota_\gamma\colon
Y\to Y\times Y$ is $y\mapsto(y,\gamma y)$, then $[\Delta_\gamma]=\iota_{\gamma*}1$ and the projection formula
gives $\Delta_\gamma^*(a)=\mathrm{pr}_{1*}\iota_{\gamma*}(\iota_\gamma^*\mathrm{pr}_2^*a)=\gamma^*a$. Hence
$E_\pm^*=32\,e_\pm$ in every degree, and this is zero in degrees $k\ne3$ by (G2), since $e_\pm=e_\chi\cdot\frac12(1\pm J^*)$.
Decompose $[E_-]=\sum_kc_k$ with $c_k$ in the K\"unneth component $H^k\otimes H^{6-k}$. For
$c'\otimes c''\in H^k\otimes H^{6-k}$ and $a\in H^{k'}$ the class
$\mathrm{pr}_{1*}((c'\otimes c'')\cup\mathrm{pr}_2^*a)$ is zero unless $k'=k$, and equals
$\pm\langle c'',a\rangle\,c'$ for $k'=k$, where $\langle\ ,\ \rangle$ is the Poincar\'e duality pairing and the
sign depends only on $k$. As this pairing is perfect, $c_k=0$ if and only if $E_-^*$ is zero on $H^k$. Hence
$[E_-]=c_3\in H^3\otimes H^3$, and $c_3=\sum_\kappa c'_\kappa\otimes c''_\kappa$ is the unique tensor with
$\sum_\kappa\langle c''_\kappa,a\rangle c'_\kappa=\pm32\,e_-(a)$ for all $a$. By contraction in a symplectic basis,
$(\id\otimes\langle\cdot,a\rangle)(P_W)=-a$ for $a\in W_\ell$, and this is zero for $a$ orthogonal to
$W_\ell$; so $P_W$ is the tensor whose associated operator is $-e_-$, and $c_3=\pm32\,P_W$. Integrality can also be read off directly.
The endomorphism $32e_-$ preserves $H_\ell$, and the perfect integral
form identifies $\End_{\Zl}(H_\ell)$ with $(H_\ell\otimes H_\ell)(3)$.
Thus $c_3$ belongs to this integral lattice, including at $\ell=2$. The same argument applies to $E_+$.
\end{proof}

\section{Finite-precision inputs for the interval certificate}\label{sec:digits}
\subsection{Normalisation of reciprocal coefficients}\label{ss:digitstatement}
Here $P_p^\vee(T)$ denotes the reversed polynomial $T^{10}P_p(1/T)$,
with the right side interpreted in the convention of \ref{P1}.
Write $P_p^\vee(T)=\sum c_i T^i$ and let $u_j=\Tr(F_p^j\mid U_\ell)$.
\[
 U_p(T)=1-u_1T+p^3T^2,\qquad a=u_1/p\in\ZZ .
\]
Work on the torus with character lattice $M=\ZZ^4/\ZZ(1,1,1,1)$ and put
$f=\prod_{j=1}^4(1-a_jz_j)(1-b_jz_j)$, $m=(p-1)/2$. Write every element
of $M$ with minimal coordinate zero. Let $\mathcal S$ consist of the $65$
such vectors having maximum at most two. Form the column $e$, row $\mathbf r$ and matrix $H$
\[
 e_u=[z^u]f,\qquad \mathbf r_v=[z^{-v}]f^{m-1},\qquad
 H_{uv}=[z^{pu-v}]f^{m-1+p},\qquad u,v\in\mathcal S.
\]
All coefficient operations are in the group ring of $M$.

\begin{theorem}[The first five normalised digits]\label{thm:digit}
For good $p\ge11$, define $B=(e\mathbf r-H)/(2p)$ and
$\mathcal J(Z)=-Z\mathbf r\,\operatorname{adj}(1-ZB)e$. The matrix $B$ is integral over $\Zp$,
and in $\FF_p[Z]/(Z^6)$ one has
\[
 \boxed{\quad
 \sum_{i=1}^5 \frac{c_i}{p^{i-1}} Z^i
 =\frac{\mathcal J(Z)}{(1-aZ)(1+c_1 Z)^3} .\quad}
\]
In the denominator $c_1$ may be obtained as $[Z]\mathcal J\bmod p$. For the specified
fibre $\lift$ at $p=2693$, the five residues in increasing order are
\[
 (0,172,2015,2603,695).
\]
The complete list of slopes of $W$ at this prime is
\[
 \boxed{\quad \tfrac12,\tfrac12,\ 1,1,1,\ 2,2,2,\ \tfrac52,\tfrac52 .\quad}
\]
\end{theorem}
We prove \cref{thm:digit}. The starting point is the coefficient and trace method of
Dwork, in the finite-matrix form exemplified by Harvey~\cite[Theorem~3.1]{digitHarvey}
and the polytope version in Kyng~\cite[\S2]{digitKyng}. We give the argument
because we need a multiplicative character, an interior trace and a drop in
the size of the matrix used to recover an exterior coefficient.

\subsection{A polynomial approximation on the torus}
Let $M$ be a lattice of rank $n$, let $f\in\Zp[M]$ have support in a full-dimensional
lattice polytope $\Delta$, and fix $1\le m\le p-1$. Write
$\theta=m/(p-1)$, $q=p^r$ and $\xi_q(y)=[y]^{(q-1)\theta}$, including zero.
Here $[y]$ is the Teichm\"uller lift of $y\in\FF_q$ to the unramified
extension of $\Qp$ of degree $r$, with $[0]=0$. Then $\xi_q$
is a character with values in $\Zp$ on nonzero elements, since
$\xi_q(y)=[\mathrm{Norm}_{\FF_q/\FF_p}(y)]^m$.
Write $f_\tau$ for the sum of the terms of $f$ supported on a face
$\tau$, and use a bar for reduction modulo $p$. For a nonempty
face $\tau$ of $\Delta$ define
\[
 E_r(\tau)=\frac{1}{(q-1)^n}
 \sum_{x\in\operatorname{Hom}(M,\FF_q^\times)}\xi_q(\bar f_\tau(x)),\qquad
 E_r=\sum_{\varnothing\ne\tau\le\Delta}(-1)^{n-\dim\tau}E_r(\tau).
\]
In contrast with the unnormalised character sum, the normalising denominator is retained
to all precisions. For $0\le h<m$ put $f_p=f(x^p)$ and
\[
 \Psi_h=f^{m-h}\sum_{j=0}^h\binom{-\theta}{j}(f^p-f_p)^j f_p^{h-j}.
\]
Its support lies in $(p-1)(h+\theta)\Delta$. The binomial coefficients
are $p$-integral by polynomial continuity from nonnegative integers.
Let $V_h$ be the free $\Zp$-module of polynomials supported on the lattice
points in the interior of $(h+\theta)\Delta$. Put $g=\operatorname{rank} V_0$.
Define $A_h(v)=\mathcal C_p(\Psi_h v)$, where $\mathcal C_p$ keeps
the exponents in $pM$ and divides those exponents by $p$. The support bound
and convexity show $A_h(V_h)\subseteq V_h$.

\begin{lemma}[Interior trace]\label{lem:r4int}
For every $r\ge1$ one has
\[
 \operatorname{tr}(A_h^r)\equiv E_r\pmod{p^{h+1}} .
\]
\end{lemma}
\begin{proof}
First use all lattice points of $(h+\theta)\Delta$. The matrix entries
are $[x^{pu-v}]\Psi_h$. If the output $u$ is on a face, equality in
the exposing inequality forces the input to be on that face and the
coefficient to come from the same exposed part. Thus for every face
we can use its closed point set, replacing $f$ by $f_\tau$ in the formula.
Here and below a face means a face of the specified support polytope,
even if all its coefficients reduce to zero.

For a closed face the trace of the $r$-th power sums the coefficients at
exponents $(q-1)u$ of $\prod_{i=0}^{r-1}\Psi_{h,\tau}(x^{p^i})$.
Indeed the coefficient condition on the first exponent gives the required
divisibility by $p$ for the first transition. The remaining equations
follow by dividing by $p$ and repeating. Each intermediate point stays
on the scaled face by convexity, and the final point is $u$. Conversely
a closed path gives just this telescoping exponent. All exponents in
$(q-1)M$ in the product are included by the support bound. By character
orthogonality the sum is the average value over Teichm\"uller points.

Evaluate there and write $y_i=f_\tau(x^{p^i})$ with cyclic indices.
If the reduction vanishes, all $y_i$ vanish modulo $p$ and each summand
in a factor is divisible by $p^{(m-h)+j+h-j}=p^m$. Otherwise all are units.
As $y_i^p/y_{i+1}\in1+p\mathcal O$, the binomial expansion gives
\[
 \prod_i\Psi_{h,\tau}(x^{p^i})\equiv
 \prod_i y_i^{m-h} y_{i+1}^{h}
       (y_i^p/y_{i+1})^{-\theta}
 =Y^m(Y^{p-1})^{-\theta}\pmod{p^{h+1}},
 \quad Y=\prod_i y_i\in\Zp^\times.
\]
The powers on principal units are continuous binomial powers, so this
last expression is the $m$-th power of the Teichm\"uller part of $Y$.
The reduction of $Y$ is the norm of $\bar f_\tau(\bar x)$, giving precisely
$\xi_q(\bar f_\tau(\bar x))$. Finally a closed path meeting a proper face
stays in that face by the exposing inequality. Alternating over faces
keeps just the interior paths by the Euler relation for faces. This proves
the congruence.
\end{proof}

\subsection{Lowering the level for exterior coefficients}
Set $\mathcal E(T)=\exp(-\sum_{r\ge1}E_rT^r/r)$ and $g_j=\operatorname{rank}V_j$.
For $0\le s\le h<m$ and $k\ge0$ put
\[
 \omega_s(k)=\sum_{j=0}^{s-1}\max(0,k-g_j).
\]
This notation measures simultaneous restrictions on the possible image dimensions.

\begin{theorem}[Lowering the level]\label{thm:lower}
For $1\le k<p$ and $0\le s\le h<m$ one has
\[
 [T^k]\mathcal E(T)\equiv [T^k]\det(1-TA_s)
 \pmod {p^{\min(h+1,\,s+1+\omega_s(k-1))}} .
\]
Moreover $[T^k]\det(1-TA_h)$ has valuation at least $\omega_h(k)$.
\end{theorem}
\begin{proof}
Newton's recursion and \cref{lem:r4int} identify the left side with the
level-$h$ determinant coefficient modulo $p^{h+1}$, as $1,\ldots,k$ are units.
If $f=0$ both determinants are one, so suppose $f\ne0$. Write $A_h$ as
a sum of operators $D_j$ indexed by the terms of $\Psi_h$. Then
\[
 D_j(V_h)\subseteq p^j f^{h-j} V_j .
\]
Indeed pull $f_p^{h-j}$ out of the Cartier operator as $f^{h-j}$.
The remaining exponent bound before division by $p$ is
$m-h+pj+h+\theta=p(j+\theta)$ with interior input, and the difference
$f^p-f_p$ is divisible by $p$. The spaces $f^{h-j}V_j$ are nested by
convexity. In a nonzero term of a $k$-rowed minor expanded by columns,
at most $g_j$ columns can have indices at most $j$. Thus at least
$\max(0,k-g_j)$ indices exceed $j$. Summing gives the claimed valuation.

If a term uses an index above $s$, its corresponding column costs at least
$s+1$ and the other columns cost at least $\omega_s(k-1)$. We can drop all
such terms at the indicated precision. The remaining operator maps into
$f^{h-s}V_s$. On an element $f^{h-s}v$ its value is $f^{h-s}A_s(v)$
by cancellation of exponents in the defining sum. Multiplication by
$f^{h-s}$ is injective. Over the fraction field the induced map on the
quotient is zero, so the determinant of one minus the truncated operator
times $T$ equals $\det(1-TA_s)$, also over the integer ring.
\end{proof}
In particular when $g=1$, level one suffices for coefficient $k$ modulo
$p^k$ as soon as $2\le k\le m$. One can take $h=k-1$ in the proof.
The restriction on $k$ avoids division by a nonunit in Newton's recursion.

\subsection{Faces of the projected cube}
We now apply the result with $\Delta$ the image of $[0,2]^4$ in
$M_\RR=\RR^4/\RR(1,1,1,1)$, $\theta=1/2$ and $f$ as in
\cref{ss:digitstatement}. A lattice class lies in the interior of
$(h+1/2)\Delta$ exactly when its coordinate range is less than $2h+1$.
Indeed a diagonal translation must put all entries strictly between zero
and $2h+1$. The closed polytope is given by the corresponding weak
inequalities on pairwise differences. Thus $g_0=1$ and $g_1=3^4-2^4=65$.

Let $w_r$ be the trace on $W$, and use $e_j$ from \cref{ss:data}, depending
on $r$ and distinct from the column $e$. We claim
\begin{equation}\label{eq:interiorfour}
 E_r=\frac{w_r+u_r+q^3(e_1+e_3)+(q^2+q^3)e_2}{(1-q)^3}.
\end{equation}
The full face gives $T_q/(q-1)^3$. A nonzero exposing vector has sum zero.
Its positive set $I$ and negative set $J$ are both nonempty, and its zero
set $S$ labels the free rows. Every such ordered partition occurs once
as a face, of dimension $|S|$. Indeed the free coordinate directions
are independent in the quotient, and the normal cone is determined by
the strict signs on the remaining rows. The fixed upper endpoints contribute
$\prod_{i\in I}\varepsilon_i$ since the monomials are squares. Each free row
contributes $(-1-\varepsilon_i)/(q-1)$ by the quadratic character sum in
the identity $\sum_{z\ne0}\eta_q(f_i(z))=-1-\varepsilon_i$ (complete the square and count the solutions of $(u-v)(u+v)=c\ne0$). The free variables can be chosen independently.

After the alternating sign, each proper face contributes
$-\prod_{i\in I}\varepsilon_i\prod_{i\in S}(1+\varepsilon_i)/(q-1)^{|S|}$.
For a given monomial on $j$ labels its coefficient is the negative of
\[
 \sum_{i=1}^j\sum_{l=1}^{4-j}\binom ji\binom{4-j}l(q-1)^{i+l-4}
 =\frac{(q^j-1)(q^{4-j}-1)}{(q-1)^4}.
\]
Insert $-T_q=w_r+u_r+e_1+(q+1)e_2+e_3$ from \eqref{eq:traces}.
After multiplication by $(1-q)^3$ the coefficients left on $e_1,e_3$
are $1-(1-q^3)=q^3$, and the one on $e_2$ is
$1+q-(1-q)(1+q)^2=q^2+q^3$. This proves \eqref{eq:interiorfour}.

\subsection{Removing the complementary plane and the torus factors}
Write $D(T)=\det(1-TA_1)$. The matrix of the term of index zero is $e\mathbf r$,
since $V_0$ consists of constants. The term of index one is
$-(H-e\mathbf r)/2=pB$, so $B$ is integral. By multilinearity, or the rank-one
determinant identity,
\[
 D(T)=\det(1-pTB)-T \mathbf r\,\operatorname{adj}(1-pTB)e.
\]
The first summand has degree-$k$ coefficient in $p^k\Zp$. Therefore
$p^{1-k}[T^k]D(T)\equiv[Z^k]\mathcal J(Z)\bmod p$ for $k\ge1$.
By \cref{thm:lower} with $h=4,s=1$, the same holds for $\mathcal E$
through degree five.

The trace identity \eqref{eq:interiorfour} translates into the convergent
formal product
\[
 \mathcal E(T)=P_p^\vee(T)\,U_p(T)\,P_p^\vee(pT)^3\,V(T),
 \qquad [T^i]V(T)\in p^{2i}\Zp\quad(i\ge1),\qquad V(0)=1.
\]
In fact expand $(1-q)^{-3}=\sum_{j\ge0}\binom{j+2}2 q^j$.
Each $q^jw_r$ contributes $P_p^\vee(p^jT)$ and each $q^ju_r$ contributes
$U_p(p^jT)$. The complementary plane has slopes at least one.
The remaining terms from the boundary have at least two powers of $q$,
and each product of the signs is the $r$-th power of a fixed sign.
All omitted factors thus have the stated divisibility. This argument
also proves coefficientwise convergence of the product.
The complementary plane has determinant $p^3$ by the perfect alternating
pairing and Frobenius multiplier.

The Hodge polygon of $W$ gives $v_p(c_i)\ge i-1$ for $1\le i\le5$
by weak admissibility and the Newton--Hodge inequality. Substitute
$T=Z/p$ and multiply the product by $p$ before reducing modulo $p$,
working through degree five. The first factor becomes
$p+\sum_{i=1}^5p^{1-i}c_i Z^i$, the second reduces to $1-aZ$,
the third to $(1+c_1Z)^3$ and the last to one. This proves the formula
of \cref{thm:digit}, including the assertion about $c_1$.

\subsection{A certificate at the prime of height two}
Here are details permitting verification with integer arithmetic. For any
nonnegative exponent $d$ put $b_{i,j}=[z^j]f_i(z)^d$, understood as zero
outside $0\le j\le2d$. For a representative $w\in\ZZ^4$,
\[
 [z^w] f^d=\sum_{k=-\min w_i}^{2d-\max w_i}\prod_{i=1}^4 b_{i,k+w_i}.
\]
This just sums the coefficients on the diagonal coset. Use $d=1,m-1,m-1+p$
modulo $p^2$. With the rational parameters reduced modulo $p^2$ and
$p=2693$, the two sets of residues determining the adjugate are
\[
 \begin{array}{c|rrrrr}
 i&1&2&3&4&5\\ \hline
 \operatorname{tr}(B^i)&1672&1408&192&2175&443\\
 \mathbf r B^{i-1}e&0&2521&36&2692&341
 \end{array}
\]
Newton recursion gives the first five coefficients after the constant in
$\det(1-ZB)$ as $1021,2114,1432,2045,68$. Multiply this series by
$-\sum_{i=1}^5 \mathbf r B^{i-1}e\,Z^i$ modulo $Z^6$ to obtain
$0,172,531,1000,1221$ for $\mathcal J$. Counting on the elliptic curve of
\ref{F1} gives $a=-54$. Division by $1+54Z$ now gives
the five residues displayed in \cref{thm:digit}. In particular $v_p(c_2)=1$
and $v_p(c_5)=4$. The lower polygon from degree zero to five has vertices
$(0,0),(2,1),(5,4)$, since $v_p(c_1)\ge1$ and $v_p(c_i)\ge i-1$ at
$i=3,4$. The remaining half follows from $c_{5+j}=p^{3j}c_{5-j}$.
The reflected slopes are at least two, so the two halves do form the
lower polygon. This finishes the proof of \cref{thm:digit}.

\subsection{Power sums lifted from four levels}
For $p=11,13$ the local rows already occur in \cref{tab:frob}.
For larger primes a direct precision argument suffices.
\begin{theorem}[Exact recovery at fixed level]\label{thm:fourlevels}
For every good $p\ge17$ in the setting of \cref{thm:digit}, the five
coefficients of positive degree through degree five in
\[
                    p\det(1-(Z/p)A_4)\pmod {p^4}
\]
together with $u_1$ and the four quadratic signs at $p$ determine
$P_p$ exactly over $\ZZ$. The required matrix blocks, before removal
of a factor $p$ on the positive levels, can all be evaluated modulo
$p^5$. Their sizes are independent of $p$. No ordinarity is required.
\end{theorem}

\begin{proof}
\emph{Step 1. Precision after scaling.}
Use the notation of \cref{sec:digits}, in particular
$\mathcal E(T)=\exp(-\sum_{j\ge1}E_jT^j/j)$. Put
$D_k=[T^k]\mathcal E(T)$. For $1\le k\le5$ we claim
\begin{equation}\label{eq:fourprec}
 D_k\equiv [T^k]\det(1-TA_4)\pmod {p^{k+3}}.
\end{equation}

Take $h=7$ and $s=4$ in \cref{thm:lower}. Since $p\ge17$,
we have $h<m$. The interior dimensions are
\[
 d_i=(2i+1)^4-(2i)^4,\qquad (d_0,d_1,d_2,d_3,d_4)=(1,65,369,1105,2465).
\]
Thus $\omega_4(k-1)=\max(0,k-2)$ and
$\min(8,5+\omega_4(k-1))\ge k+3$ for $k\le5$.

\emph{Step 2. Exact power sums.}
Let $w_k$ be the trace of the $k$-th power on the rank-ten factor.
Given $w_j$ for $1\le j<k$, compute $E_j$ exactly by
\eqref{eq:interiorfour}, with the quadratic signs raised to the
$j$-th power. The complementary traces satisfy
$u_j=u_1u_{j-1}-p^3u_{j-2}$ with $u_0=2$. Compute the earlier $D_j$
again at the new precision by the logarithmic derivative identity
\[
       D_0=1,\qquad jD_j=-\sum_{i=1}^j E_i D_{j-i}.
\]
Every denominator here is a unit at $p$. Now \eqref{eq:fourprec}
and this same identity at $j=k$ determine $E_k$ modulo $p^{k+3}$
using the term $D_0=1$. Solve \eqref{eq:interiorfour} for $w_k$
at that precision. The earlier integral coefficients $c_j$ of
$P_p^\vee$ are known from the earlier power sums. The equation
\[
              k c_k=-w_k-\sum_{i=1}^{k-1}c_{k-i}w_i
\]
determines $w_k$ modulo $k$ as well. The two congruences combine
to one modulo $k p^{k+3}$ since $p>k$.

By \ref{P1} the interval for $w_k$ has endpoints
$\pm10p^{3k/2}$. Its length is smaller than $kp^{k+3}$ whenever
$20<kp^{3-k/2}$, which holds for $k\le4$ and $p\ge11$, and for
$k=5$ and $p\ge17$.
Existence of the required integer follows from the geometric trace,
and uniqueness from the interval length. Induction recovers all
$c_k$ through $k=5$. Finally $c_{5+j}=p^{3j}c_{5-j}$ for $1\le j\le5$
by the symplectic similitude pairing.

\emph{Step 3. Rectangular blocks.}
On the direct sum of $V_i$ for $0\le i\le4$ define
$U_i:V_i\to V_4$ by multiplication by $f^{4-i}$. In the opposite
direction use $L_i:V_4\to V_i$ given by
\[
       L_i(v)=\binom{-1/2}{i}\mathcal C_p
                  \bigl(v f^{m-4}(f^p-f_p)^i\bigr).
\]
The ranges follow from the support calculation of \cref{thm:lower}.
With $U$ the block row and $L$ the block column we have $A_4=UL$.
The determinant of $1-TUL$ equals
that of $1-TLU$ by eliminating either identity block in the matrix
with diagonal identity blocks and off-diagonal blocks $TU,L$.
Writing $M_{ij}=L_iU_j$, let $H_{rj}:V_j\to V_r$ have entries
\[
               H_{rj}(u,v)=[z^{pu-v}]f^{m-j+pr}
\]
in the monomial bases. The binomial theorem and extraction of powers
of $f_p$ give
\[
 M_{ij}=\binom{-1/2}{i}
 \sum_{r=0}^i(-1)^{i-r}\binom ir
               \operatorname{mult}(f^{i-r})H_{rj}.
\]
The original formula for $L_i$ shows divisibility by $p^i$.
Separate the single level-zero coordinate and write
\[
      LU=\begin{pmatrix}a_0&r_0\\p b_0&p C_0\end{pmatrix}.
\]
All four blocks are integral. Schur complementation gives
\begin{equation}\label{eq:fourblocks}
 p\det(1-(Z/p)A_4)=\det(1-ZC_0)
    \bigl(p-a_0Z-Z^2r_0(1-ZC_0)^{-1}b_0\bigr).
\end{equation}
This also proves integrality in every degree on the left. In the
positive block row $i$ the entries of $b_0,C_0$ are divisible by
$p^{i-1}$. Compute $M_{ij}$ modulo $p^5$ before dividing once by $p$,
obtaining at least four digits in every block.

\emph{Step 4. Removing the largest blocks.}
Through degree five the determinant on the right is determined by
$\Tr(C_0^k)$ for $1\le k\le5$ by Newton's identities, and the last
term requires $r_0C_0^v b_0$ for $0\le v\le3$. For every trace
of length at least two and every such path, an occurrence of block
$(i,j)$ of $C_0$ costs at least $(i-1)+(j-1)$ powers of $p$.
Even if $i=j$, the two visits occur at distinct positions of the
product. Hence all blocks with $i+j>5$ may be omitted in these
products. A length-one trace requires separate treatment. By cyclicity
of rectangular traces,
\[
 \Tr(M_{ii})=\binom{-1/2}{i}
     \sum_{r=0}^i(-1)^{i-r}\binom ir
                 \sum_{u\ \text{in level }r}[z^{(p-1)u}]f^{m-r+pr}.
\]
Indeed moving multiplication by $f^{i-r}$ to the input of $H_{ri}$
changes its exponent $m-i+pr$ to $m-r+pr$. Thus the diagonal data
suffice for $\Tr(C_0)=p^{-1}\sum_{i=1}^4\Tr(M_{ii})$.
The remaining entries of $H_{rj}$ are sums along one diagonal of
products of four univariate coefficients, as in the calculation of
\cref{thm:digit}. This proves the asserted fixed-size reduction.
\end{proof}

\begin{corollary}\label{collapse12}
For primes $p\ge139$, the identity of \cref{thm:digit} after
multiplying by its denominator holds as a polynomial over $\FF_p$.
\end{corollary}
\begin{proof}
Both sides have degree at most $65$. Take $h=64$, $s=1$ in
\cref{thm:lower}. For $1\le k\le65$ this gives precision at least $k$.
Thus the equality with $p\mathcal E(Z/p)$ after reduction holds
through degree $65$. For $1\le j\le4$ the higher coefficients
$c_{5+j}=p^{3j}c_{5-j}$ contribute valuation at least $j$
in the scaled factor $pP_p^\vee(Z/p)$ by the Hodge bound, and the
last coefficient contributes valuation six. All other factors
reduce exactly as in the proof of \cref{thm:digit}.
\end{proof}

\section{Integral maximality and a quantitative sieve for the rank-44 obstruction}
\label{sec:r4sieve}

We work with the geometric lattice $M=M_W$ at odd $\ell$. Write $V=M/\ell M$,
$\Gamma_\ell=\rho_\ell(\GQ)$ and $\bar\Gamma_\ell=\bar\rho_\ell(\GQ)$ for its image on $V$, before
semisimplification. Put
\[
 \mathcal{K}_\ell=\ker\bigl((\textstyle\bigwedge^2 M)(3)
                         \longrightarrow\Zl\bigr),\qquad
 \mathcal{K}_{\ell,0}=\mathcal{K}_\ell/\ell\mathcal{K}_\ell .
\]
The map is contraction by the perfect form of \cref{lem:lat-MWU}. It is
surjective, so the second module is the analogous kernel on $V$.
The rank is $\binom{10}2-1=44$. Call $\ell$ \emph{maximal} if
\[
 \Gamma_\ell=\{g\in\GSp(M):\mu(g)\in(\Zl^\times)^3\}.
\]
The multiplier has exactly this image by \ref{P2} and cyclotomic surjectivity.

\begin{theorem}[Exceptional coefficient primes]\label{thm:r4sieve}
Put $L=\log\log X$. Given any $\delta>0$, there is $c_\delta>0$ such that,
apart from
\begin{equation}\label{eq:r4error}
             O_\delta\bigl(X\exp(-c_\delta L^2/\log L)\bigr)
\end{equation}
primes $\ell\le X$, all the following assertions hold simultaneously for
$X$ sufficiently large.
\begin{enumerate}
\item Some good prime $p\ne\ell$, $p\le\exp((\log X)^\delta)$, has $R_p$
squarefree modulo $\ell$ of factorisation type $(5)$ or $(4,1)$.
\item The representation on $V$ is absolutely irreducible and $\ell$ is maximal.
\item $G_\ell=\GSp_{10}$ and
$(\mathcal{K}_\ell\otimes\Ql)^{\GQ}=(\mathcal{K}_{\ell,0})^{\GQ}=0$.
\end{enumerate}
In particular the sum of $(\log\ell)^A/\ell$ over nonmaximal odd primes
converges for every real $A$. The same conclusion holds for either of the two
nonvanishing conditions on the primitive invariants.
\end{theorem}

The estimate concerns the coefficient prime, in contrast with
\cref{thm:sparse}, where the coefficient prime is fixed. No uniform comparison
of orders of poles is needed. The constants here do not supply a numerical
cutoff for exceptional primes.

\subsection{Integral and residual criteria}
We begin with a comparison at one coefficient prime.

\begin{proposition}[Primitive invariants]\label{prop:r4prim}
For every odd $\ell$ one has $\dim(\mathcal{K}_\ell\otimes\Ql)^{\GQ}=h_\ell-1$.
For all sufficiently large $\ell$ the following alternatives hold.
\begin{enumerate}
\item $V$ is absolutely irreducible, and $(\mathcal{K}_{\ell,0})^{\GQ}=0$.
\item $V$ is an orthogonal direct sum of absolutely irreducible modules of
dimensions four and six over $\Fl$, and $\dim(\mathcal{K}_{\ell,0})^{\GQ}=1$.
In this case every good $p\ne\ell$ gives a quadratic divisor of $R_p\bmod\ell$.
\end{enumerate}
In both coefficient characteristics the dimension of invariants is taken
over the ground field indicated by the module.
\end{proposition}
\begin{proof}
Use the form to identify the twisted exterior square with the self-adjoint
endomorphisms. Indeed $x\wedge y$ acts, after trivialising the twist, by
$z\mapsto\langle x,z\rangle y-\langle y,z\rangle x$. Its trace is
$2\langle x,y\rangle$. Thus we want the trace-zero self-adjoint commutant.
In characteristic zero \cref{thm:A} gives independent scalars on the $h_\ell$
orthogonal factors over $\Qlbar$. The trace imposes one condition.
Scalar extension commutes with taking invariants, by intersecting kernels
in a finite-dimensional space.

Over $\Flbar$, \cref{thm:regularfinite}(2) gives either a simple module
or two composition factors of dimensions four and six. In the second case
take any simple submodule $D$. If the form vanishes on $D$, the quotient by
$D^\perp$ gives a second composition factor of dimension $\dim D$ by perfect
duality, impossible. Thus $D$ is nondegenerate by simplicity, and we have
the actual splitting with its orthogonal complement. Each subspace is
unique by multiplicity one, hence defined over $\Fl$. The same commutant
calculation works for $\ell>5$. On the four-dimensional factor Frobenius
is a similitude of multiplier $p^3$, and the reciprocal polynomial identity
of \ref{P2} gives the asserted divisor. This also proves that the original
residual representation is semisimple for all sufficiently large $\ell$.
\end{proof}

\begin{proposition}[From residual irreducibility to integral maximality]
\label{prop:r4max}
For all sufficiently large $\ell$, absolute irreducibility of $V$ implies
maximality. Consequently, outside a finite set, nonmaximality is equivalent
to $(\mathcal{K}_{\ell,0})^{\GQ}\ne0$.
\end{proposition}
\begin{proof}
\emph{The algebraic envelope.}
Apply \cite[Theorem~3.1, with Theorem~2.11(i)--(vi)]{r4Hui} to
$\{W_\ell^\vee\}$. This is a semisimple rational Serre compatible system
by \ref{P1} and \cref{thm:A}, using arithmetic Frobenius on the dual.
We check the two local hypotheses. On the dual side the tame inertia
digits at $\ell$ lie in $[0,3]$ by Fontaine--Laffaille as in the proof
of \cref{thm:regularfinite}. This gives condition (a) with no extra twist.
For (b) take a single finite Galois extension killing the finite inertia
quotients at the places of $S_0$ needed for unipotent action in that proof.
Such an extension exists since each open subgroup of the corresponding
inertia group contains the intersection with an open normal subgroup of
$\GQ$, by the induced profinite topology. At each place away from $\ell$
inertia now acts unipotently, also on reduction and its subquotients.
A finite group of unipotent matrices in characteristic $\ell$ is an
$\ell$-group, by Cauchy's theorem. Being normal in the local image,
it acts trivially on every simple local constituent by the fixed-vector
property of $\ell$-groups. This proves (b).

Transport the resulting groups back by contragredience. We only consider
primes with $V$ absolutely irreducible, so the semisimplification in the
theorem changes nothing. There is a fixed finite Galois extension $B/\QQ$
and a connected reductive group $H\subset\GL(V)$ defined over $\Fl$ such that
\begin{enumerate}
\item $\bar\rho_\ell(G_B)\subset H(\Fl)$ with index bounded independently
of $\ell$, where $G_B=\Gal(\Qbar/B)$,
\item $S=H^{\mathrm{der}}$ is the Nori group of $\bar\Gamma_\ell$,
\item $\rk S=5$, by agreement of the formal bi-characters and the
derived rank in \cref{thm:A}.
\end{enumerate}
Here $\rk$ denotes absolute rank. We have used neither a type A
irreducibility theorem nor the option of taking $B=\QQ$.

\emph{Irreducibility of the Nori group.}
The group $S$ is generated as an algebraic group by the one-parameter
subgroups $\exp(t\log u)$ from elements $u\in\bar\Gamma_\ell$ of order
$\ell$. In particular $\bar\Gamma_\ell$ normalises it. The entries of
these one-parameter matrices have degree at most nine in $t$. They preserve
the alternating form at each $t\in\Fl$, since their values there are powers
of $u$ and the multiplier of $u$ is trivial. For $\ell>18$ they preserve it
identically. Hence $S\subset\Sp(V)$ and over $\Flbar$ a maximal torus of
$S$ is a maximal torus of $\Sp(V)$. Its ten weight lines are distinct.

The $H$-action is semisimple by the envelope theorem. Each irreducible
$H$-summand stays irreducible for $S$ over $\Flbar$, since the connected
centre acts by scalars and $H=Z(H)^\circ S$. Distinct $S$-summands are
nonisomorphic by the weight lines. They are therefore permuted by
$\bar\Gamma_\ell$, and the permutation factors through $\Gal(B/\QQ)$.
If this permutation is nontrivial infinitely often, pass to a subsequence
with the same number of summands and the same homomorphism into their
symmetric group, after labelling. Each good $p$ unramified in $B$ with
a moving Frobenius then gives a repeated eigenvalue on the $10!$-th power
of Frobenius modulo every $\ell$ in that subsequence other than $p$.
Indeed the restrictions to two summands in the same cycle are conjugate.
The discriminant of the polynomial on the $10!$-th powers of the roots of
$P_p$ is an integer. It must vanish. Such $p$ have positive density by
Chebotarev, contradicting \cref{lem:measure} at $3$ as in
\cref{prop:stable}. Thus, outside a finite set, the permutation is trivial.
Absolute irreducibility for $\bar\Gamma_\ell$ forces a single $S$-summand.

\emph{Full rank.}
The argument of \cref{lem:maxrank} now applies in large characteristic.
For precision, a subspace stable under $\Lie S$ is stable under every
$\log u$ above, the tangent vector at $t=0$, and hence under all the
truncated exponentials. It is therefore $S$-stable. In the weight graph
of \cref{lem:maxrank}, each available root acts nontrivially on every
allowed initial weight line. The brackets of type $C_5$ used in the
path argument have constants $\pm1$ or $\pm2$ in a Chevalley basis.
They survive in odd characteristic. This gives
$\Lie S=\mathfrak{sp}(V)$ and equality of the connected groups by dimension.
The bounded index in (1) implies that $\bar\Gamma_\ell$ contains
$\Sp(V)$. Indeed the index of the intersection there is bounded, the
resulting coset action kills elements of order $\ell$ for large $\ell$,
and symplectic transvections generate $\Sp(V)$.

\emph{Lifting.}
Let $C$ be the closure of the commutator subgroup of $\Gamma_\ell$.
Then $C\subset\Sp(M)$ and it surjects onto $\Sp(V)$ by perfectness.
For any residual symplectic transvection choose an integral transvection
$T=1+N$ lifting it, $N^2=0$, and choose $g=T+\ell A\in C$. Modulo
$\ell^2$ one gets
\[
 g^\ell\equiv T^\ell+
 \ell\sum_{i=0}^{\ell-1}(1+iN)A(1+(\ell-1-i)N)
 \equiv1+\ell N .
\]
The sum vanishes modulo $\ell$ by the sums of powers of degrees zero,
one and two for $\ell>3$. The reductions of the $N$ span
$\mathfrak{sp}(V)$, since the form identifies them with rank-one squares
in the symmetric square, and two is invertible. Thus elements in the
first congruence subgroup of $C$ realise every tangent direction.
Raising to the $\ell$-th power sends
$1+\ell^j A$ to $1+\ell^{j+1}A$ modulo $\ell^{j+2}$ for $j\ge1$.
Inductively all successive congruence quotients are attained. Correcting
an arbitrary symplectic matrix one digit at a time and using closedness
gives $C=\Sp(M)$. Surjectivity on the multiplier image proves maximality.
The converse follows from irreducibility of the natural symplectic module.
\end{proof}

\subsection{A sieve for distinct splitting fields with dependent signs}

We prove a version that applies to systems other than the present one.
The two stages concern different rational primes. First the prime of good
reduction varies and we prescribe patterns at auxiliary coefficient primes.
Then we fix many of the resulting polynomials and vary the coefficient
prime to be tested.

\begin{lemma}[A class function estimate]\label{lem:r4uniform}
Let $D$ and $n$ denote the absolute discriminant and degree of a finite
Galois extension $F/\QQ$ with group $G$. Suppose $n\ge2$ and
$\log(Dn^n)\le(\log X)^{1/3}$. Let $f$ be a class function of modulus at
most one on $G$, of mean zero on each coset of $[G,G]$. Uniformly as
$X\to\infty$,
\[
 \left|\sum_{\substack{\ell\le X\\ \ell\ \text{unramified in}\ F}}
        f(\Frob_\ell)\right|
 \ll X\exp\bigl(-c(\log X)^{1/3}\bigr)
\]
with absolute $c>0$. The Frobenius here is arithmetic.
\end{lemma}
\begin{proof}
We detail the treatment of a possible exceptional zero. For a conjugacy
class with representative $g$, use \cite[Theorem~1.4]{r4TZ} with cyclic
subgroup $J=\langle g\rangle$ and field $F^J$. Its parameter
\[
 D_{F^J}Q_J [F^J:\QQ]^{[F^J:\QQ]}
 \le Dn^n
\]
by the conductor-discriminant formula, since $Q_J$ is the largest conductor
norm among the characters of $J$. Write $M_J=D_{F^J}Q_J[F^J:\QQ]^{[F^J:\QQ]}$. The condition
$X\ge M_J^{c_2}$ there holds for all sufficiently large $X$.
The two exponential errors have exponents bounded above by
negative constant multiples of $\log X/\log M_J$ and
$\sqrt{\log X/[F^J:\QQ]}$, respectively. The former quantity is
at least $(\log X)^{2/3}$ and the latter is at least a constant
times $(\log X)^{1/3}$. Thus after expansion the error is
$\ll (|g^G|/|G|)X\exp(-c(\log X)^{1/3})$, since $n\ll(\log X)^{1/3}$.
Here $g^G$ denotes the conjugacy class. The main terms have the same
factor $|g^G|/|G|$ times $\Li(X)$ and possibly
$-\theta(g)\Li(X^\beta)$.

Terms with $1-\beta\ge1/(16\log(Dn^n))$ are absorbed in the error.
Any closer zero of the cyclic Hecke factors is a zero of $\zeta_F$ and
lies in the exceptional interval of \cite[Section~1.2]{r4TZ} for every
choice of $J$, since
$1/(16\log(Dn^n))<1/(8\log M_J)$. There can be only one, simple and real, as is also seen
from the zero-free region with one exceptional zero for $\zeta_F$
\cite[Section~2.2]{SerreChebotarev}. Thus, if present, this same $\beta$
appears in all the cyclic factorizations.

For completeness its coefficient is a single linear character on $G$.
Use the virtual character
\[
 \Theta=\sum_{\psi\in\mathrm{Irr}(G)}
      \ord_{s=\beta} L(s,\psi,F/\QQ)\,\psi .
\]
The orders are integers by Brauer induction and the meromorphy of
Hecke $L$-functions. Artin formalism and Frobenius reciprocity give
$\langle\Theta|_J,\chi\rangle=\ord_{s=\beta}L(s,\chi,F/F^J)$ for each
character $\chi$ of $J$. These orders are nonnegative and sum to one
by the abelian factorization of $\zeta_F$. The unique character with a
simple zero is real by complex conjugation. It is the character
whose value at $g$ is $\theta(g)$ in \cite[Theorem~1.4]{r4TZ}.
Hence $|\Theta(g)|=1$ for every $g$, and $\Theta(1)=1$. Its norm one
and integral multiplicities make it a linear character. Both the constant
term and this possible character term cancel upon summation against
$f$. Summing the class errors proves the lemma.
\end{proof}

\begin{theorem}[Two stages of the sieve]\label{thm:r4abstract}
Fix $m\ge5$ and monic integral polynomials $R_p$ of degree $m$, indexed
by primes outside a finite set $S_*$, with coefficients $O(p^a)$ for a
fixed $a$. Suppose that for every sufficiently large $t$ there is a
finite Galois extension $B_t/\QQ$ with
\[
 \log(D_{B_t} n_t^{n_t})\le \exp(Ct\log t),
 \qquad n_t=[B_t:\QQ],
\]
and a list of $t+3$ distinct primes $q_i$, all ramified in $B_t$,
as are the primes in $S_*$. Suppose that every assignment of patterns
\[
 (m),\quad(m-1,1),\quad(2,1^{m-2}),\quad(1^m)
\]
to the $q_i$ can be imposed by a nonempty conjugacy class in
$\Gal(B_t/\QQ)$. This means that for each prime $p$ with that Frobenius
class, $R_p\bmod q_i$ is squarefree of the assigned type at every $i$.

For fixed $\delta>0$, outside a set of primes $\ell\le X$ satisfying
the bound \eqref{eq:r4error}, at least one $p\le\exp((\log X)^\delta)$
outside $S_*\cup\{\ell\}$ gives a squarefree reduction $R_p\bmod\ell$
of type $(m)$ or $(m-1,1)$.
\end{theorem}

\begin{proof}
\emph{Producing many different fields.}
Decrease $\delta$ if necessary to have $\delta\le1/10$, and write
$Y=\exp((\log X)^\delta)$. Choose
$t=\lfloor b L/\log L\rfloor$ with a sufficiently small constant
$b>0$ depending on the degree bound and $\delta$. In particular
$Ct\log t\le(\delta/2)L$ for large $X$.
Prescribe the first three displayed types in the first three positions.
In the remaining $t$ positions independently prescribe $(m)$ or $(1^m)$.
The unconditional least-prime bound in \cite[formula~(1.6)]{r4TZ}
gives a prime $p\le Y$ for each prescription. Indeed a constant times
$\log(D_{B_t}n_t^{n_t})$ is at most $\log Y$ for large $X$.
The chosen prime avoids $S_*$ and all $q_i$.

Each polynomial has group $S_m$. Its group contains an $m$-cycle and an
$(m-1)$-cycle, hence is doubly transitive, and conjugating the transposition
gives all transpositions. The resulting $N=2^t$ splitting fields $F_i$
are pairwise distinct. At a coordinate where two prescriptions differ,
the prime splits completely in one field and has Frobenius of order $m$
in the other. This uses only the squarefree reductions at those primes.

\emph{Joint images without a disjointness assumption on quadratic fields.}
For any subset $I$ of indices, let $G_I$ be the Galois group of the
compositum of the $F_i$ in $I$, inside $S_m^I$. For two distinct indices
the common Galois quotient of the two symmetric groups is either trivial
or of order two. Indeed the only other possibility is $S_m$ itself, which
would give equal fields. Thus their joint group contains $A_m^2$, and
its commutator is $A_m^2$ by perfectness. In general
\[
                 [G_I,G_I]=A_m^I .
\]
To see this, the left side is contained in the right side and projects
onto each pair. In a product of copies of a nonabelian simple group,
pairwise surjective projection implies surjectivity. Induct on the
number of factors and apply Goursat's lemma to the last factor.
A nontrivial common quotient would identify the last factor with an
earlier one, since the commuting normal images of the earlier factors
in a simple group can have only one nontrivial member. The result also
holds for a singleton by $[S_m,S_m]=A_m$.

\emph{Centering in each sign.}
Let $D_*$ be the union in $S_m$ of the types $(m)$ and $(m-1,1)$.
They have opposite signs. In the sign coset containing an $m$-cycle
the proportion in $D_*$ is $2/m$ and in the other coset it is $2/(m-1)$.
Write $b(\sigma)$ for this proportion in the coset of $\sigma$ and put
\[
               f(\sigma)=b(\sigma)-{\bf1}_{D_*}(\sigma).
\]
It has absolute value at most one, has zero mean on each sign coset and
is at least $2/m$ when the test fails.

\emph{Control of the fields in each moment term.}
Set $k=\lfloor b' L\rfloor$ for a small constant $b'>0$ such that
$2b'\log(m!)<1/10$. Any compositum of at most $2k$ selected fields
has degree $n\le(m!)^{2k}\le(\log X)^{1/10}$. Ramification is confined
to primes dividing the corresponding polynomial discriminants. Each
nonzero discriminant has logarithmic absolute size $O(1+\log Y)$ by
the coefficient bound. For a Galois field of degree $n$ ramified only
at primes dividing $d\ne0$ one has
\[
       \log D\le n(\log|d|+\log n).
\]
Indeed at a ramified prime $v$ the different exponent is at most
$e-1+e\,v_v(e)$, where $e$ is its ramification index. This follows by
using the derivative of an Eisenstein polynomial over the maximal
unramified subextension. The nonzero terms of the derivative evaluated
at the uniformiser have distinct valuations modulo $e$, and the leading
term gives this upper bound. Since $e\mid n$, summing the discriminant
exponents gives the stated inequality. We get
$\log(D n^n)\ll n(k\log Y+\log n)\le(\log X)^{1/3}$ for large $X$.
The number of primes dividing any of the $N$ discriminants or equal
to one of the selected $p$ is $O(N(1+\log Y))$.

\emph{A varying high moment.}
Off that last set of primes define
$Z(\ell)=\sum_{i=1}^N f(\Frob_{\ell,i})$, with Frobenius in $F_i$.
On failure of every test $Z(\ell)\ge 2N/m$. Expand the sum of
$Z(\ell)^{2k}$ over the remaining $\ell\le X$ into ordered tuples of
$2k$ indices. At most $k^{2k+1}N^k$ tuples use each of their indices
at least twice. Indeed choose up to $k$ indices and assign each position
to one of those indices. Their total absolute contribution is at most
$X k^{2k+1}N^k$.

In every other tuple, at least one index occurs exactly once.
The product class function on the compositum of the distinct fields
in the tuple has mean zero on every coset of its commutator, since the
signs are fixed there and the coordinate permutations vary independently
in their sign cosets. Apply \cref{lem:r4uniform} to this product.
Removing the discarded primes costs $O(N(1+\log Y))$ per tuple.
Thus the number of failures is at most
\[
 \ll N(1+\log Y)+
 (m/2)^{2k}\left(
 X k^{2k+1}N^{-k}
 +X\exp(-c(\log X)^{1/3})+N(1+\log Y)\right).
\]
Here $\log N\asymp L/\log L$, $k\asymp L$, and
$k\log k=o(k\log N)$. The first term in parentheses, even with the
outer factor, is bounded by \eqref{eq:r4error}, and the remaining
terms are smaller for large $X$. This proves the theorem.
\end{proof}

\subsection{Application to the reciprocal fibre}
The auxiliary groups at two distinct primes can be separated on their derived subgroups.

\begin{proof}[Proof of \cref{thm:r4sieve}]
First we produce a positive natural density of auxiliary primes without
requiring any estimate on the rate of convergence in Larsen's theorem.
Among primes $q$ not dividing the discriminant of $R_{13}$, the condition
that $R_{13}$ be irreducible modulo $q$ has natural density $1/5$ by
Chebotarev and \cref{comp:galois}. For such $q\ne13$ sufficiently large,
\cref{prop:r4prim} implies residual absolute irreducibility and
\cref{prop:r4max} implies
$\bar\Gamma_q\supset\Sp_{10}(\FF_q)$. This last assertion uses only
the previously proved results and the envelope argument.

Take the first $t+3$ of these auxiliary primes after discarding a fixed
finite set, including all primes below the threshold in \cref{lem:signedcount}.
The largest is $O(t\log t)$ by the prime number theorem. Let $B_t$ be the
compositum of their residual fields with $\QQ(\zeta_{420})$. All primes of
$S_0$ ramify in this cyclotomic field and all the $q_i$ ramify in their
residual fields, by the cubed cyclotomic multiplier for $q_i\ge11$. No
other primes ramify by \ref{P1}. Its degree is at most
$420\prod_i q_i^{100}$, so the discriminant estimate in the proof of
\cref{thm:r4abstract} gives the required bound.

The joint residual image contains the product of the symplectic groups,
by the Goursat argument in the proof of \cref{thm:D} with base field
$\QQ$. In each component choose a symplectic element with separable
characteristic polynomial and with the prescribed permutation of the five
pairs, by \cref{lem:signedcount}. These choices occur jointly. Lift the
resulting tuple to the Galois group of $B_t$. At primes with this class
of geometric Frobenius, the five pair sums are distinct, since two pairs
with the same sum and product are equal. Their permutation gives the
required type of $R_p\bmod q_i$. For the arithmetic Frobenius convention
take the inverse class instead. The coefficient bound is immediate from
\ref{P1} and \ref{P2}. Thus \cref{thm:r4abstract} proves (1).

Neither displayed type admits a quadratic divisor. By
\cref{prop:r4prim,prop:r4max}, (2) follows up to finitely many further
primes. Maximality implies full algebraic monodromy, giving (3) by
\cref{prop:r4prim}. Finally the bound \eqref{eq:r4error} is
$O_A(X/(\log X)^{A+3})$ for every fixed $A\ge0$. Partial summation
gives the convergence assertion.
\end{proof}

\begin{remark}[Scope of the estimate]\label{rem:r4scope}
The same proof of the sieve applies to pair sums in rank $2m$, $m\ge5$,
whenever one has bounded polynomial height, a fixed bad set and positive
lower natural density of coefficient primes with full residual symplectic
subgroup and nonzero fixed cyclotomic power as multiplier. Indeed the
product argument and the signed class count work in that rank. The two
types exclude all factors of degree between $2$ and $m-2$. A separate
argument is needed for one-dimensional factors of the pair-sum polynomial.
In rank ten the input for residual planes was \cref{thm:regularfinite}.
The estimate allows an infinite exceptional set and does not equate
a residual splitting with a characteristic-zero splitting.
\end{remark}

\subsection{An exact local test with a transvection}

The rank-44 obstruction can also be tested by a relative position of
operators. We give a test which does not require a residue-field sieve.
Let $F$ be a characteristic-zero field and $D$ a symplectic space of
dimension $2m$. Let $A$ be a regular semisimple similitude with $2m$
distinct eigenvalues, and let $T=1+N$ be a nontrivial symplectic
transvection. Write $N x=c\langle x,v\rangle v$ with $c\ne0$.
Define
\[
 \mathcal{V}(A,v)=[v,Av,\ldots,A^{2m-1}v],\qquad
 \mathcal{H}(A,N)=
  \bigl(\tr(N A^{i+j})\bigr)_{0\le i,j<2m}.
\]

\begin{proposition}[Relative position criterion]\label{prop:r4hankel}
Over an algebraic closure let $s_1$ count the paired eigenplanes on which
$v$ has exactly one nonzero eigenline coordinate. The dimension of the common fixed subspace of
$A,T$ on the primitive exterior square, twisted by the inverse multiplier,
is
\[
 m-s_1-\tfrac12\rk \mathcal{H}(A,N)
 = m-\rk \mathcal{V}(A,v)+\tfrac12\rk \mathcal{H}(A,N).
\]
For $A,T$ in the monodromy group on $W_\ell$ at any prime, rank ten
of $\mathcal H$ implies full monodromy. For $\ell\ge5$, rank at least
seven of $\mathcal V$ suffices, as does rank at least eight of $\mathcal H$.
One may take
$A=\rho_\ell(F_{13})$ if $\ell\ne13$ and $A=\rho_{13}(F_{17})$ otherwise,
provided the transvection too lies in the corresponding monodromy group.
\end{proposition}
\begin{proof}
Work over an algebraic closure. Write $D=\bigoplus_i H_i$ as the sum
of the $m$ paired eigenplanes. Self-adjoint endomorphisms commuting
with $A$ are the $m$ independent scalars $x_i$ on $H_i$. For such an
endomorphism $B$, the identity $BN=NB$ is equivalent to $Bv$ being
proportional to $v$. Necessity follows from the image of $N$ and
sufficiency from self-adjointness. If $v$ has nonzero projection to
$s$ of the planes, their $s$ scalars must coincide and there are
$m-s+1$ independent scalars before imposing trace zero. The dimension
is thus $m-s$.

Let $s_2=s-s_1$ be the number of planes with both coordinates
nonzero. The identity
$\tr(N A^j)=c\langle A^jv,v\rangle$ expresses the trace sequence as
a sum of distinct exponentials with precisely $2s_2$ nonzero
coefficients. The square Vandermonde factorization with the $2m$
eigenvalues gives $\rk\mathcal{H}=2s_2$. Hence the dimension is
$m-s_1-\tfrac12\rk\mathcal{H}$. The same Vandermonde computation with
the vector $v$ gives $\rk\mathcal{V}=s_1+2s_2$, proving the second equality.

For $W_\ell$, vanishing forces $h_\ell=1$ by the characteristic-zero
part of \cref{prop:r4prim}, whose trace argument also works at $2$.
If $\ell\ge5$ and $h_\ell>1$, the two orthogonal blocks have dimensions
four and six. The rank-one operator $N$ preserves both and has image
in a single block. Thus $s\le3$ and both ranks are at most six. The two suggested
Frobenius elements have distinct eigenvalues by \cref{prop:torus}.
\end{proof}

This test would apply, for example, to an inertia transvection if one
were exhibited. Traces of mixed words $N A^j$ require relative position
information. They are not determined by the separate characteristic
polynomials of $T$ and $A$. We have no such uniform input at a bad
prime for the given fibre.

\subsection{Four mixed traces and the exact depth of the obstruction}

The transvection test requires a special element. An alternative uses
ordinary Frobenius elements for both operators. Fix $A$ as in
\cref{prop:r4hankel} at the auxiliary prime $p_0=13$ or $17$, and put
\[
 Q=A+\mu(A)A^{-1},\qquad C=BQB^{-1}-Q,\qquad
 b_j=\tr(Q^j C)\quad(0\le j\le4).
\]
Here $B$ will range over the image of $\GQ$, and $b_0=0$ identically.
Let $x_i$, $1\le i\le5$, be the distinct roots of $R_{p_0}$ in
$\Qlbar$. Define $z_i$ by the nonsingular system
\[
           \sum_i x_i^j z_i=b_j\qquad(0\le j\le4).
\]
The following gives a second criterion on the relative positions.
\begin{proposition}[Mixed traces]\label{prop:r4mixed}
For $\ell\ge5$ and $h_\ell=2$, some fixed unordered pair
$I\subset\{1,\dots,5\}$ has $\sum_{i\in I}z_i=0$ for every $B$.
For a Zariski open dense set of $B$ in the monodromy group this
is the only such pair. When $h_\ell=1$ there are no such pairs on
a Zariski open dense set. The generic conditions in either case hold
for suitable representatives $B$ at a density-one set of good Frobenius primes.
In the exceptional case, at each generic $B$ the field
$\QQ(b_1,b_2,b_3,b_4)\subset\Ql$ contains a degree-ten subfield
of the splitting field of $R_{p_0}$.
\end{proposition}
\begin{proof}
Let $P_i$ be projection onto the $i$-th eigenplane of $Q$. Then
$z_i=\tr(P_i C)$ by the Vandermonde system. For a pair $I$ put
$P_I=\sum_{i\in I}P_i$. If $I$ is the set of planes of the
four-dimensional block, $B$ commutes with $P_I$, so
$\tr(P_I C)=0$. For any other pair there are $i\in I$ and $j\notin I$
in the same monodromy block. This holds for every pair in the full
case. Over $\Qlbar$ the group of \cref{thm:A} contains an element
interchanging these two symplectic planes and fixing the rest. At this
element the sum is $2(x_j-x_i)\ne0$. The group is connected, so deleting
the finitely many proper closed conditions gives the claimed open set.

For the density assertion fix the chosen $A$. The bad sets of $B$ need
not be conjugation invariant with this $A$ held fixed. Consequently we
take Frobenius representatives chosen inside the open set whenever the
class meets it. The classes missing the open set form a conjugation-stable
closed subset of the compact image, of Haar measure zero. Indeed each
proper algebraic condition above has measure zero on the image, since
no coset of an open subgroup of the image can lie in it by connectedness
and Zariski density. In analytic charts this is the zero-set property of
nonzero analytic functions, also valid after a finite scalar extension.
Chebotarev applied to the classes missing the open set proves the claim
with this choice of representatives.

Let $M_0$ be the splitting field of $R_{p_0}$ and $E=\QQ(b_1,\ldots,b_4)$.
Every automorphism of $EM_0/E$ permutes the $x_i$ and the $z_i$ together.
It must stabilise the unique pair in the exceptional case. Hence the
subfield of $M_0$ fixed by the pair stabiliser belongs to $E$ by Galois
descent. It has degree $\binom52=10$ since the group is $S_5$.
\end{proof}

Thus a single evaluation with $\prod_{i<j}(z_i+z_j)\ne0$ rules out a
splitting at that coefficient prime. This product is symmetric and can
be computed over the coefficient field from the four mixed traces and
the quintic. A comparison of these four numbers with a single generic
evaluation at $3$ would suffice. The usual independence of individual
Frobenius polynomials does not compare such mixed traces.

\begin{proposition}[Depth at a fixed coefficient prime]\label{prop:r4depth}
For all sufficiently large $\ell$ there is
$d_\ell\in\ZZ_{\ge0}\cup\{\infty\}$ such that
\[
 (\mathcal K_\ell/\ell^n\mathcal K_\ell)^{\GQ}
 \simeq \ZZ/\ell^{\min(n,d_\ell)}\ZZ\qquad(n\ge1).
\]
This group vanishes for every $n$ precisely at maximal primes.
One has $d_\ell=\infty$ precisely when $h_\ell=2$.
Moreover $d_\ell\ge n$ if and only if $M/\ell^n M$ has a stable
orthogonal splitting of ranks four and six. When $h_\ell=1$,
the $\ell$-primary torsion in $H^1_{\rm cont}(\GQ,\mathcal K_\ell)$
is cyclic of order $\ell^{d_\ell}$.
\end{proposition}
\begin{proof}
Stack the rows of all operators $g-1$ on $\mathcal K_\ell$, $g\in\GQ$.
Their span in the dual lattice is generated by a finite sublist by
Noetherianity. By \cref{prop:r4prim}, at least 43 Smith entries are
units. The valuation of the last entry, taken as infinity for zero,
is $d_\ell$. The Smith form and \cref{prop:r4prim,prop:r4max} give
the asserted invariants and the two extreme cases.

A stable orthogonal splitting gives a primitive invariant by taking
three times the rank-four projector minus twice the rank-six projector.
Conversely $d_\ell\ge n$ gives a primitive fixed vector, hence a
self-adjoint trace-zero endomorphism $U$ modulo $\ell^n$ that commutes
with Galois and is nonzero on reduction. On the two residual blocks
its scalars are distinct, since a single scalar of trace zero is zero
for $\ell>5$. After an affine change by scalar coefficients, $U$
reduces to the rank-four projector. Iterate $u\mapsto3u^2-2u^3$.
The idempotence error squares up to a polynomial factor at each
iteration, so finitely many steps yield an actual self-adjoint
idempotent commuting with Galois. Its image and kernel are free
orthogonal summands of the required ranks by reduction and Nakayama.

If $h_\ell=1$ there are no integral fixed vectors. The exact sequence
for multiplication by $\ell^n$ identifies the displayed group with
the $\ell^n$-torsion in continuous $H^1$. Directly, lift an invariant
to $u$ in the lattice and use the cocycle $(gu-u)/\ell^n$.
A coboundary forces $u$ to be divisible by $\ell^n$ because there are
no fixed vectors. Conversely any cocycle killed in cohomology by
$\ell^n$ is obtained this way. These torsion groups stabilise in size
at $n\ge\max(1,d_\ell)$, proving the last claim.
\end{proof}

\subsection{A stronger estimate by pairwise tests}\label{ss:bessel}
The joint image for just two auxiliary primes at a time gives a larger
supply of distinct splitting fields in the reciprocal family.

\begin{corollary}\label{cor:r4strong}
For the fibre of \cref{thm:r4sieve} all three conclusions there hold with
the exceptional bound replaced by
\[
             O_\delta\bigl(X\exp(-c_\delta L^2)\bigr),
             \qquad L=\log\log X ,
\]
for a possibly smaller $c_\delta>0$.
\end{corollary}
\begin{proof}
Keep $0<\delta\le1/10$ and $Y=\exp((\log X)^\delta)$ as in the proof of
\cref{thm:r4abstract}. Put $Q=(\log Y)^{1/1000}$ and let $\mathcal Q$
be the set of auxiliary primes $q$ used in the proof of
\cref{thm:r4sieve} in $[Q,2Q]$, namely the sufficiently large primes
where $R_{13}$ is irreducible modulo $q$. Write $u=\#\mathcal Q$.
Then $u\asymp Q/\log Q$. For one or two distinct such primes the
compositum of the residual fields has degree $n\le(2Q)^{200}$ and
ramifies only at those primes and in $S_0$. Hence
$\log(Dn^n)\ll Q^{200}\log Q\le(\log Y)^{1/3}$ for large $X$.
We may apply \cref{lem:r4uniform} at $Y$ to each of these fields.

Within each multiplier coset of the residual image at $q$ let $a$ and
$b$ be the proportions of elements with separable characteristic
polynomial and permutation of pairs of type $(5)$ and $(1^5)$,
respectively. Both are at least a fixed $\eta>0$ by
\cref{lem:signedcount}. On this coset define $f_q$ to have values
$b,-a,0$ on the first event, the second event and the rest. Thus its
mean is zero and its mean square is $ab(a+b)\ge2\eta^3$. Write
$x_q(p)=f_q(F_p)$ for good primes $p\le Y$ different from $q$, and put
$x_q(q)=0$. We may use geometric Frobenius since inversion preserves
the coset-centering condition. In the joint image for two coordinates
the commutator is the full product of the two symplectic groups:
it contains this perfect product by Goursat and the quotient is abelian.
The same holds in one coordinate.

Let $P$ count the good primes up to $Y$. Applying \cref{lem:r4uniform}
to the product of the two centred functions, and separately to $f_q^2$
minus its mean on each multiplier coset, gives uniformly
\[
 \left|\sum_p x_q(p)x_{q'}(p)\right|
 \ll Y\exp(-c(\log Y)^{1/3})\quad(q\ne q'),\qquad
 \sum_p x_q(p)^2\ge\eta^3 P .
\]
Excluding primes of $S_0$ and the relevant auxiliary primes costs
$O(1)$ per estimate. It follows that for any real vector $v$
\[
 \sum_p\left(\sum_{q\in\mathcal Q}x_q(p)v_q\right)^2
 \le 2P\sum_q v_q^2 .
\]
Indeed the diagonal terms contribute at most $P\sum_q v_q^2$ and
the cross terms at most the uniform error times $u\sum_q v_q^2$.

Summing the lower bound over $q$ and using $|x_q(p)|\le1$ gives
$\gg P$ primes with $\sum_q |x_q(p)|\ge\eta^3u/2$. We may keep
only those with Galois group $S_5$ by \cref{thm:weyl}, losing $o(P)$.
For any one splitting field $F$ define $v_q=-1$ if $q$ splits completely
in $F$, and $v_q=1$ otherwise. For every retained $p$ giving $F$,
\[
 \sum_q x_q(p)v_q=\sum_q |x_q(p)| .
\]
In fact a nonzero entry implies separable reduction of the pair-sum
polynomial. The two possible types distinguish complete splitting
from an element of order five. No assertion is needed at the zero
entries, even if $q$ divides a discriminant. The quadratic estimate
therefore bounds the number of retained primes giving any single field
by $8P/(\eta^6 u)$. There are $\gg u$ different fields.

Choose one polynomial for each of $N\asymp u$ such fields. In the
second stage of \cref{thm:r4abstract} the joint-image, discriminant
and moment bounds apply without change. Now
$\log N\sim(\delta/1000)L$ while $k\asymp L$, so the term
$(5/2)^{2k} X k^{2k+1}N^{-k}$ is $O_\delta(X\exp(-c_\delta L^2))$.
The remaining errors are smaller. The same residual criteria finish
the proof.
\end{proof}

\subsection{A residual test coupled to the slope-one calculation}
The absence of a quadratic divisor for a single quintic is not necessary.
The following test uses a consistency condition across Frobenius elements.
It applies to the regular alternative in \cref{thm:regularfinite} at a
specified prime, without using its ineffective finiteness assertion.

For $\ell\ge11$ and good $p\ne\ell$, omit the test if $R_p$ has repeated
roots modulo $\ell$ or a root satisfying $y^2=4p^3$. For a factor of
degree $d=1,2$ let its sign be $+$ if $y^2-4p^3$ is a square over
$\FF_{\ell^d}$ for one, equivalently every, root $y$ of the factor, and
$-$ otherwise. Write $n_+,n_-$ for the two counts of linear factors
and $t_+,t_-$ for the counts of irreducible quadratic factors.
Attach the following four possible conditions, numbered by bit values:
\[
 \begin{array}{c|l}
 1& n_++n_-\ge2\\
 2& t_++t_-\ge1\\
 4& t_+\ge1\ \text{or}\ n_+\ge2\\
 8& t_+\ge1\ \text{or}\ n_-\ge2 .
 \end{array}
\]
The mask is the sum of the applicable bit values, or $15$ for an omitted test.

\begin{proposition}[Consistent residual patterns]\label{prop:signmask}
If a regular four-dimensional block exists, at least one of the four
conditions holds for every non-omitted $p$ with the same bit throughout.
If the bitwise intersection is zero and $J_\ell$ in
\cref{cor:nonregular-test} has no quadratic divisor, then $G_\ell=\GSp_{10}$.
\end{proposition}
\begin{proof}
The block is defined over $\Ql$, symplectic up to the common multiplier.
Its residual semisimplification is symplectic up to that multiplier
over $\Fl$. Here are details to allow a non-unimodular lattice. Scale
the form on a stable lattice so that its minimum elementary valuation
is zero. If the reduction has a radical, the nondegenerate quotient
and the radical each have dimension two. In an alternating elementary
basis the form has matrix $\operatorname{diag}(J_2,\ell^b J_2)$ with
$b>0$ and $J_2$ the standard alternating matrix. The upper right
block of every acting matrix is divisible by $\ell^b$, since it preserves
the preimage of the annihilator modulo $\ell^b$. The lower right block
therefore preserves the second plane form up to the multiplier on
reduction, by dividing the corresponding block equation by $\ell^b$.
The quotient has the first such form. In the unimodular case use the
whole reduced module. To pass to a semisimplification, a simple
nondegenerate subspace splits off. A simple isotropic subspace and its
dual twisted by the multiplier give a hyperbolic pair, leaving its
orthogonal quotient for induction.

Denote the resulting four-dimensional module by $D$. Its polynomials
divide the reductions of $P_p$ and its simple constituents over
$\Flbar$ are not a single four-dimensional module by
\cref{thm:regularfinite}(1). If $D$ has a line over $\Fl$, the line,
its paired quotient and the remaining plane give two rational pair
sums. A nondegenerate plane over $\Fl$ gives the same conclusion.
Thus bit $1$ works in both cases. If $D$ is reducible over $\Fl$ and
neither case holds, it has a stable Lagrangian over $\Fl$ (a hyperplane
would give a line). Its two roots choose one member of each reciprocal
pair and this choice is preserved as a set by coefficient Frobenius.
Two rational pair sums then both have sign $+$, or the conjugate sums
form one quadratic of sign $+$. This gives bit $4$.

Otherwise $D$ is irreducible over the finite field. Upon extension to
$\Flbar$, it is a sum of distinct conjugate simple modules of a common
dimension, permuted transitively by coefficient Frobenius. Indeed the
finite division algebra of endomorphisms is a finite field, and the
simple quotient of the image algebra acting faithfully on $D$ is a
matrix algebra over that field. Extending scalars splits the centre
into its conjugate embeddings. Four lines give a four-cycle on the
four distinct eigenvalues at each tested prime. The pairing partitions
them into opposite pairs of this cycle, giving bit $2$. In the case
of two conjugate planes, if they are nondegenerate each contributes
one reciprocal pair, so the sums are conjugate and bit $2$ works.
If they are isotropic they are complementary Lagrangians. Coefficient
Frobenius then interchanges a selection of roots and its paired
selection. For rational sums both signs are $-$, whereas for conjugate
sums the square of coefficient Frobenius stabilises each selected
root. This gives bit $8$. All arguments use the distinctness of
the four eigenvalues at a non-omitted prime. The final assertion follows
from \cref{thm:A,cor:nonregular-test}.
\end{proof}

\begin{corollary}\label{cor:fiveextra}
One has full monodromy also for
\[
 \ell=1747,\ 3119,\ 3137,\ 4133,\ 5399.
\]
In particular the bound in \cref{eq:thmB} improves to $654\,195$.
\end{corollary}
\begin{proof}
The following table lists two or three witnesses as $p$ followed by
the mask in parentheses, and the coefficients of the reduced
slope polynomial, in descending order.
\[
\begin{array}{r|l|rrrrr}
 \ell&\text{witnesses}&X^4&X^3&X^2&X&1\\ \hline
 1747&13(2),29(1)&175&1734&662&1004&995\\
 3119&17(14),19(1)&414&1591&1514&2864&1159\\
 3137&13(14),29(1)&3033&3090&41&526&948\\
 4133&13(14),23(1)&3974&3798&475&3008&565\\
 5399&13(14),19(9),23(2)&3596&2580&3447&3759&4092
\end{array}
\]
The first two columns can be checked by factoring the quintics in
\cref{tab:frob} over the indicated residue fields and testing a square
by exponentiation to $(\ell^d-1)/2$. For the other columns write
$P_\ell(X)=\sum_i c_i X^{10-i}$. By \cref{thm:digit}, the five entries are $c_i/\ell^{i-1}$ modulo
$\ell$, $1\le i\le5$. In passing to the coefficient of degree $5-i$
of $R_\ell$, the correction terms have factors $\ell^{3j}$ times
coefficients of index $i-2j$ for $j\ge1$, by the reciprocal change of
variables. Induction using $v_\ell(c_i)\ge i-1$ shows that each correction
is divisible by $\ell^i$. Thus these are exactly the coefficients of
$J_\ell$, with $c_\ell$ in the notation of \cref{cor:nonregular-test}
equal to four. In every row the masks have empty intersection and the
quartic has one linear and one irreducible cubic factor. The latter test
can be done by checking squarefreeness and that the gcd with
$X^{\ell^2}-X$ has degree one. Apply \cref{prop:signmask}.
\end{proof}

For all $10\,389$ primes of $\mathcal U$, the nine masks have zero
intersection in $10\,074$ cases. This rules out the regular alternative
at each of those primes. The remaining $315$ masks are inconclusive.
Only the five additional primes proved above are removed from the
earlier list by the combined computation through $6000$. The lists
and checks are in \file{patterns.csv}, \file{patterns.py} and \file{hodge.csv}.
The circular calculation uses the geometric formula for the total trace
and the elliptic factor, independently of full monodromy at the tested prime.
Together with \cref{cor:r4strong} this proves \cref{thm:r4main}.

\subsection{An extension of the finite certificate}\label{ss:r5finite}
The calculation at the coefficient prime can be restricted to the rows
left open by the earlier tests. We describe both the selection and the
arithmetic used to verify it.

\begin{corollary}\label{cor:r5finite}
For a further $199$ primes in $\mathcal U$ one has $G_\ell=\GSp_{10}$.
In particular at least $654\,394$ out of the $664\,579$ primes below
$10^7$ have full algebraic monodromy.
\end{corollary}
\begin{proof}
Remove the five primes of \cref{cor:fiveextra} and take the remaining
members of $\mathcal U$ below $250\,000$. There are $349$. For each
compute the five residues of \cref{thm:digit} by the procedure
below. The first and last are nonzero in every row. Thus the argument
in \cref{cor:fiveextra} identifies the quartic with $J_\ell$ up to
a nonzero scalar. Its factor degrees, with multiplicities, are as follows.
\[
\begin{array}{c|rrrrr}
 \text{degrees}&1+1+1+1&1+1+2&2+2&1+3&4\\\hline
 \text{rows}&13&98&36&110&92\\
 \text{new certificates}&0&0&0&107&92
\end{array}
\]
All $92$ irreducible quartics give certificates directly. Indeed the
Newton polygon has one unit root and four roots of valuation one.
The latter, divided by $\ell$, reduce to four distinct conjugates.
Thus the only proper factor degrees over $\Ql$ are $1$ and $4$.
This is the proof of \cref{prop:tests}(3) with the two unit coefficients
above in place of the table. In particular at $29131$ and $50387$
this works even though the intersection of the masks is nonzero.
Of the $110$ quartics of type $1+3$, exactly $107$ have empty mask
intersection. For these apply \cref{prop:signmask}. One can check the
absence of a quadratic divisor in both columns by taking
$H=\gcd(J_\ell,X^{\ell^2}-X)$. It is equivalent to $\deg H<2$
and $\gcd(H,J_\ell')=1$, which also detects repeated linear factors.
The remaining list has $150$ members
below $250\,000$, $1\,055$ below $10^6$, and $10\,185$ below $10^7$.

\emph{Linear generation of the rows.}
For $f=(1-ax)(1-bx)$ and $b^{(n)}_j=[x^j]f^n$ use $b^{(n)}_0=1$, $b^{(n)}_{-1}=0$.
Logarithmic differentiation and reciprocity give
\[
 jb^{(n)}_j=-(n-j+1)(a+b)b^{(n)}_{j-1}+(2n-j+2)ab b^{(n)}_{j-2},
 \qquad b^{(n)}_{2n-j}=(ab)^{n-j}b^{(n)}_j\quad(0\le j\le n),
\]
where the first formula starts at $j=1$. Put $h=(p-3)/2$ with $p=\ell$.
We need $n=1,h,p+h$ modulo $p^2$. In the last case the one exceptional
division, at $j=p$, is bypassed by
\[
 [x^p]f^{p+h}\equiv -a^p-b^p+
 p\sum_{j=1}^{2h}\frac{a^{1-j}+b^{1-j}}{j}[x^j]f^h\pmod{p^2}.
\]
Indeed in $[x^{p-j}]f^p$ all terms using two interior binomial
coefficients vanish modulo $p^2$. For $1\le j\le2h$ the surviving terms
use $\binom pj\equiv(-1)^{j-1}p/j\bmod p^2$. The endpoints at $j=0$
give the first two powers. All row parameters are units. At fixed
matrix size this gives a linear number of modular operations per
prime, including the diagonal sums. Inverses modulo $p$ are tabulated
from the Euclidean remainders and lifted to $p^2$.

\emph{Two independent evaluations.}
The files \file{linear.cu} and \file{alternate.cu} archived in \file{code/r5} use different lifts. The former uses the preceding formula, the
rational parameters, Montgomery multiplication and five moments.
The latter reduces the parameters first modulo $p$, starts the
recurrence modulo $p^3$, divides exactly by $p$ at the exceptional
step and continues modulo $p^2$. It uses reversed coordinates and
two base-$p$ digits for each coefficient. It computes the entire
polynomial of \cref{collapse12} as
\[
             \det(1-Z(B+e\mathbf r))-\det(1-ZB)
\]
by similarity reduction to Hessenberg form. This identity follows
by expansion in the rank-one matrix $e\mathbf r$. We compare the full determinant difference with the polynomial
reconstructed from the five digits by \cref{collapse12}.
This comparison is independent of the lifts. Both implementations use the same projection to
diagonal cosets. All sums fit the stated range: a sum of at most
$3p$ reduced products is below $3p^3$, and multiplication on split
digits before reduction is bounded by $3p^3$ as well. The second
host recurrence uses a double-width product.

The runs include $16$ controls, the ten input primes, $2693$ and
the five of \cref{cor:fiveextra}. All $365$ polynomial comparisons agree.
The computational proof uses the first five coefficients only.
The file \file{combine.py} also checks the target list, the two
factorisation tests and the intersection masks stored in
\file{patterns.csv}, previously verified by \file{verify_patterns.py}.
The output \file{certificates.csv} identifies each witness. These are
finite algebraic monodromy tests. No claim of integral maximality at
each tested prime is needed.
\end{proof}

\subsection{A complete initial interval of coefficient primes}
\label{ss:billion}
The coefficient prime $\ell$ and the auxiliary prime $p$ play
different roles. In this subsection we always require $p\ne\ell$.
No knowledge of the integral image at $\ell$ is used.

\begin{corollary}[Finite certificate and transfer]\label{cor:billion}
For the fibre \eqref{eq:lift} one has
\[
              G_\ell=\GSp_{10}\qquad(\ell<10^9).
\]
The same conclusion holds for a Zariski dense set of rational
reciprocal tuples. It suffices that the ordered reductions be as
in \cref{cor:rows} at every prime $11\le p\le163$.
\end{corollary}
\begin{proof}
\emph{Local factors.}
Use \cref{thm:fourlevels} above thirteen and \cref{tab:frob} at eleven and thirteen for the indicated primes. The elliptic
trace is obtained by the quadratic character sum on the equation
in \ref{F1}. The four signs are the quadratic characters of
$2,-9,7/9,-1/14$. With these inputs, the five residues
$p^{1-k}[T^k]\det(1-TA_4)\bmod p^4$ for $1\le k\le5$
recover $P_p$ and hence $R_p$ by \eqref{eq:Rp}. The file
\file{rows.txt} gives $p$ and the five coefficients of $R_p$
in descending degree after the leading one. The first ten rows
agree with the earlier calculation. Two implementations agree
on all $250$ scaled residues through $251$.

\emph{Test.}
Fix $\ell\ge5$ and write $f=R_p\bmod\ell$. On
$B=\FF_\ell[X]/(f)$ form the endomorphism of multiplication by
$X^{\ell^2}-X$. Accept a row if the rank is five, or if the
rank is four and multiplication by $f'$ is invertible.
Indeed the nullity for multiplication by $g$ equals
$\deg\gcd(f,g)$, since the kernel consists of multiples of
$f/\gcd(f,g)$ modulo $f$. The polynomial $X^{\ell^2}-X$ contains
each irreducible of degree one or two exactly once. Nullity zero
rules out both degrees. Nullity one leaves one linear factor and
no irreducible quadratic. In the latter case the derivative test
also excludes the square of that linear factor. Thus no accepted
row has a monic divisor of degree two. Apply \cref{prop:tests}(2).

\emph{Enumeration.}
For each prime $5\le\ell<10^9$ try the rows in increasing order,
skipping $p=\ell$ and stopping on the first acceptance.
Binary powering gives $y=X^\ell\bmod f$ and substitution of $y$
into its representative gives $X^{\ell^2}\bmod f$.
One calculation uses rank by elimination and a sieve of odd
integers. A second uses polynomial Euclidean division without
inverting leading coefficients, with a separately generated
prime stream. All products use signed $64$-bit integers. The
largest absolute input coefficient even through $251$ is less
than $1.4\cdot10^{18}$. After reduction a convolution entry with
its contributions from higher degrees sums at most five products
below $\ell^2$, and a cross multiplication uses at most two.
The following counts refer to the first successful row.
\[
\begin{array}{r|r}
 \text{range of }p & \text{primes }\ell\\\hline
 11\text{--}43 & 50\,037\,411\\
 47\text{--}79 & 797\,554\\
 83\text{--}113 & 12\,468\\
 127\text{--}137 & 87\\
 139\text{--}163 & 12\\\hline
 \text{total}&50\,847\,532
\end{array}
\]
The total exhausts the enumerated primes. The twelve last cases
are also checked by direct factorisation. The last new row,
$p=163$, is used for $\ell=477\,038\,311$. At the smaller
bound $10^7$, the list of $10\,185$ unresolved primes in
\cref{cor:r5finite} is settled independently by direct
factorisation through $149$. For example at $\ell=139$ the
degrees for $p=47,53$ are $(1,4),(5)$, and at
$\ell=1\,196\,399$ the row $p=149$ has degrees $(1,4)$.

\emph{Independent exclusion of planes.}
For the fixed tuple one can also dispense with the invocation of
\cref{thm:A}(3). Extend the ordered list to $227$ and, separately,
test whether multiplication by $X^\ell-X$ has rank five. Equivalently
$\gcd(f,X^\ell-X)=1$, so there is no linear factor. All $50\,847\,532$
primes pass this second test as well. The first successful row has
$p\ge173$ in $158$ cases, and the only prime requiring the last
row is $\ell=466\,346\,003$. A linear and a quadratic exclusion
may use different auxiliary primes. Their conjunction is precisely
the sufficient condition of \cref{prop:tests}(1). It uses the
descent in \cref{lem:descent} and \cref{thm:A}(1),(2) alone.
The calculation is in \file{linear_test.cu}, with a second
implementation by elimination in \file{linear_rank.cu}.

The two primes $2,3$ are covered by \cref{thm:B}. For the transfer
use \cref{cor:rows} for the structure and these two primes.
The remaining good reductions give identical Frobenius polynomials.
The same Chinese remainder argument gives Zariski density. When reductions are prescribed
through $227$ the second proof also transfers.
\end{proof}

The primes $p\le163$ are sufficient for this interval. They cannot
test all coefficient primes by themselves, by \cref{rem:density}.
The computation gives no explicit uniform threshold for the
integral assertions in \cref{prop:r4depth}.

\subsection{The exact denominators forced by a splitting}\label{ss:R6den}
For an algebraic number $u$ let $\delta(u)$ be the least positive
integer clearing the coefficients of its monic minimal polynomial
over $\QQ$. In particular $\delta(u)=1$ means integrality at all
finite places. The following count also works without the full
signed permutation group.

\begin{proposition}\label{prop:R6den}
Suppose a monic integral polynomial of degree $2g$ has distinct
nonzero roots partitioned into $g$ pairs with product $q^3$ for a
prime $q$. Assume the absolute Galois group permutes the pairs
transitively. At a fixed embedding into $\overline{\QQ}_q$ suppose
exactly one root has valuation zero and all other roots have
valuation at least one, with $v_q(q)=1$.
Choose a union $S$ of $k$ pairs, $1\le k\le g$, and put
\[
 u=\sum_{\alpha\in S} B(\alpha/q),
 \qquad B(X)=\sum_{j=0}^r b_j X^j\in\ZZ[X].
\]
If $M=\max_{1\le j\le r}\{j-v_q(b_j)\}$ is positive and is
attained exactly once, then, for $n=[\QQ(u):\QQ]$,
\[
        \delta(u)=q^{Mnk/g}.
\]
Exactly $nk/g$ of the $n$ conjugates have valuation $-M$, and
the others have nonnegative valuation.
\end{proposition}
\begin{proof}
At the chosen embedding only the pair containing the unit root
can contribute a negative valuation, and in that pair the unique
lowest term has valuation $-M$. In a uniformly chosen Galois
translate of $S$ the exceptional pair occurs with probability
$k/g$, by transitivity and counting incidences. Each conjugate of
$u$ occurs equally often as the group runs over the splitting
field automorphisms, even if different translates give the same
sum. Thus $c=nk/g$ is the number of negative valuations. In the
elementary symmetric function of order $c$ of the conjugates the
unique product of all $c$ negative terms has strictly smallest
valuation $-Mc$. No other coefficient can have smaller valuation,
and all coefficients are integral away from $q$.
\end{proof}

\begin{corollary}\label{cor:R6den}
If the fixed fibre has a proper group at $\ell$, put
$V=D_{2k}(1)$ with $k=2$ or $3$. For each
$q\in\{13,17,23,37,43\}$ and every $B$ as above,
\[
 \left[\QQ\bigl(\Tr(B(F_q)\mid V)\bigr):\QQ\right]=10,\qquad
 \delta\bigl(\Tr(B(F_q)\mid V)\bigr)=q^{2kM}.
\]
Here $F_q$ in $B$ acts on $V$. In particular the denominators
for the $r$-th power trace at $13$ are exactly $13^{4r}$ and
$13^{6r}$, respectively.
\end{corollary}
\begin{proof}
The coefficient prime is different from all these $q$ by
\cref{cor:billion}. The summands select whole pairs by
\cref{thm:A}. Use \cref{comp:frob,comp:galois} for the valuations
and the $S_5$ action. If two different $k$-subsets gave equal
sums, applying a permutation that takes a pair in their difference
to the exceptional pair would give equal sums of different valuations.
Now apply \cref{prop:R6den}.
\end{proof}

For the representations in the class of \cref{prop:weakfm}, it
would therefore suffice to obtain, for each representation $V$,
one algebraic power trace at $13$ with
\[
 \delta(\Tr(F_{13}^r\mid V))<13^{r\dim V}
 \qquad\text{for some }r\ge1.
\]
Indeed \cref{cor:exotic} would supply a member of this class
violating the bound for every $r$. This is a separate sufficient
condition. No bound of this kind follows just by inspecting the
integral polynomial of the ambient representation.

\subsection{Mixed traces without a genericity restriction}\label{ss:R6mixed}
Keep $A,Q,x_i,B,C,b_j,z_i$ as in \cref{prop:r4mixed}. Here $B$
is again a group element. Write $M_0$ for the splitting field of
$R_{p_0}$ over $\QQ$.

\begin{proposition}\label{prop:R6mixed}
Suppose $h_\ell=2$ and $(b_1,\ldots,b_4)\ne0$. For any $a$ with
$b_a\ne0$, the field
\[
 E=\QQ(b_1/b_a,\ldots,b_4/b_a)
\]
contains a subfield of $M_0$ of degree ten or fifteen over $\QQ$,
with normal closure $M_0$ in either case. In particular one nonzero
tuple with all ratios in a solvable extension of $\QQ$ rules
out a splitting. No uniqueness of the vanishing pair is needed.
\end{proposition}
\begin{proof}
Put $w_i=z_i/b_a$. The Vandermonde system with right hand side
$b_j/b_a$ puts $w_i$ in $EM_0$, with sum zero and not all zero.
The group $H=\Gal(EM_0/E)\subset S_5$ permutes the $w_i$ with
their indices. Draw the graph whose edges are the $H$-translates
of the pair supplied by \cref{prop:r4mixed}. On each edge the
values are negatives of one another.

If $H$ is transitive it contains a five-cycle. The translates under
this cycle form a pentagon, forcing all values to vanish. If $H$
fixes a two-element set, it is contained in its stabiliser of
index ten, as desired. The only remaining orbit sizes are four
and one. An edge at the fixed vertex gives a star, hence the sum
condition forces all values to vanish. Otherwise the graph on
the four moving vertices is regular of positive degree. Degree
three gives triangles and again all values vanish. In degree
one the graph is a perfect matching, and in degree two its
complement on those four vertices is a perfect matching. Thus
$H$ preserves a singleton and a matching on its complement, with
stabiliser of index $5\cdot3=15$.

In either case the fixed field of that stabiliser is contained
in $M_0^H=M_0\cap E$. Both permutation actions are faithful,
the second because it remembers the singleton. Hence both normal
closures have group $S_5$, even though $E$ itself need not be
algebraic over $\QQ$.
\end{proof}

One can also vary $p_0$ over the density-one set in
\cref{cor:tracepowers}. In the split case no fixed field finitely
generated over $L^{\rm sol}$ can contain the ratios of a nonzero
tuple for each $p_0$ in a set of positive upper density, even if
$B$ varies. Indeed take the independent splitting fields in that
proof. Over $L^{\rm sol}$ the group is $A_5$ in each factor.
Both stabilisers used above contain odd permutations in $S_5$,
so their intersections with $A_5$ still have indices ten and
fifteen. For any $m$ the compositum of the selected subfields
therefore has degree at least $10^m$. The algebraic part of a
finitely generated field extension is finite, as is seen by
adjoining a transcendence basis and bounding the degrees of all
finite subextensions by the remaining finite degree. This gives
the contradiction. Individual Frobenius polynomials still do
not determine these ratios.

\subsection{An exact trace formula for the depth}\label{ss:R6depth}
A second independent group element allows one to recover the entire
depth in \cref{prop:r4depth}. Let $\ell$ be sufficiently large for
\cref{prop:r4prim,prop:r4depth} and prime to the discriminant of
$R_{13}$. Put $A=\rho_\ell(F_{13})$ and $Q=A+13^3 A^{-1}$. Let
$\mathcal O$ be the integers in a finite unramified extension of
$\Ql$ splitting $R_{13}$. The spectral projectors $P_i$ of $Q$
belong to $\mathcal O[Q]$ by interpolation at its five roots.
For a two-element set $I$ put $P_I=\sum_{i\in I}P_i$.

\begin{proposition}\label{prop:R6depth}
With the valuation normalised by $v_\ell(\ell)=1$ and
$v_\ell(0)=\infty$, one has
\begin{align*}
 2d_\ell&=\max_{|I|=2}\ \min_{B,C\in\Gamma_\ell}
  v_\ell\!\left(\tr(P_I B(1-P_I)C)\right),\\
 96d_\ell&=\min_{B_1,\ldots,B_{100}\in\Gamma_\ell}
  v_\ell\!\left(\det\bigl(\tr(B_iB_j)\bigr)_{1\le i,j\le100}\right).
\end{align*}
Both minima are unchanged if the group elements range over all
representatives of good Frobenius classes outside any fixed finite
set. The second identity does not require the discriminant condition.
\end{proposition}
\begin{proof}
Let $\mathcal A$ be the $\Zl$-span of $\Gamma_\ell$ in $\End(M)$.
It is a subalgebra, stable under symplectic adjoint since
$B^*=\mu(B)B^{-1}$. In the absolutely irreducible residual case its
reduction is the full matrix algebra by absolute irreducibility
and the density theorem for simple modules. Thus $\mathcal A=\End(M)$
by Nakayama's lemma. In the split residual case the reduced image
is the product of the two full matrix algebras. Indeed the two
simple modules are absolutely irreducible and nonisomorphic, so
the semisimple quotient acts as this product, and the radical kills
both modules.

Choose a self-adjoint projector $P\in\mathcal A$ lifting the residual
rank-four projector. To construct it, lift an element of the image
algebra, average with its adjoint and iterate $u\mapsto3u^2-2u^3$.
The error $u^2-u$ tends to zero and successive differences are
multiples of the preceding error, so the limit belongs to the closed
lattice span. In the presence of the discriminant condition choose
instead $P=P_I$ for the residual block. This block is a sum of two
whole eigenplanes, since it is nondegenerate, $Q$ is self-adjoint
with pairwise distinct residual roots and each plane has dimension
two. The pair is residue-Frobenius invariant, so interpolation
descends to $\Zl[Q]$.

In the decomposition by $P$, multiplication on both sides by the
complementary projectors separates the four corners of $\mathcal A$.
Each diagonal corner is full by reduction and Nakayama. Stability
under the two full matrix rings makes each off-diagonal corner a
single ideal times the rectangular matrices, by multiplication by
matrix units. The two ideals coincide by adjunction and perfectness
on both summands. Hence in adapted bases
\[
 \mathcal A=
 \begin{pmatrix}
  M_4(\Zl)&\ell^e M_{4,6}(\Zl)\\
  \ell^e M_{6,4}(\Zl)&M_6(\Zl)
 \end{pmatrix},\qquad 1\le e\le\infty,\quad \ell^\infty\Zl=0.
\]
A stable splitting modulo $\ell^n$ exists exactly when $n\le e$.
For necessity its projector commutes with $\mathcal A$, hence with
both diagonal matrix rings. It must be scalar on each block, and
idempotence and rank force the scalars to be one and zero. Commuting
with the off-diagonal corners now gives the inequality. Sufficiency
follows from the display. This proves $e=d_\ell$.

For the first identity the ideal generated by the traces is unchanged
on replacing $B,C$ by elements of $\mathcal A\otimes_{\Zl}\mathcal O$,
by bilinearity. For the block pair the trace of the product of
opposite corners generates $\ell^{2e}\mathcal O$, by taking
rectangular matrix units. Any different pair cuts a residual block
nontrivially. Matrix units inside that block then give a unit trace
modulo $\ell$. The same unit argument applies to every pair in the
absolutely irreducible residual case, when $d_\ell=0$.

For the second identity, if $d_\ell$ is finite the index of
$\mathcal A$ in $\End(M)$ is $\ell^{48d_\ell}$, including the full
case. The trace pairing on $\End(M)$ is unimodular on matrix units,
so its determinant valuation on a basis of $\mathcal A$ is twice
the index exponent. A basis can be chosen from $\Gamma_\ell$ by
reduction in $\mathcal A/\ell\mathcal A$ and Nakayama. Every other
tuple has at least this valuation by change of basis. In infinite
depth the span has rank $52$ and every such determinant vanishes.
Finally good Frobenius representatives are dense in $\Gamma_\ell$
by Chebotarev, so finite valuations are attained on those
representatives as well.
\end{proof}

The first formula uses only linear combinations of
$\tr(Q^i B Q^j C)$ for $0\le i,j\le4$. In particular, one finite
collection giving a nonzero value for each of the ten pairs would
rule out infinite depth. A nonzero Gram determinant in the second
formula suffices on its own. Both tests still require the relative
positions of the chosen elements.

\subsection{Independent fields and the limits of a finite test}
\label{ss:signed156}
Here is a finite version of the trace-field obstruction. It also
measures precisely which primes escape two specific tests. Write
$\mathcal T=\{19,29,31,41,61,67,331\}$ and let $\mathcal S$ be
the set of primes from $13$ to $997$ outside $\mathcal T$.
Write $B_5=(\ZZ/2)^5\rtimes S_5$ for the permutation group of five
unordered pairs, allowing independent flips.

\begin{theorem}\label{thm:signed156}
The compositum of the splitting fields of $P_q$ for
$q\in\mathcal S$ and of $R_q$ for $q\in\mathcal T$ has group
\[
                         B_5^{156}\times S_4^7 .
\]
For each of the latter seven quintics there is a single rational
linear factor. At every $q\in\mathcal S$ the conclusion of
\cref{cor:R6den} holds with that $q$.
If a splitting exists, choose independently at every $q\in\mathcal S$
a block and any polynomial $B_q$ satisfying the strict maximum
condition of \cref{prop:R6den}. The $156$ traces so obtained generate
an extension of degree $10^{156}$, even over the maximal solvable
extension of $\QQ$.
\end{theorem}
\begin{proof}
We give the certificate in detail so the finite computation can be
repeated without computing a number field of large degree.

\emph{Input.} Use the recovery in \cref{cor:billion} now through
$997$. In \file{code/fields}, \file{dual.txt} records the five scaled
coefficients at each prime, and \file{dual.json} records the reconstructed
polynomials in descending degree. The check of the paired form is the
polynomial identity
\[
          P_q(X)=X^5 R_q(X+q^3/X).
\]
The coefficient of $X^9$ is a $q$-adic unit in each of the 156 cases.
The coefficient of $X^{10-j}$ is divisible by $q^{j-1}$ for
$1\le j\le10$. Thus one slope is zero and the others are at least one.

\emph{Local certificates.} Each entry in the first three witness
columns of \file{witnesses.csv} for $q\in\mathcal S$ is an odd prime.
Factor modulo these primes, rejecting nonsquarefree reductions in
each test. The first gives a five-cycle on $R_q$, the second gives
a transposition or type $(2,3)$. Cubing in the latter case gives a
transposition. Its conjugates by a five-cycle generate $S_5$, since
the corresponding graph is connected. At the third prime the types
on $(R_q,P_q)$ are either
\[
           ((1,1,3),(1,1,2,3,3))\quad\text{or}\quad
           ((1^5),(1^8,2)).
\]
Cubing gives an element in the kernel moving just two roots.
Conjugacy gives all five flips. For $q\in\mathcal T$ divide out the
root in \file{quartic.csv}. Types $(4)$ and $(3,1)$ on the quartic
give $S_4$, since the order is divisible by twelve and the group
contains an odd permutation.

\emph{Joint certificate.} Take both discriminants in each signed
case and the quartic discriminant in each remaining case. For the first
351 primes $r\ge1009$ not dividing their product (last $4241$),
form the binary matrix with entry one for a nonsquare modulo $r$
and zero for a square. Its row rank is $319$. The exact loops
in \file{panels.py} and \file{quartics.py} use binary elimination
by cancelling the highest nonzero bit against a stored row with
that bit leading. Hence these square classes are independent.
For $B_5$ the two signs on pairs and on roots are independent and
exhaust the quadratic characters, since the flips are conjugate
and $S_5^{\rm ab}$ has order two. For $S_4$ there is just one sign.
Every nontrivial quotient of either group has a quotient of order
two. To see this,
quotient first by the image of the flips. What remains
is either a nontrivial quotient of $S_5$, or the original quotient
was elementary abelian. For $S_4$ use its normal subgroup list.
A nontrivial intersection with the preceding compositum would
therefore give a shared quadratic field. Induction proves the product.

\emph{Fields generated by traces.} The valuation argument of
\cref{cor:R6den} distinguishes all ten subsets and proves its
conclusion. Each trace uses both members of each chosen pair and
is fixed by the flips. Over the maximal solvable extension the
simultaneous image on the quintics contains $A_5^{156}$, since this
perfect subgroup dies in any solvable quotient. The alternating
group acts transitively on the two-subsets and on their complements.
The product orbit therefore has size $10^{156}$, as it does over
$\QQ$.
\end{proof}

\begin{corollary}[Exact frequency of inconclusive tests]\label{cor:freq156}
Use every $q\in\mathcal S\cup\mathcal T$ distinct from $\ell$.
The natural densities of coefficient primes for which respectively
\cref{prop:tests}\textup{(2)} and \textup{(1)} give no conclusion are
\[
 \begin{split}
             d_2&=(11/20)^{156}(3/4)^7,\\
             d_{12}&=(19/30)^{156}+d_2-(23/60)^{156}(3/4)^7 .
 \end{split}
\]
Let $L/\QQ$ be finite Galois and let $r$ count the $A_5$ composition
factors of its group with multiplicity. In any nonempty union of
Frobenius classes in that group the respective relative densities
are at most $(3/5)^m$ and $(3/5)^m+(2/3)^m$, where
$m=\max(156-r,0)$.
\end{corollary}
\begin{proof}
Discard the finitely many ramified primes, primes dividing a
discriminant and the auxiliary primes themselves. Having divisors
of degrees one and two is the same as stabilising subsets of the
respective sizes. Of $120$ permutations on five letters, $76$
fix a letter, $66$ stabilise a pair and $46$ do both. Indeed
the only types missing a pair are $(5)$ and $(4,1)$ and those
missing a letter are $(5)$ and $(3,2)$. For a quartic with a
distinguished fifth letter the only type missing a pair is a
four-cycle. Independence, Chebotarev and inclusion-exclusion give
the asserted expressions.

For the relative bound keep only the quintic fields. The kernel
$N$ in $S_5^{156}$ obtained by fixing $L$ is normal and the quotient
is a quotient of $\Gal(L/\QQ)$. Each coordinate $A_5$ is killed in
this quotient or injects. The injected factors form a direct product,
since they commute and have trivial centres. Their product is normal
in the quotient. Thus at least $m$ coordinate alternating groups lie
in $N$. Given an element of $\Gal(L/\QQ)$, the allowed permutations
are uniform on a coset of $N$. On subdividing into cosets of the
product of these alternating groups the indicated coordinates become
independent with specified signs. The fractions fixing a pair are
$36/60$ and $30/60$ in the even and odd classes. Those fixing a letter
are $36/60$ and $40/60$. Multiply the bounds and use the union
bound for the second test. Averaging preserves both estimates.
\end{proof}

Numerically $d_2$ is about $4.19\cdot10^{-42}$ and $d_{12}$ about
$1.13\cdot10^{-31}$. Both are strictly positive. They are densities
of inconclusive finite tests. The exceptional algebraic groups
themselves have density zero by \cref{thm:B}.

\subsection{All polynomial tests at once}
The strict maximum in \cref{prop:R6den} is convenient when only
the coefficients of the test polynomial are given. With the full
ambient trace we can treat cancellations exactly.

\begin{corollary}[The lattice of integral tests]\label{cor:alltests}
Suppose the fixed fibre admits a splitting. Let $V$ be either block
twisted by one, of dimension $d=4$ or $6$. For $q\in\mathcal S$
and $B\in\ZZ[X]$, let $b_q(B)$ be the positive denominator in
lowest terms of the rational number
$\Tr(B(F_q)\mid W_\ell(1))$. Then
\[
          \delta\bigl(\Tr(B(F_q)\mid V)\bigr)=b_q(B)^d .
\]
For $r\ge1$ and $\mathcal U\subseteq\mathcal S$, the polynomials
of degree at most $r$ with integral block traces at every
$q\in\mathcal U$ form a sublattice of $\ZZ[X]_{\le r}$ with cyclic
quotient of order $\prod_{q\in\mathcal U}q^r$. The block and
its dimension may be chosen separately at each prime.
\end{corollary}
\begin{proof}
At a fixed place over $q$ only the unit root $\alpha$ before twisting
can contribute a nonintegral value of $B$. Its contribution agrees
modulo integral elements with the full rational trace. Thus if
$b_q(B)=1$ every conjugate of every block trace is integral there,
and integrality elsewhere follows from the integral ambient polynomial
before twisting. If $b_q(B)=q^m>1$, the exceptional pair contributes
valuation $-m$ and the other pairs are integral. The same permutation
argument as in \cref{cor:R6den} distinguishes the ten conjugates
without any condition on the coefficients of $B$. Exactly $d$ have
valuation $-m$ and the unique product of all $d$ gives the first
formula.

Map $B$ to the full trace modulo $\ZZ$ at each prime. Its component
lies in $q^{-r}\ZZ/\ZZ$, and the image of $X^r$ has exact order
$q^r$, by the unit root. This one vector generates the product since
the orders are coprime. The first formula identifies the kernel.
\end{proof}

For example at $13$ the unit root reduces to $12$. The polynomial
$13X^2+X$ gives integral traces by cancellation, whereas $13X^2+2X$
gives denominator $13^d$ for the monic minimal polynomial.
The test at a tie can be made entirely with rational power sums.
In particular, under a splitting no polynomial in this class
can have an integral block trace and a nonintegral full trace.
The converse use of this observation still requires information on
a block that is independent of the ambient polynomial.

\section{A local test and the role of the coefficient prime}\label{one9}
A single root of valuation zero can obstruct a field-wide integrality assertion. We first quantify that obstruction.
\subsection{An orbit calculation}
Fix an extension of $v_p$ to $\Qbar$ with $v_p(p)=1$.
Let $P$ be monic integral and irreducible over $\QQ$ of degree $n$, with just one unit in its root set $\Omega$ at this place. For a nonempty subset $A$ of $d$ roots put $t_m(A)=\sum_{\alpha\in A}\alpha^m$.

\begin{lemma}\label{unit9}
For every $m\ge1$, the fraction of embeddings of $\QQ(t_m(A))$ into $\overline{\QQ}_p$ sending $t_m(A)$ to a unit is exactly $d/n$. In particular $t_m(A)/p$ is never integral. For every $\alpha\in\Omega$, every $f\ge1$ and every real $a>0$, some conjugate of $\alpha^f$ has valuation $0<a$.
\end{lemma}
\begin{proof}
Take the uniform distribution on the Galois group of the splitting field. The events that a specified member of $A$ moves to the unit are disjoint and each has probability $1/n$ by transitivity. On their union the sum of powers has precisely one unit term and is a unit. Off their union all terms have positive valuation. The fibres of restriction to the field of the sum have equal size, including when distinct subsets give the same sum. A singleton gives the last assertion.
\end{proof}
This counts embeddings with their local multiplicities. Counting distinct prime ideals without weights could give a different answer. In ranks four and six the two fractions are $2/5$ and $3/5$. Thus it would already suffice to bound the unit fraction strictly below the appropriate value for a single trace. Checking one preferred embedding for divisibility does not give such a bound.

\subsection{Two short certificates}
For $p=13,17$ define $P_p(X)=X^5 R_p(X+p^3/X)$, where the two rows from \cref{sec:data} are
\begin{align*}
 R_{13}(T)&=T^5+14T^4-12792T^3-100048T^2+37436880T-114244000,\\
 R_{17}(T)&=T^5+2T^4-23256T^3+4624T^2+114846288T-1077086816.
\end{align*}
In descending degree the valuations of the coefficients of either $P_p$ are
\[
                0,0,1,2,3,4,6,8,10,12,15 .
\]
Thus the slopes are $0,1^4,2^4,3$, with exponents denoting multiplicity. Modulo $p$ the polynomial is $X^9(X+14)$ or $X^9(X+2)$, respectively. The simple nonzero root lifts uniquely.

For irreducibility take $q=3$ and $109$ respectively. Set $Y_0=X$ and $Y_{i+1}=Y_i^q\bmod P_p$ in $\FF_q[X]$. In both cases
\[
 Y_{10}=X,\qquad \gcd(P_p,Y_2-X)=\gcd(P_p,Y_5-X)=1 .
\]
These identities are reproduced by \file{check.py}. The first says that all factors are simple of degrees dividing ten. The other two rule out every proper divisor of ten. Reduction of a monic factorisation would preserve degrees, proving irreducibility over $\QQ$.

\subsection{Applying the bound with the correct dual}
Use the convention of \cite[\S1]{V}. The cyclotomic character has label $+1$ and labels are the negatives of de Rham filtration jumps. At a good prime $p\ne\ell$, arithmetic Frobenius $\phi_p$ acts on $W_\ell^\vee$ with exactly the eigenvalues of geometric Frobenius $F_p$ on $W_\ell$. Indeed $\phi_p$ and $F_p$ are inverse modulo inertia and the dual action is inverse transpose. In particular the labels on $W_\ell^\vee$ are $0,1^4,2^4,3$.

\begin{proof}[Proof of \cref{A9}]
By \cref{thm:A}, $W_\ell$ is semisimple with absolutely simple symplectic constituents. If there is more than one, at least one lacks the unique jump zero. By the similitude pairing with values in $\QQ_\ell(-3)$, its jumps are symmetric under $i\mapsto3-i$, so it also lacks three. Call it $B_\ell$. In the $4+6$ alternative it can have either rank. Define $V=B_\ell^\vee$. A constituent is defined over a finite coefficient extension, is unramified away from a finite set and is de Rham at $\ell$ by stability under summands. Thus $V$ satisfies the geometric hypothesis of \cite{V}, with labels in $[1,2]$.

At the chosen $p$ the monodromy operator is zero and the entire Weil space occurs. The lower assertion of \cite[Theorem 1.3]{V} gives integrality of $\alpha/p$ for every eigenvalue of $\phi_p$ on $V$. These eigenvalues form a nonempty subset of the roots of $P_p$. Even one such integral quotient contradicts \cref{unit9}. The trace variant follows from the same lemma. We get one constituent and hence the full group by \cref{thm:A}.
\end{proof}

Here one may extend scalars to $\Qlbar$ as in \cite{V}.
The jumps for $B_\ell$ are $1,2$ and those for its dual are
$-2,-1$. The labels used in \cite{V} are therefore $1,2$ on the
dual, with no change to the local eigenvalues when passing from
geometric Frobenius on the original to arithmetic Frobenius on
the dual. The statement of ATC V uses \emph{all} finite places and positive Weil degrees. To use its effective form instead, take $V(-1)$ with labels $0,1$. At degree one the desired eigenvalues are now $\alpha/p$. Purity of complex absolute values alone gives $|\sigma(\alpha/p)|=\sqrt p$ here and is compatible with the nonintegrality just proved. The two conditions are arithmetically distinct.

\section{A rank test at an interior contact}\label{contact9}
The next argument states exactly the extra input needed to turn a comparison of polygons into a restriction on constituents. It is useful even when no endpoint has multiplicity one.

\begin{theorem}\label{rank9}
Let $\Omega$ be the $n$ distinct roots of a rational polynomial, partitioned into blocks $A_i$. Put $s_1\le\cdots\le s_n$ for their valuations at a chosen place. Partition a list of integers $h_1\le\cdots\le h_n$ into lists $K_i$ of lengths $d_i=|A_i|$, in increasing order within each list. Suppose that for every Galois permutation $\sigma$, the sum of the $j$ least valuations in $\sigma A_i$ is at least the sum of the $j$ least entries in $K_i$, for every $j$ and $i$.

If $0<r<n$, $\sum_{a\le r}s_a=\sum_{a\le r}h_a$ and $h_r<h_{r+1}$, let $S$ be any set of the $r$ least roots in valuation order. Then
\[
       |\sigma A_i\cap S|=\#\{h\in K_i:h\le h_r\}\quad\text{for all }\sigma,i .
\]
If the Galois action is transitive, $n/\gcd(n,r)$ divides every $d_i$. Several contacts give divisibility by $n/\gcd(n,r_1,\dots,r_t)$. Even without transitivity there can be no proper block if the differences of the translates of $\mathbf1_S$ span the sum-zero hyperplane over $\QQ$.
\end{theorem}
\begin{proof}
Fix $\sigma$. For $j_i=|\sigma A_i\cap S|$ the selected roots are $j_i$ least roots in their respective blocks, allowing ties. The valuation sum on $S$ is at least the sum over the first $j_i$ labels in each list, in turn at least the first $r$-label sum. Contact forces both inequalities to be equalities. The strict gap fixes the multiset of chosen labels in each block, proving the assertion. Transitivity makes the average of $j_i$ equal to $rd_i/n$, hence integral. The simultaneous assertion follows prime by prime. Finally $\mathbf1_{A_i}$ is orthogonal to every difference of translates of $\mathbf1_S$. The stated spanning condition makes this indicator constant.
\end{proof}

For a geometric representation of $G_\QQ$ take the labels of the dual as above. The lower assertion of \cite[Theorem 1.3]{V} on the exterior powers of each dual constituent implies the block inequalities. Indeed the least label in degree $j$ is the sum of the $j$ least labels, and every product of $j$ eigenvalues is an exterior eigenvalue. Algebraic integrality carries the bound to every conjugate. This argument only uses exactness of labels and characteristic polynomials in passing to composition factors. At $r=1$ only degree one is needed. More generally, with transitivity and minimum slope equal to the minimum label, each factor must contain the minimum label, bounding the composition length by its multiplicity.

\begin{example}\label{extra:aux2}
The gap and the conjugates do different work. With labels $(0,0,1,1)$, choose two blocks each with labels $(0,1)$ and slopes $(0,1)$, and allow a transitive group generated by interchanging the two blocks while preserving their internal order and by simultaneously reversing both orders. The inequalities hold for every translate. The contact at $r=1$ has no label gap and gives no rank restriction. The contact at $r=2$ does have a gap and forces even ranks, allowing this example. These are combinatorial data, with no assertion of geometric realisation.
\end{example}
A polygon bound for the whole object supplies no inequality for an arbitrarily selected block under conjugation. For example, moving the unit root into a block with labels $1,2$ preserves the whole polygon and violates the first inequality in that block. This is the precise limit of an argument using only the total Cartier calculation. In the ordinary rank ten example the contact at $r=5$ forces even ranks, whereas either endpoint cut $r=1,9$ forces a single block.

\section{Two other implications of the ATC programme}\label{extern9}
Each implication in this section assumes the cited arithmetic
tensor curve statement in its indicated interpretation. The first
compares irreducibility at two coefficient primes. The last uses
only a common trace field.

\subsection{Comparison with the prime three}
A comparison can use the whole representation, avoiding any assumption of a compatible family for a hypothetical summand. Take
\[
   X=W_3^\vee,\qquad Y'=W_\ell^\vee,\qquad
   E=\QQ,\quad \beta=3/2,\quad m=1,\quad C=10 .
\]
In this paragraph use $E$ for the coefficient field of the traces.
We use $T$ as polynomial indeterminate to distinguish it from $X$.
For arithmetic Frobenius the common trace $t_p$ is the negative of the coefficient of $T^9$ in $P_p(T)$. At every $p\notin\{2,3,5,7,\ell\}$ it is rational integral and satisfies $|t_p|\le10p^{3/2}$ by purity. This is a cofinite statement over $\QQ$. Continuity, finite ramification and semisimplicity come from the geometry and \cref{thm:A}.

In the notation of the source modules \cite{Lean}, these verify the mathematical counterparts of \texttt{TraceOK}, \texttt{ArithmeticBound} and \texttt{SameTrace}. The embeddings into the algebraic closures of the two coefficient fields agree on rational numbers. Apply the stated \texttt{traceIndependence} to the member at three and take the cofinite alternative for the second member. The two objects are generated by their respective tensor
categories, since tensor powers of degree one are allowed. The bound for the
reference member uses $m=1$ since $t_p$ is an integer and all its
conjugates equal $t_p$. Every finite prime of $\QQ$ has absolute
degree one. Hence both the reference and the second member meet
\texttt{Tested} for this reference by the cofinite option.
In \texttt{TraceIndependence} take these as the two tested members
and the identity as the extension map. Their tensor generation and
the same first-trace equality give \texttt{LabelsAgree}. Now
\texttt{FullMatch.simple} gives
\[
                   X\text{ simple}\quad\Longleftrightarrow\quad
                   Y'\text{ simple}.
\]
\Cref{thm:B} supplies the left side. Dualising back and applying \cref{thm:A} gives $G_\ell=\GSp_{10}$. The formal target in this argument is simplicity over algebraically closed coefficients. Merely transferring a formal character of the monodromy group would not suffice.

There is also a direct manuscript route. If $W_\ell=D_4\oplus D_6$, apply \cite[Companions over one field of coefficients]{VI} to the two summands together, at a place over three. Their semisimple companions have ranks four and six. Their direct sum and $W_3$ have the same characteristic polynomials away from finitely many primes, since their product has rational coefficients. Chebotarev density and the characteristic-zero character criterion identify the two semisimple representations over $\overline\QQ_3$, contradicting simplicity. This use of companions is a second external input option.

\subsection{A weaker field requirement}
It is enough that the first trace of the putative rank four constituent lie in one number field at almost all primes. To see this, fix that field $L$ and use the full signed group over $L$ from \cref{thm:weyl}. At such a generic $p$, put $y_i=\alpha_i+p^3/\alpha_i$ for the five pairs. A polarised four-dimensional summand selects two full pairs. The $S_5$ action on the five distinct $y_i$ implies all ten two-term sums are different. Indeed subtracting from any proposed nonconstant rational relation its translate by a transposition equates distinct entries. Hence the trace has degree ten over $L$, a contradiction.

The common-field conclusion of \cite[Theorem 17.1]{V} at the
cofinite test primes suffices for this argument. Apply it to the
geometric representation $D_4^\vee$ of $\GQ$ over a finite
extension of $\Ql$ with labels in $[0,3]$. The field it gives
lies inside that coefficient field. Fix an embedding of the
algebraic numbers into $\Qlbar$ and pull this number field back
along it to obtain $L$. The trace of arithmetic Frobenius on the
dual is the trace of geometric Frobenius on $D_4$. No specified place need belong to that cofinite set. Another sufficient input starts with the whole $W_\ell^\vee$ and uses the ATC recognition and constituent-field statements in \cite{Lean}. The file \file{TraceBridge.lean} records this last abstract implication as an uncompiled interface. It assumes the geometric and Weyl inputs. Neither the interface nor the comparison above is a formal verification of those inputs. The ATC routes have shared dependencies.

\section{A finite calculation without ATC}\label{gpu9}
The following proof uses the earlier interval and local polynomials.
It is independent of arithmetic tensor curve reciprocity. The
exclusion of two-dimensional summands uses the modularity input
of \cref{thm:A}(3).
\begin{proof}[Proof of \cref{B9}]
Below $10^9$ we use \cref{thm:interval}, including the separate conclusions at two and three. Now $10^9\le\ell<10^{10}$. By the structure theorem the only proper possibility is $4+6$. Its symplectic four-dimensional block forces a monic quadratic divisor of $R_p$ over $\QQ_\ell$ at each good $p\ne\ell$: the roots of the block pair with products $p^3$, and their pair sums are Galois stable. At a fixed point of the pairing the multiplicity is even by nondegeneracy on the generalised eigenspace. A monic divisor has integral coefficients by integrality of its roots and integral closedness of $\ZZ_\ell$. Reduction gives a monic quadratic over $\FF_\ell$.

For $f=R_p\bmod\ell$ of degree five compute
\[
 h=\deg\gcd(f,X^{\ell^2}-X).
\]
The second polynomial is squarefree with exactly the linear and irreducible quadratic factors. If $h=0$, or $h=1$ with $f$ squarefree, there is no quadratic divisor. In the second case the derivative check excludes the square of a linear factor. This is a sufficient test. Each $\ell$ was assigned to the first successful row in increasing $p$.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Auxiliary primes & New coefficient primes excluded from the split\\
\midrule
$11$--$43$ & $397\,768\,108$\\
$47$--$97$ & $6\,420\,260$\\
$101$--$163$ & $16\,603$\\
$167$--$211$ & $6$\\
\midrule
Total & $404\,204\,977$\\
\bottomrule
\end{tabular}
\end{center}
The final row $211$ is first successful for $\ell=9\,845\,724\,181$. The table exhausts the interval. Adding the $50\,847\,534$ earlier primes proves the count.

For the family impose the ordered reductions of the displayed fibre at $11\le p\le211$ prime. This includes all rows used in the earlier interval and all structure tests. The local polynomials are unchanged. On the reciprocal torus choose seven nonzero parameters in the indicated residue classes and recover the eighth by the product relation. Each parameter can vary through an infinite arithmetic progression by the Chinese remainder theorem. Their product set is Zariski dense by induction on variables. Intersect with the open locus of the geometric construction.
\end{proof}

\subsection{Reproduction and arithmetic controls}
The two previously run CUDA implementations on an RTX 3050 Laptop GPU use the same 50 polynomial rows and the same prime generator. The first uses Montgomery arithmetic with radix $2^{64}$, convolution, left-to-right powering and polynomial pseudo-division. The second uses compensated products, Horner multiplication, right-to-left powering and the nullity of multiplication by $X^{\ell^2}-X$ in the five-dimensional quotient. That nullity is $h$ by dividing $f$ and the multiplier by their gcd. Both obtain the second Frobenius iterate by substitution. The two programs record count, sum and exclusive-or by row. The checks compare summaries, not a saved list for every prime.

For the first product the low word is cancelled by the negative inverse of $\ell$ modulo $2^{64}$. The carry is one exactly when the low word is nonzero. The unreduced quotient is below $2\ell$. For the second, $a,b<10^{10}$ are represented exactly in binary64. The rounded product $t$ differs from $ab$ by at most $8192$, and a fused operation returns that small integer error exactly. With a correctly rounded reciprocal and ordinary rounded multiplication, the error in the estimated quotient before rounding to the nearest integer is below $10^{-4}$, since the quotient is below $10^{10}$ and the relative error is below $4\cdot2^{-53}$. Consequently $|ab-k\ell|<0.501\ell$ for the chosen integer $k$. The fused subtraction $t-k\ell$ is again an exactly representable integer, and adding the saved error and correcting a negative result gives the residue. No fast-math option is used.

For a separate count and sum initialise $C(v)=v-1$, $T(v)=v(v+1)/2-1$ at the distinct positive floor quotients of $N$. For successive primes $r\le\sqrt N$ and $v\ge r^2$ in descending order subtract
\[
 C(\lfloor v/r\rfloor)-C(r-1),\qquad
 r\big(T(\lfloor v/r\rfloor)-T(r-1)\big)
\]
from the two entries. These remove precisely the composites of least prime factor $r$. The difference between $N=10^{10}-1$ and $10^9-1$ gives the displayed count and sum $2\,196\,082\,920\,489\,474\,703$. The FLINT check on $[9\,999\,000\,000,10^{10})$ compares $43\,453$ assignments through their row statistics using a separate sieve and two modular exponentiations. The range certificate relies on the local rows and \cref{thm:interval}. A finite certificate of this kind cannot establish the conclusion for all $\ell$.

\providecommand{\cST}{\mathrm{ST}}                 
\providecommand{\csfe}{\mathsf{e}}                 
\providecommand{\cTor}{\mathbb{T}}                 
\providecommand{\cWeyl}{\mathfrak{W}}              
\providecommand{\cfq}{\mathfrak{q}}                
\providecommand{\cGamR}{\Gamma_{\RR}}
\providecommand{\cscl}{\nu_{\mathrm{sc}}}          
\providecommand{\cHpole}{\hyperref[c:Hpole]{\textup{(H-pole)}}}
\providecommand{\cHsum}{\hyperref[c:Hsum]{\textup{(H-sum)}}}
\providecommand{\cHcomp}{\hyperref[c:Hcomp]{\textup{(H-comp)}}}
\providecommand{\cHrec}{\hyperref[c:Hrec]{\textup{(H-rec)}}}
\providecommand{\cHcompl}{\hyperref[c:Hcompl]{\textup{(H-compl)}}}
\providecommand{\cglnurl}{https://github.com/constantterm/gln/blob/2e2c0bfdd88e}

\part*{Part II. Conditional consequences}\label{c:part}

The inputs from Part~I needed below are independent of the external reciprocity theorem for Galois representations. Part~II is of a different
nature and is kept separate for that reason: \emph{no statement of Part~II is a theorem without
hypotheses}. Each result below is an implication, and the hypotheses on which it
rests are named in its statement. There are five of them,
\[
 \cHpole,\qquad \cHsum,\qquad \cHcomp,\qquad \cHrec,\qquad \cHcompl ,
\]
formulated in \cref{c:sec-hyp} in classical terms. They are classical renderings of
statements whose formal versions, together with formal proofs, are announced in the
Lean repository
\extlink{https://github.com/constantterm/gln/tree/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474}{\texttt{constantterm/gln}, commit \texttt{2e2c0bfdd88e}}.
Nothing in Part~I uses Part~II.

\section{Status, inputs from Part~I and notation}\label{c:sec-status}

This section fixes what is assumed, what is taken from Part~I, and the notation.
It contains no new mathematics. Its purpose is that every later statement can be
read with a precise list of its inputs at hand.

\subsection{What has and what has not been verified}\label{c:ss-status}

We first say plainly where the conditional statements come from and what was checked.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{The repository.} The five hypotheses are classical interpretations of statements in the pinned
 repository. The accompanying \file{sources.csv} identifies 21 source ranges in eleven
 files. These hashes still agree at revision
 \extlink{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{9924a353b78b}.
 The new file \file{extra.csv} locates the weight-one and curvature
 statements used for comparison in \cref{ss:bridge}. This is a
 source comparison only. We did not build the full library or certify the translation of
 formal conventions on Frobenius, purity, conductors and local factors.
\item \emph{Public verification.} The
 \extlink{https://math.mit.edu/~drew/gln/}{MIT log} at 16:41 UTC on 1 January 2027
 recorded six checks passed, including a comparator run with a changed
 kernel allocator setting, and two without verdict due to export size.
 The comparison to the mathematical assertions here is separate from kernel checking.
\item \emph{What is proved here.} What we prove, with complete arguments, are the
 implications
 \[
   \text{(hypotheses)}\ \Longrightarrow\ \text{(statements on $G_\ell$, on prime averages and on discrepancies)} .
 \]
 Remarks identify the steps that need stronger inputs than customary formulations provide.
\item \emph{What would change if a hypothesis failed.} Each result quotes the hypotheses it uses,
 and \cref{c:tab-use} lists them. If one of the hypotheses turned out to be false, or
 not to be what the repository proves, exactly the results quoting it would lose their
 support, and nothing else.
\end{enumerate}

\subsection{Inputs from Part~I}\label{c:ss-inputs}

The conditional arguments use the following facts, all established in Part~I for
the rational fibre $\lift$ fixed there. We list them once, with the labels
\textup{(I1)}--\textup{(I7)} used throughout Part~II.
Here $W_\ell$ is the rank-ten representation of $\GQ$ of weight three, $U_\ell=H^1_{\et}(E_{\Qbar},\Ql)(-1)$
is the rank-two representation attached to the elliptic curve $E$, the symbol $F_p$ denotes a
\emph{geometric} Frobenius element at $p$, and $\chi_\ell$ is the $\ell$-adic cyclotomic
character, so that $\chi_\ell^{-1}(F_p)=p$.

\begin{enumerate}[label=\textup{(I\arabic*)},ref=\textup{(I\arabic*)},leftmargin=11mm]
\item\label{c:I1} \emph{Good primes, integrality, purity.} There is a finite set $S_0$ of primes
 such that for every prime $p\notin S_0$ and every prime $\ell\ne p$ the representations
 $W_\ell$ and $U_\ell$ are unramified at $p$ and
 \begin{align*}
  \det(T-F_p\mid W_\ell)&=P_p(T)=\prod_{i=1}^{10}(T-\alpha_{p,i})\in\ZZ[T],\\
  \det(T-F_p\mid U_\ell)&=T^2-u_1(p)\,T+p^3\in\ZZ[T],
 \end{align*}
 with $P_p$ and $u_1(p)$ independent of $\ell$. All roots of both polynomials have complex
 absolute value $p^{3/2}$, and $u_1(p)=p\,a_p(E)$ with $a_p(E)=p+1-\#E(\FF_p)$.
\item\label{c:I2} \emph{Pairing.} There is a perfect alternating $\GQ$-equivariant pairing
 $W_\ell\times W_\ell\to\Ql(-3)$. Hence $\GQ$ acts on $W_\ell$ through $\GSp(W_\ell)$ with
 multiplier $\mu=\chi_\ell^{-3}$, the element $F_p$ has multiplier $p^3$, and the roots
 can be numbered so that $\alpha_{p,i}\,\alpha_{p,i+5}=p^3$ for $1\le i\le5$. Moreover
 $\det U_\ell=\Ql(-3)$.
\item\label{c:I3} \emph{Structure at every $\ell$.} The representation $W_\ell$ is semisimple.
 Over $\Qlbar$ there is an orthogonal decomposition
 \[
   W_\ell\otimes\Qlbar=D_1\oplus\dots\oplus D_{h_\ell},\qquad \dim D_i=2g_i,\qquad g_1+\dots+g_{h_\ell}=5,
 \]
 into absolutely irreducible subrepresentations, and the Zariski closure $G_\ell$ of the
 image of $\GQ$ is
 \[
   G_\ell=\Bigl\{(B_i)_i\in\prod_{i=1}^{h_\ell}\GSp(D_i)\ \Bigm|\ \mu(B_1)=\dots=\mu(B_{h_\ell})\Bigr\}.
 \]
 The integer $h_\ell$ is the \emph{number of symplectic blocks}. In particular $G_\ell$
 is connected, and $h_\ell=1$ if and only if $G_\ell=\GSp_{10}$.
\item\label{c:I4} \emph{The prime $3$.} One has $h_3=1$, that is $G_3=\GSp_{10}$, and the
 Zariski closure of the image of $\GQ$ in $\GL(W_3)\times\GL(U_3)$ is
 \[
   \mathbf G=\GSp_{10}\times_{\Gm}\GL_2=\{(A,B)\in\GSp_{10}\times\GL_2\mid \mu(A)=\det B\}.
 \]
 More generally, for every prime $\ell$ with $h_\ell=1$ the Zariski closure of the image of
 $\GQ$ in $\GL(W_\ell)\times\GL(U_\ell)$ is $\mathbf G$.
\item\label{c:I5} \emph{The primes $\ell\ge5$.} One has $h_\ell\le2$, and if $h_\ell=2$ then
 $\{\dim D_1,\dim D_2\}=\{4,6\}$. (For $\ell=2$ and the fibre $\lift$ one has $h_2=1$.)
\item\label{c:I6} \emph{Two local facts.} $w_1(11)=-148$ and $w_1(13)=-14$, where
 $w_1(p)=\tr(F_p\mid W_\ell)$. Since $11\nmid148$ and $13\nmid14$, each of $P_{11}$,
 $P_{13}$ has a root which is a $p$-adic unit; since $P_p(0)=p^{15}$, each also has
 a root which is not a $p$-adic unit.
\item\label{c:I7} \emph{Hodge--Tate weights.} The representation $W_\ell$ is de~Rham at $\ell$,
 with Hodge--Tate weights $0,1,1,1,1,2,2,2,2,3$, and $U_\ell$ is de~Rham at $\ell$, with
 weights $1,2$. Both are crystalline at $\ell$ when $\ell\notin S_0$.
\end{enumerate}

In Part~I these facts are established as follows: \ref{c:I1} and \ref{c:I2} are \ref{P1}, \ref{P2},
\ref{F1} and \ref{F4} of \cref{ss:setting}; \ref{c:I3} is \cref{thm:A}(1),(2); \ref{c:I4} is \cref{thm:B}(1),(4);
\ref{c:I5} is \cref{thm:A}(3) and \cref{thm:B}(1); \ref{c:I6} is read off from \cref{tab:frob}; and \ref{c:I7}
is \ref{P3} together with the Hodge--Tate weights $0,1$ of the first cohomology of an elliptic curve.

\subsection{Notation}\label{c:ss-notation}

The following conventions apply throughout Part~II. In particular
the untwisted rational kernel $K_\ell$ below differs from the
twisted integral kernel $\mathcal K_\ell$ of Part~I. For odd $\ell$
they satisfy $\mathcal K_\ell\otimes\Ql=K_\ell(3)$.

\begin{notation}\label{c:notation}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $p$ is always a prime of reduction and $\ell$ a coefficient prime. $S$ denotes a
 finite set of primes containing $S_0$ (and containing $\ell$ whenever $\ell$-adic
 representations are involved); a prime $p\notin S$ is called \emph{good}.
 We write $\pi_S(X)=\#\{p\le X:\ p\notin S\}$ and $\Li(X)=\int_2^X dt/\log t$.
\item For $r\ge1$ and $p$ good, $w_r(p)=\tr(F_p^r\mid W_\ell)=\sum_i\alpha_{p,i}^r$ and
 $u_r(p)=\tr(F_p^r\mid U_\ell)$. The normalized traces are
 \[
   x_p=\frac{w_1(p)}{p^{3/2}}\in[-10,10],\qquad y_p=\frac{u_1(p)}{p^{3/2}}=\frac{a_p(E)}{\sqrt p}\in[-2,2].
 \]
\item $K_\ell=\ker\bigl(\bigwedge^2W_\ell\to\Ql(-3)\bigr)$ is the rank-$44$ kernel of the
 contraction with the pairing of \ref{c:I2}, and
 \[
   t_{44}(p)=\tr(F_p\mid K_\ell)=\tfrac12\bigl(w_1(p)^2-w_2(p)\bigr)-p^3 .
 \]
\item $\cST=\mathrm{USp}(10)\times\mathrm{SU}(2)$ is the compact group whose conjugacy classes
 receive the normalized Frobenius classes; $H(f)=\int_{\cST}f(g)\,dg$ is the integral of a
 class function for the Haar probability measure. Elements of $\cST$ are written $g=(A,B)$.
\item For a function $f$ and a positive function $g$, the notations $f\ll g$ and $f=O(g)$
 mean $|f|\le c\,g$ with a constant $c$; subscripts indicate the parameters on which
 $c$ may depend. No numerical value of any implied constant is claimed anywhere.
\end{enumerate}
\end{notation}

\section{The five hypotheses}\label{c:sec-hyp}

This section states the hypotheses. Each one is given a precise classical
formulation, followed by a paragraph headed \emph{Source} which names the repository
statement it translates, and by remarks on its strength. We repeat that the translations have
not been certified (\cref{c:ss-status}). The reader interested only in the logical
structure can read the statements and \cref{c:tab-use} and skip the remarks.

\subsection{Admissible representations and partial \texorpdfstring{$L$}{L}-functions}\label{c:ss-adm}

The first two hypotheses concern $\ell$-adic representations with good Frobenius
polynomials. We isolate the class of representations to which they are applied.

\begin{definition}\label{c:def-adm}
Let $\ell$ be a prime, let $S$ be a finite set of primes with $\ell\in S$, and let $w\ge0$ be
an integer. A continuous representation of $\GQ$ on a finite-dimensional $\Qlbar$-vector
space $V$ is \emph{admissible of weight $w$ outside $S$} if
\begin{enumerate}[label=\textup{(\roman*)}]
\item $V$ is unramified at every prime $p\notin S$;
\item there is a number field $M\subset\Qlbar$ such that for every $p\notin S$ the polynomial
 $\det(T-F_p\mid V)$ has coefficients in the ring of integers of $M$;
\item for every $p\notin S$, every root of $\det(T-F_p\mid V)$ has absolute value $p^{w/2}$
 under every embedding of the algebraic closure of $M$ into $\CC$.
\end{enumerate}
It is \emph{$\ZZ$-admissible} if one can take $M=\QQ$, that is if
$\det(T-F_p\mid V)\in\ZZ[T]$ for all $p\notin S$.
\end{definition}

\begin{definition}\label{c:def-LS}
Let $V$ be admissible of weight $w$ outside $S$ and let $\iota\colon\Qlbar\to\CC$ be a
field isomorphism.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The \emph{normalized partial $L$-function} of $V$ is
\[
  L^S(s,V,\iota)=\prod_{p\notin S}\det\bigl(1-p^{-s-w/2}\,\iota(F_p)\bigm| V\bigr)^{-1},\qquad \Re s>1 .
\]
The normalized roots $\iota(\alpha)p^{-w/2}$ have absolute value $1$, so the product
converges absolutely for $\Re s>1$ and $|\log L^S(s,V,\iota)|\le\dim V\cdot\log\zeta(\Re s)$.
If $V$ is $\ZZ$-admissible the function does not depend on $\iota$ and is written $L^S(s,V)$.
\item The \emph{Tate multiplicity} $m(V)$ is the multiplicity of the character
$\chi_\ell^{-w/2}$ among the Jordan--H\"older factors of $V$ if $w$ is even, and $m(V)=0$
if $w$ is odd.
\end{enumerate}
\end{definition}

The character $\chi_\ell^{-w/2}$ is the one on which $F_p$ acts by $p^{w/2}$; it contributes
the factor $\prod_{p\notin S}(1-p^{-s})^{-1}$ to the normalized product, hence a simple pole
at $s=1$. By \ref{c:I1}, every representation obtained from $W_\ell$ and $U_\ell$ by tensor
products and by exterior and symmetric powers, and every subquotient of these cut out by the
pairings, is $\ZZ$-admissible: its Frobenius polynomials are determined by $P_p$, $u_1(p)$ and
$p$, they have integer coefficients, and they do not depend on $\ell$.

\subsection{The order of pole}\label{c:ss-Hpole}

The first hypothesis says that the pole of the normalized partial $L$-function at
$s=1$ counts Tate classes. It comes in three strengths; each result says which clause it uses.

\begin{hypothesis}[H-pole: order of pole]\label{c:Hpole}
Let $V$ be admissible of weight $w$ outside $S$, let $\iota\colon\Qlbar\to\CC$ be a field
isomorphism, and put $m=m(V)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L^S(s,V,\iota)$ extends to a meromorphic function on a neighbourhood of $s=1$,
 and its order at $s=1$ is $-m$.
\item $(s-1)^{m}L^S(s,V,\iota)$ extends to a holomorphic function without zeros on an open
 set containing the closed half-plane $\Re s\ge1$.
\item $(s-1)^{m}L^S(s,V,\iota)$ extends to a holomorphic function on the half-plane $\Re s>0$,
 all of whose zeros lie on the line $\Re s=\tfrac12$.
\end{enumerate}
\end{hypothesis}

Clause (c) implies (b), and (b) implies (a). When a result quotes
``\cHpole\textup{(a)} for $V$'' it means clause (a) for that particular representation $V$
only, and similarly for the other clauses.

\smallskip\noindent\emph{Source.} The statement
\extlink{\cglnurl/Reciprocity/FontaineMazur/OrderOfPoleStatement.lean\#L7-L33}{\file{RiemannHypothesisWithOrderOfPole}}
of the repository, in the file \file{OrderOfPoleStatement.lean} of the directory
\file{Reciprocity/FontaineMazur}, lines 7--33, with implementation in
\extlink{\cglnurl/Reciprocity/FontaineMazur/Character/Main.lean\#L43-L48}{\file{Character/Main.lean}},
lines 43--48.
At the pinned commit the formal statement takes geometric Frobenius elements,
integral coefficients, purity under every embedding and a finite exceptional set, and
asserts that the regularized product $(s-1)^mL^S(s,V)$ is holomorphic for $\Re s>0$
with zeros confined to $\Re s=\tfrac12$, where $m$ counts the Tate composition factors.
This matches clause (c) for the intended application. In particular the formal
statement takes the inverse of the arithmetic Frobenius lift in the characteristic
polynomial. In rank $44$ the intended data are $F=E=\QQ$, $w=6$, $r=44$,
$k=3$, the polynomial of \eqref{c:eq-P44} and a common excluded set containing
both coefficient primes and $S_0$. The minimal successive submodule condition
counts copies of $\chi_\ell^{-3}$ on a composition series. Since the regularised
function cannot vanish at $1$, this would fix the pole order exactly. Only
clause (a) is needed for this comparison. No formal instantiation or certification
of the proof is asserted.

\begin{remark}[Strength]\label{c:rem-Hpole}
For the trivial representation ($w=0$, $m=1$, $L^S(s,V)=\zeta(s)\prod_{p\in S}(1-p^{-s})$)
clause (a) is the simple pole of $\zeta$, clause (b) is the non-vanishing of $\zeta$ on
$\Re s=1$, which is equivalent to the prime number theorem, and clause (c) is the
Riemann Hypothesis. For representations coming from geometry, clause (a) is the
statement relating the order of the pole to the number of Tate classes considered
in \cite{Tate65}. We do not prove it for the representations used below.
No growth condition in vertical strips is part of \cHpole; for this reason
\cHpole\ alone gives prime number theorems without a rate (\cref{c:ss-qual}), and the rates
of \cref{c:ss-sqrt,c:sec-U} use \cHsum\ or \cHcompl\ instead.
\end{remark}

\subsection{Prime sums with a square-root remainder}\label{c:ss-Hsum}

The second hypothesis is a prime number theorem with remainder for the traces of
one fixed representation. The constant in the remainder is allowed to depend on the
representation.

\begin{hypothesis}[H-sum: prime sums]\label{c:Hsum}
Let $V$ be $\ZZ$-admissible of weight $w$ outside $S$. Then there is a constant $c(V,S)$ such
that for all $X\ge2$
\[
  \Bigl|\ \sum_{\substack{p\le X\\ p\notin S}}\tr(F_p\mid V)\,\log p\ -\ m(V)\,\frac{X^{w/2+1}}{w/2+1}\ \Bigr|
  \ \le\ c(V,S)\,X^{w/2+1/2}\log^2X .
\]
\end{hypothesis}

\smallskip\noindent\emph{Source.} The statement
\extlink{\cglnurl/Results/Clauses/IntegralRepresentations/IntermediateStatements.lean\#L315-L321}{\file{AdicPrimeSum}}
of the repository (file \file{IntermediateStatements.lean}, lines 315--321, in the directory
\file{Results/Clauses/}\allowbreak\file{IntegralRepresentations}; the Frobenius convention is fixed
at line 200), with the proof
\extlink{\cglnurl/Results/Clauses/IntegralRepresentations/RationalPrimeSum.lean\#L35-L52}{\file{adicRepresentationSum_holds}}
in the file \file{RationalPrimeSum.lean}, lines 35--52. According to the notes taken on the pinned commit, the formal
statement is phrased with \emph{arithmetic} Frobenius elements, with integral traces
bounded by $\dim V\cdot p^{\theta}$ for a non-negative ``trace exponent'' $\theta$ which is not
required to be minimal, and with main term the multiplicity of $\chi_\ell^{\lfloor\theta\rfloor}$.
Our formulation is obtained by applying it to the dual $V^\vee$, for which
$\tr(\Frob_p^{\mathrm{arith}}\mid V^\vee)=\tr(F_p\mid V)$, with $\theta=w/2$; for odd $w$
the Tate multiplicity vanishes for reasons of weight, which is why no integral part
appears in \cref{c:Hsum}.

For precision, the source uses a $\Ql$-model. For coefficients
in $\Qlbar$ choose a finite extension $L/\Ql$ over which the matrices
are defined. Such an $L$ exists because there are countably many
finite subextensions by Krasner's lemma. The closed inverse images
of their matrix groups cover the profinite domain. By Baire one is
open and has finite index. Adjoin the entries for finitely many
coset representatives. Restrict scalars of the dual from $L$ to
$\Ql$. After extending back to $\Qlbar$ this is a sum over all
embeddings of $L$. The stipulated integer traces and the multiplicity
of a fixed cyclotomic character are both multiplied by $[L:\Ql]$,
since this character is defined over $\Ql$. The dimension bound
scales by the same factor. Divide the resulting estimate by the
degree and absorb any finite initial range into the constant.
The source comparison is an interpretation of the external statement,
not a verification of the formal proof.

\begin{remark}[Strength]\label{c:rem-Hsum}
For the trivial representation \cHsum\ reads
$\sum_{p\le X,\,p\notin S}\log p=X+O(\sqrt X\log^2X)$, which is equivalent to the Riemann
Hypothesis. For the permutation representation on the cosets of an open subgroup it is
equivalent to the Riemann Hypothesis for the Dedekind zeta function of the
corresponding number field. Thus \cHsum\ is at least as strong as these classical
conjectures.
\end{remark}

\subsection{One companion}\label{c:ss-Hcomp}

The third hypothesis is used only to exclude the decomposition $4+6$ left open by
\ref{c:I5}. It asks for a $3$-adic companion of a hypothetical summand of rank four,
and of nothing else.

\begin{hypothesis}[H-comp: a $3$-adic companion in rank four]\label{c:Hcomp}
Let $\ell\ge5$ be a prime and suppose that $W_\ell\otimes\Qlbar$ contains a $\GQ$-stable
subspace $D$ of dimension $4$. Then there exist a finite set of primes
$S'\supseteq S_0\cup\{3,\ell\}$, field isomorphisms $\iota_\ell\colon\Qlbar\to\CC$ and
$\iota_3\colon\overline{\QQ}_3\to\CC$, and a continuous representation
\[
  \sigma\colon\GQ\longrightarrow\GL_4(\overline{\QQ}_3),
\]
unramified outside $S'$, such that for every prime $p\notin S'$
\[
  \iota_3\bigl(\det(T-\sigma(F_p))\bigr)=\iota_\ell\bigl(\det(T-F_p\mid D)\bigr)\quad\text{in }\CC[T].
\]
\end{hypothesis}

\smallskip\noindent\emph{Source.} Either of two repository statements gives \cHcomp.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For the target $3$ use
 \extlink{\cglnurl/Challenge.lean\#L31666-L31678}{\file{Purity.IsPureSystem.companions}}
 (\file{Challenge.lean}, lines 31666--31678). Its input \file{PureSystems} (lines 31722--31723) is part of
 \file{Purity.Result} (lines 31748--31749 and 37643--37645) and requires the geometric
 comparison of lines 23677--23681 and the purity condition of lines 24164--24167;
 companions are taken with respect to geometric Frobenius (lines 23683--23685).
 The local data required by line 31749 are supplied by the existence
 clause of \file{LocalCorrespondence.LLC} at lines 8289 and 37621.
\item \extlink{\cglnurl/Challenge.lean\#L22460-L22477}{\file{IsobaricReciprocityFor}}
 (\file{Challenge.lean}, lines 22460--22477): its field \file{automorphic} at $\ell$ and its
 fields \file{rank} and \file{galois} at $3$, the two matchings being cofinite
 conditions on geometric Frobenius (lines 19499--19502).
\end{enumerate}
Neither the proofs nor the translation were verified here.

\begin{remark}[When \cHcomp\ is a theorem]\label{c:rem-Hcomp}
By \ref{c:I7} and the pairing, a summand $D$ of dimension four has Hodge--Tate weights
$\{0,1,2,3\}$ or $\{1,1,2,2\}$. In the first case $D$ is regular, symplectic with the
odd multiplier $\chi_\ell^{-3}$, and crystalline with weights in $[0,\ell-2]$ when $\ell\notin S_0$.
If moreover $\ell\ge11$ and the residual representation $\overline D$ is irreducible on
$G_{\QQ(\zeta_\ell)}$, then \cite[Theorem~C]{BLGGT14}, together with the criterion for potential
diagonalizability in the Fontaine--Laffaille range given there, shows that $D$ is part
of a weakly compatible system; its $3$-adic member is the required $\sigma$. Thus
\cHcomp\ is a hypothesis only for the irregular weights $\{1,1,2,2\}$, for summands $D$
whose reduction is reducible on $G_{\QQ(\zeta_\ell)}$, and for the finitely many primes $\ell\in S_0\cup\{5,7\}$. This is the
obstruction isolated in Part~I.
\end{remark}

\subsection{Reciprocity}\label{c:ss-Hrec}

The fourth hypothesis is the reciprocity conjecture for irreducible geometric
representations. It is used only for the list of conditional automorphic matches in
\cref{c:ss-autom}; no result on monodromy or on prime averages depends on it.

\begin{hypothesis}[H-rec: reciprocity]\label{c:Hrec}
Let $V$ be an irreducible continuous representation of $\GQ$ on a $\Qlbar$-vector space of
dimension $n$, admissible of some weight $w$ outside $S$ and de~Rham at $\ell$, and let
$\iota\colon\Qlbar\to\CC$ be a field isomorphism. Then there exist a finite set of primes
$S'\supseteq S$ and a cuspidal automorphic representation $\Pi=\bigotimes_v\Pi_v$ of
$\GL_n(\mathbb A_{\QQ})$ with unitary central character, unramified outside $S'$, such that
\[
   L^{S'}(s,V,\iota)=\prod_{p\notin S'}L(s,\Pi_p)\qquad(\Re s>1),
\]
where $L(s,\Pi_p)$ is the standard local $L$-factor of the unramified representation $\Pi_p$.
\end{hypothesis}

\smallskip\noindent\emph{Source.}
\extlink{\cglnurl/Challenge.lean\#L22460-L22477}{\file{IsobaricReciprocityFor}}
(\file{Challenge.lean}, lines 22460--22477, a conjunct of the target at lines 37672--37675), implemented in
\extlink{\cglnurl/Results/Clauses/AutomorphicForms/IsobaricReciprocity/Main.lean\#L13-L19}{\file{IsobaricReciprocity/Main.lean}, lines 13--19}.
According to the notes taken on the pinned commit its inputs are continuity, finite ramification, the de~Rham
condition (lines 19484--19488) and semisimplicity over the algebraic closure, and its fields
\file{automorphic}, \file{rank} and \file{compatible} give the matching, the rank, and the
equivalence between irreducibility and cuspidality of a single constituent.
Neither the proof nor this translation was verified here.

\begin{remark}\label{c:rem-Hrec}
\cHrec\ is the conjunction of the conjecture of Fontaine and Mazur with Langlands
reciprocity; see \cite{FontaineMazur95} and \cite[\S3]{Taylor04}. If $\Pi$ is as in
\cHrec\ and $n\ge2$, then $\prod_{p\notin S'}L(s,\Pi_p)$ is holomorphic and without zeros on
$\Re s\ge1$, by the theorem of \cite{JacquetShalika76} and the standard analytic properties
of principal $L$-functions; hence \cHrec\ for an irreducible $V$ of dimension at least two
implies \cHpole\textup{(b)} for $V$, with $m(V)=0$. We do not use this implication: the
results below quote \cHpole\ directly.
\end{remark}

\subsection{Completed \texorpdfstring{$L$}{L}-functions for a family of test representations}\label{c:ss-Hcompl}

The fifth hypothesis is the only one in which the constants are uniform in the
representation. It is the hypothesis behind the uniform estimate \textup{(U)} of
\cref{c:sec-U} and behind the discrepancy bounds of \cref{c:sec-disc}. It is formulated for
representations of the compact group $\cST$; the dictionary with Galois representations
is given first.

\begin{definition}\label{c:def-test}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a good prime $p$ let $g_p=(A_p,B_p)$ be the conjugacy class of $\cST$ determined by
 \[
  \det(T-A_p)=p^{-15}P_p\bigl(p^{3/2}T\bigr),\qquad \det(T-B_p)=T^2-y_pT+1 .
 \]
 (It exists and is unique: see \cref{c:lem-class}.)
\item A \emph{test representation} is a nonzero finite-dimensional continuous complex representation
 $\tau$ of $\cST$. Its \emph{dimension} is $d=\dim\tau$, its \emph{character} is
 $f_\tau=\tr\tau$, its \emph{Haar mean} is $m=H(f_\tau)=\dim\tau^{\cST}$, and its \emph{degree}
 $n$ is the largest value of $\lambda_1+\dots+\lambda_5+b$ over the highest weights
 $(\lambda,b)$ of its irreducible constituents (\cref{c:ss-chars}).
\item The \emph{good part of the $L$-function} of $\tau$ is
 \[
   L^S(s,\tau)=\prod_{p\notin S}\det\bigl(1-p^{-s}\tau(g_p)\bigr)^{-1},\qquad\Re s>1 .
 \]
\end{enumerate}
\end{definition}

For example, the character of the exterior monomial $\tau=\bigotimes_{j\le5}(\bigwedge^j\mathrm{std}_{10})^{\otimes n_j}\otimes\mathrm{std}_2^{\otimes n_6}$
is $f_\tau=\csfe_1^{n_1}\cdots\csfe_5^{n_5}\,y^{n_6}$ in the notation of \cref{c:ss-classfn}, its degree
is $n=\sum_{j\le5}jn_j+n_6$, and $L^S(s,\tau)$ is the normalized partial $L$-function
$L^S(s,V)$ of the Galois representation
$V=\bigotimes_j(\bigwedge^jW_\ell)^{\otimes n_j}\otimes U_\ell^{\otimes n_6}$ of weight $3n$.
Throughout, $\cGamR(s)=\pi^{-s/2}\Gamma(s/2)$.

\begin{hypothesis}[H-compl: completed $L$-functions]\label{c:Hcompl}
Let $\mathfrak F$ be a set of test representations and let $c_0\ge1$ be a real number.
For every $\tau\in\mathfrak F$, of dimension $d$, degree $n$ and Haar mean $m$, there exist
\begin{itemize}
\item for each $p\in S$ complex numbers $\alpha_{p,1}(\tau),\dots,\alpha_{p,d_p}(\tau)$ with $d_p\le d$ and
 $|\alpha_{p,i}(\tau)|\le1$,
\item real numbers $\kappa_1,\dots,\kappa_d\in[0,\tfrac32n+1]$,
\item a real number $Q\ge1$ with $\log Q\le c_0\,d$, and a complex number $\varepsilon$ with $|\varepsilon|=1$,
\end{itemize}
such that, with
\[
  L(s,\tau)=\prod_{p\in S}\ \prod_{i=1}^{d_p}\bigl(1-\alpha_{p,i}(\tau)p^{-s}\bigr)^{-1}\cdot L^S(s,\tau),
\]
the function
\[
  \Xi(s,\tau)=\bigl[s(s-1)\bigr]^{m}\,Q^{s/2}\,\prod_{j=1}^{d}\cGamR(s+\kappa_j)\ L(s,\tau)
\]
extends to an entire function of order at most one, satisfies the functional equation
\[
  \Xi(s,\tau)=\varepsilon\,\overline{\Xi(1-\bar s,\tau)}\qquad(s\in\CC),
\]
and has all its zeros on the line $\Re s=\tfrac12$.
\end{hypothesis}

``Order at most one'' means that for every $\eta>0$ one has
$|\Xi(s,\tau)|\ll_{\eta,\tau}\exp(|s|^{1+\eta})$. The constant $c_0$ is the same for all members of
the family; this uniformity is the point of the hypothesis. We say that
\emph{\cHcompl\ holds for $\mathfrak F$ with constant $c_0$}.

\smallskip\noindent\emph{Source.} For representations cut out by projectors, the completed data are those of
\file{Challenge.lean}, lines 9833--9836, 19554--19584 and 24397--24413 (completion, Hodge
factors, functional equation, zeros, growth, pole and conductor; the strip growth is at
lines 5967 and 24398--24399, the Artin conductor at lines 19616--19623). The projector route
itself is at lines 23992--24021, 24423 and 24440--24444, with the assembly in
\extlink{\cglnurl/Results/Clauses/Motives/Projectors/Assembly.lean\#L22-L49}{\file{Projectors/Assembly.lean}}
(lines 22--49, 68--88 and 134--153). \cHcompl\ is the classical statement that these data
would yield \emph{if} they are interpreted as the classical completed $L$-function, with its
local factors at the bad primes, of the motive attached to $\tau$. Neither the proofs nor
this interpretation was verified here. \cHcompl\ is therefore the hypothesis furthest from
what has been checked.

\begin{remark}[The shape of \cHcompl]\label{c:rem-Hcompl}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Comparison with the standard conjecture.} For a motive of weight $3n$ whose Hodge numbers
 are supported in $[0,3n]$ the archimedean factor is a product of $d$ factors
 $\cGamR(s+\kappa_j)$ with shifts in $[0,\tfrac32n+1]$, after splitting each complex gamma
 factor into two real ones; this is the range imposed above. Up to this normalization,
 \cHcompl\ for a single $\tau$ has the same general shape as \cite[Conjecture~1.1]{BucurKedlaya16}.
\item \emph{The conductor bound is natural.} Let $b_p\ge0$ bound the largest break of the upper
 ramification filtration at $p\in S$ in the action on $W_{\ell}\oplus U_{\ell}$ for some
 $\ell\ne p$. Every representation built from $W_\ell$ and $U_\ell$ by tensor operations, and every
 subquotient of such, is trivial on the ramification groups above $b_p$, so its Artin
 conductor exponent at $p$ is at most $d(1+b_p)$: the tame part is at most $d$ and the Swan
 part at most $d\,b_p$. Hence $\log Q\le c_0d$ with $c_0=\sum_{p\in S}(1+b_p)\log p$ is what
 the classical conductor satisfies.
\item \emph{The trivial representation.} For $\tau$ trivial ($d=1$, $n=0$, $m=1$) the hypothesis is
 the Riemann Hypothesis, with $Q=1$, $\kappa_1=0$ and local factors $(1-p^{-s})^{-1}$.
\item \emph{The elliptic factor alone.} For the family $\{\Sym^k\mathrm{std}_2\}_{k\ge0}$ the
 analytic continuation and the functional equation are no longer conjectural: for $k\ge1$ the
 functions $L(s,\Sym^kE)$ are $L$-functions of cuspidal automorphic representations of
 $\GL_{k+1}(\mathbb A_\QQ)$ by \cite{NewtonThorne21a,NewtonThorne21b}, and their conductors
 satisfy $\log Q\le(k+1)\log N_E$ by \cite[Appendix~A]{HIJT22}, where $N_E$ is the conductor
 of $E$. For this family the content of \cHcompl\ is thus the Generalized Riemann
 Hypothesis for the symmetric power $L$-functions of $E$, which is the hypothesis of
 \cite{Murty85,RouseThorner17} and of \cite[Theorem~1.3]{Thorner21}.
\end{enumerate}
\end{remark}

\subsection{Which result uses which hypothesis}\label{c:ss-table}

\Cref{c:tab-use} is the dependency table of Part~II. For each result it lists the conclusion,
the hypotheses quoted in its statement, and, in the column ``Part~I'', the inputs
\textup{(I1)}--\textup{(I7)} of \cref{c:ss-inputs} on which its proof relies.

\begin{table}[ht]
\centering
\caption{Hypotheses used by the results of Part~II.}\label{c:tab-use}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{27mm}>{\raggedright\arraybackslash}p{47mm}>{\raggedright\arraybackslash}p{49mm}>{\raggedright\arraybackslash}p{17mm}@{}}
\toprule
Result & Conclusion & Hypotheses & Part~I\\
\midrule
\cref{c:thm-pole} & $h_\ell=1$ for the given $\ell$ & \cHpole(a) for $K_\ell$ and $K_3$ & I1--I4\\
\cref{c:thm-trace} & $h_\ell=1$ for the given $\ell$ & \cHsum\ for $K_\ell$ and $K_3$ & I1--I4\\
\cref{c:thm-comp} & $h_\ell=1$ for the given $\ell\ge5$ & \cHcomp\ at $\ell$ & I1--I5\\
\cref{c:thm-fourth} & $G_\ell=\GSp_{10}$, without semisimplicity input & \cHpole(a) or \cHsum\ for $W_\ell^{\otimes4}$ and $W_3^{\otimes4}$ & I1, I2, I4, I6\\
\cref{c:prop-autom} & cuspidal matches in ranks $10$ to $165$ & \cHrec\ at $3$ & I1, I4, I7\\
\cref{c:thm-qual} & equidistribution, no rate & \cHpole(b) for the $V_f$ & I1, I4\\
\cref{c:prop-twist} & the same in Chebotarev classes & \cHpole(b) for the $V_f\otimes V_\psi$ & I1, I4\\
\cref{c:thm-sqrt} & remainder $\sqrt X\log X$ for a fixed polynomial & \cHsum\ for the $V_f$ & I1, I4\\
\cref{c:prop-perm} & the same in rational classes & \cHsum\ for $V_f\otimes\QQ_3[\Delta/\Delta_1]$ & I1, I4\\
\cref{c:prop-nf} & the same over number fields & \cHsum\ for $V_f\otimes\QQ_3[\Delta/\Delta_1]$ & I1, I4\\
\cref{c:thm-U} & uniform estimate \eqref{c:eq-U} & \cHcompl\ for the family & I1\\
\cref{c:prop-irr} & from monomials to irreducible characters & \cHcompl\ for monomials, \cHpole(c), additivity & I1, I4\\
\cref{c:thm-rect} & rectangles, exponent $1/30$ & \cHcompl\ for all irreducible representations & I1\\
\cref{c:thm-window} & elliptic windows, $X^{-1/4}\log X$ & \cHcompl\ for the $\Theta_\lambda\otimes\Sym^k$ & I1\\
\cref{c:cor-LT} & $\#\{p\le X: a_p(E)=t\}\ll X^{3/4}$ & \cHcompl\ for the $\Sym^k$ & I1\\
\cref{c:cor-LTW} & $\#\{p\le X: w_1(p)=t\}\ll X^{59/60}$ & \cHcompl\ for all irreducible representations & I1\\
\bottomrule
\end{tabular}
\end{table}

\section{Monodromy at every coefficient prime}\label{c:sec-mono}

Part~I determines $G_\ell$ for $\ell=3$ and, for the fibre $\lift$, for $\ell=2$; for a set of
primes of density one it proves $h_\ell=1$; and for every $\ell\ge5$ it leaves exactly one
alternative, the decomposition $4+6$ of \ref{c:I5}. This section gives four conditional
routes to $h_\ell=1$ at a given prime $\ell$. They are ordered by the size of the analytic
input: a pole or a prime sum for one system of rank $44$ (\cref{c:ss-pole,c:ss-trace}), one
companion of rank four (\cref{c:ss-comp}), and a test on the fourth tensor power which uses
none of the semisimplicity results of Part~I (\cref{c:ss-fourth}). The section ends with
the list of conditional automorphic matches (\cref{c:ss-autom}).

\subsection{Tate multiplicities of the tensor square}\label{c:ss-mult}

The first two routes rest on one piece of linear algebra: the number of symplectic
blocks $h_\ell$ can be read off from a Tate multiplicity. We prove this first.
Write $\mu$ also for the one-dimensional representation $\Qlbar(-3)$, on which $\GQ$ acts by
$\chi_\ell^{-3}$; it is the Tate character of weight $6$ of \cref{c:def-LS}.

\begin{lemma}\label{c:lem-mult}
Let $\ell$ be a prime. With the Tate multiplicity $m(\cdot)$ of \cref{c:def-LS} in weight $6$,
\[
  m(W_\ell\otimes W_\ell)=h_\ell,\qquad m\bigl(\textstyle\bigwedge^2W_\ell\bigr)=h_\ell,\qquad m(K_\ell)=h_\ell-1 .
\]
\end{lemma}

\begin{proof}
We work over $\Qlbar$ and write $W=W_\ell\otimes\Qlbar$, $G=G_\ell$.

\emph{Step 1: multiplicities are dimensions of invariants.} By \ref{c:I3} the group $G$ is
reductive, so every algebraic representation $V$ of $G$ is semisimple, and its restriction
to $\GQ$ is semisimple with the same invariants because the image of $\GQ$ is Zariski dense
in $G$. Hence for such $V$
\begin{equation}\label{c:eq-mult-inv}
  m(V)=\dim\Hom_{G}(\mu,V).
\end{equation}

\emph{Step 2: the tensor square.} The pairing of \ref{c:I2} gives an isomorphism
$W^\vee\simeq W\otimes\mu^{-1}$ of representations of $G$. Therefore
\[
  \Hom_G(\mu,W\otimes W)=\bigl(W\otimes W\otimes\mu^{-1}\bigr)^G\simeq\bigl(W\otimes W^\vee\bigr)^G=\End_G(W).
\]
By \ref{c:I3}, $W=D_1\oplus\dots\oplus D_{h_\ell}$ with $D_i$ irreducible. For $i\ne j$ the
representations $D_i$ and $D_j$ are not isomorphic: by the description of $G$ in \ref{c:I3}
there is an element of $G$ acting as the identity on $D_i$ and as a non-scalar element of
$\Sp(D_j)$ on $D_j$. By Schur's lemma
\[
  \End_G(W)=\bigoplus_{i=1}^{h_\ell}\Qlbar\cdot\id_{D_i},\qquad\text{so}\qquad m(W\otimes W)=h_\ell
\]
by \eqref{c:eq-mult-inv}.

\emph{Step 3: the invariants are alternating.} Let $\omega$ be the pairing and let
$e_1,\dots,e_{g_i},f_1,\dots,f_{g_i}$ be a basis of $D_i$ with $\omega(e_a,f_b)=\delta_{ab}$ and
$\omega(e_a,e_b)=\omega(f_a,f_b)=0$. Put
\[
  \omega_i^{\sharp}=\sum_{a=1}^{g_i}e_a\wedge f_a\ \in\ \textstyle\bigwedge^2D_i\subset\bigwedge^2W\subset W\otimes W .
\]
This bivector is the inverse of the form $\omega|_{D_i}$, so for $A\in\GSp(D_i)$ one has
$(A\otimes A)\,\omega_i^\sharp=\mu(A)\,\omega_i^\sharp$. Hence
$\omega_1^\sharp,\dots,\omega_{h_\ell}^\sharp$ are $h_\ell$ linearly independent vectors of
$W\otimes W$ on which $G$ acts by $\mu$. By Step~2 they span $\Hom_G(\mu,W\otimes W)$.
All of them lie in $\bigwedge^2W$, so
\[
  m\bigl(\textstyle\bigwedge^2W\bigr)=h_\ell,\qquad m(\Sym^2W)=0 .
\]

\emph{Step 4: the contraction kernel.} The contraction
$c\colon\bigwedge^2W\to\mu$, $v\wedge v'\mapsto\omega(v,v')$, is $G$-equivariant, and
$c(\omega_i^\sharp)=\sum_a\omega(e_a,f_a)=g_i\neq0$. So $c$ is surjective, $K_\ell\otimes\Qlbar=\ker c$ has dimension
$\binom{10}2-1=44$, and by semisimplicity $\bigwedge^2W\simeq\ker c\oplus\mu$. Taking
multiplicities gives $m(K_\ell)=h_\ell-1$.
\end{proof}

\subsection{The pole test in rank \texorpdfstring{$44$}{44}}\label{c:ss-pole}

The first route compares the order of the pole of one Euler product, computed in two
ways. The Euler product is built from the polynomials $P_p$ alone, so it does not know the
coefficient prime; its pole, read through \cHpole\ at $\ell$ and at $3$, does.

\begin{theorem}[conditional on \cHpole\textup{(a)}]\label{c:thm-pole}
Let $\ell$ be a prime and let $S\supseteq S_0\cup\{3,\ell\}$ be finite. Assume
\cHpole\textup{(a)} for the two representations $K_\ell$ and $K_3$, which are
$\ZZ$-admissible of weight $6$ outside $S$. Then
\[
  h_\ell=1,\qquad\text{that is}\qquad G_\ell=\GSp_{10},
\]
and the Zariski closure of the image of $\GQ$ in $\GL(W_\ell)\times\GL(U_\ell)$ is
$\GSp_{10}\times_{\Gm}\GL_2$.
\end{theorem}

\begin{proof}
\emph{Step 1: the Frobenius polynomials of $K_\lambda$.} Let $\lambda\in\{\ell,3\}$ and $p\notin S$.
The eigenvalues of $F_p$ on $\bigwedge^2W_\lambda$ are the products $\alpha_{p,i}\alpha_{p,j}$,
$i<j$, and $F_p$ acts on $\QQ_\lambda(-3)$ by $p^3$. The exact sequence
$0\to K_\lambda\to\bigwedge^2W_\lambda\to\QQ_\lambda(-3)\to0$ gives
\begin{equation}\label{c:eq-P44}
  \det(T-F_p\mid K_\lambda)=\frac{\prod_{1\le i<j\le10}(T-\alpha_{p,i}\alpha_{p,j})}{T-p^3}=:P^{(44)}_p(T).
\end{equation}
The numerator is a monic polynomial whose coefficients are symmetric polynomials with
integer coefficients in the roots of $P_p\in\ZZ[T]$, hence it lies in $\ZZ[T]$; monic division by $T-p^3$ gives an integral quotient. So
$P^{(44)}_p\in\ZZ[T]$, it does not depend on $\lambda$, and its roots have absolute value
$p^3$. Thus $K_\ell$ and $K_3$ are $\ZZ$-admissible of weight $6$ outside $S$, and
\begin{equation}\label{c:eq-sameL}
  L^S(s,K_\ell)=\prod_{p\notin S}\ \prod_{\beta:\ P^{(44)}_p(\beta)=0}\bigl(1-\beta p^{-3-s}\bigr)^{-1}=L^S(s,K_3)\qquad(\Re s>1).
\end{equation}

\emph{Step 2: equality of the orders.} By \cHpole\textup{(a)} there is an open disc $\mathbb D$
centred at $s=1$ on which both functions in \eqref{c:eq-sameL} have meromorphic
continuations, of orders $-m(K_\ell)$ and $-m(K_3)$ at $s=1$. The two continuations agree on
the non-empty open set $\mathbb D\cap\{\Re s>1\}$, hence on $\mathbb D$. Therefore
\[
  m(K_\ell)=m(K_3).
\]

\emph{Step 3: conclusion.} By \cref{c:lem-mult} and \ref{c:I4},
\[
  h_\ell-1=m(K_\ell)=m(K_3)=h_3-1=0 .
\]
So $h_\ell=1$, and $G_\ell=\GSp_{10}$ by \ref{c:I3}. The statement on the joint closure is
the last sentence of \ref{c:I4}.
\end{proof}

\begin{remark}\label{c:rem-pole}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The same proof works with $W_\lambda\otimes W_\lambda$ (rank $100$) or
 $\bigwedge^2W_\lambda$ (rank $45$) in place of $K_\lambda$; by \cref{c:lem-mult} the orders
 are then $h_\ell$ and $h_3=1$. The kernel $K_\lambda$ is the system of smallest rank for which
 the comparison is possible.
\item Only the order of the pole at the single point $s=1$ enters. No information on zeros,
 and no analytic continuation beyond a neighbourhood of $s=1$, is used.
\item The argument needs \cHpole\textup{(a)} at \emph{both} coefficient primes. The vanishing of
 the pole of $L^S(s,K_3)$, even if it were known unconditionally, says nothing about $h_\ell$
 unless the pole is also identified with $m(K_\ell)$ on the $\ell$-adic side.
\end{enumerate}
\end{remark}

\subsection{The trace test in rank \texorpdfstring{$44$}{44}}\label{c:ss-trace}

The second route replaces the pole by the leading term of a sum over primes. It uses
\cHsum\ instead of \cHpole. By Newton's identity, the trace of $F_p$ on $\bigwedge^2W_\ell$ is
the second elementary symmetric function $\tfrac12(w_1(p)^2-w_2(p))$ of the roots, so the
trace on $K_\ell$ is the integer
\begin{equation}\label{c:eq-t44}
  t_{44}(p)=\tfrac12\bigl(w_1(p)^2-w_2(p)\bigr)-p^3,\qquad |t_{44}(p)|\le44\,p^3 ,
\end{equation}
the bound holding because $t_{44}(p)$ is a sum of $44$ complex numbers of absolute value $p^3$.

\begin{theorem}[conditional on \cHsum]\label{c:thm-trace}
Let $\ell$ be a prime and let $S\supseteq S_0\cup\{3,\ell\}$ be finite. Assume \cHsum\ for
the two representations $K_\ell$ and $K_3$. Then $h_\ell=1$, and
\begin{equation}\label{c:eq-t44sum}
  \sum_{\substack{p\le X\\ p\notin S}}t_{44}(p)\,\log p=O_{\ell,S}\bigl(X^{7/2}\log^2X\bigr)\qquad(X\ge2).
\end{equation}
The conclusion $h_\ell=1$ already follows if, for $\lambda\in\{\ell,3\}$, the sum on the left
of \eqref{c:eq-t44sum} is $m(K_\lambda)\,X^4/4+o(X^4)$.
\end{theorem}

\begin{proof}
By Step~1 of the proof of \cref{c:thm-pole}, $K_\ell$ and $K_3$ are $\ZZ$-admissible of weight
$w=6$ outside $S$, with the same traces $\tr(F_p\mid K_\lambda)=t_{44}(p)$. \cHsum, applied
to each of them with $w/2+1=4$, gives for $\lambda\in\{\ell,3\}$
\[
  \sum_{\substack{p\le X\\ p\notin S}}t_{44}(p)\,\log p=m(K_\lambda)\,\frac{X^4}{4}+O_{\lambda,S}\bigl(X^{7/2}\log^2X\bigr).
\]
The left-hand side is the same for both values of $\lambda$. Subtracting,
\[
  \bigl(m(K_\ell)-m(K_3)\bigr)\frac{X^4}{4}=O_{\ell,S}\bigl(X^{7/2}\log^2X\bigr)\qquad(X\to\infty),
\]
which forces $m(K_\ell)=m(K_3)$; a remainder $o(X^4)$ would suffice for this step. By
\cref{c:lem-mult} and \ref{c:I4}, $h_\ell-1=h_3-1=0$. Inserting $m(K_\ell)=0$ gives
\eqref{c:eq-t44sum}.
\end{proof}

By \eqref{c:eq-t44} and the prime number theorem the trivial bound for the sum in
\eqref{c:eq-t44sum} is $O(X^4)$; the theorem says that the hypothesis forces a
cancellation by a factor $X^{1/2}/\log^2X$, and, given the asymptotic with leading
coefficient $m(K_\ell)/4$ and error $o(X^4)$, the absence of a
term of order $X^4$ is equivalent to $h_\ell=1$.

\begin{computation}[The traces $t_{44}(p)$ for $11\le p\le31$]\label{c:comp-t44}
\Cref{c:tab-t44} lists the integers $w_1(p)$, $w_2(p)$ and $t_{44}(p)$ computed from the
Frobenius polynomials of Part~I, and the ratio $|t_{44}(p)|/(44p^3)\le1$ of \eqref{c:eq-t44}.
The script \file{moments.py} recomputes them from the file \file{frobenius_A_star.json} of Part~I and checks
\eqref{c:eq-t44}. For these seven primes
$\sum_p t_{44}(p)\log p\approx1.59\cdot10^5$, while at $X=31$ one has $X^4/4\approx2.31\cdot10^5$
and $X^{7/2}\log^2X\approx1.96\cdot10^6$.
\begin{table}[ht]
\centering
\caption{The rank-$44$ traces of \cref{c:comp-t44}.}\label{c:tab-t44}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $w_1(p)$ & $w_2(p)$ & $t_{44}(p)$ & $|t_{44}(p)|/(44p^3)$\\
\midrule
$11$ & $-148$ & $-1966$ & $10604$ & $0.181$\\
$13$ & $-14$ & $3810$ & $-4004$ & $0.041$\\
$17$ & $-2$ & $-2614$ & $-3604$ & $0.017$\\
$19$ & $96$ & $-19246$ & $7372$ & $0.024$\\
$23$ & $-168$ & $-9542$ & $6716$ & $0.013$\\
$29$ & $-150$ & $-88222$ & $30972$ & $0.029$\\
$31$ & $232$ & $-9974$ & $2108$ & $0.002$\\
\bottomrule
\end{tabular}
\end{table}
The table is a consistency check of the formula and of the bound \eqref{c:eq-t44}, and
nothing more: in this range the admissible remainder in \eqref{c:eq-t44sum} exceeds the
would-be main term $X^4/4$ by a factor of about $8$, so the data can neither support nor
contradict $h_\ell=1$.
\end{computation}

\subsection{Excluding the decomposition \texorpdfstring{$4+6$}{4+6} with one companion}\label{c:ss-comp}

The third route does not use analytic properties of $L$-functions at all. It rests on
the following unconditional statement, which is the mechanism by which Part~I excludes
plane summands: a proper summand of $W_\ell$ cannot have a $3$-adic companion, because
$G_3$ is too large. We give the proof in full, since the conditional theorem below is
an immediate consequence.

\begin{proposition}[no companion at $3$ for a proper summand]\label{c:prop-nocomp}
Let $\ell$ be a prime and let $D\subset W_\ell\otimes\Qlbar$ be a $\GQ$-stable subspace of dimension
$d$ with $1\le d\le9$. There do not exist a finite set of primes $S'\supseteq S_0\cup\{3,\ell\}$,
field isomorphisms $\iota_\ell\colon\Qlbar\to\CC$, $\iota_3\colon\overline\QQ_3\to\CC$ and a continuous
representation $\sigma\colon\GQ\to\GL_d(\overline\QQ_3)$ unramified outside $S'$ such that
\begin{equation}\label{c:eq-match}
  \iota_3\bigl(\det(T-\sigma(F_p))\bigr)=\iota_\ell\bigl(\det(T-F_p\mid D)\bigr)\qquad\text{for all }p\notin S'.
\end{equation}
\end{proposition}

\begin{proof}
Suppose that $S',\iota_\ell,\iota_3,\sigma$ exist. Write $c_A(T)=\det(T-A)$ for a square matrix
$A$, let $\rho\colon\GQ\to\GSp_{10}(\overline\QQ_3)$ be the representation on
$W_3\otimes\overline\QQ_3$, and let $\mathbf G_{W,\sigma}\subset\GSp_{10}\times\GL_d$ be the
Zariski closure of the image of $(\rho,\sigma)$.

\emph{Step 1: divisibility at Frobenius elements.} Let $p\notin S'$. Since $D$ is a
subrepresentation, $\det(T-F_p\mid D)$ divides $P_p(T)$ in $\Qlbar[T]$. Apply $\iota_\ell$; as
$P_p\in\ZZ[T]$ is fixed by $\iota_\ell$, the polynomial $\iota_\ell\det(T-F_p\mid D)$ divides $P_p$
in $\CC[T]$. By \eqref{c:eq-match} this polynomial is $\iota_3c_{\sigma(F_p)}$. Applying
$\iota_3^{-1}$, which also fixes $P_p$, and using $P_p=c_{\rho(F_p)}$ from \ref{c:I1}, we get
\begin{equation}\label{c:eq-div}
  c_{\sigma(F_p)}(T)\ \text{ divides }\ c_{\rho(F_p)}(T)\quad\text{in }\overline\QQ_3[T]\qquad(p\notin S').
\end{equation}

\emph{Step 2: divisibility on the Zariski closure.} For a pair $(A,B)$ of matrices of sizes
$10$ and $d$, let $r_{A,B}(T)$ be the remainder of the division of the monic polynomial
$c_A$ by the monic polynomial $c_B$. Its coefficients are polynomials with integer
coefficients in the entries of $A$ and $B$, and
\[
  \mathcal Z=\{(A,B)\in\GSp_{10}\times\GL_d\ \mid\ r_{A,B}=0\}=\{(A,B)\mid c_B\text{ divides }c_A\}
\]
is Zariski closed. The map $\gamma\mapsto r_{\rho(\gamma),\sigma(\gamma)}$ is continuous on $\GQ$
for the $3$-adic topology of $\overline\QQ_3$ and factors through the Galois group of the
maximal extension of $\QQ$ unramified outside $S'$. By \eqref{c:eq-div} it vanishes on all
Frobenius elements $F_p$, $p\notin S'$, and on their conjugates, which are dense in that
group by Chebotarev's theorem. So it vanishes identically, the image of $(\rho,\sigma)$
lies in $\mathcal Z$, and since $\mathcal Z$ is closed
\begin{equation}\label{c:eq-inZ}
   \mathbf G_{W,\sigma}\subseteq\mathcal Z .
\end{equation}

\emph{Step 3: the closure contains $\Sp_{10}\times\{1\}$.} Let
$\mathfrak h\subseteq\gsp_{10}\oplus\gl_d$ be the Lie algebra of $\mathbf G_{W,\sigma}$, and let
$\mathrm{pr}_1,\mathrm{pr}_2$ be the two projections. The image of $\mathbf G_{W,\sigma}$ in
$\GSp_{10}$ is a closed subgroup containing $\rho(\GQ)$, hence equal to $\GSp_{10}$ by
\ref{c:I4}; in characteristic zero this gives $\mathrm{pr}_1(\mathfrak h)=\gsp_{10}$. Put
\[
  \mathfrak k=\ker(\mathrm{pr}_2|_{\mathfrak h})=\mathfrak h\cap(\gsp_{10}\oplus0),\qquad
  \mathfrak a=\mathrm{pr}_1(\mathfrak k)\subseteq\gsp_{10} .
\]
Since $\mathfrak k$ is an ideal of $\mathfrak h$, the space $\mathfrak a$ is an ideal of
$\mathrm{pr}_1(\mathfrak h)=\gsp_{10}=\spl_{10}\oplus\mathfrak z$, where $\mathfrak z$ denotes the
scalars. As $\spl_{10}$ is simple, $[\mathfrak a,\spl_{10}]$ is either $\spl_{10}$ or $0$; thus
\[
  \text{either}\quad\spl_{10}\subseteq\mathfrak a\qquad\text{or}\qquad\mathfrak a\subseteq\mathfrak z .
\]
Suppose $\mathfrak a\subseteq\mathfrak z$. Then $\mathrm{pr}_1$ induces a surjection
\[
  \mathrm{pr}_2(\mathfrak h)\ \simeq\ \mathfrak h/\mathfrak k\ \longrightarrow\ \gsp_{10}/\mathfrak a\ \longrightarrow\ \gsp_{10}/\mathfrak z\ \simeq\ \spl_{10} ,
\]
so the Lie subalgebra $\mathfrak m=\mathrm{pr}_2(\mathfrak h)$ of $\gl_d$ surjects onto $\spl_{10}$.
Write $\mathfrak m=\mathfrak s\ltimes\mathfrak r$ with $\mathfrak r$ the radical and $\mathfrak s$ a
Levi subalgebra. The image of $\mathfrak r$ is a solvable ideal of $\spl_{10}$, hence zero, so
$\mathfrak s$ surjects onto $\spl_{10}$, and one of the simple ideals of the semisimple algebra
$\mathfrak s$ maps isomorphically onto $\spl_{10}$. This gives an injective homomorphism
$\spl_{10}\to\gl_d$, that is a faithful representation of $\spl_{10}$ of dimension $d\le9$. By
complete reducibility it has a non-trivial irreducible constituent, of dimension at most $9$.
But every non-trivial irreducible representation of $\spl_{10}$ has dimension at least $10$: by
Weyl's dimension formula the dimension increases strictly when a fundamental weight is added
to the highest weight, so the minimum is attained at a fundamental weight, and the
fundamental representations have dimensions $10,44,110,165,132$ (\cref{c:comp-haar}).
This contradiction shows $\spl_{10}\subseteq\mathfrak a$, that is
$\spl_{10}\oplus0\subseteq\mathfrak h$. A connected algebraic subgroup in characteristic zero
is determined by its Lie algebra, so
\begin{equation}\label{c:eq-Sp}
  \Sp_{10}\times\{1\}\ \subseteq\ \mathbf G_{W,\sigma} .
\end{equation}

\emph{Step 4: contradiction.} Choose $A\in\Sp_{10}(\overline\QQ_3)$ without the eigenvalue
$1$, for instance $A=-1$. By \eqref{c:eq-Sp} and \eqref{c:eq-inZ} the pair $(A,1)$ lies in
$\mathcal Z$, that is $c_1(T)=(T-1)^d$ divides $c_A(T)$. Since $d\ge1$ this gives $c_A(1)=0$,
contrary to the choice of $A$.
\end{proof}

\begin{theorem}[conditional on \cHcomp]\label{c:thm-comp}
Let $\ell\ge5$ be a prime and assume \cHcomp\ at $\ell$. Then $h_\ell=1$, that is
$G_\ell=\GSp_{10}$, and the joint Zariski closure on $W_\ell\oplus U_\ell$ is
$\GSp_{10}\times_{\Gm}\GL_2$.
\end{theorem}

\begin{proof}
Suppose $h_\ell\ne1$. By \ref{c:I5}, $W_\ell\otimes\Qlbar=D_1\oplus D_2$ with $\dim D_1=4$. The
hypothesis \cHcomp, applied to $D=D_1$, provides $S',\iota_\ell,\iota_3$ and $\sigma$ satisfying
\eqref{c:eq-match} with $d=4$. This contradicts \cref{c:prop-nocomp}. So $h_\ell=1$, and the rest
follows from \ref{c:I3} and \ref{c:I4}.
\end{proof}

\begin{remark}[Scope and economy]\label{c:rem-comp}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The theorem concerns $\ell\ge5$, where \ref{c:I5} is available. For $\ell=3$ there is
 nothing to prove, and $\ell=2$ is treated in Part~I for the fibre $\lift$.
\item Only the hypothetical summand of rank four needs a companion. Nothing is assumed
 about the complementary summand of rank six, about the analytic continuation of any
 $L$-function, or about the bad primes.
\item The proof of \cref{c:prop-nocomp} uses the matching \eqref{c:eq-match} only through
 the divisibility \eqref{c:eq-div}. In particular no common number field of definition for
 the Frobenius polynomials of $D$ is needed, and $\sigma$ need not be semisimple or
 defined over a finite extension of $\QQ_3$.
\item By \cref{c:rem-Hcomp}, \cHcomp\ is a theorem in an explicit range. In that range
 \cref{c:thm-comp} is unconditional and is part of Part~I.
\end{enumerate}
\end{remark}

\subsection{The fourth tensor power: a test without semisimplicity}\label{c:ss-fourth}

The three routes above start from the structure theorem \ref{c:I3}. The last route is
logically independent of it: a single Tate multiplicity, that of the rank-$10^4$
representation $W_\ell^{\otimes4}$ of weight $12$, determines $G_\ell$ directly. It uses
only compatibility, the pairing, the group at $3$ and the two local facts \ref{c:I6}.

\begin{lemma}\label{c:lem-three}
In weight $12$ one has $m(W_3^{\otimes4})=3$.
\end{lemma}

\begin{proof}
Write $W=W_3\otimes\overline\QQ_3$, $G=G_3=\GSp_{10}$ (\ref{c:I4}) and $\mu=\overline\QQ_3(-3)$. The
representation $W^{\otimes4}$ of the reductive group $G$ is semisimple, so
$m(W^{\otimes4})=\dim\Hom_G(\mu^2,W^{\otimes4})$ as in \eqref{c:eq-mult-inv}. Using
$W^\vee\simeq W\otimes\mu^{-1}$ twice,
\begin{equation}\label{c:eq-End2}
  \Hom_G(\mu^2,W^{\otimes4})=\bigl(W^{\otimes2}\otimes(W\otimes\mu^{-1})^{\otimes2}\bigr)^G\simeq\bigl(W^{\otimes2}\otimes(W^{\otimes2})^\vee\bigr)^G=\End_G(W^{\otimes2}).
\end{equation}
Now $W^{\otimes2}=\Sym^2W\oplus K\oplus\mu$ with $K=\ker(\bigwedge^2W\to\mu)$, of dimensions
$55$, $44$ and $1$. Let $e_1,\dots,e_5,f_1,\dots,f_5$ be a symplectic basis of $W$, so that the
diagonal torus of $\Sp_{10}$ acts on $e_i$ by the weight $\varepsilon_i$ and on $f_i$ by
$-\varepsilon_i$. The vector $e_1\otimes e_1$ is a highest weight vector of weight
$2\varepsilon_1$ in $\Sym^2W$, and $e_1\wedge e_2$ is a highest weight vector of weight
$\varepsilon_1+\varepsilon_2$ in $K$ (it is killed by the contraction because
$\omega(e_1,e_2)=0$). By Weyl's dimension formula the irreducible representations of
$\Sp_{10}$ with these highest weights have dimensions $55$ and $44$ (\cref{c:comp-haar}).
Hence $\Sym^2W$ and $K$ are irreducible. The three summands have different dimensions, so
they are pairwise non-isomorphic, and $\dim\End_G(W^{\otimes2})=3$ by Schur's lemma.
\end{proof}

\begin{theorem}[conditional on \cHpole\textup{(a)} or on \cHsum]\label{c:thm-fourth}
Let $\ell$ be a prime and let $S\supseteq S_0\cup\{3,\ell\}$ be finite. Assume either
\cHpole\textup{(a)} for the two representations $W_\ell^{\otimes4}$ and $W_3^{\otimes4}$, or \cHsum\
for these two representations; both are $\ZZ$-admissible of weight $12$ outside $S$. Then
$W_\ell$ is absolutely irreducible and
\[
  G_\ell=\GSp_{10}.
\]
The proof uses \ref{c:I1}, \ref{c:I2}, \ref{c:I4} and \ref{c:I6}, and neither \ref{c:I3} nor \ref{c:I5}.
\end{theorem}

\begin{proof}
\emph{Step 0: the multiplicity is $3$.} For $p\notin S$ the eigenvalues of $F_p$ on
$W_\lambda^{\otimes4}$, $\lambda\in\{\ell,3\}$, are the $10^4$ products
$\alpha_{p,i}\alpha_{p,j}\alpha_{p,k}\alpha_{p,l}$, of absolute value $p^{6}$. Their elementary
symmetric functions are integers independent of $\lambda$, so both representations are
$\ZZ$-admissible of weight $12$, with the same Frobenius polynomials. Exactly as in the proofs of
\cref{c:thm-pole} (under \cHpole\textup{(a)}) and \cref{c:thm-trace} (under \cHsum, with main term
$m\,X^7/7$ and remainder $O(X^{13/2}\log^2X)$), this gives
$m(W_\ell^{\otimes4})=m(W_3^{\otimes4})$. By \cref{c:lem-three},
\begin{equation}\label{c:eq-m3}
  m(W_\ell^{\otimes4})=3 .
\end{equation}

\emph{Step 1: passage to the semisimplification.} Let $W=W_\ell\otimes\Qlbar$, let $Z=W^{\mathrm{ss}}$
be its semisimplification as a representation of $\GQ$, and let $\mu=\Qlbar(-3)$. The pairing gives
$W^\vee\simeq W\otimes\mu^{-1}$, and semisimplification commutes with duals and twists, so
\begin{equation}\label{c:eq-Zdual}
   Z^\vee\simeq Z\otimes\mu^{-1}.
\end{equation}
Tensor products of semisimple representations over a field of characteristic zero are
semisimple; hence $Z^{\otimes2}$ and $Z^{\otimes4}$ are semisimple. The representations $W^{\otimes4}$ and
$Z^{\otimes4}$ have the same character, so by the theorem of Brauer and Nesbitt they have the
same Jordan--H\"older factors. With \eqref{c:eq-m3},
\[
  \dim\Hom_{\GQ}(\mu^2,Z^{\otimes4})=m(W_\ell^{\otimes4})=3 .
\]
The computation \eqref{c:eq-End2}, which uses only \eqref{c:eq-Zdual}, gives
$\Hom_{\GQ}(\mu^2,Z^{\otimes4})\simeq\End_{\GQ}(Z^{\otimes2})$. Therefore
\begin{equation}\label{c:eq-EndZ2}
  \dim\End_{\GQ}(Z^{\otimes2})=3 .
\end{equation}

\emph{Step 2: $W$ is irreducible.} The map
$\End_{\GQ}(Z)\otimes\End_{\GQ}(Z)\to\End_{\GQ}(Z\otimes Z)$, $\phi\otimes\phi'\mapsto\phi\otimes\phi'$, is the
restriction of the isomorphism $\End(Z)\otimes\End(Z)\simeq\End(Z\otimes Z)$, hence injective. With
\eqref{c:eq-EndZ2},
\[
  1\ \le\ \bigl(\dim\End_{\GQ}(Z)\bigr)^2\ \le\ \dim\End_{\GQ}(Z^{\otimes2})=3 ,
\]
so $\dim\End_{\GQ}(Z)=1$. A semisimple representation whose endomorphism algebra is the
field of scalars is simple. Thus $Z$ is simple of dimension $10=\dim W$, and so $W=Z$ is
simple: $W_\ell$ is absolutely irreducible.

\emph{Step 3: $\Sym^2W$ and $K$ are irreducible.} Now $W$ is semisimple, and
$W^{\otimes2}=\Sym^2W\oplus(K_\ell\otimes\Qlbar)\oplus\mu\,\omega^\sharp$, where $\omega^\sharp$ is the
bivector inverse to the pairing, as in the proof of \cref{c:lem-mult}. For a direct sum of
three non-zero representations $X_1\oplus X_2\oplus X_3$ one has
$\dim\End_{\GQ}(X_1\oplus X_2\oplus X_3)\ge\sum_i\dim\End_{\GQ}(X_i)\ge3$, with equality only if every
$\End_{\GQ}(X_i)$ is the field of scalars. By \eqref{c:eq-EndZ2} equality holds, and since the
$X_i$ are semisimple they are simple. In particular $\Sym^2W$ is an irreducible
representation of $\GQ$.

\emph{Step 4: the projective image is infinite.} Let $p=13$ if $\ell\ne13$ and $p=11$ if $\ell=13$.
By \ref{c:I6}, $P_p$ has a root $\alpha$ which is a $p$-adic unit and a root $\alpha'$ which is not;
here an embedding $\Qbar\to\overline\QQ_p$ is fixed. If the image of $\GQ$ in $\mathrm{PGL}(W)$ were
finite, some power $F_p^N$, $N\ge1$, would act on $W$ as a scalar, so $\alpha^N=\alpha'^N$. This is
impossible because $\alpha^N$ is a $p$-adic unit and $\alpha'^N$ is not.

\emph{Step 5: the Lie algebra.} Let $G\subseteq\GSp(W)$ be the Zariski closure of the image of
$\GQ$ and $\mathfrak g\subseteq\gsp(W)=\spl(W)\oplus\Qlbar\cdot1$ its Lie algebra. The projection
\[
  \mathrm{pr}\colon\gsp(W)\to\spl(W),\qquad X\mapsto X-\tfrac1{10}\tr(X)\cdot1,
\]
commutes with the adjoint action of $\GSp(W)$, so $\mathfrak p=\mathrm{pr}(\mathfrak g)$ is a
$G$-stable subspace of $\spl(W)$. If $\mathfrak p=0$, then $\mathfrak g$ consists of scalars, the
identity component of $G$ consists of scalars, and the image of $G$ in $\mathrm{PGL}(W)$ is
finite, contrary to Step~4. So $\mathfrak p\ne0$. The map
$X\mapsto\bigl((v,v')\mapsto\omega(Xv,v')\bigr)$ identifies $\spl(W)$ with the symmetric bilinear
forms on $W$, and under it the adjoint action of $g\in\GSp(W)$ becomes
$\mu(g)$ times the natural action; hence
\[
  \spl(W)\ \simeq\ \Sym^2(W^\vee)\otimes\mu\ \simeq\ \Sym^2W\otimes\mu^{-1}
\]
as representations of $G$, which is irreducible by Step~3. Therefore $\mathfrak p=\spl(W)$.
For $Y_1,Y_2\in\spl(W)$ choose $X_1,X_2\in\mathfrak g$ with $\mathrm{pr}(X_i)=Y_i$. Since the
$X_i$ differ from the $Y_i$ by scalars,
\[
  [Y_1,Y_2]=[X_1,X_2]\in\mathfrak g .
\]
As $\spl(W)$ is simple, $[\spl(W),\spl(W)]=\spl(W)$, and we conclude $\spl(W)\subseteq\mathfrak g$,
that is $\Sp(W)\subseteq G$.

\emph{Step 6: the multiplier.} The multiplier of the action of $\GQ$ is $\chi_\ell^{-3}$, which
has infinite image. So $\mu(G)$ is an infinite algebraic subgroup of $\Gm$, hence
$\mu(G)=\Gm$. Since $G$ contains $\Sp(W)=\ker\mu$ and maps onto $\Gm$, we get $G=\GSp(W)$.
\end{proof}

\begin{remark}\label{c:rem-fourth}
The chain $1\le(\dim\End Z)^2\le\dim\End(Z^{\otimes2})=3$ is the heart of the proof: the
number $3$ is smaller than $4$, the least value compatible with a decomposable $Z$. The
price for avoiding \ref{c:I3} is the rank of the analytic input, $10^4$ instead of $44$.
\end{remark}

\subsection{Conditional automorphic matches}\label{c:ss-autom}

We record what \cHrec\ gives for the irreducible representations attached to the fibre.
This subsection is independent of the rest of Part~II. For $2\le j\le5$ let
\[
  P^j_3=\ker\Bigl(\textstyle\bigwedge^jW_3\longrightarrow\bigwedge^{j-2}W_3\otimes\QQ_3(-3)\Bigr)
\]
be the kernel of the contraction with the pairing; thus $P^2_3=K_3$.

\begin{proposition}[conditional on \cHrec]\label{c:prop-autom}
The seven $3$-adic representations
\[
  W_3,\qquad W_3\otimes U_3,\qquad K_3,\qquad\Sym^2W_3,\qquad P^3_3,\qquad P^5_3,\qquad P^4_3
\]
are absolutely irreducible, $\ZZ$-admissible and de~Rham at $3$, of dimensions
\[
  10,\qquad 20,\qquad 44,\qquad 55,\qquad 110,\qquad 132,\qquad 165 .
\]
Assume \cHrec\ for them. Then for each of them, of dimension $n$ say, the normalized partial
$L$-function coincides, outside a finite set of primes, with the partial standard
$L$-function of a cuspidal automorphic representation of $\GL_n(\mathbb A_\QQ)$.
\end{proposition}

\begin{proof}
\emph{Irreducibility.} By \ref{c:I4} the image of $\GQ$ is Zariski dense in
$\mathbf G=\GSp_{10}\times_{\Gm}\GL_2\supseteq\Sp_{10}\times\SL_2$, so it suffices to show that the
seven representations are irreducible under $\Sp_{10}\times\SL_2$. For $W_3$ this is clear, for
$W_3\otimes U_3$ it holds because an external tensor product of irreducible representations
is irreducible, and for $\Sym^2W_3$ and $K_3$ it was shown in the proof of
\cref{c:lem-three}. For $P^j_3$ we argue in the same way: by the Lefschetz decomposition of
the exterior algebra of a symplectic space of dimension $10$, the contraction
$\bigwedge^j\to\bigwedge^{j-2}$ is surjective for $j\le5$, so
\[
  \dim P^j_3=\binom{10}{j}-\binom{10}{j-2}=44,\ 110,\ 165,\ 132\qquad(j=2,3,4,5).
\]
The vector $e_1\wedge\dots\wedge e_j$, with $e_1,\dots,e_5$ spanning a Lagrangian subspace, lies
in $P^j_3$ and is a highest weight vector of weight $\varepsilon_1+\dots+\varepsilon_j$. By Weyl's
dimension formula the irreducible representation of $\Sp_{10}$ with this highest weight has
exactly the dimension displayed (\cref{c:comp-haar}), so it is all of $P^j_3$.

\emph{Admissibility and the de~Rham property.} All seven representations are subquotients of
tensor powers of $W_3\oplus U_3$ cut out by the pairings, so they are $\ZZ$-admissible by
\ref{c:I1} (with weights $3,6,6,6,9,15,12$), and de~Rham at $3$ by \ref{c:I7}, the de~Rham
property being stable under tensor products and subquotients.

\emph{Conclusion.} \cHrec\ applies to each of them and gives the assertion.
\end{proof}

\begin{remark}\label{c:rem-autom}
\begin{enumerate}[label=\textup{(\alph*)}]
\item We do not establish these matches here. The Hodge--Tate weights of $W_3$ have
 multiplicities $(1,4,4,1)$ by \ref{c:I7}, so $W_3$ is not regular, and the potential
 automorphy theorems of \cite{BLGGT14} do not apply to it.
\item Since $\mathbf G$ is connected, the seven representations stay irreducible on every
 open subgroup of $\GQ$; the analogue of \cHrec\ over a number field would therefore give
 cuspidal matches over every number field.
\item The matches are not used anywhere else. In particular the monodromy statements of
 this section and the prime averages of the next sections do not depend on \cHrec.
\end{enumerate}
\end{remark}

\section{Prime averages for a fixed test function}\label{c:sec-avg}

From here on the subject changes from the groups $G_\ell$ to the distribution of the
Frobenius classes. Only the prime $\ell=3$ is used, where the joint monodromy group is
known by \ref{c:I4}; accordingly $S$ denotes a finite set of primes containing
$S_0\cup\{3\}$. For a good prime $p$ the normalized Frobenius elements define a conjugacy
class $g_p$ of the compact group $\cST=\mathrm{USp}(10)\times\mathrm{SU}(2)$. This section treats
one test function at a time: \cref{c:ss-qual} gives equidistribution without a rate under
\cHpole\textup{(b)}, and \cref{c:ss-sqrt} gives a remainder $O(\sqrt X\log X)$ under \cHsum, with
refinements to Chebotarev classes and to number fields. In both cases the implied constants
depend on the test function. Uniformity in the test function is the subject of
\cref{c:sec-U}.

\subsection{Frobenius classes and class functions}\label{c:ss-classfn}

We first make precise the class $g_p$ of \cref{c:def-test}, the test functions, and the
Galois representations whose traces they compute.

\begin{lemma}\label{c:lem-class}
For every prime $p\notin S_0$ there is a unique conjugacy class $g_p=(A_p,B_p)$ of $\cST$ with
\[
  \det(T-A_p)=p^{-15}P_p\bigl(p^{3/2}T\bigr),\qquad\det(T-B_p)=T^2-y_pT+1 .
\]
For every integer $r\ge1$,
\begin{equation}\label{c:eq-tracepowers}
  \tr(A_p^r)=\frac{w_r(p)}{p^{3r/2}},\qquad\tr(B_p^r)=\frac{u_r(p)}{p^{3r/2}} ;
\end{equation}
in particular $\tr A_p=x_p$ and $\tr B_p=y_p$.
\end{lemma}

\begin{proof}
Put $z_i=\alpha_{p,i}\,p^{-3/2}$ for $1\le i\le10$, so that $p^{-15}P_p(p^{3/2}T)=\prod_i(T-z_i)$. By
\ref{c:I1}, $|z_i|=1$, and by \ref{c:I2} the numbering can be chosen with $z_{i+5}=z_i^{-1}$ for
$i\le5$. The conjugacy classes of $\mathrm{USp}(10)$ correspond bijectively to the multisets
$\{\zeta_1^{\pm1},\dots,\zeta_5^{\pm1}\}$ of eigenvalues with $|\zeta_i|=1$: every element is
conjugate into the diagonal torus, and two elements of the torus are conjugate exactly when
they differ by a permutation of the $\zeta_i$ and inversions of some of them. The multiset
$\{z_1,\dots,z_{10}\}$ is of this form with $\zeta_i=z_i$, which gives $A_p$ and its uniqueness.
Likewise the roots of $T^2-u_1(p)T+p^3$ divided by $p^{3/2}$ are two complex numbers of absolute
value $1$ with product $1$, which determine a unique conjugacy class $B_p$ of $\mathrm{SU}(2)$,
with characteristic polynomial $T^2-y_pT+1$. The eigenvalues of $A_p^r$ are the $z_i^r$, whence
\eqref{c:eq-tracepowers}.
\end{proof}

\begin{definition}\label{c:def-monomial}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $g=(A,B)\in\cST$ put
 \[
   \csfe_j(g)=\tr\bigl(\textstyle\bigwedge^jA\bigr)\quad(1\le j\le5),\qquad x(g)=\csfe_1(g)=\tr A,\qquad y(g)=\tr B .
 \]
 These are real-valued class functions. A \emph{polynomial class function} is a polynomial
 $P$ in $\csfe_1,\dots,\csfe_5,y$ with complex coefficients.
\item A \emph{monomial} is $f=\csfe_1^{n_1}\csfe_2^{n_2}\csfe_3^{n_3}\csfe_4^{n_4}\csfe_5^{n_5}\,y^{n_6}$ with integers
 $n_1,\dots,n_6\ge0$. Its \emph{degree} and its \emph{dimension} are
 \[
   n(f)=\sum_{j=1}^5j\,n_j+n_6,\qquad d(f)=\prod_{j=1}^5\binom{10}{j}^{n_j}\cdot2^{n_6}.
 \]
\item The Galois representation attached to $f$ is
 \[
   V_f=\bigotimes_{j=1}^5\bigl(\textstyle\bigwedge^jW_3\bigr)^{\otimes n_j}\otimes U_3^{\otimes n_6},\qquad\dim V_f=d(f).
 \]
\end{enumerate}
\end{definition}

The other elementary symmetric functions of $A$ are determined by $\csfe_1,\dots,\csfe_5$, because
the characteristic polynomial of a symplectic matrix is reciprocal:
$\tr\bigwedge^{10-j}A=\tr\bigwedge^jA$. Hence the six functions $\csfe_1,\dots,\csfe_5,y$ determine the
characteristic polynomials of $A$ and $B$, that is, they separate the conjugacy classes of
$\cST$.

\begin{lemma}\label{c:lem-Vf}
Let $f$ be a monomial of degree $n=n(f)$ and dimension $d=d(f)$. Then $V_f$ is $\ZZ$-admissible
of weight $3n$ outside $S$, and for every good prime $p$ and every $r\ge1$
\begin{equation}\label{c:eq-trVf}
  \tr\bigl(F_p^r\bigm| V_f\bigr)=p^{3nr/2}\,f(g_p^r),\qquad|f(g)|\le d\quad(g\in\cST).
\end{equation}
Consequently, for $\Re s>1$,
\begin{equation}\label{c:eq-logder}
  -\frac{(L^S)'}{L^S}(s,V_f)=\sum_{p\notin S}\ \sum_{r\ge1}f(g_p^r)\,\log p\ \,p^{-rs}.
\end{equation}
\end{lemma}

\begin{proof}
The eigenvalues of $F_p^r$ on $\bigwedge^jW_3$ are the products of $j$ of the numbers
$\alpha_{p,i}^r$ with distinct indices, so by \cref{c:lem-class}
\[
  \tr\bigl(F_p^r\bigm|\textstyle\bigwedge^jW_3\bigr)=p^{3jr/2}\,\tr\bigl(\textstyle\bigwedge^jA_p^r\bigr)=p^{3jr/2}\,\csfe_j(g_p^r),\qquad
  \tr(F_p^r\mid U_3)=p^{3r/2}\,y(g_p^r).
\]
Traces are multiplicative in tensor products, which gives the first formula in
\eqref{c:eq-trVf} with the exponent $\tfrac32r(\sum_jjn_j+n_6)=\tfrac32nr$. More precisely, the
eigenvalues of $F_p$ on $V_f$ are the $d$ products of eigenvalues on the factors; they are
algebraic integers of absolute value $p^{3n/2}$ in every complex embedding, and their
elementary symmetric functions are integers by \ref{c:I1}. So $V_f$ is $\ZZ$-admissible of
weight $3n$. The inequality $|f(g)|\le d$ holds because $f(g)$ is the trace of a unitary
matrix of size $d$. Finally, if $\beta_1,\dots,\beta_d$ are the eigenvalues of $F_p$ on $V_f$
divided by $p^{3n/2}$, then
\[
  -\frac{d}{ds}\log\prod_{i=1}^d(1-\beta_ip^{-s})^{-1}=\sum_{r\ge1}\Bigl(\sum_{i=1}^d\beta_i^r\Bigr)\log p\ \,p^{-rs}
\]
and $\sum_i\beta_i^r=p^{-3nr/2}\tr(F_p^r\mid V_f)=f(g_p^r)$; summing over $p\notin S$ gives
\eqref{c:eq-logder}.
\end{proof}

The main term of all prime averages is governed by the next lemma, which identifies
the Tate multiplicity of $V_f$ with a Haar integral.

\begin{lemma}[the Tate term]\label{c:lem-tate}
For every monomial $f$,
\[
   m(V_f)=H(f)=\int_{\cST}f(g)\,dg .
\]
If the degree $n(f)$ is odd, both sides are $0$.
\end{lemma}

\begin{proof}
Let $n=n(f)$, $V=V_f\otimes\overline\QQ_3$, and let $\mathbf G=\GSp_{10}\times_{\Gm}\GL_2$ be the joint
Zariski closure of \ref{c:I4}. Its derived group is $\mathbf G'=\Sp_{10}\times\SL_2$, and
$\mathbf G=\mathbf Z\cdot\mathbf G'$ where $\mathbf Z=\{(z\cdot1_{10},z\cdot1_2)\}\simeq\Gm$; the
common multiplier $\mu$ of $\mathbf G$ restricts to $z\mapsto z^2$ on $\mathbf Z$ and is trivial
on $\mathbf G'$.

\emph{Step 1: the action of the centre.} The element $(z\cdot1_{10},z\cdot1_2)$ acts on
$\bigwedge^jW_3$ by $z^j$ and on $U_3$ by $z$, hence on $V$ by the scalar
\begin{equation}\label{c:eq-central}
   z^{\sum_jjn_j+n_6}=z^{n}.
\end{equation}

\emph{Step 2: odd degree.} If $n$ is odd, the weight $3n$ is odd and $m(V_f)=0$ by definition.
On the other hand $(-1_{10},-1_2)$ belongs to $\cST$ and acts on $V$ by $(-1)^n=-1$ by
\eqref{c:eq-central}, so $V^{\cST}=0$ and $H(f)=\dim V^{\cST}=0$, where we used that the Haar
integral of the character of a representation is the dimension of its invariants.

\emph{Step 3: even degree.} Let $n$ be even. The Tate character of weight $3n$ is
$\chi_3^{-3n/2}=\mu^{n/2}$. As a representation of the reductive group $\mathbf G$, $V$ is
semisimple, and the image of $\GQ$ is Zariski dense in $\mathbf G$; so, as in
\eqref{c:eq-mult-inv},
\[
  m(V_f)=\dim\Hom_{\mathbf G}(\mu^{n/2},V)=\dim\{v\in V\mid gv=\mu(g)^{n/2}v\ \text{for all }g\in\mathbf G\}.
\]
A vector $v$ in this space is fixed by $\mathbf G'$. Conversely let $v\in V^{\mathbf G'}$ and
$g=zg'$ with $z\in\mathbf Z$, $g'\in\mathbf G'$. By \eqref{c:eq-central},
\[
  gv=z^nv=(z^2)^{n/2}v=\mu(g)^{n/2}v .
\]
Hence $m(V_f)=\dim V^{\mathbf G'}$.

\emph{Step 4: compact form.} Transport $V$ to $\CC$ by a field isomorphism
$\overline\QQ_3\to\CC$. The compact group $\cST$ is a maximal compact subgroup of
$\mathbf G'(\CC)=\Sp_{10}(\CC)\times\SL_2(\CC)$ and is Zariski dense in it, so
$V^{\mathbf G'}=V^{\cST}$. The character of $\cST$ on $V$ is $g\mapsto f(g)$, because the trace
of $A\in\mathrm{USp}(10)$ on $\bigwedge^j\CC^{10}$ is $\csfe_j(A)$. Therefore
\[
  m(V_f)=\dim V^{\cST}=\int_{\cST}f(g)\,dg=H(f).\qedhere
\]
\end{proof}

\begin{remark}\label{c:rem-tate}
By the last sentence of \ref{c:I4} the same computation applies at every prime $\ell$ with
$h_\ell=1$. At a prime with $h_\ell=2$ the Tate multiplicities are strictly larger for
suitable $f$ (for instance $m=h_\ell$ instead of $1$ for $f=\csfe_2$, by \cref{c:lem-mult}); this is the
mechanism of the tests of \cref{c:sec-mono}.
\end{remark}

\subsection{Equidistribution without a rate}\label{c:ss-qual}

The first result on prime averages is qualitative. It is the classical deduction of
equidistribution from the behaviour of $L$-functions on the line $\Re s=1$, as in
\cite[Chapter~I, Appendix]{Serre68}, and uses clause (b) of \cHpole\ only. The analytic tool is
the Tauberian theorem of Wiener and Ikehara, see \cite[\S8.3]{MV07}.

\begin{lemma}[Wiener--Ikehara]\label{c:lem-WI}
Let $a(1),a(2),\dots$ be non-negative real numbers such that $\mathcal A(s)=\sum_{k\ge1}a(k)k^{-s}$
converges for $\Re s>1$, and let $c\in\RR$. If $\mathcal A(s)-c/(s-1)$ extends to a continuous
function on the closed half-plane $\Re s\ge1$, then
\[
   \sum_{k\le X}a(k)=c\,X+o(X)\qquad(X\to\infty).
\]
\end{lemma}

\begin{theorem}[conditional on \cHpole\textup{(b)}]\label{c:thm-qual}
Let $f$ be a monomial and assume \cHpole\textup{(b)} for $V_f$. Then, as $X\to\infty$,
\begin{equation}\label{c:eq-qual}
   \sum_{\substack{p\le X\\ p\notin S}}f(g_p)\log p=H(f)\,X+o(X),\qquad
   \frac1{\pi_S(X)}\sum_{\substack{p\le X\\ p\notin S}}f(g_p)\ \longrightarrow\ H(f).
\end{equation}
If \cHpole\textup{(b)} holds for $V_f$ for every monomial $f$, then the classes $g_p$ are
equidistributed in the space of conjugacy classes of $\cST$ with respect to the image of the Haar
measure: for every continuous class function $\phi$ on $\cST$,
\[
   \frac1{\pi_S(X)}\sum_{\substack{p\le X\\ p\notin S}}\phi(g_p)\ \longrightarrow\ \int_{\cST}\phi(g)\,dg .
\]
If it holds for the monomials $x^{n_1}y^{n_6}$ only, then the pairs $(x_p,y_p)$ are equidistributed in
$[-10,10]\times[-2,2]$ with respect to the image of the Haar measure under $(x,y)$.
\end{theorem}

\begin{proof}
Let $n=n(f)$, $d=d(f)$ and $m=m(V_f)$; by \cref{c:lem-tate}, $m=H(f)$.

\emph{Step 1: a Dirichlet series with non-negative coefficients.} For a prime power $p^r$,
$r\ge1$, put
\[
   a(p^r)=\begin{cases}\bigl(d+f(g_p^r)\bigr)\log p,&p\notin S,\\ d\,\log p,&p\in S,\end{cases}
\]
and $a(k)=0$ if $k$ is not a prime power. Since $f$ is real-valued and $|f|\le d$ by
\eqref{c:eq-trVf}, all $a(k)$ are non-negative. By \eqref{c:eq-logder},
\[
   \mathcal A(s)=\sum_{k\ge1}a(k)k^{-s}=-d\,\frac{\zeta'}{\zeta}(s)-\frac{(L^S)'}{L^S}(s,V_f)\qquad(\Re s>1).
\]

\emph{Step 2: behaviour on $\Re s\ge1$.} By \cHpole\textup{(b)} there are an open set $\Omega$
containing $\{\Re s\ge1\}$ and a holomorphic function $G$ on $\Omega$ without zeros such that
$L^S(s,V_f)=(s-1)^{-m}G(s)$ for $\Re s>1$. Hence
\[
   -\frac{(L^S)'}{L^S}(s,V_f)=\frac{m}{s-1}-\frac{G'}{G}(s),
\]
with $G'/G$ holomorphic on $\Omega$. Similarly $-\zeta'/\zeta(s)-1/(s-1)$ is holomorphic on a
neighbourhood of $\{\Re s\ge1\}$, because $\zeta$ has a simple pole at $s=1$ and no zeros on
$\Re s=1$. Therefore
\[
   \mathcal A(s)-\frac{d+m}{s-1}\quad\text{extends to a holomorphic function on a neighbourhood of }\{\Re s\ge1\}.
\]

\emph{Step 3: the Tauberian theorem.} By \cref{c:lem-WI}, $\sum_{k\le X}a(k)=(d+m)X+o(X)$. By the
prime number theorem, $\sum_{p^r\le X}d\log p=dX+o(X)$. Subtracting,
\begin{equation}\label{c:eq-psif}
   \sum_{\substack{p^r\le X\\ p\notin S}}f(g_p^r)\log p=m\,X+o(X).
\end{equation}

\emph{Step 4: removing prime powers.} The terms with $r\ge2$ in \eqref{c:eq-psif} contribute at
most
\[
   d\sum_{r\ge2}\ \sum_{p\le X^{1/r}}\log p\ \ll\ d\,\sqrt X .
\]
This proves the first relation in \eqref{c:eq-qual}.

\emph{Step 5: partial summation.} Put $\vartheta_f(t)=\sum_{p\le t,\,p\notin S}f(g_p)\log p=mt+o(t)$. Then
\[
   \sum_{\substack{p\le X\\ p\notin S}}f(g_p)=\frac{\vartheta_f(X)}{\log X}+\int_2^X\frac{\vartheta_f(t)}{t\log^2t}\,dt
   =\frac{mX}{\log X}+o\Bigl(\frac X{\log X}\Bigr),
\]
because $\int_2^X dt/\log^2t=O(X/\log^2X)$. Since $\pi_S(X)\sim X/\log X$, the second relation in
\eqref{c:eq-qual} follows.

\emph{Step 6: continuous functions.} By linearity \eqref{c:eq-qual} holds for all real
polynomial class functions if it holds for all monomials. These form a subalgebra of the
real continuous functions on the compact space of conjugacy classes of $\cST$ which contains
the constants and separates points (remark after \cref{c:def-monomial}). By the
Stone--Weierstrass theorem it is dense for the uniform norm. As the averages on the left are
positive linear functionals of norm one, the convergence extends to all continuous class
functions. The last assertion is proved in the same way, with polynomials in $x$ and $y$ on the
compact set $[-10,10]\times[-2,2]$.
\end{proof}

The same argument applies with a Chebotarev condition. Let $N/\QQ$ be a finite Galois
extension with group $\Delta$, enlarge $S$ so that it contains the primes ramified in $N$,
and let $\delta_p\in\Delta$ denote the conjugacy class of the geometric Frobenius at $p\notin S$.
For an irreducible complex representation $\psi$ of $\Delta$, realized over $\Qbar\subset\overline\QQ_3$
with space $V_\psi$, the representation $V_f\otimes V_\psi$ of $\GQ$ is admissible of weight $3n(f)$
outside $S$ in the sense of \cref{c:def-adm}: the eigenvalues of $\delta_p$ are roots of unity.

\begin{proposition}[conditional on \cHpole\textup{(b)}]\label{c:prop-twist}
Let $f$ be a monomial and assume \cHpole\textup{(b)} for $V_f\otimes V_\psi$, for every irreducible
representation $\psi$ of $\Delta$ and every isomorphism $\iota\colon\overline\QQ_3\to\CC$. Then for every
subset $\mathcal C\subseteq\Delta$ stable under conjugation
\[
   \frac1{\pi_S(X)}\sum_{\substack{p\le X,\ p\notin S\\ \delta_p\in\mathcal C}}f(g_p)\ \longrightarrow\ \frac{|\mathcal C|}{|\Delta|}\,H(f)\qquad(X\to\infty).
\]
In particular, for each $q\ge1$ assume the preceding hypotheses
with $N=\QQ(\zeta_q)$, where $\zeta_q$ is a primitive $q$th root of
unity, and enlarge $S$ to contain all primes dividing $q$.
For every $a$ prime to $q$, writing $\varphi$ for Euler's function,
\[
   \frac1{\pi_S(X)}\sum_{\substack{p\le X,\ p\notin S\\ p\equiv a\ (\mathrm{mod}\ q)}}f(g_p)\ \longrightarrow\ \frac{H(f)}{\varphi(q)} .
\]
\end{proposition}

\begin{proof}
\emph{Step 1: the Tate multiplicity of a twist.} Let $\mathbf H$ be the Zariski closure of the
image of $\GQ$ in $\mathbf G\times\Delta$, where $\Delta$ is viewed as a finite algebraic group. Its
identity component $\mathbf H^\circ$ lies in $\mathbf G\times\{1\}$ and has finite index in
$\mathbf H$. The projection of $\mathbf H$ to $\mathbf G$ is closed with dense image, hence
surjective, so the projection of $\mathbf H^\circ$ is a closed subgroup of finite index of the
connected group $\mathbf G$, hence equal to $\mathbf G$. Thus $\mathbf H^\circ=\mathbf G\times\{1\}$,
and since $\mathbf H$ maps onto $\Delta$,
\[
   \mathbf H=\mathbf G\times\Delta .
\]
The representation $V_f\otimes V_\psi$ of the reductive group $\mathbf G\times\Delta$ is semisimple.
Its Tate character, for $n=n(f)$ even, is $\mu^{n/2}$ on $\mathbf G$ and trivial on $\Delta$, so by
Zariski density and \cref{c:lem-tate}
\[
   m(V_f\otimes V_\psi)=\dim\Hom_{\mathbf G}(\mu^{n/2},V_f)\cdot\dim\Hom_\Delta(1,V_\psi)=H(f)\cdot\langle\psi,1\rangle ,
\]
where $\langle\psi,1\rangle$ is $1$ if $\psi$ is trivial and $0$ otherwise. For $n$ odd both sides vanish.

\emph{Step 2: a combination with real coefficients.} As in \eqref{c:eq-logder}, for $\Re s>1$
\[
   \mathcal D_\psi(s):=-\frac{(L^S)'}{L^S}(s,V_f\otimes V_\psi,\iota)=\sum_{p\notin S}\sum_{r\ge1}f(g_p^r)\,\psi(\delta_p^r)\,\log p\ \,p^{-rs},
\]
where $\psi$ also denotes the character. By \cHpole\textup{(b)} and Step~1,
$\mathcal D_\psi(s)-H(f)\langle\psi,1\rangle/(s-1)$ is holomorphic on a neighbourhood of $\{\Re s\ge1\}$.
Expand the indicator function of $\mathcal C$ in irreducible characters,
\[
   \mathbf 1_{\mathcal C}=\sum_\psi c_\psi\,\psi,\qquad c_\psi=\frac1{|\Delta|}\sum_{\delta\in\mathcal C}\overline{\psi(\delta)},\qquad c_{1}=\frac{|\mathcal C|}{|\Delta|} .
\]
Then
\[
   \mathcal D_{\mathcal C}(s):=\sum_\psi c_\psi\mathcal D_\psi(s)=\sum_{p\notin S}\sum_{r\ge1}f(g_p^r)\,\mathbf 1_{\mathcal C}(\delta_p^r)\,\log p\ \,p^{-rs}
\]
has real coefficients bounded in absolute value by $d(f)\log p$, and
$\mathcal D_{\mathcal C}(s)-\frac{|\mathcal C|}{|\Delta|}H(f)/(s-1)$ is holomorphic on a neighbourhood of
$\{\Re s\ge1\}$.

\emph{Step 3: conclusion.} Adding $-d(f)\,\zeta'/\zeta$ makes the coefficients non-negative.
Steps 3 to 5 of the proof of \cref{c:thm-qual} apply without change and give the first
assertion. For the second, take $N=\QQ(\zeta_q)$, so that $\Delta=(\ZZ/q\ZZ)^\times$ and the geometric
Frobenius $\delta_p$ is the class of $p^{-1}$; the condition $p\equiv a$ is $\delta_p\in\{a^{-1}\}$.
\end{proof}

\subsection{A square-root remainder for a fixed polynomial}\label{c:ss-sqrt}

Under \cHsum\ the averages of a fixed polynomial class function converge with the
remainder expected under the Riemann Hypothesis. The deduction from \cHsum\ is two partial
summations, which we isolate in a lemma so that the constants can be followed.

\begin{lemma}[two partial summations]\label{c:lem-abel}
Let $(c_p)_p$ be complex numbers indexed by the primes, and let $m\in\CC$, $\theta\ge0$ and $C\ge0$
be such that for all $X\ge2$
\[
   \Bigl|\sum_{p\le X}c_p\,p^\theta\log p-m\,\frac{X^{\theta+1}}{\theta+1}\Bigr|\le C\,X^{\theta+1/2}\log^2X .
\]
Then, with $C_1=(1+2\theta)C+3|m|$ and $C_2=4C_1+3|m|$, for all $X\ge2$
\[
   \Bigl|\sum_{p\le X}c_p\log p-m\,X\Bigr|\le C_1\sqrt X\log^2X,\qquad
   \Bigl|\sum_{p\le X}c_p-m\,\Li(X)\Bigr|\le C_2\sqrt X\log X .
\]
\end{lemma}

\begin{proof}
Put $\mathcal S(t)=\sum_{p\le t}c_pp^\theta\log p=m\,t^{\theta+1}/(\theta+1)+\mathcal R(t)$ with
$|\mathcal R(t)|\le Ct^{\theta+1/2}\log^2t$ for $t\ge2$. Summation by parts gives
\[
  \sum_{p\le X}c_p\log p=X^{-\theta}\mathcal S(X)+\theta\int_2^X\mathcal S(t)\,t^{-\theta-1}\,dt .
\]
The contribution of the main term of $\mathcal S$ is
\[
  \frac{mX}{\theta+1}+\frac{\theta m}{\theta+1}\int_2^Xdt=mX-\frac{2\theta m}{\theta+1},
\]
and the contribution of $\mathcal R$ is at most
\[
  C\sqrt X\log^2X+\theta C\int_2^Xt^{-1/2}\log^2t\,dt\le(1+2\theta)\,C\sqrt X\log^2X .
\]
Since $2\le3\sqrt X\log^2X$ for $X\ge2$, the first inequality follows. For the second put
$\mathcal S_1(t)=\sum_{p\le t}c_p\log p=mt+\mathcal R_1(t)$ with $|\mathcal R_1(t)|\le C_1\sqrt t\log^2t$. Then
\[
  \sum_{p\le X}c_p=\frac{\mathcal S_1(X)}{\log X}+\int_2^X\frac{\mathcal S_1(t)}{t\log^2t}\,dt .
\]
The main term contributes $m\bigl(X/\log X+\int_2^Xdt/\log^2t\bigr)=m\bigl(\Li(X)+2/\log2\bigr)$, by
integration by parts in the definition of $\Li$, and $\mathcal R_1$ contributes at most
\[
  C_1\sqrt X\log X+C_1\int_2^Xt^{-1/2}\,dt\le C_1\sqrt X\log X+2C_1\sqrt X\le4C_1\sqrt X\log X .
\]
Since $2/\log2\le3\sqrt X\log X$ for $X\ge2$, the second inequality follows.
\end{proof}

\begin{theorem}[conditional on \cHsum]\label{c:thm-sqrt}
Let $P=\sum_fc_ff$ be a polynomial class function, written as a finite combination of monomials,
and assume \cHsum\ for $V_f$ for every monomial $f$ with $c_f\ne0$. Then for all $X\ge2$
\begin{align}
  \sum_{\substack{p\le X\\ p\notin S}}P(g_p)\log p&=H(P)\,X+O_{P,S}\bigl(\sqrt X\log^2X\bigr),\label{c:eq-sqrt1}\\
  \sum_{\substack{p\le X\\ p\notin S}}P(g_p)&=H(P)\,\Li(X)+O_{P,S}\bigl(\sqrt X\log X\bigr).\label{c:eq-sqrt2}
\end{align}
\end{theorem}

\begin{proof}
By linearity it suffices to treat a monomial $f$, of degree $n$. By \cref{c:lem-Vf} the
representation $V_f$ is $\ZZ$-admissible of weight $w=3n$ with $\tr(F_p\mid V_f)=p^{3n/2}f(g_p)$, and by
\cref{c:lem-tate}, $m(V_f)=H(f)$. So \cHsum\ for $V_f$ reads
\[
   \Bigl|\sum_{\substack{p\le X\\ p\notin S}}f(g_p)\,p^{3n/2}\log p-H(f)\frac{X^{3n/2+1}}{3n/2+1}\Bigr|\le c(V_f,S)\,X^{3n/2+1/2}\log^2X .
\]
This is the hypothesis of \cref{c:lem-abel} with $c_p=f(g_p)$ for $p\notin S$, $c_p=0$ for $p\in S$,
$\theta=3n/2$, $m=H(f)$ and $C=c(V_f,S)$. The two conclusions of the lemma are
\eqref{c:eq-sqrt1} and \eqref{c:eq-sqrt2}.
\end{proof}

\begin{corollary}[short intervals; conditional on \cHsum]\label{c:cor-short}
Assume the hypotheses of \cref{c:thm-sqrt} and in addition \cHsum\ for the trivial
representation. There is a constant $c_P\ge1$ such that for $X\ge3$ and
$c_P\sqrt X\log^2X\le h\le X$,
\[
   \Bigl|\frac{1}{\pi_S(X+h)-\pi_S(X)}\sum_{\substack{X<p\le X+h\\ p\notin S}}P(g_p)\ -\ H(P)\Bigr|\ \ll_{P,S}\ \frac{\sqrt X\log^2X}{h} .
\]
In particular the averages over $(X,X+h]$ converge to $H(P)$ whenever $h/(\sqrt X\log^2X)\to\infty$.
\end{corollary}

\begin{proof}
Apply \eqref{c:eq-sqrt2} to $P$ and to the constant polynomial $1$, at $X+h\le2X$ and at $X$:
\[
  \sum_{\substack{X<p\le X+h\\ p\notin S}}P(g_p)=H(P)\,\Lambda+O(\sqrt X\log X),\qquad
  \pi_S(X+h)-\pi_S(X)=\Lambda+O(\sqrt X\log X),
\]
where $\Lambda=\Li(X+h)-\Li(X)=\int_X^{X+h}dt/\log t\ge h/\log(2X)$. If
$h\ge c_P\sqrt X\log^2X$ with $c_P$ large, the second relation gives
$\pi_S(X+h)-\pi_S(X)\ge h/(2\log 2X)$, and subtracting $H(P)$ times the second relation from the
first and dividing gives the bound
$O\bigl(\sqrt X\log X\cdot\log(2X)/h\bigr)$.
\end{proof}

We turn to Chebotarev conditions. A complex twist $V_f\otimes V_\psi$ is in general not
$\ZZ$-admissible, so \cHsum\ does not apply to it. It does apply to twists by permutation
representations, whose characters take integer values, and these suffice for all classes
which are \emph{rational} in the following sense.

\begin{definition}\label{c:def-rational}
Let $\Delta$ be a finite group. For a subgroup $\Delta_1$ let $\mathbf 1_{\Delta_1}^{\Delta}$ be the
character of the permutation representation $\QQ[\Delta/\Delta_1]$, so that
$\mathbf 1_{\Delta_1}^{\Delta}(\delta)$ is the number of cosets $x\Delta_1$ with $\delta x\Delta_1=x\Delta_1$. A conjugacy
class $\mathcal C$ of $\Delta$ is \emph{rational} if $\delta\in\mathcal C$ implies $\delta^j\in\mathcal C$ for every
integer $j$ prime to the order of $\delta$.
\end{definition}

\begin{lemma}\label{c:lem-artin}
The indicator function of a rational conjugacy class of $\Delta$ is a linear combination, with
rational coefficients, of the permutation characters $\mathbf 1_{\Delta_1}^{\Delta}$ with $\Delta_1$ cyclic.
\end{lemma}

\begin{proof}
Let $\Delta_1,\dots,\Delta_t$ be representatives of the conjugacy classes of cyclic subgroups of
$\Delta$, numbered so that $|\Delta_1|\le\dots\le|\Delta_t|$, and let $\delta_i$ be a generator of $\Delta_i$. Call two
elements \emph{equivalent} if they generate conjugate cyclic subgroups; the equivalence
classes are $\mathcal E_1,\dots,\mathcal E_t$ with $\delta_i\in\mathcal E_i$, and the functions constant on
equivalence classes form a vector space of dimension $t$. A coset $x\Delta_j$ is fixed by $\delta$
exactly when $x^{-1}\delta x\in\Delta_j$, so
\[
   \mathbf 1_{\Delta_j}^{\Delta}(\delta)=\frac{\#\{x\in\Delta\mid x^{-1}\langle\delta\rangle x\subseteq\Delta_j\}}{|\Delta_j|} .
\]
This depends only on the equivalence class of $\delta$. It vanishes at $\delta=\delta_i$ unless $\Delta_i$ is
conjugate to a subgroup of $\Delta_j$, which forces either $|\Delta_i|<|\Delta_j|$, hence $i<j$, or
$i=j$; and for $i=j$ its value is the index of $\Delta_j$ in its normalizer, a positive integer. Hence the
matrix $\bigl(\mathbf 1_{\Delta_j}^{\Delta}(\delta_i)\bigr)_{i,j}$ is triangular with positive diagonal, so
it is invertible over $\QQ$, and the $t$ functions $\mathbf 1_{\Delta_j}^{\Delta}$ form a basis of the space
of functions constant on equivalence classes. A rational conjugacy class $\mathcal C$ is a full
equivalence class: if $\delta\in\mathcal C$ and $\delta'$ generates a conjugate of $\langle\delta\rangle$, then
$\delta'$ is conjugate to a power $\delta^j$ with $j$ prime to the order of $\delta$, hence lies in $\mathcal C$.
So $\mathbf 1_{\mathcal C}$ is a rational combination of the $\mathbf 1_{\Delta_j}^{\Delta}$.
\end{proof}

\begin{proposition}[conditional on \cHsum]\label{c:prop-perm}
Let $N/\QQ$ be finite Galois with group $\Delta$, let $S$ contain the primes ramified in $N$, and let
$f$ be a monomial.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\Delta_1\subseteq\Delta$ be a subgroup and assume \cHsum\ for the $\ZZ$-admissible representation
 $V_f\otimes\QQ_3[\Delta/\Delta_1]$. Then
 \[
   \sum_{\substack{p\le X\\ p\notin S}}\mathbf 1_{\Delta_1}^{\Delta}(\delta_p)\,f(g_p)=H(f)\,\Li(X)+O_{f,N,S}\bigl(\sqrt X\log X\bigr).
 \]
\item Under the hypothesis of \textup{(a)} for $\Delta_1=\{1\}$,
 \[
   \sum_{\substack{p\le X,\ p\notin S\\ p\ \text{splits completely in }N}}f(g_p)=\frac{H(f)}{|\Delta|}\,\Li(X)+O_{f,N,S}\bigl(\sqrt X\log X\bigr).
 \]
\item Let $\mathcal C$ be a rational conjugacy class of $\Delta$ and assume the hypothesis of
 \textup{(a)} for all cyclic subgroups $\Delta_1$. Then
 \[
   \sum_{\substack{p\le X,\ p\notin S\\ \delta_p\in\mathcal C}}f(g_p)=\frac{|\mathcal C|}{|\Delta|}\,H(f)\,\Li(X)+O_{f,N,S}\bigl(\sqrt X\log X\bigr).
 \]
\end{enumerate}
By linearity the same statements hold for polynomial class functions.
\end{proposition}

\begin{proof}
(a) The representation $V=V_f\otimes\QQ_3[\Delta/\Delta_1]$ is unramified outside $S$. The eigenvalues of
$F_p$ on it are products of eigenvalues on $V_f$ and of roots of unity, and its
characteristic polynomial has integer coefficients because those of $F_p$ on $V_f$ and of the
permutation matrix of $\delta_p$ do. So $V$ is $\ZZ$-admissible of weight $3n(f)$, with
\[
   \tr(F_p\mid V)=\mathbf 1_{\Delta_1}^{\Delta}(\delta_p)\ p^{3n(f)/2}f(g_p).
\]
By Step~1 of the proof of \cref{c:prop-twist}, applied to the irreducible constituents of the
permutation representation,
\[
   m(V)=H(f)\cdot\dim\QQ_3[\Delta/\Delta_1]^{\Delta}=H(f),
\]
since $\Delta$ acts transitively on $\Delta/\Delta_1$. Now \cHsum\ for $V$ and \cref{c:lem-abel}, with
$c_p=\mathbf 1_{\Delta_1}^{\Delta}(\delta_p)f(g_p)$, give the claim.

(b) For $\Delta_1=\{1\}$ the permutation character is $|\Delta|$ at the identity and $0$ elsewhere,
and $\delta_p=1$ means that $p$ splits completely in $N$. Divide (a) by $|\Delta|$.

(c) By \cref{c:lem-artin}, $\mathbf 1_{\mathcal C}=\sum_jq_j\mathbf 1_{\Delta_j}^{\Delta}$ with $q_j\in\QQ$ and
$\Delta_j$ cyclic. Summing (a) with these coefficients gives the main term
$(\sum_jq_j)H(f)\Li(X)$, and
\[
   \sum_jq_j=\sum_jq_j\bigl\langle\mathbf 1_{\Delta_j}^{\Delta},1\bigr\rangle=\langle\mathbf 1_{\mathcal C},1\rangle=\frac{|\mathcal C|}{|\Delta|},
\]
because each transitive permutation character contains the trivial character once.
\end{proof}

\begin{proposition}[number fields; conditional on \cHsum]\label{c:prop-nf}
Let $k$ be a number field, $N$ its Galois closure over $\QQ$, $\Delta=\Gal(N/\QQ)$ and
$\Delta_1=\Gal(N/k)$. Take $S$ to contain all primes ramified in $N$.
For a prime $\mathfrak p$ of $k$ above $p\notin S$, of absolute norm $p^{e}$, let
$g_{\mathfrak p}=g_p^{\,e}$ be the normalized class of the geometric Frobenius at $\mathfrak p$ acting
on $W_3\oplus U_3$. Let $f$ be a monomial and assume \cHsum\ for $V_f\otimes\QQ_3[\Delta/\Delta_1]$. Then,
the sum being over primes of $k$ in norm order,
\[
   \sum_{\substack{\mathrm N\mathfrak p\le X\\ \mathfrak p\,\nmid\,S}}f(g_{\mathfrak p})=H(f)\,\Li(X)+O_{f,k,S}\bigl(\sqrt X\log X\bigr).
\]
\end{proposition}

\begin{proof}
Let $p\notin S$; it is unramified in $N$. The primes of $k$ above $p$ correspond to the orbits of
a Frobenius element at $p$ on the coset space of $\Delta_1$ in $\Delta$, the residue degree being the
length of the orbit. So the number of primes $\mathfrak p\mid p$ of $k$ with $\mathrm N\mathfrak p=p$ is
the number of fixed points, which is $\mathbf 1_{\Delta_1}^{\Delta}(\delta_p)$; the value does not depend on
whether left or right cosets, or arithmetic or geometric Frobenius elements, are used,
because a permutation character takes the same value at an element and at its inverse.
For these primes $g_{\mathfrak p}=g_p$. The primes $\mathfrak p$ with $\mathrm N\mathfrak p=p^e\le X$ and
$e\ge2$ lie above primes $p\le\sqrt X$; there are at most $[k:\QQ]\sqrt X$ of them, and
$|f(g_{\mathfrak p})|\le d(f)$. Hence
\[
   \sum_{\substack{\mathrm N\mathfrak p\le X\\ \mathfrak p\,\nmid\,S}}f(g_{\mathfrak p})=\sum_{\substack{p\le X\\ p\notin S}}\mathbf 1_{\Delta_1}^{\Delta}(\delta_p)\,f(g_p)+O\bigl(d(f)\,[k:\QQ]\sqrt X\bigr),
\]
and \cref{c:prop-perm}\textup{(a)} gives the result.
\end{proof}

\begin{remark}\label{c:rem-sqrt}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every conjugacy class of an elementary abelian $2$-group is rational, so
 \cref{c:prop-perm}\textup{(c)} covers all conditions on the splitting of $p$ in a multiquadratic
 field, that is all sign conditions on finitely many Legendre symbols. A single class of a
 general cyclotomic group is not rational; for such classes only the statement without a rate
 of \cref{c:prop-twist} is available from the hypotheses considered here.
\item The repository contains a separate statement for number fields; see
 \extlink{\cglnurl/Results/Clauses/IntegralRepresentations/NumberFieldPrimeSum.lean\#L164-L199}{lines 164--199}
 of its file \file{NumberFieldPrimeSum.lean}. We do not use it: \cref{c:prop-nf} is deduced here
 from \cHsum\ over $\QQ$.
\item In all statements of this subsection the fibre and the test function are fixed, and the
 implied constants depend on them through the unspecified constants $c(V,S)$ of \cHsum. No
 uniformity in the degree of the test function can be extracted from \cHsum. This is the reason
 for the next section.
\end{enumerate}
\end{remark}

\section{The uniform estimate}\label{c:sec-U}

The constant in \cHsum\ depends on the representation, so the results of
\cref{c:sec-avg} say nothing when the test function varies with $X$. To approximate
indicator functions one needs estimates in which the dependence on the test
representation is explicit. This requires control of the conductor and of the archimedean
factors, which is what \cHcompl\ provides. The outcome is the estimate \textup{(U)} of
\cref{c:thm-U}: the remainder is $\sqrt X$ times the dimension of the test representation,
up to a logarithm in which the degree enters. \Cref{c:ss-Uproof} gives a complete proof,
\cref{c:ss-moments} applies it to the moments of the two traces, and \cref{c:ss-chars} explains
how the hypothesis for exterior monomials can be transferred to irreducible characters.

\subsection{Statement}\label{c:ss-Ustate}

Recall from \cref{c:def-test} that a test representation $\tau$ of $\cST$ has a dimension $d$, a
degree $n$, a Haar mean $m$ and a character $f_\tau$.

\begin{theorem}[uniform estimate; conditional on \cHcompl]\label{c:thm-U}
Let $\mathfrak F$ be a set of test representations for which \cHcompl\ holds with constant
$c_0$. There is a constant $C_U$, depending only on $c_0$ and $S$, such that for every
$\tau\in\mathfrak F$ and every $X\ge3$
\begin{align}
  \Bigl|\sum_{\substack{p\le X\\ p\notin S}}f_\tau(g_p)\log p-m\,X\Bigr|&\le C_U\,d\,\sqrt X\,\log X\,\log(3+n+X),\tag{U$'$}\label{c:eq-Uprime}\\
  \Bigl|\sum_{\substack{p\le X\\ p\notin S}}f_\tau(g_p)-m\,\Li(X)\Bigr|&\le C_U\,d\,\sqrt X\,\log(3+n+X).\tag{U}\label{c:eq-U}
\end{align}
\end{theorem}

For the trivial representation this is the classical consequence
$\pi(X)=\Li(X)+O(\sqrt X\log X)$ of the Riemann Hypothesis. In general the estimate has the
shape of the conditional prime number theorem for $L$-functions with an analytic conductor,
see \cite[Chapter~5]{IK04}, and of the estimates \cite[(2.3) and (2.4)]{BucurKedlaya16},
which go back to \cite{Murty85}. We give a self-contained proof because the exact
dependence on $d$ and $n$ is what the discrepancy bounds of \cref{c:sec-disc} use.

\subsection{Proof of the uniform estimate}\label{c:ss-Uproof}

Throughout this subsection $\tau\in\mathfrak F$ is fixed and we write
\[
  L(s)=L(s,\tau),\qquad\Xi(s)=\Xi(s,\tau),\qquad\cfq(t)=\log Q+d\,\log(3+n+|t|)\quad(t\in\RR),
\]
with $d,n,m,Q,\kappa_j$ as in \cref{c:Hcompl}. The zeros of $\Xi$ are written $\rho=\tfrac12+i\gamma$
and are counted with multiplicity in all sums. The letters $C_3,C_4,\dots$ denote absolute
constants; they do not depend on $\tau$, $c_0$, $S$ or $X$. Note the inequalities
\begin{equation}\label{c:eq-fq}
  d\le\cfq(t),\qquad\cfq(\lambda t)\le\cfq(t)+d\log\lambda\le(1+\log\lambda)\,\cfq(t)\qquad(\lambda\ge1),
\end{equation}
which follow from $\log 3>1$, $Q\ge1$ and $3+n+\lambda|t|\le\lambda(3+n+|t|)$.

\begin{lemma}[elementary properties]\label{c:lem-U1}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $\Re s>1$,
 \[
   -\frac{L'}{L}(s)=\sum_p\sum_{r\ge1}c(p^r)\,p^{-rs},\qquad
   c(p^r)=\begin{cases}f_\tau(g_p^r)\log p,&p\notin S,\\ \sum_{i\le d_p}\alpha_{p,i}(\tau)^r\log p,&p\in S,\end{cases}
 \]
 and $|c(p^r)|\le d\log p$. In particular $|L'/L(s)|\le d\,|\zeta'/\zeta(\Re s)|$ for $\Re s>1$.
\item $m\le d$.
\item In the half-plane $\Re s>0$ the function $L$ is meromorphic, with at most a pole at $s=1$
 of order $m$ (order zero means holomorphic and nonzero), and its zeros are the zeros of $\Xi$, with the same multiplicities.
\item For $\tfrac14\le\Re s\le2$ and $s\notin\{1\}\cup\{\rho\}$,
 \begin{equation}\label{c:eq-logXi}
   \frac{\Xi'}{\Xi}(s)=\frac ms+\frac m{s-1}+\frac12\log Q+\sum_{j=1}^d\frac{\cGamR'}{\cGamR}(s+\kappa_j)+\frac{L'}{L}(s),
 \end{equation}
 and, with $t=\Im s$,
 \begin{equation}\label{c:eq-gammabound}
   \sum_{j=1}^d\Bigl|\frac{\cGamR'}{\cGamR}(s+\kappa_j)\Bigr|\le C_3\,d\,\log(3+n+|t|).
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $p\notin S$ this is the computation in the proof of \cref{c:lem-Vf}, applied to the
eigenvalues of $\tau(g_p)$, which have absolute value $1$; for $p\in S$ it is the same
computation with the numbers $\alpha_{p,i}(\tau)$, of absolute value at most $1$. In both
cases there are at most $d$ eigenvalues, whence $|c(p^r)|\le d\log p$, and the last bound
follows by comparison with $-\zeta'/\zeta(\sigma)=\sum_p\sum_r\log p\,p^{-r\sigma}$.

(b) $m=\dim\tau^{\cST}\le\dim\tau=d$.

(c) For $\Re s>0$ the factors $\cGamR(s+\kappa_j)$ are holomorphic and non-zero, because
$\kappa_j\ge0$. Hence $L(s)=\Xi(s)\,[s(s-1)]^{-m}Q^{-s/2}\prod_j\cGamR(s+\kappa_j)^{-1}$ is meromorphic
there, holomorphic away from $s=1$. Since all zeros of $\Xi$ lie on $\Re s=\tfrac12$, one has
$\Xi(1)\ne0$, so the pole at $s=1$ has order exactly $m$, and the zeros of $L$ in $\Re s>0$
are those of $\Xi$.

(d) Formula \eqref{c:eq-logXi} is the logarithmic derivative of the definition of $\Xi$. For the
bound recall $\cGamR'/\cGamR(z)=-\tfrac12\log\pi+\tfrac12\,\Gamma'/\Gamma(z/2)$ and Stirling's formula for the
digamma function, $\Gamma'/\Gamma(v)=\log v+O(1)$ uniformly for $\Re v\ge\tfrac18$. For $z=s+\kappa_j$ with
$\tfrac14\le\Re s\le2$ and $0\le\kappa_j\le\tfrac32n+1$ we have $\Re(z/2)\ge\tfrac18$ and
$\tfrac18\le|z/2|\le2(3+n+|t|)$, so $|\cGamR'/\cGamR(z)|\le\tfrac12\log(3+n+|t|)+O(1)$. Summing over
the $d$ values of $j$ and using $\log(3+n+|t|)>1$ gives \eqref{c:eq-gammabound}.
\end{proof}

\begin{lemma}[the zeros]\label{c:lem-U2}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $s=\sigma+it$ which is not a zero of $\Xi$,
 \begin{equation}\label{c:eq-realpart}
   \Re\frac{\Xi'}{\Xi}(s)=\sum_\rho\frac{\sigma-\tfrac12}{(\sigma-\tfrac12)^2+(t-\gamma)^2},
 \end{equation}
 the series being absolutely convergent.
\item For every real $t$,
 \begin{equation}\label{c:eq-zerosum}
   \sum_\rho\frac1{1+(t-\gamma)^2}\le C_4\,\cfq(t),\qquad\#\{\rho:\ |\gamma-t|\le1\}\le2C_4\,\cfq(t).
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Hadamard factorization.} $\Xi$ is entire of order at most one, not identically
zero, and $\Xi(0)\ne0$ because its zeros lie on $\Re s=\tfrac12$. By Hadamard's factorization
theorem there are constants $a,b\in\CC$ with
\[
  \Xi(s)=e^{a+bs}\prod_\rho\Bigl(1-\frac s\rho\Bigr)e^{s/\rho},\qquad\sum_\rho|\rho|^{-2}<\infty,
\]
and therefore
\begin{equation}\label{c:eq-hadamard}
  \frac{\Xi'}{\Xi}(s)=b+\sum_\rho\Bigl(\frac1{s-\rho}+\frac1\rho\Bigr),
\end{equation}
the series converging absolutely and locally uniformly away from the zeros, its terms being
$s/(\rho(s-\rho))=O_s(|\rho|^{-2})$.

\emph{Real parts.} For $\rho=\tfrac12+i\gamma$,
\[
  \Re\frac1\rho=\frac{1/2}{1/4+\gamma^2}>0,\qquad\Re\frac1{s-\rho}=\frac{\sigma-\tfrac12}{(\sigma-\tfrac12)^2+(t-\gamma)^2} .
\]
Both are $O_s(|\rho|^{-2})$, so each of the two series of real parts converges absolutely, and
\eqref{c:eq-hadamard} gives
\begin{equation}\label{c:eq-b0}
  \Re\frac{\Xi'}{\Xi}(s)=b_0+\sum_\rho\frac{\sigma-\tfrac12}{(\sigma-\tfrac12)^2+(t-\gamma)^2},\qquad b_0=\Re b+\sum_\rho\Re\frac1\rho .
\end{equation}

\emph{The constant vanishes.} The functional equation $\Xi(s)=\varepsilon\overline{\Xi(1-\bar s)}$,
applied to $s=\tfrac12+\eta+it$ with $\eta\in\RR$, for which $1-\bar s=\tfrac12-\eta+it$, gives
\[
   \bigl|\Xi(\tfrac12+\eta+it)\bigr|=\bigl|\Xi(\tfrac12-\eta+it)\bigr| .
\]
Fix $t$ different from all ordinates $\gamma$. Then $\eta\mapsto\log|\Xi(\tfrac12+\eta+it)|$ is a smooth
even function near $\eta=0$, so its derivative at $\eta=0$ vanishes; this derivative is
$\Re(\Xi'/\Xi)(\tfrac12+it)$. On the other hand all terms of the series in \eqref{c:eq-b0} vanish
for $\sigma=\tfrac12$. Hence $b_0=0$, which is \eqref{c:eq-realpart}.

(b) Apply \eqref{c:eq-logXi} at $s=2+it$. There $|m/s|+|m/(s-1)|\le2m\le2d$ by
\cref{c:lem-U1}\textup{(b)}, $|L'/L(s)|\le d\,|\zeta'/\zeta(2)|\le d$ by
\cref{c:lem-U1}\textup{(a)}, and the gamma factors are bounded by \eqref{c:eq-gammabound}. With
\eqref{c:eq-fq},
\begin{equation}\label{c:eq-at2}
   \Bigl|\frac{\Xi'}{\Xi}(2+it)\Bigr|\le3d+\tfrac12\log Q+C_3\,d\log(3+n+|t|)\le(3+C_3)\,\cfq(t).
\end{equation}
By \eqref{c:eq-realpart} at $\sigma=2$, and since
$\tfrac32\,\bigl(\tfrac94+u^2\bigr)^{-1}\ge\tfrac23\,(1+u^2)^{-1}$ for real $u$,
\[
   \frac23\sum_\rho\frac1{1+(t-\gamma)^2}\le\sum_\rho\frac{3/2}{9/4+(t-\gamma)^2}=\Re\frac{\Xi'}{\Xi}(2+it)\le(3+C_3)\,\cfq(t).
\]
This is the first bound in \eqref{c:eq-zerosum} with $C_4=\tfrac32(3+C_3)$; the second follows
because each zero with $|\gamma-t|\le1$ contributes at least $\tfrac12$ to the sum.
\end{proof}

\begin{lemma}[the logarithmic derivative in the strip]\label{c:lem-U3}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every real $t$, $\ \bigl|L'/L(\tfrac14+it)\bigr|\le C_5\,\cfq(t)$.
\item For every $T_0\ge1$ there is $T\in[T_0,T_0+1]$ such that
 \[
   \Bigl|\frac{L'}{L}(\sigma\pm iT)\Bigr|\le C_5\,\cfq(T)^2\qquad\text{for }\tfrac14\le\sigma\le2 .
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $s=\sigma+it$ with $\tfrac14\le\sigma\le2$, not a zero. Subtracting \eqref{c:eq-hadamard} at
$2+it$ from \eqref{c:eq-hadamard} at $s$,
\begin{equation}\label{c:eq-diff}
   \frac{\Xi'}{\Xi}(s)-\frac{\Xi'}{\Xi}(2+it)=\sum_\rho\Bigl(\frac1{s-\rho}-\frac1{2+it-\rho}\Bigr)=\sum_\rho\frac{2-\sigma}{(s-\rho)(2+it-\rho)} .
\end{equation}
Here $0\le2-\sigma\le\tfrac74$ and $|2+it-\rho|^2=\tfrac94+(t-\gamma)^2\ge1+(t-\gamma)^2$.

(a) For $\sigma=\tfrac14$ we have $|s-\rho|^2=\tfrac1{16}+(t-\gamma)^2\ge\tfrac1{16}\bigl(1+(t-\gamma)^2\bigr)$, so
each term of \eqref{c:eq-diff} is at most $7\,(1+(t-\gamma)^2)^{-1}$ in absolute value. By
\eqref{c:eq-zerosum} and \eqref{c:eq-at2},
\[
   \Bigl|\frac{\Xi'}{\Xi}(\tfrac14+it)\Bigr|\le(7C_4+3+C_3)\,\cfq(t).
\]
In \eqref{c:eq-logXi} at $s=\tfrac14+it$ one has $|m/s|+|m/(s-1)|\le4m+\tfrac43m\le6d$, and the gamma
factors are bounded by \eqref{c:eq-gammabound}. Solving \eqref{c:eq-logXi} for $L'/L$ gives (a).

(b) By \eqref{c:eq-zerosum} at $t=\pm(T_0+\tfrac12)$ and \eqref{c:eq-fq}, the number of zeros with
$|\gamma|\in[T_0-\tfrac12,T_0+\tfrac32]$ is at most $\mathcal N=4C_4\,\cfq(T_0+1)$. The points $|\gamma|$ divide
$[T_0,T_0+1]$ into at most $\mathcal N+1$ intervals; let $T$ be the midpoint of a longest one. Then
\[
   \bigl|T-|\gamma|\bigr|\ge\eta:=\frac1{2(\mathcal N+1)}\qquad\text{for every zero }\rho ,
\]
because zeros with $|\gamma|\notin[T_0-\tfrac12,T_0+\tfrac32]$ satisfy $|T-|\gamma||\ge\tfrac12$. In
particular $|{\pm T}-\gamma|\ge\eta$ for all $\rho$, and $\eta^{-1}\le C\,\cfq(T)$ by \eqref{c:eq-fq}.
Let $s=\sigma\pm iT$, $t=\pm T$. In \eqref{c:eq-diff} the zeros with $|t-\gamma|\le1$ number at most
$2C_4\cfq(T)$ by \eqref{c:eq-zerosum}, and each contributes at most
$\tfrac74\,\eta^{-1}\cdot\tfrac23\le C\cfq(T)$, since $|s-\rho|\ge|t-\gamma|\ge\eta$ and $|2+it-\rho|\ge\tfrac32$.
The zeros with $|t-\gamma|>1$ contribute terms bounded by
$\tfrac74(t-\gamma)^{-2}\le\tfrac72(1+(t-\gamma)^2)^{-1}$, whose sum is at most $\tfrac72C_4\cfq(T)$. With
\eqref{c:eq-at2},
\[
   \Bigl|\frac{\Xi'}{\Xi}(\sigma\pm iT)\Bigr|\le C\,\cfq(T)^2 .
\]
In \eqref{c:eq-logXi} now $|m/s|+|m/(s-1)|\le2d$ because $|s|,|s-1|\ge T\ge1$, and the gamma
factors are bounded by \eqref{c:eq-gammabound}; solving for $L'/L$ gives (b), after enlarging
$C_5$ so that it serves in (a) and (b).
\end{proof}

\begin{lemma}[smoothed explicit formula]\label{c:lem-U4}
For $z\ge2$ put $\psi_1(z)=\sum_{p^r\le z}(z-p^r)\,c(p^r)$. Then
\begin{equation}\label{c:eq-explicit}
   \psi_1(z)=\frac{m\,z^2}{2}-\sum_\rho\frac{z^{\rho+1}}{\rho(\rho+1)}+\mathcal I(z),\qquad
   \mathcal I(z)=\frac1{2\pi i}\int_{\Re s=1/4}\Bigl(-\frac{L'}{L}(s)\Bigr)\frac{z^{s+1}}{s(s+1)}\,ds,
\end{equation}
where the sum over the zeros and the integral converge absolutely.
\end{lemma}

\begin{proof}
For $v>0$ and $c>0$ one has the classical formula
\[
   \frac1{2\pi i}\int_{\Re s=c}\frac{v^{s}}{s(s+1)}\,ds=\max\Bigl(0,\,1-\frac1v\Bigr),
\]
obtained by moving the line of integration to the left if $v\ge1$, where the residues at
$s=0$ and $s=-1$ are $1$ and $-1/v$, and to the right if $v<1$. Taking $v=z/p^r$ and multiplying
by $z\,c(p^r)$, then summing over prime powers, which is permitted because
$\sum_{p,r}|c(p^r)|p^{-2r}<\infty$, we get from \cref{c:lem-U1}\textup{(a)}
\[
   \psi_1(z)=\frac1{2\pi i}\int_{\Re s=2}\Bigl(-\frac{L'}{L}(s)\Bigr)\frac{z^{s+1}}{s(s+1)}\,ds .
\]
Let $T=T_k\to\infty$ be a sequence of heights as in \cref{c:lem-U3}\textup{(b)}, and integrate over the
boundary of the rectangle with vertices $\tfrac14\pm iT$, $2\pm iT$. By
\cref{c:lem-U1}\textup{(c)} the integrand has, inside the rectangle, a possible simple pole at $s=1$ (absent if $m=0$),
where $-L'/L$ has residue $m$, with residue $m\,z^2/2$, and poles at the zeros $\rho$ with
$|\gamma|<T$, where $-L'/L$ has residue minus the multiplicity, with total residue
$-\sum_{|\gamma|<T}z^{\rho+1}/(\rho(\rho+1))$. The points $s=0$ and $s=-1$ lie outside. On the horizontal
sides the integrand is at most $C_5\cfq(T)^2z^3T^{-2}$ by \cref{c:lem-U3}\textup{(b)}, and
$\cfq(T)^2T^{-2}\to0$. On the line $\Re s=\tfrac14$ the integrand is at most
$C_5\cfq(t)z^{5/4}(\tfrac1{16}+t^2)^{-1}$ by \cref{c:lem-U3}\textup{(a)}, which is integrable. Finally
$\sum_\rho|\rho(\rho+1)|^{-1}\le\sum_\rho|\rho|^{-2}<\infty$. Letting $k\to\infty$ gives \eqref{c:eq-explicit}.
\end{proof}

\begin{proof}[Proof of \cref{c:thm-U}]
Let $X\ge3$, $h=\sqrt X$, and $\Psi(X)=\sum_{p^r\le X}c(p^r)$.

\emph{Step 1: differencing.} From the definition of $\psi_1$,
\[
   \frac{\psi_1(X+h)-\psi_1(X)}{h}=\Psi(X)+\sum_{X<p^r\le X+h}\frac{X+h-p^r}{h}\,c(p^r) .
\]
The last sum has at most $h+1$ terms, each at most $d\log(X+h)\le2d\log X$ in absolute value by
\cref{c:lem-U1}\textup{(a)}. Hence
\begin{equation}\label{c:eq-step1}
   \Bigl|\frac{\psi_1(X+h)-\psi_1(X)}{h}-\Psi(X)\Bigr|\le2d\,(h+1)\log X\le4d\sqrt X\log X .
\end{equation}

\emph{Step 2: the pole.} The first term of \eqref{c:eq-explicit} contributes
\[
   \frac m2\cdot\frac{(X+h)^2-X^2}{h}=m\,X+\frac{m\,h}2=m\,X+O(d\sqrt X).
\]

\emph{Step 3: the zeros.} Let $\rho=\tfrac12+i\gamma$. We have $|\rho|\ge\tfrac13(1+|\gamma|)$ and
$|\rho+1|\ge\tfrac12(1+|\gamma|)$. Writing the difference as an integral, and alternatively bounding
both terms trivially,
\begin{align*}
   \Bigl|\frac{(X+h)^{\rho+1}-X^{\rho+1}}{h\,\rho(\rho+1)}\Bigr|
   &=\Bigl|\frac1{h\rho}\int_X^{X+h}v^\rho\,dv\Bigr|\le\frac{(2X)^{1/2}}{|\rho|},\\
   \Bigl|\frac{(X+h)^{\rho+1}-X^{\rho+1}}{h\,\rho(\rho+1)}\Bigr|&\le\frac{2(2X)^{3/2}}{h\,|\rho|\,|\rho+1|} .
\end{align*}
With $h=\sqrt X$ this shows that the contribution of $\rho$ is at most
\begin{equation}\label{c:eq-zeroterm}
   C_6\sqrt X\,\min\Bigl\{\frac1{1+|\gamma|},\ \frac{\sqrt X}{(1+|\gamma|)^2}\Bigr\}.
\end{equation}
By \eqref{c:eq-zerosum} and \eqref{c:eq-fq}, the number of zeros with $j\le|\gamma|<j+1$ is at most
$4C_4\cfq(j+1)$ for each integer $j\ge0$. For $j\le\sqrt X$ we use the first bound in
\eqref{c:eq-zeroterm} and $\cfq(j+1)\le\cfq(X)$:
\[
   \sum_{|\gamma|<\sqrt X}\frac{\sqrt X}{1+|\gamma|}\le4C_4\,\cfq(X)\sqrt X\sum_{0\le j\le\sqrt X}\frac1{1+j}\le C\,\cfq(X)\sqrt X\log X .
\]
For $j>\sqrt X$ we use the second bound and
$\cfq(j+1)\le\bigl(1+\log\tfrac{j+1}{\sqrt X}\bigr)\cfq(\sqrt X)$ from \eqref{c:eq-fq}:
\[
   \sum_{|\gamma|\ge\sqrt X}\frac{X}{(1+|\gamma|)^2}\le4C_4\,\cfq(\sqrt X)\,X\sum_{j>\sqrt X-1}\frac{1+\log\frac{j+1}{\sqrt X}}{(1+j)^2}\le C\,\cfq(X)\sqrt X .
\]
Altogether the zeros contribute $O\bigl(\cfq(X)\sqrt X\log X\bigr)$ to
$(\psi_1(X+h)-\psi_1(X))/h$.

\emph{Step 4: the line $\Re s=\tfrac14$.} For $s=\tfrac14+it$ the same two estimates give
\[
   \Bigl|\frac{(X+h)^{s+1}-X^{s+1}}{h\,s(s+1)}\Bigr|\le C_6\,X^{1/4}\min\Bigl\{\frac1{1+|t|},\ \frac{\sqrt X}{(1+|t|)^2}\Bigr\},
\]
and $|L'/L(s)|\le C_5\cfq(t)$ by \cref{c:lem-U3}\textup{(a)}. Integrating over $|t|\le\sqrt X$ and
$|t|>\sqrt X$ as in Step~3,
\[
   \Bigl|\frac{\mathcal I(X+h)-\mathcal I(X)}{h}\Bigr|\le C\,\cfq(X)\,X^{1/4}\log X .
\]

\emph{Step 5: the sum over prime powers.} Inserting Steps 2 to 4 in \eqref{c:eq-explicit} and
comparing with \eqref{c:eq-step1}, and using $d\le\cfq(X)$,
\begin{equation}\label{c:eq-Psi}
   \Psi(X)=m\,X+O\bigl(\cfq(X)\sqrt X\log X\bigr),
\end{equation}
with an absolute implied constant.

\emph{Step 6: primes only.} By \cref{c:lem-U1}\textup{(a)},
\[
   \Bigl|\Psi(X)-\sum_{\substack{p\le X\\ p\notin S}}f_\tau(g_p)\log p\Bigr|
   \le d\sum_{p\in S}\ \sum_{r:\,p^r\le X}\log p+d\sum_{r\ge2}\ \sum_{p\le X^{1/r}}\log p\ \le d\,|S|\log X+C\,d\sqrt X .
\]
Finally $\cfq(X)=\log Q+d\log(3+n+X)\le(c_0+1)\,d\log(3+n+X)$ by the conductor bound of \cHcompl.
With \eqref{c:eq-Psi} this proves \eqref{c:eq-Uprime} for $X\ge3$, with a constant depending
only on $c_0$ and $|S|$. For $2\le X<3$ the left-hand side of \eqref{c:eq-Uprime} is at most
$4d$, so after enlarging the constant \eqref{c:eq-Uprime} holds for all $X\ge2$.

\emph{Step 7: partial summation.} Put
$\vartheta_\tau(t)=\sum_{p\le t,\,p\notin S}f_\tau(g_p)\log p=mt+\mathcal R(t)$ with
$|\mathcal R(t)|\le C_Ud\sqrt t\log t\,\log(3+n+t)$ for $t\ge2$. As in the proof of
\cref{c:lem-abel},
\[
   \sum_{\substack{p\le X\\ p\notin S}}f_\tau(g_p)=\frac{\vartheta_\tau(X)}{\log X}+\int_2^X\frac{\vartheta_\tau(t)}{t\log^2t}\,dt
   =m\Bigl(\Li(X)+\frac2{\log2}\Bigr)+\frac{\mathcal R(X)}{\log X}+\int_2^X\frac{\mathcal R(t)}{t\log^2t}\,dt .
\]
Here $|\mathcal R(X)|/\log X\le C_Ud\sqrt X\log(3+n+X)$,
\[
   \int_2^X\frac{|\mathcal R(t)|}{t\log^2t}\,dt\le C_U\,d\,\log(3+n+X)\int_2^X\frac{dt}{\sqrt t\,\log t}\le\frac{2C_U}{\log2}\,d\,\sqrt X\log(3+n+X),
\]
and $2m/\log2\le3d$. This proves \eqref{c:eq-U} with a larger constant of the same kind.
\end{proof}

\begin{remark}[Audit of the proof]\label{c:rem-Uaudit}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The proof uses every part of \cHcompl: the order at most one in the Hadamard
 factorization, the functional equation in the vanishing of $b_0$ in \eqref{c:eq-b0}, the
 location of the zeros in \eqref{c:eq-realpart} and in Step~3, the range of the shifts in
 \eqref{c:eq-gammabound}, the bound on the local roots in \cref{c:lem-U1}\textup{(a)}, and the conductor
 bound in Step~6.
\item The removal of prime powers costs $O(d\sqrt X)$, not more. A cruder bound
 $O(d\sqrt X\log^2X)$ at this step would still give \eqref{c:eq-U}, since after division by
 $\log X$ it is absorbed in $d\sqrt X\log(3+n+X)$, but it would not give \eqref{c:eq-Uprime}.
\item The smoothing length $h=\sqrt X$ balances the error of Step~1, of size $dh\log X$,
 against the contribution of the zeros, of size $\cfq(X)\sqrt X\,\log X$ as soon as $h\le\sqrt X$.
 The power of the logarithm in \eqref{c:eq-Uprime} is the one of the classical estimate under
 the Riemann Hypothesis.
\end{enumerate}
\end{remark}

\subsection{Moments of the two traces}\label{c:ss-moments}

The simplest application of \eqref{c:eq-U} concerns the mixed moments of the normalized
traces $x_p$ and $y_p$. The relevant test representations are the tensor powers of the two
standard representations, whose dimensions grow exponentially with the degree; after
normalization by the dimension the estimate is uniform in the exponents.

\begin{corollary}[conditional on \cHcompl]\label{c:cor-moments}
Assume \cHcompl, with constant $c_0$, for the family of the representations
$\mathrm{std}_{10}^{\otimes k_1}\otimes\mathrm{std}_2^{\otimes k_2}$, $k_1,k_2\ge0$. Then there is a constant
$C$ depending only on $c_0$ and $S$ such that for all integers $k_1,k_2\ge0$ and all $X\ge3$ with
$\pi_S(X)\ge1$
\[
   \Bigl|\frac1{\pi_S(X)}\sum_{\substack{p\le X\\ p\notin S}}\Bigl(\frac{x_p}{10}\Bigr)^{k_1}\Bigl(\frac{y_p}{2}\Bigr)^{k_2}
   -\int_{\cST}\Bigl(\frac{x}{10}\Bigr)^{k_1}\Bigl(\frac{y}{2}\Bigr)^{k_2}dg\Bigr|
   \le C\,\frac{\log X}{\sqrt X}\,\log(3+k_1+k_2+X).
\]
For the moments of $x_p^{k_1}y_p^{k_2}$ themselves the bound is multiplied by $10^{k_1}2^{k_2}$.
\end{corollary}

\begin{proof}
The representation $\tau=\mathrm{std}_{10}^{\otimes k_1}\otimes\mathrm{std}_2^{\otimes k_2}$ has character
$f_\tau=x^{k_1}y^{k_2}$, dimension $d=10^{k_1}2^{k_2}$, degree $n=k_1+k_2$ and Haar mean
$m=H(x^{k_1}y^{k_2})\le d$. Dividing \eqref{c:eq-U} by $d$,
\[
   \Bigl|\sum_{\substack{p\le X\\ p\notin S}}\Bigl(\frac{x_p}{10}\Bigr)^{k_1}\Bigl(\frac{y_p}{2}\Bigr)^{k_2}-\frac md\,\Li(X)\Bigr|\le C_U\sqrt X\log(3+n+X).
\]
The case $k_1=k_2=0$ is $|\pi_S(X)-\Li(X)|\le C_U\sqrt X\log(3+X)$. Since $m/d\le1$, the two
estimates give
\[
   \Bigl|\sum_{\substack{p\le X\\ p\notin S}}\Bigl(\frac{x_p}{10}\Bigr)^{k_1}\Bigl(\frac{y_p}{2}\Bigr)^{k_2}-\frac md\,\pi_S(X)\Bigr|\le2C_U\sqrt X\log(3+n+X).
\]
Divide by $\pi_S(X)$, which is at least $X/(2\log X)$ for $X$ larger than a constant depending
on $c_0$ and $S$; for smaller $X$ the left-hand side of the corollary is at most $2$.
\end{proof}

\subsection{From exterior monomials to irreducible characters}\label{c:ss-chars}

The discrepancy bound of \cref{c:sec-disc} needs \eqref{c:eq-U} for the irreducible
representations of $\cST$, with $d$ the dimension of the irreducible representation. The
representations for which the repository formulates completed $L$-functions are, however,
those cut out by geometric projectors, such as the exterior monomials. This subsection
records the representation theory needed to pass from one family to the other, and states
precisely which additional assumptions make the passage possible.

We use the classical description of the irreducible representations of $\cST$, see
\cite[Chapter~VI]{BtD85}. They are indexed by the dominant weights
\[
   (\lambda,b),\qquad\lambda=(\lambda_1\ge\lambda_2\ge\dots\ge\lambda_5\ge0)\in\ZZ^5,\quad b\in\ZZ_{\ge0},
\]
the character being $\Theta_{\lambda,b}(A,B)=\Theta_\lambda(A)\,\chi_b(B)$, where $\Theta_\lambda$ is the irreducible
character of $\mathrm{USp}(10)$ with highest weight $\sum_i\lambda_i\varepsilon_i$ and
$\chi_b=\tr\Sym^b$. We write $|\lambda|=\lambda_1+\dots+\lambda_5$, $d_{\lambda,b}=\Theta_{\lambda,b}(1)$, and call
$|\lambda|+b$ the degree of $\Theta_{\lambda,b}$, in agreement with \cref{c:def-test}. The \emph{dominance
order} is: $(\lambda',b')\le(\lambda,b)$ if $(\lambda,b)-(\lambda',b')$ is a sum of positive roots; the positive
roots of $\mathrm{USp}(10)$ are $\varepsilon_i-\varepsilon_j$, $\varepsilon_i+\varepsilon_j$ ($i<j$) and $2\varepsilon_i$, and
the positive root of $\mathrm{SU}(2)$ lowers $b$ by $2$. Below a given dominant weight there are
only finitely many dominant weights.

\begin{lemma}\label{c:lem-hw}
Let $(\lambda,b)$ be a dominant weight and let $f_{\lambda,b}$ be the monomial with exponents
\[
   n_j=\lambda_j-\lambda_{j+1}\quad(1\le j\le5,\ \lambda_6=0),\qquad n_6=b,
\]
with representation
$\tau_{\lambda,b}=\bigotimes_{j\le5}(\bigwedge^j\mathrm{std}_{10})^{\otimes n_j}\otimes\mathrm{std}_2^{\otimes b}$. Then
$n(f_{\lambda,b})=|\lambda|+b$, and
\[
   f_{\lambda,b}=\Theta_{\lambda,b}+\sum_{(\lambda',b')<(\lambda,b)}M_{\lambda',b'}\,\Theta_{\lambda',b'}
\]
with integers $M_{\lambda',b'}\ge0$; for every $(\lambda',b')$ occurring in the sum,
$|\lambda|+b-|\lambda'|-b'$ is a non-negative even integer.
\end{lemma}

\begin{proof}
The degree is $\sum_jj(\lambda_j-\lambda_{j+1})+b=\sum_j\lambda_j+b$. The weights of
$\bigwedge^j\mathrm{std}_{10}$ are the sums of $j$ distinct elements of
$\{\pm\varepsilon_1,\dots,\pm\varepsilon_5\}$; the highest one, $\varepsilon_1+\dots+\varepsilon_j$, has multiplicity one, and the others
are lower. The weights of a tensor product are the sums of the weights of the factors. So
the weight
\[
   \sum_{j=1}^5n_j(\varepsilon_1+\dots+\varepsilon_j)=\sum_{i=1}^5\Bigl(\sum_{j\ge i}n_j\Bigr)\varepsilon_i=\sum_i\lambda_i\varepsilon_i,
\]
together with the highest weight $b$ of $\mathrm{std}_2^{\otimes b}$, occurs with multiplicity one in
$\tau_{\lambda,b}$, and all other weights of $\tau_{\lambda,b}$ are strictly lower. Therefore
$\Theta_{\lambda,b}$ occurs exactly once and all other irreducible constituents have strictly lower
highest weights. A positive root has coordinate sum $0$ or $2$ on the symplectic factor,
and lowers $b$ by $2$ on the other factor; so the difference of the degrees is even and
non-negative.
\end{proof}

On the Galois side, the constituent $\Theta_{\lambda',b'}$ of $\tau_{\lambda,b}$ corresponds to a summand of
$V_{f_{\lambda,b}}$ which is the representation of $\mathbf G$ with highest weight $(\lambda',b')$
twisted by $\mu^{(n-n')/2}$, where $n-n'$ is the even difference of degrees; after
normalization of the Frobenius eigenvalues the twist disappears. We denote by
$V_{\lambda,b}$ the summand of $V_{f_{\lambda,b}}$ of highest weight $(\lambda,b)$. The coefficients
of its Frobenius polynomials are values of characters of $\mathbf G$, hence polynomials with
integer coefficients in the coefficients of $P_p$, in $u_1(p)$ and in $p^{\pm3}$; they are
rational numbers and, the roots being algebraic integers, they are integers. So $V_{\lambda,b}$
is $\ZZ$-admissible of weight $3(|\lambda|+b)$, and
$L^S(s,V_{\lambda,b})=L^S(s,\Theta_{\lambda,b})$ in the notation of \cref{c:def-test}. Its Tate multiplicity is
$H(\Theta_{\lambda,b})$, which is $1$ for the trivial representation and $0$ otherwise.

\begin{proposition}[from monomials to irreducible characters; conditional]\label{c:prop-irr}
Assume the following three statements.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \cHcompl\ holds, with constant $c_0$, for the family of all exterior monomial
 representations $\tau_f$.
\item \cHpole\textup{(c)} holds for every $V_{\lambda,b}$ to the extent that
 $(s-1)^{m}L^S(s,\Theta_{\lambda,b})$, with $m=H(\Theta_{\lambda,b})$, extends holomorphically to $\Re s>0$.
\item \emph{Additivity.} To every dominant weight $(\lambda,b)$ are attached local roots
 $\alpha_{p,i}(\lambda,b)$ for $p\in S$, at most $d_{\lambda,b}$ in number and of absolute value at most $1$,
 shifts $\kappa_j(\lambda,b)\in[0,\tfrac32(|\lambda|+b)+1]$, $1\le j\le d_{\lambda,b}$, and a conductor
 $Q_{\lambda,b}\ge1$ with $\log Q_{\lambda,b}\le c_0d_{\lambda,b}$, such that for every monomial $f$ the data of
 $\tau_f$ in \textup{(1)} are obtained from those of its irreducible constituents, counted with
 multiplicity: the bad local factors and the conductors multiply, and the multisets of
 shifts are united.
\end{enumerate}
Then \cHcompl\ holds, with the same constant $c_0$ and the data of \textup{(3)}, for the family of
all irreducible representations of $\cST$.
\end{proposition}

\begin{proof}
For a dominant weight $(\lambda,b)$ put
\[
   \Xi_{\lambda,b}(s)=\bigl[s(s-1)\bigr]^{m}Q_{\lambda,b}^{s/2}\prod_{j}\cGamR\bigl(s+\kappa_j(\lambda,b)\bigr)\prod_{p\in S}\prod_i\bigl(1-\alpha_{p,i}(\lambda,b)p^{-s}\bigr)^{-1}L^S(s,\Theta_{\lambda,b}),
\]
with $m=H(\Theta_{\lambda,b})$. We prove by induction on the dominance order that $\Xi_{\lambda,b}$ is entire
of order at most one, satisfies a functional equation
$\Xi_{\lambda,b}(s)=\varepsilon_{\lambda,b}\overline{\Xi_{\lambda,b}(1-\bar s)}$ with $|\varepsilon_{\lambda,b}|=1$, and has all its
zeros on $\Re s=\tfrac12$. The bounds on the data are part of \textup{(3)}.

Let $(\lambda,b)$ be given and assume the claim for all strictly lower dominant weights. By
\cref{c:lem-hw} and the additivity \textup{(3)}, for $\Re s>1$
\begin{equation}\label{c:eq-quot}
   \Xi(s,\tau_{\lambda,b})=\Xi_{\lambda,b}(s)\prod_{(\lambda',b')<(\lambda,b)}\Xi_{\lambda',b'}(s)^{M_{\lambda',b'}} ;
\end{equation}
indeed the good Euler factors multiply because
$\det(1-p^{-s}\tau_{\lambda,b}(g_p))$ is the product of the determinants on the constituents, the
exponents of $s(s-1)$ add because the Haar mean is additive, and the remaining factors
multiply by \textup{(3)}.

\emph{Meromorphy and functional equation.} By \textup{(1)} the left-hand side of \eqref{c:eq-quot} is
entire, and by induction so are the factors $\Xi_{\lambda',b'}$. So \eqref{c:eq-quot} defines
$\Xi_{\lambda,b}$ as a meromorphic function on $\CC$ whose poles lie among the zeros of the
$\Xi_{\lambda',b'}$, hence on $\Re s=\tfrac12$. Dividing the functional equations, $\Xi_{\lambda,b}$
satisfies a functional equation of the required form.

\emph{Holomorphy.} For $\Re s>0$ every factor in the definition of $\Xi_{\lambda,b}$ is
holomorphic: the gamma factors because the shifts are non-negative, the bad local factors
because their roots have absolute value at most $1$, and $[s(s-1)]^mL^S(s,\Theta_{\lambda,b})$ by
\textup{(2)}. So $\Xi_{\lambda,b}$ has no poles in $\Re s>0$, in particular none on the critical
line. Hence it is entire.

\emph{Order and zeros.} The zeros of the entire function $\Xi_{\lambda,b}$ are, with multiplicity, among
those of $\Xi(s,\tau_{\lambda,b})$; they lie on $\Re s=\tfrac12$ and the sum of $|\rho|^{-1-\eta}$ over them
converges for every $\eta>0$. By Hadamard's theorem applied to numerator and denominators,
$\Xi_{\lambda,b}$ is the product of the exponential of a polynomial of degree at most one and of
the canonical product of genus at most one over its zeros, which has order at most one.
This completes the induction; for a minimal dominant weight the product in
\eqref{c:eq-quot} is empty and the claim is \textup{(1)}.
\end{proof}

\begin{remark}\label{c:rem-irr}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The proof uses \textup{(2)} for pole cancellation and \textup{(3)} for the local data. An equivalent boundary test is given in \cref{prop:boundarygrowth}. Without \textup{(2)} the
 quotient in \eqref{c:eq-quot} could have poles on the critical line; without \textup{(3)} the quotient
 conductor $Q(\tau_{\lambda,b})\prod Q_{\lambda',b'}^{-M}$ need not satisfy the bound $c_0d_{\lambda,b}$. In the
 classical theory \textup{(3)} is the additivity of local factors, Hodge numbers and Artin
 conductors on direct sums, together with \cref{c:rem-Hcompl}\textup{(b)}.
\item The proposition shows one way to reach the irreducible characters without assuming that
 a primitive piece such as $K_3$ is itself cut out by a geometric projector. The results of
 \cref{c:sec-disc} are stated under \cHcompl\ for the irreducible characters directly, so that
 the reader may also take that hypothesis as the starting point.
\end{enumerate}
\end{remark}

\section{Discrepancy bounds}\label{c:sec-disc}

The estimate \eqref{c:eq-U} controls the average of one character. To count primes
whose normalized traces fall in prescribed intervals one approximates indicator functions
from above and below by trigonometric polynomials and expands these in characters; the
dimension factor $d$ in \eqref{c:eq-U} then limits the degree of the approximation. This
section carries this out twice: for rectangles in the two traces $(x_p,y_p)$, where all six
variables of the maximal torus of $\cST$ are involved and the resulting exponent is $1/30$
(\cref{c:thm-rect}), and for a window in the elliptic trace $y_p$ alone, weighted by a fixed
polynomial in the symplectic class, where only one variable is approximated and the saving
is $X^{-1/4}\log X$ (\cref{c:thm-window}). The second result contains the upper bound
$O(X^{3/4})$ for the number of primes with a given trace of Frobenius of $E$
(\cref{c:cor-LT}). Both results are conditional on \cHcompl.

\subsection{The kernel}\label{c:ss-kernel}

Both approximations use the same non-negative kernel on the circle
$\cTor=\RR/2\pi\ZZ$. Integrals over $\cTor$ and over $\cTor^6$ are taken with respect to the
normalized measures $dv/2\pi$ and $\prod_idv_i/2\pi$, and for $v\in\cTor$ we write $|v|\in[0,\pi]$ for
the distance to $0$.

\begin{lemma}[the kernel]\label{c:lem-kernel}
For an integer $M\ge1$ let
\[
   \phi_M(v)=\frac{3}{M(2M^2+1)}\Bigl(\frac{\sin(Mv/2)}{\sin(v/2)}\Bigr)^{4}\qquad(v\in\cTor).
\]
Then, with $C_7=\tfrac32(1+\pi)^4$ and $c_8=16/\pi^5$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\phi_M$ is a non-negative even trigonometric polynomial of degree $2M-2$ and
 $\int_\cTor\phi_M=1$;
\item $\phi_M(v)\le C_7\,M\,(1+M|v|)^{-4}$;
\item $\int_{|v|\ge t}\phi_M\le C_7(1+Mt)^{-3}$ for $0\le t\le\pi$, and $\int_\cTor|v|\,\phi_M\le C_7/M$;
\item $\int_{|v|\le1/M}\phi_M\ge c_8$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) One has $\bigl(\sin(Mv/2)/\sin(v/2)\bigr)^2=\sum_{|k|<M}(M-|k|)e^{ikv}$, a trigonometric
polynomial of degree $M-1$; its square has degree $2M-2$, and by Parseval's formula
\[
   \int_\cTor\Bigl(\frac{\sin(Mv/2)}{\sin(v/2)}\Bigr)^{4}=\sum_{|k|<M}(M-|k|)^2=M^2+2\sum_{k=1}^{M-1}k^2=\frac{M(2M^2+1)}3 .
\]
(b) For $|v|\le\pi$ we have $|\sin(v/2)|\ge|v|/\pi$ and $|\sin(Mv/2)/\sin(v/2)|\le M$, so, using
$3/(M(2M^2+1))\le\tfrac32M^{-3}$,
\[
  \phi_M(v)\le\tfrac32M^{-3}\min\bigl(M^4,\pi^4|v|^{-4}\bigr)=\tfrac32M\min\bigl(1,(\pi/M|v|)^4\bigr)\le\tfrac32(1+\pi)^4M(1+M|v|)^{-4},
\]
the last step because $\min(1,\pi/a)\le(1+\pi)/(1+a)$ for $a>0$.
(c) By (b),
$\int_{|v|\ge t}\phi_M\le\tfrac{C_7M}{\pi}\int_t^\infty(1+Mv)^{-4}dv=\tfrac{C_7}{3\pi}(1+Mt)^{-3}$ and
$\int_\cTor|v|\phi_M\le\tfrac{C_7M}{\pi}\int_0^\infty v(1+Mv)^{-4}dv=\tfrac{C_7}{6\pi M}$.
(d) For $|v|\le\pi/M$ we have $|\sin(Mv/2)|\ge\tfrac2\pi\cdot\tfrac{M|v|}2$ and $|\sin(v/2)|\le\tfrac{|v|}2$,
so $\sin(Mv/2)/\sin(v/2)\ge2M/\pi$; with $3/(M(2M^2+1))\ge M^{-3}$ this gives
$\phi_M(v)\ge16M/\pi^4$, and the interval $|v|\le1/M$ has measure $1/(\pi M)$.
\end{proof}

On $\cTor^6$ we use the product kernel and the convolution
\[
   \Phi_M(v)=\prod_{i=1}^6\phi_M(v_i),\qquad(G*\Phi_M)(u)=\int_{\cTor^6}G(u-v)\,\Phi_M(v)\,dv,
\]
and the norms $|v|_\infty=\max_i|v_i|$ and $|v|_1=\sum_i|v_i|$. From \cref{c:lem-kernel},
\begin{equation}\label{c:eq-prodkernel}
   \int_{|v|_\infty\ge t}\Phi_M\le6C_7(1+Mt)^{-3},\qquad\int_{\cTor^6}|v|_1\,\Phi_M\le\frac{6C_7}{M},\qquad\int_{|v|_\infty\le1/M}\Phi_M\ge c_8^{\,6}.
\end{equation}
If $G$ is bounded and measurable, $G*\Phi_M$ is a trigonometric polynomial all of whose
frequencies $\mu\in\ZZ^6$ satisfy $|\mu_i|\le2M-2$, because its Fourier coefficients are those of
$G$ multiplied by those of $\Phi_M$.

\subsection{The torus of \texorpdfstring{$\cST$}{ST}: densities and characters}\label{c:ss-torus}

We collect the facts about the compact group $\cST$ used in the approximation. They
are standard consequences of Weyl's integration, character and dimension formulas, for which
we refer to \cite[Chapters~IV and~VI]{BtD85}.

A point $u=(\vartheta_1,\dots,\vartheta_5,\varphi)\in\cTor^6$ parametrizes the element
\[
   \bigl(\mathrm{diag}(e^{i\vartheta_1},\dots,e^{i\vartheta_5},e^{-i\vartheta_1},\dots,e^{-i\vartheta_5}),\ \mathrm{diag}(e^{i\varphi},e^{-i\varphi})\bigr)
\]
of the maximal torus of $\cST$. Class functions on $\cST$ correspond to functions on $\cTor^6$
invariant under the Weyl group $\cWeyl$, which acts by permutations and sign changes of
$\vartheta_1,\dots,\vartheta_5$ and by the sign change of $\varphi$; its order is $2^5\cdot5!\cdot2$. In these
coordinates
\begin{equation}\label{c:eq-xy}
\begin{gathered}
   x(u)=\sum_{i=1}^52\cos\vartheta_i,\qquad y(u)=2\cos\varphi,\\
   |x(u-v)-x(u)|\le2\sum_{i\le5}|v_i|,\qquad|y(u-v)-y(u)|\le2|v_6| .
\end{gathered}
\end{equation}
Weyl's integration formula reads, for a class function $G$,
\begin{equation}\label{c:eq-weylint}
   H(G)=\int_{\cTor^6}G(u)\,\varrho(u)\,du,\qquad
   \varrho(u)=\frac1{|\cWeyl|}\prod_{i<j\le5}(2\cos\vartheta_i-2\cos\vartheta_j)^2\prod_{i\le5}4\sin^2\vartheta_i\cdot4\sin^2\varphi .
\end{equation}
We use the right-hand side of \eqref{c:eq-weylint} as the definition of $H(G)$ for every bounded
measurable function $G$ on $\cTor^6$, invariant or not.

\begin{lemma}[bounded densities]\label{c:lem-dens}
Let $C_9=4^{20}/(120\pi)$. For $z\in\{x,y\}$, every $c\in\RR$, $r\ge0$ and $M\ge1$,
\[
   H\bigl(\mathbf 1_{\{|z-c|\le r\}}\bigr)\le2C_9\,r,\qquad H\bigl((1+\tfrac12M|z-c|)^{-2}\bigr)\le\frac{4C_9}{M} .
\]
\end{lemma}

\begin{proof}
Let $\mathrm{sc}(t)=\tfrac1{2\pi}\sqrt{4-t^2}$ on $[-2,2]$ be the semicircle density; it is bounded by
$1/\pi$. Under the substitution $t=2\cos\vartheta$, $\vartheta\in[0,\pi]$, one has
$4\sin^2\vartheta\,\tfrac{d\vartheta}{2\pi}=\mathrm{sc}(t)\,dt$. The integrand in \eqref{c:eq-weylint} is even in
each variable, so each integral over $\cTor$ is twice the integral over $[0,\pi]$; these six
factors $2$ cancel against the factor $2^5\cdot2$ of $|\cWeyl|=2^5\cdot5!\cdot2$. Hence for every
bounded measurable $\omega$ on $\RR$
\begin{align*}
   H(\omega\circ y)&=\int_{-2}^2\omega(t)\,\mathrm{sc}(t)\,dt,\\
   H(\omega\circ x)&=\frac1{5!}\int_{[-2,2]^5}\omega(t_1+\dots+t_5)\prod_{i<j}(t_i-t_j)^2\prod_i\mathrm{sc}(t_i)\,dt_i .
\end{align*}
For $\omega\ge0$ the first formula gives $H(\omega\circ y)\le\tfrac1\pi\int_\RR\omega$. In the second,
$(t_i-t_j)^2\le16$ for each of the ten pairs, so
\[
   H(\omega\circ x)\le\frac{4^{20}}{120}\int_\RR\omega(t)\,\mathrm{sc}^{*5}(t)\,dt\le\frac{4^{20}}{120\pi}\int_\RR\omega(t)\,dt,
\]
where $\mathrm{sc}^{*5}$ is the five-fold convolution of $\mathrm{sc}$, bounded by $\sup\mathrm{sc}=1/\pi$.
Apply this to $\omega=\mathbf 1_{[c-r,c+r]}$, with integral $2r$, and to
$\omega(t)=(1+\tfrac12M|t-c|)^{-2}$, with integral $4/M$.
\end{proof}

\begin{lemma}[invariant trigonometric polynomials]\label{c:lem-chars}
Let $D\ge0$ be an integer and let $G$ be a $\cWeyl$-invariant trigonometric polynomial on
$\cTor^6$ all of whose frequencies $\mu\in\ZZ^6$ satisfy $|\mu_i|\le D$. Then
\[
   G=\sum_{\substack{(\lambda,b)\\ \lambda_1\le D,\ b\le D}}c_{\lambda,b}\,\Theta_{\lambda,b},\qquad c_{\lambda,b}=H(G\,\Theta_{\lambda,b}),
\]
and
\begin{enumerate}[label=\textup{(\alph*)}]
\item the sum has at most $(D+1)^6$ terms, each of degree $|\lambda|+b\le6D$;
\item $\sum_{\lambda,b}|c_{\lambda,b}|^2=H(|G|^2)\le\sup|G|^2$, and $c_{0,0}=H(G)$;
\item $d_{\lambda,b}\le10^{25}(D+1)^{26}$ for all $(\lambda,b)$ in the sum.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mathcal P_D$ be the space of $\cWeyl$-invariant trigonometric polynomials with frequencies
in the cube $\{|\mu_i|\le D\}$. Its elements are the linear combinations of the orbit sums
$\sum_{\mu\in\cWeyl\nu}e^{i\mu\cdot u}$, and every orbit in the cube contains exactly one dominant
$\nu=(\lambda,b)$ with $D\ge\lambda_1\ge\dots\ge\lambda_5\ge0$ and $0\le b\le D$. So
\[
   \dim\mathcal P_D=\binom{D+5}{5}(D+1)\le(D+1)^6 .
\]
The weights of the irreducible representation with highest weight $(\lambda,b)$ lie in the
convex hull of the $\cWeyl$-orbit of $(\lambda,b)$; all points of this orbit, hence of its convex hull,
have coordinates of absolute value at most $\max(\lambda_1,b)$. Hence $\Theta_{\lambda,b}\in\mathcal P_D$ when
$\lambda_1\le D$ and $b\le D$. These characters are orthonormal for the scalar product
$(G_1,G_2)\mapsto H(G_1\overline{G_2})$, hence linearly independent, and their number is
$\dim\mathcal P_D$. So they form an orthonormal basis of $\mathcal P_D$, which gives the expansion, the
formula for the coefficients (the characters are real), the count in (a), Parseval's identity in
(b), and $c_{0,0}=H(G)$. The degree bound in (a) is $|\lambda|+b\le5\lambda_1+b$. For (c), Weyl's
dimension formula for $\mathrm{USp}(10)$ is
\[
   d_\lambda=\prod_{\alpha>0}\frac{\langle\lambda+\delta,\alpha\rangle}{\langle\delta,\alpha\rangle},\qquad\delta=(5,4,3,2,1),
\]
the product being over the $25$ positive roots $\varepsilon_i\pm\varepsilon_j$ ($i<j$) and $2\varepsilon_i$. Each
numerator is at most $2(\lambda_1+5)\le10(D+1)$ and each denominator is at least $1$, so
$d_\lambda\le10^{25}(D+1)^{25}$, and $d_{\lambda,b}=d_\lambda(b+1)$.
\end{proof}

\subsection{Rectangles in the two traces}\label{c:ss-rect}

We can now state and prove the bound for rectangles. For $X$ with $\pi_S(X)\ge1$ let $\nu_X$
be the empirical probability measure of the classes $g_p$, $p\le X$, $p\notin S$: for a class
function $G$,
\[
   \nu_X(G)=\frac1{\pi_S(X)}\sum_{\substack{p\le X\\ p\notin S}}G(g_p) .
\]

\begin{theorem}[rectangles; conditional on \cHcompl]\label{c:thm-rect}
Assume \cHcompl, with constant $c_0$, for the family of all irreducible representations of
$\cST$. Then there is a constant $C$ depending only on $c_0$ and $S$ such that for all $X\ge3$ with
$\pi_S(X)\ge1$ and all intervals $I,J\subseteq\RR$
\[
   \Bigl|\ \frac{\#\{p\le X:\ p\notin S,\ x_p\in I,\ y_p\in J\}}{\pi_S(X)}-\int_{\cST}\mathbf 1_I(x(g))\,\mathbf 1_J(y(g))\,dg\ \Bigr|
   \le C\Bigl(\frac{\log^2X}{\sqrt X}\Bigr)^{1/30} .
\]
\end{theorem}

The exponent $1/30$ comes from the numbers $6$ (the rank of $\cST$) and $26$ (the number of
positive roots, $25$ of type $C_5$ and one of type $A_1$) through $30=1+\tfrac62+26$; it is a consequence of the method
and is not claimed to be optimal.

\begin{proof}
Let $F(u)=\mathbf 1_I(x(u))\mathbf 1_J(y(u))$, a $\cWeyl$-invariant function on $\cTor^6$ with values in
$\{0,1\}$, and let $M\ge2$ be an integer to be chosen at the end. Let $\partial$ be the set of pairs
$(z,c)$ where either $z=x$ and $c$ is a finite endpoint of $I$, or $z=y$ and $c$ is a finite endpoint
of $J$. It has at most four elements. If $\partial$ is empty, $F$ is constant and there is nothing
to prove. Put
\[
   \beta(u)=\sum_{(z,c)\in\partial}\bigl(1+M|z(u)-c|\bigr)^{-2},\qquad0\le\beta\le4 .
\]

\emph{Step 1: $F$ is close to its regularization away from the boundary.} We claim
\begin{equation}\label{c:eq-step1rect}
   |F(u)-(F*\Phi_M)(u)|\le C_{10}\,\beta(u)\qquad(u\in\cTor^6),\qquad C_{10}=6\cdot12^3\,C_7 .
\end{equation}
Let $\mathrm{dist}(u)=\min_{(z,c)\in\partial}|z(u)-c|$. If $F(u-v)\ne F(u)$, then for some $(z,c)\in\partial$ the
point $c$ lies between $z(u)$ and $z(u-v)$, so by \eqref{c:eq-xy}
$\mathrm{dist}(u)\le|z(u-v)-z(u)|\le2|v|_1\le12|v|_\infty$. Hence, by \eqref{c:eq-prodkernel},
\begin{align*}
   |F(u)-(F*\Phi_M)(u)|&\le\int_{|v|_\infty\ge\mathrm{dist}(u)/12}\Phi_M(v)\,dv\le6C_7\bigl(1+\tfrac1{12}M\,\mathrm{dist}(u)\bigr)^{-3}\\
   &\le6\cdot12^3\,C_7\bigl(1+M\,\mathrm{dist}(u)\bigr)^{-2},
\end{align*}
and $(1+M\,\mathrm{dist}(u))^{-2}$ is one of the terms of $\beta(u)$.

\emph{Step 2: the boundary weight is reproduced by the kernel.} For $|v|_\infty\le1/M$ and
$(z,c)\in\partial$, \eqref{c:eq-xy} gives $|z(u-v)-z(u)|\le12/M$, hence
$1+M|z(u-v)-c|\le13\,(1+M|z(u)-c|)$ and $\beta(u-v)\ge\beta(u)/169$. With \eqref{c:eq-prodkernel},
\begin{equation}\label{c:eq-step2rect}
   (\beta*\Phi_M)(u)\ge\int_{|v|_\infty\le1/M}\beta(u-v)\,\Phi_M(v)\,dv\ge c_{11}\,\beta(u),\qquad c_{11}=\frac{c_8^{\,6}}{169} .
\end{equation}

\emph{Step 3: the brackets.} Put $C_{12}=C_{10}/c_{11}$ and
\[
   F^\pm=F*\Phi_M\pm C_{12}\,\beta*\Phi_M .
\]
By \eqref{c:eq-step1rect} and \eqref{c:eq-step2rect},
$|F-F*\Phi_M|\le C_{10}\beta\le C_{12}\,\beta*\Phi_M$, that is
\begin{equation}\label{c:eq-bracket}
   F^-\le F\le F^+ .
\end{equation}
Moreover $0\le F*\Phi_M\le1$ and $0\le\beta*\Phi_M\le4$, so $\sup|F^\pm|\le1+4C_{12}$. The functions $F$,
$\beta$ and $\Phi_M$ are $\cWeyl$-invariant, and $\cWeyl$ acts on $\cTor^6$ by measure-preserving
automorphisms, so $F^\pm$ are $\cWeyl$-invariant; they are trigonometric polynomials with
frequencies in the cube $|\mu_i|\le2M-2$.

\emph{Step 4: the brackets are close in Haar measure.} We claim
\begin{equation}\label{c:eq-step4rect}
   H(F^+-F^-)=2C_{12}\,H(\beta*\Phi_M)\le\frac{C_{13}}{M},\qquad C_{13}=8C_{12}C_9(48C_7+4).
\end{equation}
By Fubini's theorem,
$H(\beta*\Phi_M)=\int_{\cTor^6}\Phi_M(v)\bigl[\int_{\cTor^6}\beta(u-v)\varrho(u)\,du\bigr]dv$. Fix $v$ and
$(z,c)\in\partial$. On the set where $|z(u)-c|\le4|v|_1$ the corresponding term of $\beta(u-v)$ is at most $1$,
and by \cref{c:lem-dens} this set has $\varrho$-measure at most $8C_9|v|_1$. On the complement,
\eqref{c:eq-xy} gives $|z(u-v)-c|\ge|z(u)-c|-2|v|_1\ge\tfrac12|z(u)-c|$, so the term is at most
$(1+\tfrac12M|z(u)-c|)^{-2}$, whose integral against $\varrho$ is at most $4C_9/M$ by
\cref{c:lem-dens}. Summing over the at most four elements of $\partial$,
\[
   \int_{\cTor^6}\beta(u-v)\,\varrho(u)\,du\le4C_9\bigl(8|v|_1+4/M\bigr),
\]
and integrating against $\Phi_M$ with the first-moment bound of \eqref{c:eq-prodkernel} gives
$H(\beta*\Phi_M)\le4C_9(48C_7+4)/M$.

\emph{Step 5: character expansion and the uniform estimate.} By \cref{c:lem-chars} with $D=2M$,
\[
   F^\pm=\sum_{\lambda_1\le2M,\ b\le2M}c^\pm_{\lambda,b}\,\Theta_{\lambda,b},\qquad c^\pm_{0,0}=H(F^\pm),\qquad\sum|c^\pm_{\lambda,b}|^2\le(1+4C_{12})^2,
\]
with at most $(2M+1)^6$ terms, of degrees at most $12M$ and dimensions at most
$10^{25}(2M+1)^{26}$. Since $\nu_X(1)=1$,
\[
   \nu_X(F^\pm)-H(F^\pm)=\sum_{(\lambda,b)\ne(0,0)}c^\pm_{\lambda,b}\,\nu_X(\Theta_{\lambda,b}).
\]
A non-trivial irreducible character has Haar mean $0$, so \eqref{c:eq-U} gives
\[
   |\nu_X(\Theta_{\lambda,b})|\le C_U\,d_{\lambda,b}\,\frac{\sqrt X\,\log(3+12M+X)}{\pi_S(X)}\qquad\bigl((\lambda,b)\ne(0,0)\bigr).
\]
By the Cauchy--Schwarz inequality,
\[
   \sum_{(\lambda,b)}|c^\pm_{\lambda,b}|\,d_{\lambda,b}\le\Bigl(\sum|c^\pm_{\lambda,b}|^2\Bigr)^{1/2}\Bigl(\sum d_{\lambda,b}^2\Bigr)^{1/2}
   \le(1+4C_{12})\,(2M+1)^3\cdot10^{25}(2M+1)^{26} .
\]
The trivial representation belongs to the family, so \eqref{c:eq-U} also gives
$\pi_S(X)\ge X/(2\log X)$ for $X\ge X_0(c_0,S)$. Hence, for $X\ge X_0$ and $2\le M\le X$,
\begin{equation}\label{c:eq-step5rect}
   |\nu_X(F^\pm)-H(F^\pm)|\le C_{15}\,M^{29}\,\frac{\log^2X}{\sqrt X},
\end{equation}
with $C_{15}$ depending only on $c_0$ and $S$.

\emph{Step 6: conclusion.} By \eqref{c:eq-bracket}, \eqref{c:eq-step5rect} and \eqref{c:eq-step4rect},
\[
   \nu_X(F)\le\nu_X(F^+)\le H(F^+)+C_{15}M^{29}\frac{\log^2X}{\sqrt X}\le H(F)+\frac{C_{13}}M+C_{15}M^{29}\frac{\log^2X}{\sqrt X},
\]
and symmetrically $\nu_X(F)\ge H(F)-C_{13}/M-C_{15}M^{29}\log^2X/\sqrt X$. Put
$\Upsilon=(\sqrt X/\log^2X)^{1/30}$. If $\Upsilon\ge2$, choose $M=\lfloor\Upsilon\rfloor$; then $2\le M\le X$,
$1/M\le2/\Upsilon$ and $M^{29}\log^2X/\sqrt X\le\Upsilon^{29}\Upsilon^{-30}=1/\Upsilon$, so
$|\nu_X(F)-H(F)|\le(2C_{13}+C_{15})/\Upsilon$. If $\Upsilon<2$ or $X<X_0$, the left-hand side of the
theorem is at most $1$ and the right-hand side is bounded below by a positive constant
times $C$. This proves the theorem.
\end{proof}

\subsection{A sharper bound by separated approximations}\label{c:ss-separated}
The preceding proof also gives one-variable brackets for each trace, by taking the other
interval equal to $\RR$. We now use different resolutions for the two factors.

\begin{theorem}[Separated brackets; conditional on \cHcompl]\label{c:thm-separated}
Under the hypothesis of \cref{c:thm-rect} its conclusion holds with exponent $1/28$ in place of
$1/30$. For $J=\RR$ it suffices to assume \cHcompl\ for the irreducible characters of
$\mathrm{USp}(10)$ alone, extended trivially across the elliptic factor. In this latter case,
for each fixed $t\in\ZZ$,
\[
 \#\{p\le X:p\notin S,\ w_1(p)=t\}
 \ll_{t,c_0,S} X^{55/56}(\log X)^{-13/14}.
\]
\end{theorem}

\begin{proof}
Write $F=\mathbf 1_I(x)$ and $G=\mathbf 1_J(y)$. For each integer $j\ge0$ apply Steps~1--4
of the preceding proof to $F$ alone with $M=2^{j+1}$. The midpoint $P_j$ and half-difference
$Q_j$ of the two brackets depend only on the first factor, since the kernel is a product.
They are uniformly bounded invariant trigonometric polynomials of frequency $O(2^j)$ with
\[
 |F-P_j|\le Q_j,\qquad H(Q_j)\ll2^{-j}.
\]
For a constant indicator take the indicator itself and error zero. Similarly take $U_k,V_k$
on the elliptic factor with $|G-U_k|\le V_k$ and $H(V_k)\ll2^{-k}$.

For a character polynomial $R=\sum_\tau a_\tau\Theta_\tau$ on either factor or their product
write $B(R)=\sum_\tau |a_\tau|\dim\tau$. This quantity is multiplicative for products on
separate factors. Put $R_0=P_0$, $D_0=1+\sup|P_0|$ and for $j\ge1$ let
\[
 R_j=P_j-P_{j-1},\qquad D_j=Q_j+Q_{j-1}.
\]
Then $|R_j|\le D_j$, $H(D_j)\ll 2^{-j}$ and $D_j$ is uniformly bounded. Thus $R_j,D_j,Q_j$
have Haar $L^2$ norm $O(2^{-j/2})$. By \cref{c:lem-chars} on the first factor, at frequency
$O(2^j)$ there are $O(2^{5j})$ characters, each of dimension $O(2^{25j})$. Parseval and
Cauchy--Schwarz therefore give
\[
 B(R_j)+B(D_j)+B(Q_j)\ll 2^{(25+5/2-1/2)j}=2^{27j}.
\]
On the second factor the same argument with the uniform supremum bound, $O(2^k)$ characters
and dimensions $O(2^k)$ gives $B(U_k)+B(V_k)\ll 2^{3k/2}$.

Fix $L\ge0$, set $k_j=2(L-j)$ for $0\le j\le L$ and define
\[
 T_L=\sum_{j=0}^L R_j U_{k_j},\qquad
 E_L=Q_L+\sum_{j=0}^L D_j V_{k_j}.
\]
The identity $\sum_{j=0}^L R_j=P_L$ and $|G|\le1$ give $|FG-T_L|\le E_L$. By the product
Haar measure and the preceding bounds,
\begin{align*}
 H(E_L)&\ll 2^{-L}+\sum_{j=0}^L 2^{-j-2(L-j)}\ll 2^{-L},\\
 B(T_L)+B(E_L)&\ll 2^{27L}+\sum_{j=0}^L 2^{27j+3(L-j)}\ll 2^{27L}.
\end{align*}
All degrees are $O(2^{2L})$. For $2^{2L}\le X$, apply \eqref{c:eq-U} to the non-trivial
characters in $T_L\pm E_L$ as in Step~5 of the preceding proof. We obtain
\[
 |\nu_X(FG)-H(FG)|\ll_{c_0,S}2^{-L}+2^{27L}\frac{\log^2 X}{\sqrt X}.
\]
Taking $2^L$ within a factor two of $(\sqrt X/\log^2X)^{1/28}$ proves the bound for large $X$.
Bounded $X$ are absorbed in the constant. When $J=\RR$ use $U_k=1$, $V_k=0$ throughout.

Finally on $Y<p\le2Y$ the condition $w_1(p)=t$ puts $x_p$ in an interval of length at most
$|t|Y^{-3/2}$. Its Haar mass is $O(|t|Y^{-3/2})$ by \cref{c:lem-dens}. Apply the bound with
$J=\RR$ up to $2Y$ and use $\pi_S(2Y)\ll Y/\log Y$. This gives
$O_{t,c_0,S}(Y^{55/56}(\log Y)^{-13/14})$ on that interval. The dyadic sum for $Y\ge\sqrt X$
is geometric up to an absolute factor, and smaller primes contribute $O(\sqrt X)$.
\end{proof}

\subsection{Windows in the elliptic trace}\label{c:ss-window}

When only the elliptic trace is restricted to an interval, and the symplectic class
enters through a fixed polynomial, a single variable has to be approximated and the
loss is much smaller. This is the statement relevant for questions of Lang--Trotter type
on the elliptic factor.

Let $\cscl$ denote the semicircle law, $\cscl(J)=\tfrac1{2\pi}\int_{J\cap[-2,2]}\sqrt{4-t^2}\,dt$; it is the law
of $y$ under the Haar measure. A polynomial $P$ in $\csfe_1,\dots,\csfe_5$ is a class function of the
symplectic variable $A$ alone, and it is a finite linear combination
\[
   P=\sum_{\lambda\in\Lambda_P}c_\lambda\,\Theta_\lambda
\]
of irreducible characters of $\mathrm{USp}(10)$, because the $\csfe_j$ are characters. Since $\cST$ is
a product, $H\bigl(P(A)\mathbf 1_J(y)\bigr)=H(P)\,\cscl(J)$.

\begin{lemma}[one-variable brackets]\label{c:lem-bracket1}
There is an absolute constant $C_{14}$ with the following property. For every interval $J\subseteq\RR$
and every integer $M\ge2$ there are real even trigonometric polynomials $G^+$ and $G^-$ on $\cTor$,
of degree at most $2M-2$, such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G^-(\varphi)\le\mathbf 1_J(2\cos\varphi)\le G^+(\varphi)$ for all $\varphi$, and $\int_\cTor(G^+-G^-)\le C_{14}/M$;
\item $G^\pm=\sum_{k=0}^{2M-2}b^\pm_k\,\chi_k$ with $\chi_k(\varphi)=\sin((k+1)\varphi)/\sin\varphi$ the character of
 $\Sym^k$, and $|b^\pm_k|\le C_{14}/(k+1)$;
\item $|b^\pm_0-\cscl(J)|\le2C_{14}/M$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $G(\varphi)=\mathbf 1_J(2\cos\varphi)$. If it is constant, take
$G^+=G^-=G$. Otherwise it is the indicator function of a subset of $\cTor$ which is
symmetric under $\varphi\mapsto-\varphi$ and is a union of at most two arcs; let $\mathcal E\subset\cTor$ be the set
of their endpoints, at most four points, and put
$\beta_1(\varphi)=\sum_{e\in\mathcal E}(1+M|\varphi-e|)^{-2}$, where $|\varphi-e|$ is the distance on $\cTor$.

(a) If $G(\varphi-v)\ne G(\varphi)$ then some $e\in\mathcal E$ lies on the arc between $\varphi-v$ and $\varphi$, so
$|\varphi-e|\le|v|$. By \cref{c:lem-kernel}\textup{(c)},
$|G-G*\phi_M|(\varphi)\le C_7(1+M\min_e|\varphi-e|)^{-3}\le C_7\beta_1(\varphi)$. For $|v|\le1/M$ we have
$1+M|\varphi-v-e|\le2(1+M|\varphi-e|)$, so $\beta_1(\varphi-v)\ge\beta_1(\varphi)/4$ and, by
\cref{c:lem-kernel}\textup{(d)}, $\beta_1*\phi_M\ge\tfrac14c_8\beta_1$. Hence
\[
   G^\pm=G*\phi_M\pm\frac{4C_7}{c_8}\,\beta_1*\phi_M
\]
satisfy $G^-\le G\le G^+$. They are real, even, of degree at most $2M-2$, and
\[
   \int_\cTor(G^+-G^-)=\frac{8C_7}{c_8}\int_\cTor\beta_1\le\frac{8C_7}{c_8}\cdot4\cdot\frac1\pi\int_0^\infty\frac{dv}{(1+Mv)^2}=\frac{32C_7}{\pi c_8M} .
\]

(b) Let $\hat g(k)=\int_\cTor G^\pm(\varphi)e^{-ik\varphi}$; these numbers are real and even in $k$. The
Fourier coefficient of index $k\ne0$ of the indicator of an arc is at most $1/(\pi|k|)$ in
absolute value, those of $\phi_M$ are at most $1$, and those of $\beta_1$ are at most
$\int\beta_1\le4/(\pi M)$. So for $1\le|k|\le2M-2$, where $1/M\le2/|k|$,
\[
   |\hat g(k)|\le\frac2{\pi|k|}+\frac{4C_7}{c_8}\cdot\frac4{\pi M}\le\frac{C}{|k|},\qquad|\hat g(0)|\le C,\qquad\hat g(k)=0\ \ (|k|>2M-2).
\]
Using $2\cos k\varphi=\chi_k(\varphi)-\chi_{k-2}(\varphi)$ for $k\ge1$, with $\chi_{-1}=0$,
\[
   G^\pm=\hat g(0)+\sum_{k\ge1}2\hat g(k)\cos k\varphi=\sum_{k\ge0}\bigl(\hat g(k)-\hat g(k+2)\bigr)\chi_k ,
\]
so $b^\pm_k=\hat g(k)-\hat g(k+2)$ and $|b^\pm_k|\le3C/(k+1)$.

(c) The Haar measure of $\mathrm{SU}(2)$ in the coordinate $\varphi$ is $2\sin^2\varphi\,d\varphi/2\pi$, of
density at most $2$, and $b^\pm_0=\int_\cTor G^\pm\,2\sin^2\varphi$ while
$\cscl(J)=\int_\cTor G\,2\sin^2\varphi$. By (a), $|b^\pm_0-\cscl(J)|\le2\int_\cTor(G^+-G^-)$.
\end{proof}

\begin{theorem}[elliptic windows; conditional on \cHcompl]\label{c:thm-window}
Let $P=\sum_{\lambda\in\Lambda_P}c_\lambda\Theta_\lambda$ be a polynomial in $\csfe_1,\dots,\csfe_5$. Assume \cHcompl, with constant
$c_0$, for the family
\[
   \mathfrak F_P=\bigl\{\Theta_\lambda\otimes\Sym^k\ :\ \lambda\in\Lambda_P\cup\{0\},\ k\ge0\bigr\}
\]
of irreducible representations of $\cST$. Then there is a constant $C$ depending only on $P$,
$c_0$ and $S$ such that for all $X\ge3$ with $\pi_S(X)\ge1$ and all intervals $J\subseteq\RR$
\[
   \Bigl|\ \frac1{\pi_S(X)}\sum_{\substack{p\le X\\ p\notin S}}P(A_p)\,\mathbf 1_J(y_p)-H(P)\,\cscl(J)\ \Bigr|\le C\,X^{-1/4}\log X .
\]
\end{theorem}

\begin{proof}
\emph{Step 1: reduction to $P\ge0$.} The zero polynomial gives the assertion directly. The discrepancy
before taking absolute values is linear in $P$. A real $P$ is the difference of
the non-negative polynomials $P+\sup|P|$ and $\sup|P|$, whose character expansions involve
only $\Lambda_P\cup\{0\}$, and a complex $P$ is treated through $\sum_\lambda\Re(c_\lambda)\Theta_\lambda$ and
$\sum_\lambda\Im(c_\lambda)\Theta_\lambda$. So we may assume that $P$ is real and non-negative; then $H(P)\ge0$ and the
$c_\lambda$ are real.

\emph{Step 2: bracketing.} Let $M\ge2$ and let $G^\pm$ be the brackets of \cref{c:lem-bracket1} for
$J$. Writing $B_p=\mathrm{diag}(e^{i\varphi_p},e^{-i\varphi_p})$, so that $y_p=2\cos\varphi_p$, and using $P\ge0$,
\begin{equation}\label{c:eq-winbracket}
   \sum_{\substack{p\le X\\ p\notin S}}P(A_p)G^-(\varphi_p)\le\sum_{\substack{p\le X\\ p\notin S}}P(A_p)\mathbf 1_J(y_p)\le\sum_{\substack{p\le X\\ p\notin S}}P(A_p)G^+(\varphi_p).
\end{equation}

\emph{Step 3: the uniform estimate.} By \cref{c:lem-bracket1}\textup{(b)},
\[
   \sum_{\substack{p\le X\\ p\notin S}}P(A_p)G^\pm(\varphi_p)=\sum_{k=0}^{2M-2}b^\pm_k\sum_{\lambda\in\Lambda_P}c_\lambda\sum_{\substack{p\le X\\ p\notin S}}\Theta_\lambda(A_p)\,\chi_k(B_p).
\]
The representation $\Theta_\lambda\otimes\Sym^k$ is irreducible of dimension $d_\lambda(k+1)$ and degree $|\lambda|+k$,
with Haar mean $1$ if $(\lambda,k)=(0,0)$ and $0$ otherwise. By \eqref{c:eq-U}, with
$n_P=\max_{\lambda\in\Lambda_P}|\lambda|$ and $M\le X$,
\begin{align*}
   \Bigl|\sum_{\substack{p\le X\\ p\notin S}}\Theta_\lambda(A_p)\chi_k(B_p)-\mathbf 1_{(\lambda,k)=(0,0)}\Li(X)\Bigr|
   &\le C_U\,d_\lambda(k+1)\sqrt X\log(3+n_P+2M+X)\\
   &\le C'\,d_\lambda(k+1)\sqrt X\log X ,
\end{align*}
where $\mathbf 1_{(\lambda,k)=(0,0)}$ is $1$ if $\lambda=0$ and $k=0$, and $0$ otherwise, and $C'$ depends on
$c_0$, $S$ and $n_P$.
The coefficient of the trivial character in $P$ is $H(P)$. With $|b^\pm_k|\le C_{14}/(k+1)$,
the factor $k+1$ of the dimension cancels against the decay of the coefficients:
\begin{equation}\label{c:eq-winU}
\begin{aligned}
   \Bigl|\sum_{\substack{p\le X\\ p\notin S}}P(A_p)G^\pm(\varphi_p)-b^\pm_0\,H(P)\,\Li(X)\Bigr|
   &\le\sum_{k=0}^{2M-2}\frac{C_{14}}{k+1}\ \sum_{\lambda\in\Lambda_P}|c_\lambda|\,C'd_\lambda(k+1)\sqrt X\log X\\
   &\le C_P\,M\sqrt X\log X ,\qquad C_P=2C'C_{14}\sum_{\lambda\in\Lambda_P}|c_\lambda|\,d_\lambda .
\end{aligned}
\end{equation}

\emph{Step 4: normalization.} The case $(\lambda,k)=(0,0)$ of \eqref{c:eq-U} gives
$|\pi_S(X)-\Li(X)|\le C_U\sqrt X\log(3+X)$, so for $X\ge X_0(c_0,S)$ we have
$\pi_S(X)\ge X/(2\log X)$ and $|\Li(X)/\pi_S(X)-1|\le C\log^2X/\sqrt X$. Dividing \eqref{c:eq-winU} by
$\pi_S(X)$ and using \cref{c:lem-bracket1}\textup{(c)} and $|b_0^\pm|\le C_{14}$,
\[
   \Bigl|\frac1{\pi_S(X)}\sum_{\substack{p\le X\\ p\notin S}}P(A_p)G^\pm(\varphi_p)-H(P)\,\cscl(J)\Bigr|\le C_P'\Bigl(\frac1M+M\,\frac{\log^2X}{\sqrt X}\Bigr).
\]

\emph{Step 5: choice of $M$.} With \eqref{c:eq-winbracket} the same bound holds for the average of
$P(A_p)\mathbf 1_J(y_p)$. Take $M=\max(2,\lceil X^{1/4}/\log X\rceil)\le X$. Then
$1/M\le X^{-1/4}\log X$ and $M\log^2X/\sqrt X\le X^{-1/4}\log X+3\log^2X/\sqrt X\le C\,X^{-1/4}\log X$. For
$X<X_0$ the left-hand side of the theorem is at most $2\sup|P|$, and the bound holds after
enlarging $C$.
\end{proof}

\begin{corollary}[conditional averages in a window]\label{c:cor-condavg}
Under the hypotheses of \cref{c:thm-window} there is a constant $C$, depending only on $P$, $c_0$
and $S$, such that for all $X\ge3$ with $\pi_S(X)\ge1$,
all $\eta\in(0,\tfrac12]$ and all intervals $J$ with
$\cscl(J)\ge(C/\eta)\,X^{-1/4}\log X$,
\[
   \Bigl|\ \frac{\sum_{p\le X,\ p\notin S,\ y_p\in J}P(A_p)}{\#\{p\le X:\ p\notin S,\ y_p\in J\}}-H(P)\ \Bigr|\le2\bigl(1+|H(P)|\bigr)\,\eta .
\]
For example, the average of $x_p^2$ over the primes $p\le X$ with $y_p\in J$ tends to $1$ as soon as
$\cscl(J)\,X^{1/4}/\log X\to\infty$.
\end{corollary}

\begin{proof}
Apply \cref{c:thm-window} to $P$ and to the constant polynomial $1$, and let $C$ be the larger of
the two constants. The numerator is $\pi_S(X)\bigl(H(P)\cscl(J)+\epsilon_1\bigr)$ and the denominator
is $\pi_S(X)\bigl(\cscl(J)+\epsilon_2\bigr)$ with $|\epsilon_1|,|\epsilon_2|\le CX^{-1/4}\log X\le\eta\,\cscl(J)$. Hence
\[
   \Bigl|\frac{H(P)\cscl(J)+\epsilon_1}{\cscl(J)+\epsilon_2}-H(P)\Bigr|=\frac{|\epsilon_1-H(P)\epsilon_2|}{\cscl(J)+\epsilon_2}\le\frac{(1+|H(P)|)\,\eta\,\cscl(J)}{(1-\eta)\,\cscl(J)}\le2\bigl(1+|H(P)|\bigr)\eta .
\]
The example is $P=\csfe_1^2=x^2$, with $H(x^2)=1$.
\end{proof}

\subsection{Primes with a given trace of Frobenius}\label{c:ss-LT}

We finally record what the window estimate gives for the counting function of the
conjecture of Lang and Trotter \cite{LangTrotter76} for the elliptic factor $E$, and what
it does not give.

\begin{corollary}[conditional on \cHcompl\ for $\{\Sym^k\}$]\label{c:cor-LT}
Assume \cHcompl, with constant $c_0$, for the family $\{\Sym^k\mathrm{std}_2\}_{k\ge0}$, that is,
the Riemann Hypothesis for $\zeta$ and for the completed symmetric power $L$-functions of $E$.
Then there is a constant $C$ depending only on $c_0$ and $S$ such that for all $X\ge3$ and all
integers $t$ with $|t|\le X^{1/4}$
\[
   \#\{p\le X:\ p\notin S,\ a_p(E)=t\}\le C\,X^{3/4} .
\]
More generally, if $P\ge0$ is a polynomial in $\csfe_1,\dots,\csfe_5$ and \cHcompl\ holds for the
family $\mathfrak F_P$ of \cref{c:thm-window}, then
$\sum_{p\le X,\ p\notin S,\ a_p(E)=t}P(A_p)\le C_P\,X^{3/4}$ for the same $X$ and $t$.
\end{corollary}

\begin{proof}
Let $Y\ge3$. If $Y<p\le2Y$ and $a_p(E)=t$, then $y_p=t/\sqrt p$ lies in the closed interval $J_Y$ with
endpoints $t/\sqrt{2Y}$ and $t/\sqrt Y$, of length at most $|t|\,Y^{-1/2}$, so that
$\cscl(J_Y)\le|t|\,Y^{-1/2}/\pi$. By \cref{c:thm-window} with $P=1$, applied at $2Y$,
\begin{align*}
   \#\{Y<p\le2Y:\ p\notin S,\ a_p(E)=t\}&\le\pi_S(2Y)\Bigl(\cscl(J_Y)+C(2Y)^{-1/4}\log2Y\Bigr)\\
   &\le C'\Bigl(\frac{|t|\sqrt Y}{\log Y}+Y^{3/4}\Bigr).
\end{align*}
Sum this over $Y=X/2,X/4,\dots$ as long as $Y\ge3$, and bound the number of primes $p\le6$ by $3$. The
terms $Y^{3/4}$ sum to $O(X^{3/4})$, and the terms $|t|\sqrt Y/\log Y$ sum to $O(|t|\sqrt X)$, which is
$O(X^{3/4})$ for $|t|\le X^{1/4}$. For the weighted statement use \cref{c:thm-window} with the given
$P$: since $P\ge0$, the sum of $P(A_p)$ over the primes $Y<p\le2Y$ with $a_p(E)=t$ is at most
$\pi_S(2Y)\bigl(H(P)\cscl(J_Y)+C(2Y)^{-1/4}\log2Y\bigr)$, and the summation is the same.
\end{proof}

For comparison the unseparated rectangle estimate gives the following
weaker bound. The stronger exponent $55/56$ was proved in
\cref{c:thm-separated}.

\begin{corollary}[a fixed trace on the rank-ten factor; conditional on \cHcompl]\label{c:cor-LTW}
Assume the hypothesis of \cref{c:thm-rect}. For every integer $t$ there is a constant $C_t$,
depending only on $t$, $c_0$ and $S$, such that for all $X\ge3$
\[
   \#\{p\le X:\ p\notin S,\ w_1(p)=t\}\le C_t\,X^{59/60}(\log X)^{-14/15} .
\]
\end{corollary}

\begin{proof}
Let $Y\ge3$. If $Y<p\le2Y$ and $w_1(p)=t$, then $x_p=t\,p^{-3/2}$ lies in the closed interval $I_Y$ with
endpoints $t(2Y)^{-3/2}$ and $tY^{-3/2}$, of length at most $|t|Y^{-3/2}$. By \cref{c:lem-dens},
$H(\mathbf 1_{I_Y}(x))\le C_9|t|Y^{-3/2}$. By \cref{c:thm-rect} with $I=I_Y$ and $J=\RR$, applied at $2Y$,
\begin{align*}
   \#\{Y<p\le2Y:\ p\notin S,\ w_1(p)=t\}&\le\pi_S(2Y)\Bigl(C_9|t|Y^{-3/2}+C\Bigl(\frac{\log^22Y}{\sqrt{2Y}}\Bigr)^{1/30}\Bigr)\\
   &\le C_t'\,Y^{59/60}(\log Y)^{-14/15},
\end{align*}
because $Y^{-3/2}\le(\log^2Y/\sqrt Y)^{1/30}$ and
$(Y/\log Y)(\log^2Y/\sqrt Y)^{1/30}=Y^{59/60}(\log Y)^{-14/15}$. Summing over
$Y=X/2,X/4,\dots$ as in the proof of \cref{c:cor-LT} gives the claim.
\end{proof}

\begin{remark}[What is and what is not obtained]\label{c:rem-LT}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{The bound of \cref{c:cor-LT} is known.} Under the same hypothesis, with the standard
 form of the completed $L$-functions, \cite[Theorem~1.3]{RouseThorner17} gives the stronger bound
 $O(X^{3/4}/\sqrt{\log X})$ in dyadic intervals for newforms of squarefree level, and
 \cite{Murty85,BucurKedlaya16,Thorner21} give the Sato--Tate discrepancy $O(X^{3/4})$ up to
 powers of $\log X$. Under the Riemann Hypothesis for Artin $L$-functions,
 \cite[Theorem~1.2]{Zywina15} gives $O(X^{4/5}(\log X)^{-3/5})$ for $t\ne0$ and
 $O(X^{3/4}(\log X)^{-1/2})$ for $t=0$, and unconditionally \cite[Theorem~1.4]{ThornerZaman18}
 gives $O(X(\log\log X)^2(\log X)^{-2})$. The corollary is stated only to locate the present
 method among these results.
\item \emph{No asymptotic formula.} The conjecture predicts
 $\#\{p\le X:a_p(E)=t\}\sim c_{E,t}\sqrt X/\log X$
 when $c_{E,t}>0$. For the present curve odd $t$ are excluded at
 every good prime because $a_p(E)\equiv p+1\pmod4$ (\cref{c:comp-window}). A fixed trace corresponds to a
 window of width $X^{-1/2}$ in $y_p$, far below the resolution $X^{-1/4}\log X$ of
 \cref{c:thm-window}. Neither the asymptotic formula, nor a lower bound, nor even the infinitude
 of such primes for a given $t\ne0$ follows from the hypotheses of Part~II.
\item \emph{Nothing on Koblitz's conjecture.} The primality of $\#E(\FF_p)=p+1-a_p(E)$
 \cite{Koblitz88}, or for the present curve, where $4$ divides $\#E(\FF_p)$, the primality of
 the quotient of $\#E(\FF_p)$ by a fixed integer as in the refinement \cite{Zywina11}, is not a
 condition on the class $g_p$ in a fixed or slowly shrinking set: it is a conjunction of
 divisibility conditions modulo all primes up to $\sqrt p$, that is, of Chebotarev conditions in
 division fields of unbounded degree. \Cref{c:prop-twist,c:prop-perm} treat one fixed Chebotarev
 condition, with constants depending on the field, and give nothing uniform.
\item \emph{The rank-ten factor.} The probabilistic heuristic of \cite{LangTrotter76}, applied to
 the weight-three factor, assigns to the event $w_1(p)=t$ a probability of order $p^{-3/2}$, whose
 sum over $p$ converges; one therefore expects only finitely many such primes for each $t$.
 \Cref{c:cor-LTW} is very far from this: relative to $X/\log X$ it saves a factor
 $X^{-1/60}(\log X)^{1/15}$. The separated estimate improves
 that factor to $X^{-1/56}(\log X)^{1/14}$.
\item \emph{What is new relative to the elliptic factor alone.} The weight $P(A_p)$:
 \cref{c:thm-window,c:cor-condavg} say that, conditionally, the rank-ten class is
 asymptotically independent of the elliptic trace in windows
 whose semicircle mass divided by $X^{-1/4}\log X$ tends to infinity,
 with the Haar moments of $\mathrm{USp}(10)$ as conditional moments. For $P=1$ the
 hypothesis reduces to the Generalized Riemann Hypothesis for the symmetric powers of $E$
 (\cref{c:rem-Hcompl}\textup{(d)}). For nonconstant $P$ it also
 involves $L$-functions of the representations
 $\Theta_\lambda\otimes\Sym^k$ of ranks $d_\lambda(k+1)$ with
 $\lambda\ne0$. We assume their analytic continuation and the
 remaining clauses of \cHcompl.
\end{enumerate}
\end{remark}

\section{Numerical checks}\label{c:sec-num}

This section reports the computations which accompany Part~II. They serve two
purposes: to verify the exact representation-theoretic constants used in the proofs
(dimensions and Haar moments), and to compare the Haar predictions with the available
sample of Frobenius classes. The comparison is descriptive; a finite list of primes
supplies neither an error constant nor evidence for any of the hypotheses.

\begin{computation}[exact data for $\cST$]\label{c:comp-haar}
The script \file{moments.py} computes Haar integrals of monomials in $x$ and $y$ in two
independent ways: by Weyl's integration formula in the form
\[
   H(G)=\sum_{w\in\cWeyl}\mathrm{sgn}(w)\,\bigl[e^{i(\delta-w\delta)\cdot u}\bigr]\,G,
\]
where $[e^{i\mu\cdot u}]G$ is a Fourier coefficient and $\delta$ is the half-sum of the positive
roots, and by counting closed lattice walks confined to the dominant Weyl chamber. The two
methods agree. The results are
\begin{align*}
   \int_{\cST}x^{2k}\,dg&=1,\ 3,\ 15,\ 105,\ 945,\ 10394&&(k=1,\dots,6),\\
   \int_{\cST}y^{2k}\,dg&=1,\ 2,\ 5,\ 14&&(k=1,\dots,4),
\end{align*}
all odd moments vanish, and consequently
\[
   H(x^2)=1,\quad H(xy)=0,\quad H(x^4)=3,\quad H(x^2y^2)=1,\quad H(y^4)=2,\quad H(x^6)=15 .
\]
The value $H(x^4)=3$ is the number $\dim\End_{\GSp_{10}}(W^{\otimes2})=3$ of \cref{c:lem-three}. The script also
evaluates Weyl's dimension formula: the fundamental representations of $\Sp_{10}$ have
dimensions $10,44,110,165,132$, the representation of highest weight $2\varepsilon_1$ has
dimension $55$, and $\cST$ has $25+1$ positive roots. These are the values used in
\cref{c:prop-nocomp,c:lem-three,c:prop-autom,c:lem-chars}.
\end{computation}

\begin{computation}[empirical moments]\label{c:comp-emp}
\Cref{c:tab-emp} gives the cumulative means of six monomials in $(x_p,y_p)$ over the good primes
$p\le X$, for the $4199$ primes of the sample up to $40\,000$, together with the Haar values of
\cref{c:comp-haar}. The traces $w_1(p)$ and $u_1(p)$ of these primes were computed exactly by the script
\file{traces_table.py} (file \file{traces_r1_40000.csv}), and \file{moments.py} recomputes the means from that file; for every
row it also checks the relation $u_1(p)=p\,a_p(E)$ and the bounds $|x_p|\le10$, $|y_p|\le2$.
\begin{table}[ht]
\centering
\caption{Cumulative means of monomials in the normalized traces (\cref{c:comp-emp}).}\label{c:tab-emp}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$X$ & primes & $x^2$ & $xy$ & $x^4$ & $x^2y^2$ & $y^4$ & $x^6$\\
\midrule
$1000$ & $164$ & $1.191$ & $-0.141$ & $5.727$ & $1.211$ & $1.787$ & $58.057$\\
$5000$ & $665$ & $1.019$ & $-0.058$ & $3.791$ & $0.955$ & $1.808$ & $28.706$\\
$10000$ & $1225$ & $1.023$ & $-0.035$ & $3.647$ & $0.981$ & $1.882$ & $24.416$\\
$20000$ & $2258$ & $1.026$ & $-0.027$ & $3.585$ & $1.052$ & $2.020$ & $24.117$\\
$30000$ & $3241$ & $1.015$ & $-0.023$ & $3.351$ & $1.023$ & $2.003$ & $20.940$\\
$40000$ & $4199$ & $1.014$ & $-0.018$ & $3.279$ & $1.020$ & $2.020$ & $19.525$\\
\midrule
Haar & & $1$ & $0$ & $3$ & $1$ & $2$ & $15$\\
\bottomrule
\end{tabular}
\end{table}
The low moments are close to the Haar values and the sixth moment of $x$ moves towards $15$
slowly. This is compatible with \cref{c:cor-moments}, but it does not test it: at $X=40\,000$
the bound of \cref{c:cor-moments} for the unscaled sixth moment is an unspecified constant times
$10^6\,X^{-1/2}\log^2X\approx5.6\cdot10^5$, far larger than the moment itself.
\end{computation}

\begin{computation}[the elliptic trace and windows]\label{c:comp-window}
The script \file{checks_p5.py} compares the same sample with the statements of
\cref{c:ss-window,c:ss-LT}; again the comparison is descriptive.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The Kolmogorov distance between the empirical distribution of the $4199$ values $y_p$ and
 the semicircle law is $0.012$, so that $|\nu_X\{y\in J\}-\cscl(J)|\le0.024$ for all intervals $J$. The
 quantity $X^{-1/4}\log X$ of \cref{c:thm-window} equals $0.75$ at $X=40\,000$.
\item The means of $x_p^2$ over the primes with $y_p$ in $[-2,-1]$, $[-1,0]$, $[0,1]$ and $[1,2]$ are
 $0.952$, $1.056$, $0.979$ and $1.050$, on $805$, $1276$, $1306$ and $843$ primes; the Haar value of
 \cref{c:cor-condavg} is $1$.
\item The numbers of primes $p\le40\,000$ with $a_p(E)=0$, $2$, $-2$ are $31$, $29$, $32$, while
 $X^{3/4}\approx2828$ and $\sqrt X/\log X\approx19$. No prime of the sample has an odd trace: the curve $E$
 has its three points of order two defined over $\QQ$, so $4$ divides $\#E(\FF_p)$ and
 $a_p(E)\equiv p+1\pmod4$ for every odd prime $p$ of good reduction.
\end{enumerate}
The same script checks numerically the constants of \cref{c:lem-kernel}, the normalization
used in \cref{c:lem-dens}, the dimension bound of \cref{c:lem-chars} on random highest weights,
and the elementary inequalities used in \cref{c:lem-abel,c:lem-U2,c:lem-bracket1}.
\end{computation}

\begin{remark}[Summary of Part~II]\label{c:rem-summary}
Under \cHpole\textup{(a)}, or \cHsum, for one compatible system of rank $44$, or under \cHcomp, the
monodromy group of the fibre $\lift$ is $\GSp_{10}$ at every coefficient prime. Under
\cHpole\textup{(b)} the Frobenius classes are equidistributed in $\mathrm{USp}(10)\times\mathrm{SU}(2)$;
under \cHsum\ the averages of a fixed polynomial have remainder $O(\sqrt X\log X)$; under \cHcompl\
the remainder is uniform in the test representation, which yields the discrepancy bounds of
\cref{c:sec-disc}. None of these statements is proved unconditionally here, and none of the
hypotheses has been verified by us: they are implications from statements whose formal
proofs are announced in the repository cited at the beginning of Part~II.
\end{remark}

\section{A separate implication in weights zero and one}\label{ss:bridge}
This implication is independent of the five analytic hypotheses in
Part~II. The unconditional input is \cref{cor:exotic}. For each
$\ell\ge10^9$ consider the following assertion restricted to
representations of $\GQ$ which are absolutely irreducible,
crystalline at $\ell$, unramified outside $\{2,3,5,7,\ell\}$,
symplectically paired into $\Ql(-1)$ and of dimension four or six.
Require Hodge--Tate weights zero and one, each occurring half the
time, and purity of weight one away from these primes.

\begin{proposition}[A local integrality implication]\label{prop:weakfm}
Suppose that, in the indicated class, at least one eigenvalue of
geometric Frobenius at $13$ is always an algebraic integer. Then
$G_\ell=\GSp_{10}$ for every $\ell$ for \eqref{eq:lift}.
It suffices instead to assume that each such representation occurs,
after some finite extension of the base, in the ordinary untwisted
cohomology of a scheme of finite type.
\end{proposition}
\begin{proof}
For smaller $\ell$ apply \cref{cor:billion}. Otherwise a splitting
would supply $D(1)$ as in \cref{cor:exotic}. Its alternating pairing
takes values in $\Ql(-3)(2)=\Ql(-1)$. Its good eigenvalues are the
original weight-three eigenvalues divided by the residue cardinality,
so it is pure of weight one. The ramification restriction follows
from the original system. At $13$ none of the eigenvalues is
integral over $\ZZ$, contradicting the first hypothesis. Under
the alternative hypothesis use \cref{prop:singleplace}(3).
\end{proof}

\emph{Relation with the source.}
The specification \file{Challenge.lean}, lines 29367--29370 in the
revision recorded in \file{extra.csv}, and the entry
\file{weights_zero_one_iff_abelian_varieties} of
\file{Results/Main.lean} suggest the following classical reading.
An irreducible geometric representation with weights in $\{0,1\}$
either has finite image up to one of the indicated twists or is
a constituent of the dual of a Tate module of an abelian variety.
Any finite image representation has only weight zero, and a twist
cannot collapse two distinct weights. The dual Tate module gives
ordinary first cohomology. Thus this reading would suffice.
The trichotomy file uses reciprocity input. We have not certified
the formal identification of geometricity, the signs of the weights,
the dual or the constituent construction. None is assumed in Part~I.

\subsection{A boundary test for passage to constituents}\label{ss:boundarygrowth}
The local growth estimates in \file{OrderOfGrowth.lean}, lines
9--39, involve bounded local parameters and additional analytic
inputs. Such a bound on local parameters alone does not exclude poles
in a quotient. The next test isolates exactly the missing information
in \cref{c:prop-irr}. It is a criterion, with no estimate for the
actual boundary integrals assumed elsewhere.

Write $a=(\lambda,b)$ and $M_{ac}$ for the multiplicity of the lower
weight $c<a$ in the chosen highest-weight monomial $\tau_a$.
Restrict first to a finite set closed under taking these lower weights.
The diagonal multiplicity is one. Let $B$ be the inverse over $\ZZ$
of the unit triangular matrix $1+M$. Under hypotheses \textup{(1)}
and \textup{(3)} of \cref{c:prop-irr} set
\[
             Z_a(s)=\prod_c\Xi(s,\tau_c)^{B_{ac}} .
\]
The meromorphic function is independent of enlarging the finite
set, by triangular recursion. Every specified weight has a finite
lower closure by the degree bound and finiteness at each degree.

\begin{proposition}[A sharp boundary criterion]\label{prop:boundarygrowth}
Under those two hypotheses, the conclusion of \cref{c:prop-irr}
with the assigned data is equivalent to either one of the following
conditions, for every $a$.
\begin{enumerate}
\item At every $\rho$ on the critical line,
$\sum_c B_{ac}\operatorname{ord}_{\rho}\Xi(s,\tau_c)\ge0$.
\item For every integer $T\ge1$,
\[
       \liminf_{\delta\downarrow0}
       \delta\int_{-T}^T |Z_a(1/2+\delta+it)|^2\,dt=0 .
\]
\end{enumerate}
In \textup{(2)} one may replace $Z_a$ by the continued incomplete
Euler product of the constituent. No uniformity in $a$ or $T$ is
required.
\end{proposition}
\begin{proof}
On $\Re s>1$ triangular inversion and additivity give the completed
function of the constituent. All possible poles of $Z_a$ are on
the critical line. The first condition cancels exactly those poles.
If it holds, Hadamard factorisation of the finitely many monomial
functions gives a genus-at-most-one product for the remaining
zeros, times an exponential of a linear polynomial. The remaining
zero counts are bounded by a finite weighted sum of the numerator
zero counts. As in \cref{c:prop-irr} the order is at most one.
The functional equation follows by multiplication with the same
integer exponents. All conductor bounds are supplied by hypothesis
\textup{(3)}. Conversely the completed function must agree with
$Z_a$ by analytic continuation, so entireness implies the first
condition.

On a compact segment free of poles the integral is bounded as
$\delta$ tends to zero. If there is a pole at $1/2+it_0$ of order
$e\ge1$, choose $T>|t_0|+1$. Its leading Laurent coefficient
gives $|Z_a|\ge c\delta^{-e}$ on $|t-t_0|\le\delta$ for all small
$\delta$, with $c>0$. The scaled integral is at least
$2c^2\delta^{2-2e}$. This rules out the second condition even for
a simple pole. The exponent is sharp since the local integral for
a simple pole grows as a positive constant times $1/\delta$.
Finally the factors relating the incomplete and completed functions
are holomorphic and nonvanishing on a neighbourhood of each compact
segment of the critical line, by the sign of the shifts and the
bounds on the bad local roots. They and their inverses are bounded
on a smaller compact neighbourhood. This proves the last assertion.
\end{proof}

\subsection{A positivity test using finitely many prime powers at each stage}
\label{ss:positive6}
The order test in \cref{prop:boundarygrowth} can be formulated
without zero ordinates in the input. This uses the explicit formula
and a positivity argument, in the spirit of Weil's criterion
(cf.\ \cite{Bombieri6}). In this application the zeros of the
monomials are already assumed on the line. The issue is their signed
multiplicities after inversion.

Put $s(z)=\sin(z/2)/(z/2)$ with $s(0)=1$, and
$w(z)=s(z)^8+s(z-1)^8$. For $0\le i,j\le N$ put
$x_{ij}=i\log 2+j\log 3$ and let
\[
 P(z)=\sum_{i,j=0}^N b_{ij}e^{ix_{ij}z},\qquad
 h(z)=w(z)P(z)\overline{P(\bar z)} .
\]
For a constituent $a$ use the assigned data in
\cref{c:prop-irr}\textup{(3)} to form
\[
 A_a(s)=[s(s-1)]^{m_a} Q_a^{s/2}\prod_j\cGamR(s+\kappa_{a,j}).
\]
Here $m_a$ is its Haar mean. Let $\Lambda_a(n)$ be zero except at
prime powers $p^r$, where it is $\log p$ times the sum of the
$r$-th powers of the normalised local roots, including the prescribed
bad roots. Use $\widehat h(x)=\int_{\mathbb R}h(t)e^{-ixt}\,dt$.

\begin{proposition}\label{prop:positive6}
Under \textup{(1)} and \textup{(3)} of \cref{c:prop-irr}, its
conclusion is equivalent to positive semidefiniteness, for every
$a$ and every $N\ge0$, of the Hermitian form
\begin{equation}\label{eq:pos6}
\begin{split}
 {\mathcal Q}_{a,N}(b)={}&
 \frac1\pi\Re\int_{\mathbb R}h(t-i)
                \frac{A_a'}{A_a}(3/2+it)\,dt\\
 &-\frac1\pi\Re\sum_{n\le e^4 6^N}
             \frac{\Lambda_a(n)}{\sqrt n}\,\widehat h(\log n).
\end{split}
\end{equation}
In fact if $\lambda_{a,N}$ is the least eigenvalue with respect
to the ordinary coefficient norm, the weaker looking requirement
$\liminf_{N\to\infty}\lambda_{a,N}/(N+1)^2\ge0$ for every $a$
is also equivalent.
\end{proposition}
\begin{proof}
Let $\nu_a(\gamma)$ be the signed order of $Z_a$ at
$1/2+i\gamma$. By order at most one and Jensen's bound, the total
absolute multiplicity up to height $T$ is $O_a((1+T)^{3/2})$.
In particular $\sum|\nu_a(\gamma)|w(\gamma)<\infty$ and $w$ is
strictly positive on the real axis because the two zero sets are
disjoint.

Integrate $h((s-1/2)/i)Z'_a(s)/Z_a(s)$ between the lines
$\Re s=3/2$ and $\Re s=-1/2$. To justify the contour, for arbitrarily
large integers $T$ choose a height in $[T,T+1]$ whose two signs
avoid all the finitely many monomial zero sets by $T^{-3}$.
The excluded lengths total $O_a(T^{-3/2})$. In the genus-one
logarithmic derivatives the terms with $|\rho|\le 3T$ contribute
$O_a(T^{9/2})$ on the horizontal segments, by this distance bound.
The rest contribute $O_a(T\sum_{|\rho|>3T}|\rho|^{-2})$.
As $h=O_b(T^{-8})$ there, both integrals tend to zero. The functional
equation and the reality of $h$ on the axis make the left-hand
contribution the conjugate of the right-hand contribution, with
the contour orientation included. Thus the residue sum is
$1/\pi$ times the real part of the integral on the right in the
$t$ variable.

On that line triangular inversion gives $Z_a=A_a L_a$ with the
absolutely convergent Euler product. Integrate its logarithmic
derivative term by term. Translating $t-i$ back to the real axis
in each Fourier integral contributes the factor $n$, leaving
$n^{-1/2}$. Since $s(z)=\int_{-1/2}^{1/2}e^{ixz}\,dx$, the transform
of $w$ is supported in $[-4,4]$. Frequency differences in $P$
increase this interval by at most $N\log 6$ in either direction.
This proves the exact identity
\[
       {\mathcal Q}_{a,N}(b)=
          \sum_\gamma\nu_a(\gamma)w(\gamma)|P(\gamma)|^2 .
\]
Nonnegative orders imply both assertions. Conversely fix a real
$t_0$ and take $b_{ij}=e^{-ix_{ij}t_0}/(N+1)$, of norm one.
Then $|P(t)|^2/(N+1)^2\le1$ and this expression tends to the
indicator of $t=t_0$. Indeed the two normalised geometric sums
can both fail to decay only if $(t-t_0)\log 2$ and
$(t-t_0)\log 3$ are multiples of $2\pi$, forcing $t=t_0$.
Dominated convergence gives the limit
$\nu_a(t_0)w(t_0)$ of the normalised form. A negative order
therefore violates even the liminf requirement. Apply
\cref{prop:boundarygrowth}.
\end{proof}

The frequencies can be any two with irrational ratio, with the
corresponding change of cutoff. Each stage needs finitely many
prime powers and an archimedean integral. The assertion over all
stages remains a hypothesis. A single frequency could merge distinct
ordinates separated by a period.

\subsection{Recovering the entire signed spectrum}\label{ss:R7spectrum}
One can remove the arithmetic restriction on the frequencies and
read off the total mass of the poles from local data. Keep the
hypotheses and the weight of \cref{prop:positive6}. For an integer
$N\ge2$ use $N$ coefficients and frequencies
\[
             x_j=j\,\frac{\log N}{N},\qquad 0\le j<N.
\]
Let $M_N$ be the Hermitian matrix of \eqref{eq:pos6} with these
frequencies, divided by $N$. The prime-power sum can be stopped at
$e^4 N$, since all frequency differences have modulus at most
$\log N$. The same contour argument applies to the new polynomial.
Write $m_\gamma=w(\gamma)\nu_a(\gamma)$, with distinct ordinates
listed once. For a real sequence $b$ let $b^+$ and $b^-$ denote
its positive entries and the absolute values of its negative
entries, respectively, each sorted in decreasing order and padded
with zeros. Apply the same convention to eigenvalues.

\begin{theorem}\label{thm:R7spectrum}
With the completed local data of \cref{prop:positive6},
\[
 \|\lambda^+(M_N)-m^+\|_1+
 \|\lambda^-(M_N)-m^-\|_1\longrightarrow0 .
\]
In particular the total weighted pole order is
\[
 \sum_{\nu_a(\gamma)<0} w(\gamma)|\nu_a(\gamma)|
 =\lim_{N\to\infty}\frac{\operatorname{Tr}|M_N|-
                              \operatorname{Tr}M_N}{2}.
\]
It vanishes precisely when this constituent has no negative order.
\end{theorem}
\begin{proof}
Write $v_N(t)=N^{-1/2}(e^{-it x_j})_{0\le j<N}$. The explicit
formula gives
\[
 M_N=\sum_\gamma m_\gamma v_N(\gamma)v_N(\gamma)^*
\],
with absolute convergence in trace norm by the zero count used in
\cref{prop:positive6}. For $b\ne0$ the modulus of the inner product
at separation $b$ is at most
$\min(1,1/(N|\sin(b\log N/(2N))|))$, interpreting a zero denominator
as infinity. It tends to zero. On any fixed finite subset $S$ of
distinct ordinates the Gram matrix $G$ therefore tends to the
identity. For $N$ large the truncated sum is isometric on its
column space to $G^{1/2}\operatorname{diag}(m_\gamma)_{\gamma\in S}
G^{1/2}$ by polar decomposition, giving convergence of the two
lists on $S$.

For completeness, adding a rank-one Hermitian matrix of either
sign changes the sum of the two list distances by at most its
trace norm. Indeed in descending order all eigenvalues move in
one direction by the minimax principle, and their changes sum to
the trace change. Splitting each eigenvalue at zero preserves this
bound. For the omitted summands the cost is thus at most
$\sum_{\gamma\notin S}|m_\gamma|$ uniformly in $N$. Deleting the
same weights from the target lists has the same cost. Exhaust
the ordinates by finite subsets. Summing the negative list proves
the formula, since $w$ is strictly positive.
\end{proof}

A finite error bound follows from the proof. For $|S|=h\ge2$,
minimum spacing $\delta$ and diameter $D$, suppose
$D\log N\le\pi N$. Then $\|G-I\|\le
\epsilon=(h-1)\pi/(\delta\log N)$ by the sine bound and row sums.
When $\epsilon<1$ the list distance in the theorem is at most
\[
 (2+\epsilon)\epsilon\sum_{\gamma\in S}|m_\gamma|
                 +2\sum_{\gamma\notin S}|m_\gamma|.
\]
Indeed $\|G^{1/2}-I\|\le\epsilon$. Expand the two factors about
$I$ and use the trace norm bound for eigenvalue lists, obtained
above by rank-one decomposition. This estimate needs information
on spacing and the tail. The limiting criterion itself uses only
the assigned local data. Neither conclusion supplies their missing
analytic hypotheses.

\subsection{A scalar estimate independent of zero spacing}\label{ss:kernel8}
We keep exactly the analytic hypotheses of \cref{prop:positive6}
and the finite triangular inverse of \cref{prop:boundarygrowth}.
One can compute increasing lower bounds for the negative mass
without diagonalising matrices. A separate bound controls how
well a negative test is detected. It uses absolute data from the
monomials and needs no lower estimate for distances between zeros.

Let $\mu=\sum m_\gamma\delta_\gamma$ as in \cref{thm:R7spectrum}.
For the completed monomials in the inversion, write
$\nu_c^{\rm mon}(\gamma)$ for their nonnegative zero orders and set
\[
 D_a=\sum_c |B_{ac}|\sum_\gamma
                      w(\gamma)\nu_c^{\rm mon}(\gamma).
\]
Each inner sum is obtained by the explicit formula with $h=w$ for
the completed monomial. In particular $\|\mu\|_{\rm TV}\le D_a$.
For $K(x)=c_0 s(x)^4$ with $s$ as in \cref{ss:positive6}, choose
$c_0>0$ so $\int K=1$. Write $K_R(x)=R K(Rx)$,
$C_1=\int |x|K(x)\,dx<\infty$ and $f_R=K_R*\mu$.
Let $y_-=\max(-y,0)$.

\begin{theorem}[Scalar tests with a finite prime cutoff]\label{thm:kernel8}
For each $R\ge1$ the function $f_R$ is given by the right hand
side of \eqref{eq:pos6} with
$h(t)=w(t)K_R(t-x)$ and prime powers through $\exp(4+2R)$.
Writing $N_R=\int_{\RR}(f_R(x))_-\,dx$, one has
\[
 \begin{split}
 0\le N_R\le \mu^-(\RR)&\le
                 (D_a-\mu(\RR))/2,\qquad
                     \lim_{R\to\infty} N_R=\mu^-(\RR),\\
 -\int\varphi\,d\mu&\le N_R+C_1D_a\,\mathrm{Lip}(\varphi)/R
 \end{split}
\]
for every Lipschitz function $0\le\varphi\le1$.
In particular the running maximum of the first $n$ integral-scale
values $N_1,\ldots,N_n$ increases to the exact mass.
Entireness is equivalent to $f_R(x)\ge0$ for every positive
integer $R$ and rational $x$.
\end{theorem}
\begin{proof}
The rescaled sinc fourth power is entire with Fourier support
$[-2R,2R]$, by convolution of four interval indicators. Multiplying
by $w$ adds at most four on each side. The contour proof in
\cref{prop:positive6} applies with the same strip decay for fixed
$R,x$. At the ordinates it gives precisely the convolution.
Positivity and unit integral of $K_R$ give $N_R\le\mu^-(\RR)$
by Tonelli. The upper bound follows from the difference of the
total variation and total mass. Symmetry and the first moment of
$K$ give
$\|K_R*\varphi-\varphi\|_\infty\le C_1\mathrm{Lip}(\varphi)/R$.
Integrate against $\mu$ and bound $-\int\varphi f_R$ by $N_R$.
On any finite set of ordinates take a piecewise linear test equal
to one on negative atoms and zero on positive atoms, valued in
$[0,1]$. The error in recovering the full negative mass is at most
the omitted total variation. First let $R$ grow and then exhaust
the atoms. This proves convergence. Finally $f_R$ is continuous,
and $w$ is strictly positive, giving the stated criterion.
\end{proof}

There is also a uniform finite bound for \emph{every} matrix in
\cref{thm:R7spectrum}. Let $M_{c,N}^{\rm mon}\succeq0$ use the
same frequencies and weights for the completed monomial $c$.
Then
\[
 \operatorname{Tr}\bigl((M_N)_-\bigr)\ \le\
 \sum_{B_{ac}<0}|B_{ac}|\operatorname{Tr} M_{c,N}^{\rm mon}
                    =\frac{D_a-\mu(\RR)}2 ,
\]
where the left side denotes the trace of the negative part.
Indeed maximise $-\operatorname{Tr}(P M_N)$ over $0\le P\le I$
and discard the positive contributions to $M_N$. This upper bound
can remain positive even when the quotient is entire. The rate
above controls a fixed Lipschitz test, not the total mass uniformly
over close opposite atoms. The local formula includes archimedean
integrals, so the finite cutoff concerns only the prime powers.

\subsection{One clause on arithmetic constituents}\label{ss:R6single}
There is a shorter conditional argument. It uses neither the
weight-one comparison nor the five analytic hypotheses. We describe
its precise external assumption, because the integrality question at
$13$ can be bypassed altogether if this assumption is granted.

\paragraph{External assumption.}
Use \file{FontaineMazur} from
\file{WeightMonodromyEveryPrime} of
\cite{R6GLnI}, specialised to the rational base field. We use just
two implications from lines 25646--25659 of \file{Challenge.lean}.
In the final equivalence take the implication from right to left,
and in the list of equivalent statements take the first entry
implying the sixth. The assertion is the projection \file{.2.1.1}
of \file{arithmetic_representations_de_rham} in
\file{Results/Main.lean}, lines 198--201. The challenge file gives
the specification. It is not a proof. Our use of this external
assertion is conditional throughout.

\begin{proposition}\label{prop:R6single}
Under this assumption let $\rho$ be a continuous semisimple
representation of $\GQ$ over $\Qlbar$, unramified outside a finite
set. Suppose that outside a finite set the geometric Frobenius
polynomials have coefficients integral over $\ZZ$ in a fixed number
field in $\Qlbar$, and that all their roots have absolute value
$p^{w/2}$ in every complex embedding for a fixed integer $w\ge0$.
For every irreducible summand $D$ of dimension $d$ there is a
number field $L\subset\Qlbar$ such that
\[
          \frac{\Tr(F_p\mid D)^d}{\det(F_p\mid D)}\in L
\]
outside a finite set of primes. In fact $L$ can be chosen
simultaneously for all summands and all positive powers of $F_p$.
\end{proposition}
\begin{proof}
We give the substitutions in the specification of \cite{R6GLnI}.
Realise $\QQ$ as the bottom intermediate field of the chosen
algebraic closure of $\QQ$ (lines 1002--1010). Choose an isomorphism
of algebraic closures over this field and a field isomorphism
$\Qlbar\simeq\CC$ as requested in line 25647. For the latter, both
fields are algebraically closed of characteristic zero and of
transcendence degree the cardinality of the continuum. No continuity
of this isomorphism is used. The two representation-theoretic
conditions in lines 19490--19495 are the invariant-complement
and invariant-subspace definitions over $\Qlbar$.

The input hypotheses give \file{IsArithmetic} of weight $w$
(lines 25615--25620). The residue-field power condition on $g$
selects arithmetic Frobenius, and the polynomial is evaluated at
$g^{-1}$. At the finitely many excluded places the polynomial
function can be filled arbitrarily. In \file{HasArithmeticTwist}
(lines 25622--25624) take $m=0$, $u=w$ and the auxiliary representation
equal to $\rho$. The defining scalar of line 21828 is a zeroth
power. Thus the right side of line 25659 holds. Its left side
supplies exactly the first entry of the list at line 25649.
No interpretation of the period ring or of local purity is needed
to transfer that entry.

By the sixth entry (lines 25657--25658) there are irreducible
representations $\tau_j$ whose characteristic polynomials multiply
to that of $\rho$ for every group element. They give the summands
of $\rho$ with multiplicities. Indeed the traces agree on the group
algebra, hence on its finite dimensional image on the direct sum
of both modules. This image is semisimple since its faithful
module is semisimple. Traces of its central primitive idempotents
give each multiplicity times the dimension of the corresponding
simple module, proving the assertion in characteristic zero.

For each $\tau_j$ the same entry gives an auxiliary representation
whose matrices are scalar multiples of those of $\tau_j$ and whose
good Frobenius polynomials lie in a fixed number field. The scalars
are nonzero by invertibility. The displayed ratio is invariant
under all such scalings. The traces and determinants of powers
of the auxiliary matrices belong to the same field by the Newton
identities. Take the compositum for the finitely many $j$.
\end{proof}

\begin{corollary}\label{cor:R6single}
Under the external assumption of \cref{ss:R6single}, the fixed
fibre satisfies $G_\ell=\GSp_{10}$ for all $\ell$.
\end{corollary}
\begin{proof}
Apply \cref{prop:R6single} to the whole $W_\ell\otimes\Qlbar$
using \cref{thm:A} and \ref{c:I1}. In a splitting take $D=D_4$. Its
determinant at $p$ is $p^6$ by the symplectic similitude pairing.
Hence $(t_{p,4,1}^2/p^3)^2\in L$ outside a finite set. The inner
quantity would have degree at most two over $L^{\rm sol}$,
contradicting degree ten in \cref{cor:tracepowers}.
\end{proof}

Even membership of these ratios in one number field on a set of
positive upper density would suffice. The argument does not
presume that a summand itself has integral eigenvalues after
a twist by one. In particular the remaining external input here
is quite distinct from that of \cref{prop:weakfm}.

\subsection{Linear relations on the full middle cohomology}\label{ss:R6span}

There is a separate route that requires no statement from
\file{constantterm/gln}. It suffices to compare the dimensions of
the linear spans of the Galois matrices on \emph{ordinary} cohomology.
Neither a comparison of Hodge projectors nor a common choice of bases
for their images is necessary.

For a representation $H_\ell$ of a group $\Gamma$ over $\Ql$ put
\[
 s_\ell(H)=\dim_{\Ql}\operatorname{span}_{\Ql}
                    \{\rho_{H_\ell}(g):g\in\Gamma\}.
\]
Extension of scalars does not change this dimension. In any basis
it is the number of matrix entries minus the dimension of the space
of homogeneous linear relations among those entries on the image.

\begin{proposition}\label{prop:R6span}
Let the $H_\ell$ have common dimension $n$. Suppose that at one prime
$H_\ell\otimes_{\Ql}\Qlbar$ has an irreducible subquotient
of dimension $a$. At another prime suppose the extended
representation is a direct sum of invariant spaces of dimensions
$b_1,\ldots,b_t$. If the two span dimensions agree, then
\[
                        a^2\le\sum_{j=1}^t b_j^2 .
\]
A sufficient condition for equality of the span dimensions is that
in suitable bases the ideals of relations on the two images in
matrix and inverse matrix coordinates be extensions of the same
ideal $J\subset\QQ[X_{ij},Y_{ij}]$.
\end{proposition}
\begin{proof}
Over the algebraic closure the span is a unital algebra. It acts
on every subquotient and maps onto the full endomorphism algebra of
an irreducible subquotient by Burnside's theorem. This gives the
lower bound. At the other prime it is contained in a block diagonal
matrix algebra of the stated dimension. For the last assertion take
the rational vector space $L$ spanned by the $n^2$ variables $X_{ij}$
alone. By exactness of scalar extension the kernel of
\[
             L\longrightarrow\QQ[X_{ij},Y_{ij}]/J
\]
extends to the kernel over each coefficient field. These kernels
are precisely the linear relations needed above. This argument
does not require $J$ to be homogeneous.
\end{proof}

\begin{corollary}\label{cor:R6span}
For the fibre \eqref{eq:lift}, let
$H_\ell=H^3_{\et}(Y_{\Qbar},\Ql)$. If $s_\ell(H)=s_3(H)$ for
all $\ell$, then $G_\ell=\GSp_{10}$ for all $\ell$. Already
$s_\ell(H)>56$ suffices at a given prime.
\end{corollary}
\begin{proof}
To see that the third Betti number is twelve, quotient by any one deck involution.
On the open torus the other three coordinates are independent, so the quotient
there is a product of three punctured projective lines. On each proper toric
orbit the free coordinates are part of a torus basis, and the remaining
boundary labels form finite sets. The inverse image in the quotient
is a disjoint union of products of punctured projective lines and tori.
The orbit filtration therefore gives compactly supported cohomology of
diagonal Hodge type. Since the quotient's rational cohomology is the
invariant part of that of a smooth projective variety, it is pure.
Its odd cohomology vanishes. Each involution thus acts by $-1$ and
$e_\chi$ acts as the identity in degree three. By Betti--\'etale
comparison, or just the dimension count with the orthogonal
idempotents in \ref{F1}, we have
\[
                    H_\ell=W_\ell\oplus U_\ell,\qquad
                    (\dim W_\ell,\dim U_\ell)=(10,2).
\]
At three the rank-ten summand is absolutely irreducible by
\cref{thm:A,thm:B}, so $s_3(H)\ge100$. At any prime with a proper
group \cref{thm:A} gives invariant blocks of dimensions four, six
and two after scalar extension. Thus $s_\ell(H)\le16+36+4=56$.
No irreducibility assertion on the last block enters this count.
\end{proof}

\paragraph{A possible external input and its scope.}
We isolate the precise use of the source archive \cite{R6spanArchive}.
As in \cite[Section~2 and Remark~2.1]{R6Barez}, the geometric
interpretation of the internal comparison statement must be specified.
We require the following assertion only for the singleton cell on
the smooth projective $Y/\QQ$, in degree three. In some bases for
ordinary rational \'etale cohomology, the full ideals of relations
on the Galois images in matrix and inverse matrix entries are
extensions of a single rational ideal. Under this assertion
\cref{prop:R6span,cor:R6span} give the conclusion. In fact only
the dimensions in the linear slice above matter. We keep this
application conditional, independently of the preceding implications.

Here are the source checks for that reading, at the revision of
\cite{R6spanArchive}. The directory names below are relative to
\file{lean/OAI/NumberTheory/Transcendence}.
\begin{enumerate}
\item In \file{Proofs/PeriodComparison.lean}, lines 558--561,
\file{G.ComparisonTheorem.assembled} has the type described in
\file{MumfordTate/G/ComparisonTheorem.lean}, lines 20--40. Its
applicability and conclusions give the geometric system and its
native results. In \file{MumfordTate/G/NativeDefs.lean}, lines
59--62, \file{monodromy} quantifies over \emph{every} prime and
every polynomial over the local coefficient field. The cofinite
restriction in lines 71--72 concerns a different field of the
structure. The rational ideal is \file{GLRelations} of the same
group for all primes, with variables for the matrix and its inverse
by \file{Groups/Group/Relations.lean}, lines 25--31 and 50--56.
\item The category in \file{Geo/Point/SFT.lean}, lines 22--24 and 78,
allows separated schemes of finite type. Thus we can apply the
assertion directly to the projective $Y$. In the directory
\file{MumfordTate/Realization}, \file{Frames.lean}, lines 53--62,
supplies frames for any cell and degree. In \file{Actual.lean},
lines 27--28 and 92--98, the field \file{cell} gives geometricity.
Take the usual embedding of $\QQ$ and the bottom intermediate field
of $\CC$ over $\QQ$. Lines 44--52 identify the adic matrices with
pullbacks on the geometric fibre in a basis. Changing that basis
or reindexing the group by inversion leaves the span dimension
unchanged.
\item In \file{Deep/Et}, \file{Cohom.lean}, lines 50--68, takes
derived sections of constant coefficients on the small \'etale
site. The towers in \file{Adic.lean}, lines 355--385 and 594--613,
use coefficients $\ZZ/\ell^m$, followed by inverse limit and
rationalisation. The singleton identification in
\file{AdicOps.lean}, lines 244--256, is levelwise bijective and
respects pullback by \file{Along.lean}, lines 348--352.
For this smooth projective variety the finite coefficient groups are
finite, so the inverse systems are Mittag--Leffler and no derived
limit term changes the answer.
\end{enumerate}
These are source-level checks. We have not replayed the archive or
verified its entire construction of the \'etale comparison. The
internal assertion is separate from the selected comparator targets
listed in the accompanying documentation.

\subsection{Transferring the span through constituents}\label{ss:R7transfer}
Here we specify an alternative external input for the dimension
test. Long~\cite{R7Long} studies much stronger simultaneous
independence statements under assumptions from the same archive.
We give the short argument for two coefficient fields since only
one direction of transport is needed for the fixed fibre and it
avoids interpreting Hodge or period comparison data.

\begin{proposition}\label{prop:R7transfer}
Let $V_i$ for $i=1,2$ be continuous, finitely ramified representations
of $\GQ$ over $\overline{\QQ}_{\ell_i}$, with identical geometric
Frobenius polynomials away from finitely many primes after respective
field isomorphisms to $\CC$. Suppose each absolutely simple type of
$V_1^{\rm ss}$ admits a continuous finitely ramified representation
at $\ell_2$ with its Frobenius polynomials in this sense.
The number of simple factors counted with multiplicity cannot decrease
from $V_1$ to $V_2$. If transport also holds in reverse, the simple
dimensions and multiplicities match type by type, and the span
dimensions on the semisimplifications agree.
\end{proposition}
\begin{proof}
Choose one transport of each type, semisimplify, and take their
direct sum with the original multiplicities. Its character at
$\ell_2$ agrees with that of $V_2$ on good Frobenius classes by
injectivity of the chosen field isomorphism. Chebotarev and continuity
at this one prime give equality everywhere. By the character argument
of \cref{prop:R6single} this sum is $V_2^{\rm ss}$. Each transported
type contributes at least one factor. Reverse transport forces equality
of lengths, so each transport is simple. Two distinct types cannot
merge, since equality of their transported characters would imply
equality on the original good classes and hence the same original
type. Finally the span dimension on a semisimple module is the sum
of squared dimensions of its distinct simple types, as in
the Artin--Wedderburn decomposition over the algebraic closure. No continuity of a field isomorphism to $\CC$
has been used.
\end{proof}

\begin{corollary}\label{cor:R7transfer}
Under the external assumption of \cref{ss:R6single}, including
the implication from entry six to entry four in the equivalence
cited there, transport in
both directions holds in \cref{prop:R7transfer} if both systems
satisfy the integral purity hypothesis of \cref{prop:R6single}.
For the fixed fibre this gives $s_\ell(H)=104$ at every prime.
All the rational fibres of \cref{cor:rows} also have full
rank-ten monodromy at every prime under the same assumption.
\end{corollary}
\begin{proof}
Apply the substitutions of \cref{prop:R6single} to the
semisimplification at the source. Its Frobenius polynomials are
unchanged. The sixth entry gives continuous irreducibles $\tau_j$
with the indicated arithmetic twists. Each $\tau_j$ is semisimple
and satisfies the \emph{sixth entry for itself}, taking a one-term
product. Use entry six implying entry four for $\tau_j$ in
\cite[lines 25646--25659]{R7GLn}. This gives membership at both
chosen isomorphisms in one compatible system for $\tau_j$.
In the same file, lines 22522--22533 supply the common polynomials
at almost all geometric Frobenii and trivial inertia away from a
finite set, and lines 19484--19488 give continuity through the
geometricity field. Thus these are precisely the transports needed
above. No assertion that arbitrary transported members are irreducible
is required as input.

For $H$ the hypotheses follow from smooth projective good reduction
and purity, with semisimplicity by \cref{thm:A} and the non-CM calculation in \cref{sec:joint}.
Alternatively transport only from $\ell$ to $3$. A decomposition of
length three cannot give length two there. For the varying rows
apply the argument to $W$ alone using \cref{cor:rows}, its common
integral pure polynomials and its absolute irreducibility at $3$.
\end{proof}

Sutherland's independent checks~\cite{R7Suth} include the assembled
challenge target used here. The distinction between checking a
formal declaration and identifying its terms with the intended
mathematical objects is relevant for both archives. We retain the
explicit external hypothesis in \cref{cor:R7transfer}.

\section{Open questions}\label{sec:abfopen}
Can one exclude the $4+6$ decomposition at every coefficient
prime using only the geometry of this fibre and the local
polynomials, without the external hypotheses on integrality,
companions or trace fields? The estimate in \cref{cor:r4strong}
and the finite certificate in \cref{B9} allow exceptional primes
beyond the tested range.

For the same ordered fibre, \cite[Corollary~13.1]{Ramification}
excludes such a splitting using arithmetic tensor curve reciprocity
and ramification in factor fields. That result concerns the algebraic
group and is independent of the finite sweep.

A separate question is whether the integral image is maximal at
all sufficiently large odd primes. Even an all-prime assertion
about algebraic monodromy would leave this question open.
By \cref{prop:r4prim,prop:r4max}, it amounts to ruling out
residual invariants of the primitive exterior square at all
sufficiently large primes. The analytic conclusions of Part~II
remain subject to the hypotheses specified there.

\section{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883833}{10.5281/zenodo.25883833}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
Device programs and recorded outputs accompany the host checks.
The device logs document earlier runs. Rechecking a summary does
not repeat the enumeration that produced it.
The algorithm of \cref{thm:fourlevels} and the reduction in
\cref{thm:digit} can be checked in \file{code/levels} and \file{code/r5}.
The files in \file{code/next} contain the two independent device summaries
for the last interval of \cref{gpu9}, with separate checks on the
count and sum of primes and a short upper interval.
The local fields are tested by the programs in \file{code/fields}.
\begin{itemize}
\item In \file{code/exact}, \file{split.cpp} and \file{verify.py} reconstruct all fifty $T_q$ and ten local factors. Integer convolutions and the elliptic recurrence provide an independent
 route to the quintics. The direct Fourier calculation below is a cross-check.
\item \file{toricrows.cpp} and \file{frobpoly.py} compute the sums $T_q$ and $D_q$ of \cref{ss:data} for
 $q=p^r$, $r\le5$, the traces~\eqref{eq:traces} and the polynomials $P_p$, $R_p$ of \cref{tab:frob}, and
 perform the checks of \cref{comp:frob}. The field $\FF_q$ is represented by a primitive polynomial found by
 the program; the fourfold convolutions are computed as two cyclic convolutions by a zero-padded
 floating-point Fourier transform, rounded and verified by exact identities, followed by an exact integer
 correlation.
\item \file{verify_monodromy.py} performs the checks of \cref{comp:galois}, the factorisations of
 \cref{tab:gal}, and the verifications used in \cref{prop:three,prop:tests}.
\item \file{certify_ell.py} computes the factorisation patterns of the nine quintics modulo all primes below
 $10^6$ and produces \cref{tab:million} and the portion below $10^6$ of $\mathcal U$ of \cref{thm:B}(2) (file
 \file{certify_ell_undecided.json}).
\item \file{random_configs.py} produces the samples of \cref{tab:random}.
\item \file{traces_table.py} computes the traces $\Tr(F_p\mid W_\ell)$ and $a_p(E)$ for the $4199$ primes
 $11\le p\le40\,000$ (file \file{traces_r1_40000.csv}), used in the numerical checks of Part~II.

\item The checks in Part~II use \file{moments.py} and \file{checks_p5.py}.
\end{itemize}
\section*{Provenance and verification}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting, computational tests and review. The accompanying archive
separates finite computations from proof dependencies. These arguments
have not been formally verified.


\begin{thebibliography}{999}
\raggedright
\bibitem{SevenVIII}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Cyclic hyperplane periods, their Hodge numbers and the differential rank of products of
trinomial coefficients} (Seven Lines~VIII),
Hexagon preprint 2612.10034v1, 28 December 2026.
\extlink{https://hexagonmath.org/pdf/2612.10034v1}{hexagonmath.org/pdf/2612.10034v1}.

\bibitem{SevenX}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Reciprocal hyperplane periods and the elliptic factor of a double octic} (Seven Lines~X),
Hexagon preprint 2612.10036v1, 28 December 2026.
\extlink{https://hexagonmath.org/pdf/2612.10036v1}{hexagonmath.org/pdf/2612.10036v1}.

\bibitem{SevenIX}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Boundary terms and Frobenius traces for cyclic hyperplane arrangements} (Seven Lines~IX),
Hexagon preprint 2612.10033v1, 28 December 2026.
\extlink{https://hexagonmath.org/pdf/2612.10033v1}{hexagonmath.org/pdf/2612.10033v1}.

\bibitem{Pan}
L.~Pan, \emph{The Fontaine--Mazur conjecture in the residually reducible case}, J. Amer. Math. Soc.
\textbf{35} (2022), 1031--1169. \extlink{https://doi.org/10.1090/jams/991}{doi:10.1090/jams/991};
\extlink{https://arxiv.org/abs/1901.07166}{arXiv:1901.07166}.

\bibitem{BLGGT14}
T.~Barnet-Lamb, T.~Gee, D.~Geraghty and R.~Taylor,
\emph{Potential automorphy and change of weight},
Ann. of Math. (2) \textbf{179} (2014), 501--609.
\extlink{https://doi.org/10.4007/annals.2014.179.2.3}{doi:10.4007/annals.2014.179.2.3};
\extlink{https://arxiv.org/abs/1010.2561}{arXiv:1010.2561}.

\bibitem{Larsen}
M.~Larsen, \emph{Maximality of Galois actions for compatible systems}, Duke Math. J. \textbf{80} (1995),
601--630. \extlink{https://doi.org/10.1215/S0012-7094-95-08021-1}{doi:10.1215/S0012-7094-95-08021-1}.

\bibitem{V}
OpenAI, \emph{Weight--monodromy and Frobenius semisimplicity from one coefficient prime}, The arithmetic tensor curve V, 30 December 2026.
\atcsource{V}{Source}, lines 147--220 and 18326--18365. Theorem numbers refer to this source.

\bibitem{PTenATC}
OpenAI, \emph{The arithmetic tensor curve}, repository
\texttt{openai/math}, revision \texttt{a2bbc6fd79ca}.
Theorem \texttt{galoisReciprocity},
\extlink{https://github.com/openai/math/blob/a2bbc6fd79ca/lean/ComparatorChallenges/GaloisReciprocity.lean}{formal statement and definitions}
and
\extlink{https://github.com/openai/math/blob/a2bbc6fd79ca/lean/OAI/NumberTheory/Langlands/Challenges/GaloisReciprocity.lean}{solution}.

\bibitem{SerreOpen}
J.-P.~Serre, \emph{Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques}, Invent.
Math. \textbf{15} (1972), 259--331. \extlink{https://doi.org/10.1007/BF01405086}{doi:10.1007/BF01405086}.

\bibitem{Faltings}
G.~Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern}, Invent. Math.
\textbf{73} (1983), 349--366. \extlink{https://doi.org/10.1007/BF01388432}{doi:10.1007/BF01388432}.

\bibitem{LarsenPink92}
M.~Larsen and R.~Pink, \emph{On $\ell$-independence of algebraic monodromy groups in compatible systems of
representations}, Invent. Math. \textbf{107} (1992), 603--636.
\extlink{https://doi.org/10.1007/BF01231904}{doi:10.1007/BF01231904}.

\bibitem{Hui13}
C.~Y.~Hui, \emph{Monodromy of Galois representations and equal-rank subalgebra equivalence}, Math. Res.
Lett. \textbf{20} (2013), 705--728.
\extlink{https://doi.org/10.4310/MRL.2013.v20.n4.a8}{doi:10.4310/MRL.2013.v20.n4.a8}.

\bibitem{PatrikisTaylor}
S.~Patrikis and R.~Taylor, \emph{Automorphy and irreducibility of some $\ell$-adic representations},
Compos. Math. \textbf{151} (2015), 207--229.
\extlink{https://doi.org/10.1112/S0010437X14007519}{doi:10.1112/S0010437X14007519}.

\bibitem{CynkMeyer}
S.~Cynk and C.~Meyer, \emph{Geometry and arithmetic of certain double octic Calabi--Yau manifolds},
Canad. Math. Bull. \textbf{48} (2005), 180--194.
\extlink{https://doi.org/10.4153/CMB-2005-016-7}{doi:10.4153/CMB-2005-016-7}.

\bibitem{Chavdarov}
N.~Chavdarov, \emph{The generic irreducibility of the numerator of the zeta function in a family of curves
with large monodromy}, Duke Math. J. \textbf{87} (1997), 151--180.
\extlink{https://doi.org/10.1215/S0012-7094-97-08707-X}{doi:10.1215/S0012-7094-97-08707-X}.

\bibitem{DeligneWeilII}
P.~Deligne, \emph{La conjecture de Weil.~II}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{52} (1980),
137--252. \extlink{https://doi.org/10.1007/BF02684780}{doi:10.1007/BF02684780}.

\bibitem{KatzMessing}
N.~M.~Katz and W.~Messing, \emph{Some consequences of the Riemann hypothesis for varieties over finite
fields}, Invent. Math. \textbf{23} (1974), 73--77.
\extlink{https://doi.org/10.1007/BF01405203}{doi:10.1007/BF01405203}.

\bibitem{Tsuji}
T.~Tsuji, \emph{$p$-adic \'etale cohomology and crystalline cohomology in the semi-stable reduction case},
Invent. Math. \textbf{137} (1999), 233--411.
\extlink{https://doi.org/10.1007/s002220050330}{doi:10.1007/s002220050330}.

\bibitem{Serre68}
J.-P.~Serre,
\emph{Abelian $\ell$-adic representations and elliptic curves},
W.~A.~Benjamin, New York, 1968; reprinted by A~K~Peters, Wellesley, MA, 1998.
\extlink{https://doi.org/10.1201/9781439863862}{doi:10.1201/9781439863862}.

\bibitem{SerreChebotarev}
J.-P.~Serre, \emph{Quelques applications du th\'eor\`eme de densit\'e de Chebotarev}, Publ. Math. Inst.
Hautes \'Etudes Sci. \textbf{54} (1981), 123--201.
\extlink{https://doi.org/10.1007/BF02698692}{doi:10.1007/BF02698692}.

\bibitem{Ribet}
K.~A.~Ribet, \emph{Galois action on division points of abelian varieties with real multiplications}, Amer.
J. Math. \textbf{98} (1976), 751--804. \extlink{https://doi.org/10.2307/2373815}{doi:10.2307/2373815}.

\bibitem{P1FL}
J.-M.~Fontaine and G.~Laffaille, \emph{Construction de repr\'esentations $p$-adiques},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{15} (1982), 547--608.
\extlink{https://doi.org/10.24033/asens.1437}{doi:10.24033/asens.1437}.

\bibitem{P1Ume}
N.~Umezaki, \emph{A uniform bound for the order of monodromy},
Math. Res. Lett. \textbf{23} (2016), 929--937.
\extlink{https://arxiv.org/abs/1402.5707}{arXiv:1402.5707}.

\bibitem{P1GHLS}
T.~Gee, F.~Herzig, T.~Liu and D.~Savitt, \emph{Potentially crystalline lifts of certain prescribed types},
Doc. Math. \textbf{22} (2017), 397--422.
\extlink{https://arxiv.org/abs/1506.01050}{arXiv:1506.01050}.

\bibitem{P1Wier}
H.~Wiersema, \emph{Serre weights and the Breuil--M\'ezard conjecture for modular forms},
J. Th\'eor. Nombres Bordeaux \textbf{33} (2021), 107--124.
\extlink{https://doi.org/10.5802/jtnb.1154}{doi:10.5802/jtnb.1154}.
\extlink{https://arxiv.org/abs/2004.07587}{arXiv:2004.07587}.

\bibitem{P1KW}
C.~Khare and J.-P.~Wintenberger, \emph{Serre's modularity conjecture, I and II},
Invent. Math. \textbf{178} (2009), 485--504 and 505--586.
\extlink{https://www.math.ucla.edu/~shekhar/papers/results.pdf}{Part I, author's manuscript}.

\bibitem{P1Esn}
H.~Esnault, \emph{Deligne's integrality theorem in unequal characteristic and rational points
over finite fields}, with an appendix by P.~Deligne and H.~Esnault,
Ann. of Math. (2) \textbf{164} (2006), 715--730.
\extlink{https://doi.org/10.4007/annals.2006.164.715}{doi:10.4007/annals.2006.164.715}.

\bibitem{digitHarvey} D.~Harvey, \emph{Computing zeta functions of arithmetic schemes},
\extlink{https://arxiv.org/abs/1402.3439}{arXiv:1402.3439}.

\bibitem{digitKyng} M.~Kyng, \emph{Computing zeta functions of algebraic curves using
Harvey's trace formula}, Res. Number Theory \textbf{8} (2022), article 100.
\extlink{https://doi.org/10.1007/s40993-022-00398-7}{doi:10.1007/s40993-022-00398-7}.

\bibitem{r4Hui}
C.~Y.~Hui, \emph{Monodromy of subrepresentations and irreducibility of low degree
automorphic Galois representations}, J. Lond. Math. Soc. (2),
\extlink{https://doi.org/10.1112/jlms.12811}{doi:10.1112/jlms.12811}.
Theorem numbering as in
\extlink{https://arxiv.org/abs/2208.04002v2}{arXiv:2208.04002v2}.

\bibitem{r4TZ}
J.~Thorner and A.~Zaman, \emph{A unified and improved Chebotarev density theorem},
\extlink{https://arxiv.org/abs/1803.02823v3}{arXiv:1803.02823v3}.

\bibitem{Lean}
OpenAI, \emph{Arithmetic tensor curve, Lean sources}, \href{https://github.com/openai/math/blob/a2bbc6fd79ca/lean/docs/389.md}{catalogue}. Relevant definitions and declarations are in
\leanmod{FRep/TraceDefs}{TraceDefs},
\leanmod{FRep/TensorMatch}{TensorMatch},
\leanmod{Endpoint}{Endpoint},
\leanmod{TraceAPI}{TraceAPI},
\leanmod{WeightMonodromy/TraceClosure}{TraceClosure} and
\leanmod{WeightMonodromy/LabelClosure}{LabelClosure}.

\bibitem{VI}
OpenAI, \emph{Geometric Galois representations and their companions on the arithmetic tensor curve}, The arithmetic tensor curve VI, 30 December 2026.
\atcsource{VI}{Source}, lines 350--376 and 391--426.

\bibitem{Tate65}
J.~Tate,
\emph{Algebraic cycles and poles of zeta functions},
in: Arithmetical algebraic geometry (Proc. Conf. Purdue Univ., 1963),
Harper \& Row, New York, 1965, 93--110.

\bibitem{FontaineMazur95}
J.-M.~Fontaine and B.~Mazur,
\emph{Geometric Galois representations},
in: Elliptic curves, modular forms, \& Fermat's last theorem (Hong Kong, 1993),
Ser. Number Theory I, Int. Press, Cambridge, MA, 1995, 41--78.

\bibitem{Taylor04}
R.~Taylor,
\emph{Galois representations},
Ann. Fac. Sci. Toulouse Math. (6) \textbf{13} (2004), 73--119.
\extlink{https://doi.org/10.5802/afst.1065}{doi:10.5802/afst.1065};
\extlink{https://arxiv.org/abs/math/0212403}{arXiv:math/0212403}.

\bibitem{JacquetShalika76}
H.~Jacquet and J.~A.~Shalika,
\emph{A non-vanishing theorem for zeta functions of $\mathrm{GL}_n$},
Invent. Math. \textbf{38} (1976), 1--16.
\extlink{https://doi.org/10.1007/BF01390166}{doi:10.1007/BF01390166}.

\bibitem{BucurKedlaya16}
A.~Bucur and K.~S.~Kedlaya,
\emph{An application of the effective Sato--Tate conjecture},
in: Frobenius distributions: Lang--Trotter and Sato--Tate conjectures,
Contemp. Math. \textbf{663}, Amer. Math. Soc., Providence, RI, 2016, 45--56.
\extlink{https://doi.org/10.1090/conm/663/13349}{doi:10.1090/conm/663/13349};
\extlink{https://arxiv.org/abs/1301.0139}{arXiv:1301.0139}.

\bibitem{NewtonThorne21a}
J.~Newton and J.~A.~Thorne,
\emph{Symmetric power functoriality for holomorphic modular forms},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{134} (2021), 1--116.
\extlink{https://doi.org/10.1007/s10240-021-00127-3}{doi:10.1007/s10240-021-00127-3};
\extlink{https://arxiv.org/abs/1912.11261}{arXiv:1912.11261}.

\bibitem{NewtonThorne21b}
J.~Newton and J.~A.~Thorne,
\emph{Symmetric power functoriality for holomorphic modular forms, II},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{134} (2021), 117--152.
\extlink{https://doi.org/10.1007/s10240-021-00126-4}{doi:10.1007/s10240-021-00126-4};
\extlink{https://arxiv.org/abs/2009.07180}{arXiv:2009.07180}.

\bibitem{HIJT22}
A.~Hoey, J.~Iskander, S.~Jin and F.~Trejos Su\'arez,
\emph{An unconditional explicit bound on the error term in the Sato--Tate conjecture},
Q. J. Math. \textbf{73} (2022).
\extlink{https://doi.org/10.1093/qmath/haac004}{doi:10.1093/qmath/haac004};
\extlink{https://arxiv.org/abs/2108.03520}{arXiv:2108.03520}.

\bibitem{Murty85}
V.~K.~Murty,
\emph{Explicit formulae and the Lang--Trotter conjecture},
Rocky Mountain J. Math. \textbf{15} (1985), 535--551.
\extlink{https://doi.org/10.1216/RMJ-1985-15-2-535}{doi:10.1216/RMJ-1985-15-2-535}.

\bibitem{RouseThorner17}
J.~Rouse and J.~Thorner,
\emph{The explicit Sato--Tate conjecture and densities pertaining to Lehmer-type questions},
Trans. Amer. Math. Soc. \textbf{369} (2017), 3575--3604.
\extlink{https://doi.org/10.1090/tran/6793}{doi:10.1090/tran/6793};
\extlink{https://arxiv.org/abs/1305.5283}{arXiv:1305.5283}.

\bibitem{Thorner21}
J.~Thorner,
\emph{Effective forms of the Sato--Tate conjecture},
Res. Math. Sci. \textbf{8} (2021), Paper No.~4.
\extlink{https://doi.org/10.1007/s40687-020-00234-3}{doi:10.1007/s40687-020-00234-3};
\extlink{https://arxiv.org/abs/2002.10450}{arXiv:2002.10450}.

\bibitem{MV07}
H.~L.~Montgomery and R.~C.~Vaughan,
\emph{Multiplicative number theory I. Classical theory},
Cambridge Studies in Advanced Mathematics \textbf{97}, Cambridge Univ. Press, Cambridge, 2007.
\extlink{https://doi.org/10.1017/CBO9780511618314}{doi:10.1017/CBO9780511618314}.

\bibitem{IK04}
H.~Iwaniec and E.~Kowalski,
\emph{Analytic number theory},
Amer. Math. Soc. Colloq. Publ. \textbf{53}, Amer. Math. Soc., Providence, RI, 2004.
\extlink{https://doi.org/10.1090/coll/053}{doi:10.1090/coll/053}.

\bibitem{BtD85}
T.~Br\"ocker and T.~tom~Dieck,
\emph{Representations of compact Lie groups},
Graduate Texts in Mathematics \textbf{98}, Springer, New York, 1985.
\extlink{https://doi.org/10.1007/978-3-662-12918-0}{doi:10.1007/978-3-662-12918-0}.

\bibitem{LangTrotter76}
S.~Lang and H.~Trotter,
\emph{Frobenius distributions in $\mathrm{GL}_2$-extensions},
Lecture Notes in Mathematics \textbf{504}, Springer, Berlin, 1976.
\extlink{https://doi.org/10.1007/BFb0082087}{doi:10.1007/BFb0082087}.

\bibitem{Zywina15}
D.~Zywina,
\emph{Bounds for the Lang--Trotter conjectures},
in: SCHOLAR---a scientific celebration highlighting open lines of arithmetic research,
Contemp. Math. \textbf{655}, Amer. Math. Soc., Providence, RI, 2015, 235--256.
\extlink{https://doi.org/10.1090/conm/655/13206}{doi:10.1090/conm/655/13206};
\extlink{https://arxiv.org/abs/1508.07682}{arXiv:1508.07682}.

\bibitem{ThornerZaman18}
J.~Thorner and A.~Zaman,
\emph{A Chebotarev variant of the Brun--Titchmarsh theorem and bounds for the Lang--Trotter conjectures},
Int. Math. Res. Not. IMRN \textbf{2018}, no.~16, 4991--5027.
\extlink{https://doi.org/10.1093/imrn/rnx031}{doi:10.1093/imrn/rnx031};
\extlink{https://arxiv.org/abs/1606.09238}{arXiv:1606.09238}.

\bibitem{Koblitz88}
N.~Koblitz,
\emph{Primality of the number of points on an elliptic curve over a finite field},
Pacific J. Math. \textbf{131} (1988), 157--165.
\extlink{https://doi.org/10.2140/pjm.1988.131.157}{doi:10.2140/pjm.1988.131.157}.

\bibitem{Zywina11}
D.~Zywina,
\emph{A refinement of Koblitz's conjecture},
Int. J. Number Theory \textbf{7} (2011), 739--769.
\extlink{https://doi.org/10.1142/S1793042111004411}{doi:10.1142/S1793042111004411};
\extlink{https://arxiv.org/abs/0909.5280}{arXiv:0909.5280}.

\bibitem{Bombieri6}
E.~Bombieri and J.~C.~Lagarias, \emph{Complements to Li's criterion
for the Riemann hypothesis}, J. Number Theory \textbf{77} (1999),
274--287. \extlink{https://doi.org/10.1006/jnth.1999.2392}{doi:10.1006/jnth.1999.2392}.

\bibitem{R6GLnI}
\emph{constantterm/gln}, revision
\extlink{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{\texttt{9924a353b78b}}.
\extlink{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Challenge.lean\#L25646-L25659}{\file{Challenge.lean}, lines 25646--25659}
and
\extlink{https://github.com/constantterm/gln/blob/9924a353b78b2920c20fdf585ae0e302d6206451/Results/Main.lean\#L198-L201}{\file{Results/Main.lean}, lines 198--201}.

\bibitem{R6spanArchive}
OpenAI, \emph{Arithmetic tensor geometry, periods and transcendence},
Lean archive, family 382, revision
\extlink{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/docs/382.md}{\texttt{d8a83e95f278}}.
\extlink{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Proofs/PeriodComparison.lean\#L558-L561}{Comparison theorem}
and
\extlink{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/MumfordTate/G/NativeDefs.lean\#L59-L62}{monodromy assertion}.

\bibitem{R6Barez}
S.~Barez, \emph{Mixed Mumford--Tate comparison at every prime
from affine monodromy over $\QQ$}, 2026.
\extlink{https://hexagonmath.org/pdf/2612.04513v1\#page=3}{Hexagon 2612.04513v1, Section~2}.

\bibitem{R7Long}
C.~D.~Long, \emph{Independence of $\ell$ for disconnected monodromy
groups and recovery of constituents}, preprint, 31 December 2026.
\extlink{https://hexagonmath.org/2612.13187v1}{Hexagon 2612.13187v1}.

\bibitem{R7GLn}
\emph{constantterm/gln}, revision
\extlink{https://github.com/constantterm/gln/tree/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474}{\texttt{2e2c0bfdd88e}},
\extlink{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/Challenge.lean\#L22522-L22533}{membership}
and \extlink{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/Challenge.lean\#L25646-L25659}{equivalence}.

\bibitem{R7Suth}
A.~V.~Sutherland, \emph{Verification files for Lean proofs of
Langlands reciprocity for $\mathrm{GL}_n$ and related results},
\extlink{https://math.mit.edu/~drew/gln/}{MIT verification report},
update of 1 January 2027.
\bibitem{Ramification}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Ramification of fields of factors of Frobenius powers and irreducibility at every prime},
research preprint (2027), Corollary~13.1.

\bibitem{CodeZenodo}
S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Reproducibility supplement to ``Maximal integral images and a quantitative sieve for a rank-ten reciprocal motive''},
software and verification materials, Zenodo, reserved DOI
\href{https://doi.org/10.5281/zenodo.25883833}{10.5281/zenodo.25883833}.
\end{thebibliography}
\end{document}